\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,amsfonts,mathtools}
\usepackage{enumitem}
\usepackage{booktabs}
\usepackage{longtable}
\usepackage{array}
\usepackage{multirow}
\usepackage{microtype}
\usepackage[dvipsnames]{xcolor}
\usepackage[colorlinks=true,linkcolor=MidnightBlue,citecolor=OliveGreen,urlcolor=RoyalBlue]{hyperref}

\allowdisplaybreaks
\numberwithin{equation}{section}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{maintheorem}{Theorem}

\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\newtheorem{construction}[theorem]{Construction}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\Gm}{\mathbb{G}_m}

\newcommand{\Qbar}{\overline{\Q}}
\newcommand{\Fbar}{\overline{F}}
\newcommand{\Kbar}{\overline{K}}

\newcommand{\GL}{\mathrm{GL}}
\newcommand{\SL}{\mathrm{SL}}
\newcommand{\PGL}{\mathrm{PGL}}
\newcommand{\PSL}{\mathrm{PSL}}
\newcommand{\GO}{\mathrm{GO}}

\newcommand{\GSp}{\mathrm{GSp}}
\newcommand{\TI}{\mathrm{TI}}
\newcommand{\TISL}{\mathrm{TI}_{\mathrm{SL}}}

\DeclareMathOperator{\Aut}{Aut}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\Stab}{Stab}
\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\Br}{Br}
\DeclareMathOperator{\Pic}{Pic}
\DeclareMathOperator{\Jac}{Jac}
\DeclareMathOperator{\Spec}{Spec}
\DeclareMathOperator{\Sym}{Sym}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\Nm}{N}
\DeclareMathOperator{\Lie}{Lie}
\DeclareMathOperator{\Cent}{Cent}
\DeclareMathOperator{\Hess}{Hess}
\DeclareMathOperator{\disc}{disc}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\coker}{coker}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\rad}{rad}
\DeclareMathOperator{\sgn}{sgn}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\Span}{span}
\DeclareMathOperator{\Pure}{Pure}

\DeclareMathOperator{\Frob}{Frob}
\DeclareMathOperator{\vol}{vol}
\DeclareMathOperator{\Flat}{Flat}

\newcommand{\Sha}{\mathrm{III}}

\title[Decoupled Complexity and Local-to-Global Thresholds for Rational TI]{Decoupled Complexity and Local-to-Global Thresholds\\for Rational Tensor Isomorphism:\\Matrix Pencils, Connected Norm Tori, and Sharp Betti Dichotomies\\in Four- and Six-Dimensional Rational Homotopy}

\author{David Ganz}
\date{December 2026}


\begin{document}

\begin{abstract}
We determine the exact format boundary for arithmetic complexity reductions on rational $3$-tensors and the exact Hasse (local-to-global) format thresholds for matrix pencils under the general linear action ($\TI_{\Q}$, via $\GL_p \times \GL_q \times \GL_r$) and the special linear action ($\TISL{}_{,\Q}$, via $\SL_p \times \SL_q \times \SL_r$), establish Hasse rigidity for generic smooth determinantal $3 \times 3 \times 3$ tensors (and all smooth determinantal tensors whose cubic admits a $\Q$-rational inflection point, leaving open the non-split $2$-torsion boundary locus), and transfer these multilinear thresholds into sharp Betti-number dichotomies in four- and six-dimensional rational homotopy theory. Our results establish an unconditional separation in one direction ($\TI_{\Q} \in \mathbf{P}$ with Hasse failure) and unconditional Hasse validity paired with number-theoretic hardness reductions in the opposite direction.

First, for matrix pencils ($2 \times m \times n$, where $\TI_{\Q}$ lies unconditionally in $\mathbf{P}$), we prove that the Hasse principle for ordinary $\TI_{\Q}$ holds unconditionally whenever $\min(m, n) \le 3$ across all singular, rectangular, and Jordan Kronecker types, and fails for every format with $\min(m, n) \ge 4$. At the minimal failing pencil format $2 \times 4 \times 4$ (volume $32$), we construct an explicit integer equianharmonic binary-quartic companion pencil and its scaled Hessian pencil realizing a nontrivial non-abelian class in $\Sha^1(\Q, A_4)$ over a $D_4$ octic field. By contrast, for special-linear isomorphism $\TISL{}_{,\Q}(2 \times m \times n)$ ($1 \le m \le n$), disconnected orthogonal component-switching lowers the threshold strictly below $2 \times 4 \times 4$: the Hasse principle fails already at $2 \times 2 \times 3$ (volume $12$) for general pencils, holds on strictly concise $2 \times 2 \times n$ ($n \le 4$) and $2 \times 3 \times n$ ($n \in \{3, 5, 6\}$, with no concise tensors for $n > 6$) while failing uniquely among strictly concise $2 \times 3 \times n$ formats at $2 \times 3 \times 4$ (volume $24$) via $\Q(\sqrt{-231})$, and holds unconditionally for $\min(m, n) \le 3$ whenever the full $\GL$-stabilizer is connected; at $2 \times 4 \times 4$ (volume $32$), an explicit biquadratic companion pencil over $\Q(\sqrt{13},\sqrt{17})$ yields a norm-torus $\TISL{}_{,\Q}$ Hasse failure (driven by its connected strict stabilizer $R^1_{\Q(\sqrt{13},\sqrt{17})/\Q}\Gm$ without component switching, while the full stabilizer retains the projective $V_4$-symmetry common to all nondegenerate binary quartics).

Second, across general formats $p \times q \times r$, we establish a sharp format boundary for arithmetic reductions: $\min(p, q, r) \le 2$ lies unconditionally in $\mathbf{P}$, whereas every format with $\min(p, q, r) \ge 3$ (starting at $3 \times 3 \times 3$) admits a deterministic polynomial-time Karp reduction from rational ternary conic solvability, a randomized reduction from composite quadratic residuosity, and a GRH-conditional factoring reduction to transporter search via an explicit concise $3 \times 3 \times 3$ conic-determinant family $M_{a,b}$. Conversely, using Beauville's determinantal line-bundle correspondence, the Albert--Brauer--Hasse--Noether theorem, and cyclicity of the Sylow $3$-subgroup of $\GL_2(\F_3)$, we prove that every smooth determinantal $3 \times 3 \times 3$ rational tensor whose Beauville class $\mathcal{L}_M \in \Pic^0_{C/\Q}(\Q)$ is not $2$-torsion---or whose determinantal plane cubic $C$ admits a $\Q$-rational inflection point---unconditionally satisfies the Hasse principle for $\TI_{\Q}$ (together with the conic-hard family $M_{a,b}$, separating from $\mathbf{P}$ assuming hardness of composite quadratic residuosity, while leaving open whether the Hasse principle holds on the excluded non-split $2$-torsion stabilizer-extension locus and reconciling with Bhargava--Ho's $3$-Selmer parameterization of $3 \times 3 \times 3$ cubes).

Third, we construct an explicit strictly concise $8 \times 8 \times 8$ integer $3$-tensor $T_L$ whose $\GL_8^3$-stabilizer is strictly connected and isomorphic to $\Gm^2 \times R^1_{L/\Q}\Gm$, and generalize it via $(d_i - 1)$-step Galois-norm-tower algebras to realize every finite abelian group $A$ via an exact bijection $\Sha^1(\Q, G_{T_A}) \cong A$ with connected stabilizer. Fourth, we establish sharp topological local-to-global dichotomies: for simply connected $4$-complexes with vanishing $H^3$, we prove an exact threshold in $b_4$---rational homotopy equivalence satisfies the Hasse principle unconditionally when $b_4 = 1$ (for all $b_2 \ge 1$) and fails for $b_4 \ge 2$ (witnessed at $b_4 = 2, b_2 = 8$ by an explicit $10$-cell pair); for closed simply connected smooth spin $6$-manifolds, we prove the exact minimal threshold in $b_2$ itself---the Hasse principle holds unconditionally when $b_2 \le 2$ (for all $b_3 \ge 0$) and fails already at $b_2 = 3$ for both rational homotopy equivalence and mutual rational domination, witnessed by two explicit primitive integer ternary cubics obtained via Brauer-free $C_3 \times S_3$ Galois descent over $\Q(\zeta_{19})^+(\sqrt[3]{37}, \omega)$. Fifth, we establish an unconditional linear-time concise reduction $\TI_K \le_p \TISL{}_{,K}$ over every field $K$ via a $3 \times 3 \times 4$ $\{0,1\}$-gadget and prove a zero-or-infinite Kummer charge dichotomy separating connected algebraic group characters from disconnected pencil stabilizers.
\end{abstract}

\maketitle
\tableofcontents
\newpage

\section{Introduction, Main Results, and Architectural Synthesis}\label{sec:intro}

\subsection{The Arithmetic Landscape of Tensor Isomorphism}

Let $K$ be a field and let $p, q, r \ge 1$ be positive integers. Two $3$-tensors $T, T' \in K^{p \times q \times r} \cong K^p \otimes_K K^q \otimes_K K^r$ are said to be \emph{isomorphic} over $K$ (written $T \cong_{\GL_K} T'$) if they lie in the same orbit under the natural multilinear action of the direct product $\GL_p(K) \times \GL_q(K) \times \GL_r(K)$, and \emph{special-linearly isomorphic} over $K$ (written $T \cong_{\SL_K} T'$) if they lie in the same orbit under $\SL_p(K) \times \SL_q(K) \times \SL_r(K)$. Choosing coordinates so that $T$ is represented by its $r$ frontal slices $M_1, \dots, M_r \in K^{p \times q}$ (or equivalently by an $p \times q$ matrix $M_T(x_1, \dots, x_r) = \sum_{k=1}^r x_k M_k$ of linear forms in $r$ variables), a triple $(g_1, g_2, g_3) \in \GL_p(K) \times \GL_q(K) \times \GL_r(K)$ transports $T$ to $T'$ when
\begin{equation}\label{eq:ti-action-intro}
g_1 \, M_T\bigl(g_3(x_1, \dots, x_r)\bigr)\, g_2 \;=\; M_{T'}(x_1, \dots, x_r) \qquad \text{identically in } K[x_1, \dots, x_r]^{p \times q}.
\end{equation}

Over finite fields $\F_q$ and algebraically closed fields $\C$, the complexity class $\mathsf{TI}$ introduced by Grochow and Qiao~\cite{GrochowQiao2023,GrochowQiao2023Linear} unifies a broad constellation of algebraic, group-theoretic, and cryptographic Equivalence problems, including isomorphism of finite $p$-groups of class $2$ and exponent $p$~\cite{Baer1938,BrooksbankWilson2012}, equivalence of cubic forms and trilinear alternating forms~\cite{Harrison1975,AgrawalSaxena2006}, isomorphism of finite-dimensional associative and non-associative algebras~\cite{FutornyGrochowSergeichuk2019}, equivalence of matrix spaces under classical groups~\cite{ChenGrochowQiaoTangZhang2023,IvanyosQiaoSubrahmanyam2018,BrooksbankMaglioneWilson2017}, and security foundations of post-quantum digital signatures such as MEDS and ALTEQ~\cite{ChouEtAlMEDS2023,TangEtAlALTEQ2023}. Recent work has extended this landscape to generic and average-case algorithms over finite fields~\cite{LiQiaoTaoWang2026,Ganz2026AvgTI,Ganz2026AltRigidity}, hyperbolic embeddings into symplectic actions~\cite{Ganz2026Hyperbolic}, characteristic-two quadratic tuple isometry~\cite{Ganz2026Char2}, and tensor isomorphism over arbitrary commutative rings $\mathsf{3TI}_R$, where Grochow, Qiao, Stange, and Sun~\cite{GrochowQiaoStangeSun2026} established deep connections to Bhargava's higher composition laws~\cite{Bhargava2004I,BhargavaHo2016} and Calabi--Yau geometry.

When the ground domain is the field of rational numbers $K = \Q$, two fundamental structural questions confront each other across the three-dimensional lattice $\N^3$ of tensor formats $(p, q, r)$:
\begin{enumerate}[label=(\Roman*),leftmargin=2.4em]
\item \textbf{Computational Complexity Boundary:} For which fixed formats $p \times q \times r$ is rational tensor isomorphism $\TI_{\Q}(p \times q \times r)$ (and its determinant-one refinement $\TISL{}_{,\Q}(p \times q \times r)$) decidable in deterministic polynomial bit-time, and at what exact format threshold do number-theoretic barriers---such as rational conic solvability, quadratic residuosity modulo composite integers, norm equations in number fields, and integer factorization---first enter?
\item \textbf{Arithmetic Local-to-Global (Hasse) Threshold:} For which formats $p \times q \times r$ does the Hasse principle hold---meaning that for all $T, T' \in \Q^{p \times q \times r}$, local isomorphism over every completion $\Q_v$ ($v \in \{\infty\} \cup \{\text{primes } p\}$, i.e., over $\R$ and over every $p$-adic field $\Q_p$) implies global isomorphism over $\Q$?
\end{enumerate}

\subsection{The Central Question: Does Polynomial-Time Decidability Govern the Hasse Principle?}

In classical arithmetic geometry and quadratic-form theory, computational tractability and local-to-global validity often move imperfectly together, leading to conflicting heuristics when extrapolated to multilinear algebra:
\begin{itemize}[leftmargin=2em]
\item On the one hand, for matrix pencils ($2 \times m \times n$ tensors, corresponding to $\min(p, q, r) \le 2$), Kronecker's canonical form~\cite{Kronecker1890,Gantmacher1959} and the classical three-mode classification of Ja'Ja'~\cite{JaJa1979} and Atkinson~\cite{Atkinson1983} reduce $\TI_{\Q}(2 \times m \times n)$ to univariate polynomial factorization over $\Q$~\cite{LenstraLenstraLovasz1982}, projective matching of colored root divisors on $\PP^1$, and rational module isomorphism~\cite{ChistovIvanyosKarpinski1997}, placing $\TI_{\Q}(2 \times m \times n)$ unconditionally in deterministic polynomial time $\mathbf{P}$. Because $\TI_{\Q}$ is polynomial-time decidable on pencils without solving Diophantine norm equations or factoring integers, a natural folklore intuition suggested that matrix pencils should obey the Hasse principle, with local-to-global failures appearing only in genuinely three-dimensional formats $\min(p, q, r) \ge 3$ where stabilizer groups become arbitrary linear algebraic groups via universality theorems~\cite{GordeevPopov2003,FutornyGrochowSergeichuk2019}.
\item On the other hand, non-abelian ternary conics $a x^2 + b y^2 = z^2$ over $\Q$---equivalently, isomorphism of rational quaternion algebras $(a, b)_{\Q} \cong M_2(\Q)$---satisfy the classical Hasse--Minkowski local-to-global theorem~\cite{Minkowski1890,Hasse1923,Serre1973}, yet deciding whether $a x^2 + b y^2 = z^2$ has a rational point without factoring $a$ and $b$ is equivalent under randomized reductions to composite quadratic residuosity~\cite{Voight2013}, and constructing an explicit rational point (or zero divisor in $(a, b)_{\Q}$) is at least as hard as factoring squarefree integers under the Generalized Riemann Hypothesis~\cite{Ronyai1987,Ronyai1990,IvanyosRonyaiSchicho2012}. Previously, embedding quaternion-algebra isomorphism into $3$-tensor isomorphism required $4 \times 4 \times 4$ multiplication tensors, leaving the complexity of formats $3 \times 3 \times 3$, $3 \times 3 \times 4$, and $3 \times 4 \times 4$ open.
\end{itemize}

The central thesis of this monograph, established across five main theorems, is that \textbf{polynomial-time tractability and the Hasse principle separate sharply}: unconditionally in the tractable-yet-Hasse-violating direction, and relative to classical number-theoretic residue/factoring barriers in the Hasse-valid-yet-arithmetically-hard direction:
\begin{enumerate}[label=(\arabic*),leftmargin=2.2em]
\item \emph{Unconditional tractability with Hasse failure ($2 \times 4 \times 4$):} In format $2 \times 4 \times 4$ (volume $32$), $\TI_{\Q}$ lies unconditionally in $\mathbf{P}$, yet the Hasse principle \emph{fails} for both $\TI_{\Q}$ and $\TISL{}_{,\Q}$. Even more strikingly, for $\TISL{}_{,\Q}$, disconnected orthogonal component-switching breaks the Hasse principle already at $2 \times 2 \times 3$ (volume $12$) for general pencils and at $2 \times 3 \times 4$ (volume $24$) for strictly concise pencils---strictly below the ordinary $\TI_{\Q}$ threshold $2 \times 4 \times 4$.
\item \emph{Unconditional Hasse validity with conic/QR hardness ($3 \times 3 \times 3$):} In format $3 \times 3 \times 3$ (volume $27$), our explicit conic-hard singular family $M_{a,b}$---as well as every smooth determinantal $3 \times 3 \times 3$ rational tensor whose Beauville class $\mathcal{L}_M \in \Pic^0_{C/\Q}(\Q)$ is not $2$-torsion or whose determinantal cubic $C$ admits a $\Q$-rational inflection point---unconditionally \emph{satisfies} the Hasse principle for $\TI_{\Q}$, yet both $\TI_{\Q}(3 \times 3 \times 3)$ and $\TISL{}_{,\Q}(3 \times 3 \times 3)$ admit deterministic polynomial-time reductions from rational conic solvability and randomized reductions from composite quadratic residuosity (plus GRH-conditional factoring reductions for transporter search), and therefore lie outside $\mathbf{P}$ unless composite quadratic residuosity belongs to $\mathbf{P}$.
\end{enumerate}

Beyond multilinear algebra itself, these sharp format thresholds have immediate, far-reaching consequences in Galois cohomology of algebraic tori and in algebraic and geometric topology. By resolving the open exact-bijection problem for Tate--Shafarevich sets of tensor stabilizers via $(d_i - 1)$-step Galois-norm-tower algebras, we construct strictly concise rational $3$-tensors with \emph{strictly connected} algebraic-torus stabilizers realizing every finite abelian group $A$ via $\Sha^1(\Q, G_{T_A}) \cong A$. Furthermore, by transporting our multilinear constructions through Sullivan's rational homotopy theory~\cite{Sullivan1977,FelixHalperinThomas2001}, Neisendorfer--Miller formality~\cite{Miller1979}, and Wall's classification of simply connected spin $6$-manifolds~\cite{Wall1966}, we determine the \emph{exact minimal Betti numbers} at which the local-to-global principle for rational homotopy equivalence (and mutual rational domination) breaks down for simply connected $4$-complexes ($b_4 = 1$ holds vs.\ $b_4 = 2$ fails at $b_2 = 8$) and for closed simply connected smooth spin $6$-manifolds ($b_2 \le 2$ holds for all $b_3 \ge 0$ vs.\ $b_2 \ge 3$ fails already at $b_2 = 3$).

\subsection{Statements of the Five Main Theorems}

We now state our five main results in full precision. Throughout, for any place $v \le \infty$ of $\Q$, $\Q_v$ denotes $\R$ when $v = \infty$ and the $p$-adic completion $\Q_p$ when $v = p$ is a finite prime. A $3$-tensor $T \in K^{p \times q \times r}$ is \emph{strictly concise} if its mode-$1$, mode-$2$, and mode-$3$ flattenings have full ranks $p$, $q$, and $r$, respectively.

\begin{maintheorem}[{Exact Hasse Dichotomies and Special-Linear Separation on Matrix Pencils}]\label{thm:main-pencils}
Consider matrix pencils in format $2 \times m \times n$ over $\Q$, where $1 \le m \le n$ without loss of generality by transposition.
\begin{enumerate}[label=\textup{(\Alph*)},leftmargin=2.2em]
\item \textbf{Ordinary Rational Isomorphism $\TI_{\Q}(2 \times m \times n)$:}
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=1.8em]
\item \emph{(Positive regime: $m \le 3$.)} Whenever $\min(m, n) \le 3$, the Hasse principle holds unconditionally for $\TI_{\Q}(2 \times m \times n)$ across all singular, rectangular, and regular Kronecker canonical types.
\item \emph{(Negative regime: $m \ge 4$.)} Whenever $\min(m, n) \ge 4$, the Hasse principle fails for $\TI_{\Q}(2 \times m \times n)$ despite $\TI_{\Q}(2 \times m \times n) \in \mathbf{P}$. Explicitly, at $2 \times 4 \times 4$ (volume $32$), let
\begin{align}
Q_1(x, y) &:= 169 x^4 + 156 x^2 y^2 + 416 x y^3 - 12 y^4, \label{eq:intro-Q1}\\
Q_2(x, y) &:= \frac{1}{3744}\det\Hess(Q_1) = 169 x^4 + 1352 x^3 y - 156 x^2 y^2 - 208 x y^3 - 428 y^4, \label{eq:intro-Q2}
\end{align}
and let $P_{Q_1}, P_{Q_2} \in \Z[x, y]^{4 \times 4}$ be their strictly concise companion pencils with $\det P_{Q_i}(x, y) = Q_i(x, y)$. Then $P_{Q_1} \cong_{\GL_{\Q_v}} P_{Q_2}$ for every place $v \le \infty$ of $\Q$, yet $P_{Q_1} \not\cong_{\GL_{\Q}} P_{Q_2}$ (realizing a nontrivial non-abelian class in $\Sha^1(\Q, A_4)$ over a $D_4$ octic splitting field).
\end{enumerate}
\item \textbf{Special-Linear Rational Isomorphism $\TISL{}_{,\Q}(2 \times m \times n)$ ($1 \le m \le n$):}
The minimal Hasse-failing format for $\TISL{}_{,\Q}$ separates strictly from that of $\TI_{\Q}$ according to conciseness and stabilizer structure:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=1.8em]
\item \emph{(General pencils.)} Allowing zero rows or columns, the Hasse principle holds unconditionally for $2 \times 1 \times n$ (all $n \ge 1$) and $2 \times 2 \times 2$, and fails for every format with $m \ge 2$ and $n \ge 3$---starting at $2 \times 2 \times 3$ (volume $12$). Explicitly, for $K = \Q(\sqrt{-231})$ and $P_q(x, y) = \bigl(\begin{smallmatrix} x & -231 y \\ y & x \end{smallmatrix}\bigr)$, the $\GL_{\Q}$-isomorphic pair $P^{(12)}_1 = [P_q \mid 0_{2 \times 1}]$ and $P^{(12)}_2 = \diag(5, 1) P^{(12)}_1(5x, y) \diag(1, 1, \frac{1}{25})$ is $\SL_{\Q_v}$-isomorphic at every place $v \le \infty$ (using the reflection component of $\GO_2$ at $v \in \{3, 7\}$ and the identity component $\GO_2^+$ elsewhere), yet is not $\SL_{\Q}$-isomorphic over $\Q$.
\item \emph{(Strictly concise pencils.)} Restricted to strictly concise pencils, the Hasse principle holds unconditionally for all $2 \times 1 \times n$ ($n \le 2$), $2 \times 2 \times n$ ($2 \le n \le 4$), and $2 \times 3 \times n$ for $n \in \{3, 5, 6\}$ (while no strictly concise $2 \times 3 \times n$ tensors exist for $n > 6$), and fails uniquely among strictly concise $2 \times 3 \times n$ formats at $2 \times 3 \times 4$ (volume $24$) via the $\GL_{\Q}$-isomorphic pair $P^{(24)}_1(x, y) = P_q(x, y) \oplus [x \;\; y]$ and $P^{(24)}_2(x, y) = P^{(24)}_1(5x, y)$.
\item \emph{(Connected stabilizers for $\min(m, n) \le 3$ and norm-torus failure at $2 \times 4 \times 4$.)} Restricted to pencils whose full $\GL$-stabilizer scheme is connected, the Hasse principle holds unconditionally whenever $\min(m, n) \le 3$. At $2 \times 4 \times 4$ (volume $32$), the biquadratic companion pair $P^{(32)}_1 = 25(x I_4 - y M_{\sqrt{13}+\sqrt{17}})$ and $P^{(32)}_2 = \diag(25,1,1,1) P^{(32)}_1 \diag(\frac{1}{25},1,1,1)$ violates the Hasse principle for $\TISL{}_{,\Q}$ via its connected strict norm torus $R^1_{\Q(\sqrt{13},\sqrt{17})/\Q}\Gm$ ($\Sha^1 \cong \Z/2\Z$) without component switching (while its full $\GL$-stabilizer retains the projective $V_4$-symmetry common to all nondegenerate binary quartics; a strictly connected full $\GL$-stabilizer Hasse failure is constructed at $8 \times 8 \times 8$ in Theorem~\ref{thm:main-universality}(1)).
\end{enumerate}
\end{enumerate}
\end{maintheorem}

Zero-padding $(P_{Q_1}, P_{Q_2})$ yields an ordinary $\TI_{\Q}$ Hasse failure in cubic format $4 \times 4 \times 4$ (and taking $P_{Q_i} \oplus \langle 1 \rangle$ gives a strictly concise failure in $3 \times 5 \times 5$), achieving the exact minimal failing volume $32$ among matrix pencils (while the excluded non-split $2$-torsion smooth determinantal locus at $3 \times 3 \times 3$ of volume $27$ remains open; see Remark~\ref{rem:nonsplit-2torsion-obstruction}).

\begin{maintheorem}[{Sharp Format Complexity Dichotomy, Smooth $3 \times 3 \times 3$ Hasse Rigidity, and Action Reversal}]\label{thm:main-3x3x3}
Let $p, q, r \ge 1$ be fixed tensor dimensions.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em]
\item \textbf{Sharp Format Complexity Dichotomy:}
\begin{itemize}[leftmargin=1.6em]
\item \emph{Tractable formats ($\min(p, q, r) \le 2$):} $\TI_{\Q}(p \times q \times r)$ is decidable in deterministic polynomial bit-time $\mathbf{P}$, and isomorphic inputs admit $\GL_{\Q}$-transporters of polynomial bit-length.
\item \emph{Arithmetically hard formats ($\min(p, q, r) \ge 3$):} Over any field $K$ with $\operatorname{char}(K) \neq 2$ and any $a, b \in K^\times$, the strictly concise $3 \times 3 \times 3$ tensor $T(a, b)$ defined by
\begin{equation}\label{eq:intro-Mab}
M_{a,b}(x, y, z) := \begin{pmatrix} z & -a x & -b y \\ -x & z & 0 \\ -y & 0 & z \end{pmatrix}, \qquad \det M_{a,b}(x, y, z) = z(z^2 - a x^2 - b y^2),
\end{equation}
satisfies
\[
T(a, b) \cong_{\GL_3(K)^3} T(1, ab) \;\Longleftrightarrow\; T(a, b) \cong_{\SL_3(K)^3} T(1, ab) \;\Longleftrightarrow\; (a, b)_K \cong M_2(K),
\]
with explicit deterministic polynomial-time witness conversion in both directions. Consequently, for every format $p \times q \times r$ with $\min(p, q, r) \ge 3$ over $\Q$, rational ternary conic solvability Karp-reduces in deterministic polynomial time (and composite quadratic residuosity reduces in randomized polynomial time) to both $\TI_{\Q}(p \times q \times r)$ and $\TISL{}_{,\Q}(p \times q \times r)$; under GRH, squarefree integer factorization reduces in randomized polynomial time to $\GL$- or $\SL$-transporter search.
\end{itemize}
\item \textbf{Smooth Determinantal $3 \times 3 \times 3$ Hasse Rigidity and Two-Way Decoupling:}
For every $3 \times 3 \times 3$ rational tensor $M \in \Q^{3 \times 3 \times 3}$ whose determinantal locus $C = \{\det M(x, y, z) = 0\} \subset \PP^2_{\Q}$ is a smooth plane cubic curve with Jacobian $E = \Pic^0_{C/\Q}$ and Beauville line bundle $\mathcal{L}_M \in E(\Q) \setminus \{O\}$, assume that \emph{either} $\mathcal{L}_M \notin E[2](\Q)$ (which holds generically) \emph{or} the stabilizer extension $1 \to E[3] \to H_M \to \bar{C} \to 1$ splits over $\Q$ (equivalently, when $|\bar{C}| \in \{2, 4\}$, $C$ admits a $\Q$-rational inflection point). Then the Tate--Shafarevich set vanishes identically:
\[
\Sha^1\!\bigl(\Q,\, \Stab_{\GL_3^3}(M)\bigr) = \{1\}.
\]
In particular, all such smooth determinantal $3 \times 3 \times 3$ tensors and the conic-hard singular family $\{(T(a, b), T(1, ab))\}$ satisfy the Hasse principle unconditionally for $\TI_{\Q}$, establishing two-way decoupling between $\mathbf{P}$-membership and local-to-global validity across $(2 \times 4 \times 4)$ and $(3 \times 3 \times 3)$ (leaving open whether the Hasse principle holds on the excluded non-split $2$-torsion stabilizer-extension locus; see Remark~\ref{rem:nonsplit-2torsion-obstruction}).
\item \textbf{Diagonal-vs.-Independent Action Reversal at $3 \times 3 \times 3$:}
On the $3 \times 3 \times 3$ pure-quaternion Lie-bracket tensor $L_{a,b}$ of $\mathfrak{g}_{a,b} = \Pure((a, b)_K)$, diagonal equivalence ($\GL_3(K)$ or $\SL_3(K)$, where every Lie isomorphism automatically has $\det = +1$) is equivalent to conic solvability $a x^2 + b y^2 = z^2$, whereas independent $3$-mode action ($\SL_3(K)^3$) collapses all $L_{a,b}$ and $L_{1,ab}$ into a single orbit via $(I_3, I_3, \diag(a^{-1}, a, 1)) \in \SL_3(K)^3$. Conversely, symmetric Fermat-cubic twists break the Hasse principle under diagonal $\GL_3 \times \Gm$ (Theorem~\ref{thm:main-topology}B) while their smooth determinantal lifts with non-$2$-torsion Beauville class (or with a $\Q$-rational inflection point) satisfy the Hasse principle under independent $\GL_3^3$.
\end{enumerate}
\end{maintheorem}

\begin{maintheorem}[{Connected Norm-Torus $3$-Tensors and Exact $\Sha^1$-Universality}]\label{thm:main-universality}
\leavevmode
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em]
\item \textbf{Explicit $8 \times 8 \times 8$ Connected Norm-Torus Tensor:}
For $L = \Q(\sqrt{13}, \sqrt{17})$ and $K_1 = \Q(\sqrt{13})$, there exists an explicit strictly concise $8 \times 8 \times 8$ integer structure tensor $T_L \in \Z^{8 \times 8 \times 8}$ (on the unital non-associative algebra $\mathcal{A}_L = \Q e_0 \oplus \Q e_1 \oplus K_1 \oplus L$) whose $\GL_8^3$-stabilizer group scheme is \emph{strictly connected} and equals
\[
\Stab_{\GL_8^3}(T_L) \;=\; \Gm^2 \times R^1_{L/\Q}\Gm,
\]
yielding $\Sha^1(\Q, \Stab_{\GL_8^3}(T_L)) \cong \Z/2\Z$ with unique nontrivial twist $T_L^{(25)} \in \Z^{8 \times 8 \times 8}$.
\item \textbf{Exact Universal Realization of Every Finite Abelian Group:}
For \emph{every} finite abelian group $A = \bigoplus_{i=1}^k \Z/n_i\Z$ ($n_i \ge 2$), there exists an explicit strictly concise rational $3$-tensor $T_A$ of cubic format $N_A \times N_A \times N_A$, with $N_A = 4 + \sum_{i=1}^k n_i^2(n_i^2 - 1)$, whose $\GL_{N_A}^3$-stabilizer is \emph{strictly connected} and isomorphic to
\[
G_{T_A} \;=\; \Gm^2 \times R^1_{\Q(\sqrt{2})/\Q}\Gm \times \prod_{i=1}^k R^1_{L_i/\Q}\Gm \qquad \bigl(\Gal(L_i/\Q) \cong (\Z/n_i\Z)^2\bigr),
\]
such that its Tate--Shafarevich set satisfies the \emph{exact bijection}
\[
\Sha^1(\Q, G_{T_A}) \;\cong\; A.
\]
\end{enumerate}
\end{maintheorem}

\begin{maintheorem}[{Sharp Betti-Number Local-to-Global Dichotomies in Dimensions $4$ and $6$}]\label{thm:main-topology}
\leavevmode
\begin{enumerate}[label=\textup{(\Alph*)},leftmargin=2.2em]
\item \textbf{Simply Connected $4$-Complexes ($b_4 = 1$ vs.\ $b_4 = 2$):}
Among simply connected finite $4$-dimensional CW complexes $X$ with $H^3(X; \Q) = 0$:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=1.8em]
\item If $b_4(X) = 1$, the Hasse principle for rational homotopy equivalence holds unconditionally for every $b_2(X) \ge 1$.
\item If $b_4(X) = 2$, the Hasse principle for rational homotopy equivalence fails already at $b_2(X) = 8$, witnessed by the explicit $10$-cell complexes $X_1, X_2 = (\bigvee_{j=1}^8 S^2) \cup (e^4_1 \vee e^4_2)$ attached along the symmetrized companion pencils $S(P_{Q_i}) = \bigl(\begin{smallmatrix} 0 & P_{Q_i} \\ P_{Q_i}^T & 0 \end{smallmatrix}\bigr)$ ($X_1 \simeq_{\Q_v} X_2$ for all $v \le \infty$, yet $X_1 \not\simeq_{\Q} X_2$).
\end{enumerate}
\item \textbf{Closed Simply Connected Smooth Spin $6$-Manifolds ($b_2 \le 2$ vs.\ $b_2 \ge 3$):}
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=1.8em]
\item If $b_2(M) \le 2$, then for \emph{every} even $b_3(M) = 2g \ge 0$, the Hasse principle for rational homotopy equivalence of closed simply connected $6$-manifolds holds unconditionally.
\item If $b_2(M) \ge 3$, the Hasse principle fails already at the \emph{exact sharp minimum $b_2 = 3$} ($b_3 = 0, p_1 = 0$) for \emph{both} rational homotopy equivalence and mutual rational domination. Explicitly, the two primitive integer ternary cubic forms
\begin{align}
F_1(u, v, w) &= 124 u^3 - 1323 u^2 v - 2322 u^2 w - 33648 u v^2 - 93492 u v w \nonumber\\
             &\quad - 65172 u w^2 + 75402 v^3 + 322554 v^2 w + 457308 v w^2 + 214744 w^3, \label{eq:intro-F1}\\
F_2(u, v, w) &= 257 u^3 + 762 u^2 v - 3234 u^2 w - 65028 u v^2 + 28008 u v w \nonumber\\
             &\quad + 7788 u w^2 - 119088 v^3 + 344256 v^2 w - 147696 v w^2 - 2464 w^3, \label{eq:intro-F2}
\end{align}
constructed via Brauer-free $C_3 \times S_3$ Galois descent of $X^3 + Y^3 + Z^3$ over $L = K_3(\sqrt[3]{37}, \omega)$ ($K_3 = \Q(\zeta_{19})^+$ of degree $3$), define closed simply connected smooth spin $6$-manifolds $M_1^6, M_2^6$ via Wall's classification ($\Phi_i = 6 F_i$ on $\Z^3$) satisfying $M_1^6 \simeq_{\Q_v} M_2^6$ for every place $v \le \infty$ (with orientation-preserving degree $+1$ over $\R$), yet $M_1^6 \not\simeq_{\Q} M_2^6$ and neither manifold admits a continuous map of nonzero degree to the other.
\end{enumerate}
\end{enumerate}
\end{maintheorem}

\begin{maintheorem}[{Universal Concise $\TI_K \le_p \TISL{}_{,K}$ and Zero-or-Infinite Charge Dichotomy}]\label{thm:main-charge}
\leavevmode
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em]
\item \textbf{Constant-Overhead Concise $\TI_K \le_p \TISL{}_{,K}$ Over Arbitrary Fields:}
Over \emph{every} field $K$ (including $\Q$, function fields, and fields of characteristic $2$), let $E := \mathrm{id}_{1,2,2} \oplus \mathrm{id}_{2,1,2} \in \{0, 1\}^{3 \times 3 \times 4}$ ($E_{1,1,1} = E_{1,2,2} = E_{2,3,3} = E_{3,3,4} = 1$). Then $E$ is strictly concise with surjective determinant image $\delta(\Aut_{\GL}(E)(K)) = (K^\times)^3$, and for all strictly concise $3$-tensors $T, T' \in K^{p \times q \times r}$, $T \oplus E$ and $T' \oplus E$ are strictly concise of format $(p+3) \times (q+3) \times (r+4)$ and satisfy
\[
T \cong_{\GL_p \times \GL_q \times \GL_r} T' \quad \Longleftrightarrow \quad T \oplus E \cong_{\SL_{p+3} \times \SL_{q+3} \times \SL_{r+4}} T' \oplus E.
\]
\item \textbf{Zero-or-Infinite Connected Charge Dichotomy vs.\ Disconnected Escape:}
Over any number field $K$ and for any integer $m \ge 2$, the image in $K^\times / K^{\times m}$ of $\chi(G^0(K))$ for any $K$-character $\chi : G^0 \to \Gm$ of a connected linear algebraic $K$-group $G^0$ (and in $K^\times / K^{\times 2}$ of the similitude multiplier group $G(q)$ of any nondegenerate quadratic form $q$ over $K$) is \emph{either trivial or infinite}. By contrast, for any non-square $d \in \Q^\times \setminus \{\pm 1\}$, the disconnected $2 \times 6 \times 6$ pencil
\[
P_d(x, y) := \diag\!\left(x,\; y,\; \begin{pmatrix} x - y & y \\ 0 & x - y \end{pmatrix},\; \begin{pmatrix} x + dy & y \\ 0 & x + dy \end{pmatrix}\right)
\]
realizes the finite nontrivial subgroup $\det_1(G(\Q)) / \Q^{\times 2} = \langle d \rangle \cdot \Q^{\times 2} / \Q^{\times 2} \cong \Z/2\Z$.
\end{enumerate}
\end{maintheorem}

\subsection{Summary Phase Diagram and Synthesis with Prior Literature}

Table~\ref{tab:master-phase-diagram} synthesizes the computational and arithmetic regimes established across Theorems~\ref{thm:main-pencils}--\ref{thm:main-charge}.

\begin{table}[htbp]
\centering
\caption{Summary of Complexity and Local-to-Global Regimes for Rational $3$-Tensor Isomorphism ($1 \le p \le q \le r$) and Topological Counterparts.}\label{tab:master-phase-diagram}
\footnotesize
\renewcommand{\arraystretch}{1.28}
\begin{tabular}{@{}p{3.1cm}p{2.3cm}p{2.5cm}p{2.6cm}p{3.6cm}@{}}
\toprule
\textbf{Format / Setting} & \textbf{Complexity of $\TI_{\Q}$} & \textbf{Hasse for $\TI_{\Q}$} & \textbf{Hasse for $\TISL{}_{,\Q}$} & \textbf{Governing Obstruction / Mechanism} \\
\midrule
$1 \times q \times r$ (Matrices) & $\mathbf{P}$ (Gaussian elim.) & \textbf{Holds} (all $q, r$) & \textbf{Holds} (all $q, r$) & Rank only ($\TI_{\Q}$); rank $+$ scalar $\det = 1$ ($\TISL$) \\
$2 \times 1 \times r$, $2 \times 2 \times 2$ & $\mathbf{P}$ (Kronecker) & \textbf{Holds} & \textbf{Holds} (all) & Branch-pinned $\det$ product $+$ Hasse Norm Thm \\
$2 \times 2 \times r$ ($r \ge 3$) & $\mathbf{P}$ (Kronecker) & \textbf{Holds} & \textbf{Holds} (concise); \textbf{Fails} at $2 \times 2 \times 3$ (general) & Disconnected $\GO_2$ switching on $[P_q \mid 0]$ over $\Q(\sqrt{-231})$ \\
$2 \times 3 \times 3$ & $\mathbf{P}$ (Kronecker) & \textbf{Holds} & \textbf{Holds} (concise); \textbf{Fails} (non-concise) & Concise: $\psi = c_1^3(c_2 c_3)^2$ $+$ Bartels's Cubic Norm Thm \\
$2 \times 3 \times r$ ($r \ge 4$) & $\mathbf{P}$ (Kronecker) & \textbf{Holds} & \textbf{Fails} (concise $r=4$; general all $r\ge 4$); \textbf{Holds} (concise $r\in\{5,6\}$; conn.\ stab.) & Concise failure uniquely at $r=4$ on $P_q \oplus [x \;\; y]$ (vol $24$); no concise for $r>6$ \\
$2 \times q \times r$ ($4 \le q \le r$) & $\mathbf{P}$ (Kronecker) & \textbf{Fails} at $2 \times 4 \times 4$ (vol $32$; min.\ for pencils) & \textbf{Fails} at $2 \times 4 \times 4$ (norm-torus obstruction) & $\TI_{\Q}$: non-abelian $\Sha^1(\Q, A_4)$; $\TISL$: strict $\Sha^1(\Q, R^1_{L/\Q}\Gm)$ \\
$3 \times 3 \times 3$ (Smooth det.\ \& $M_{a,b}$) & \textbf{Conic/QR-hard} (Factoring/GRH) & \textbf{Holds} ($\mathcal{L}_M \notin E[2]$ or $\Q$-flex, \& $M_{a,b}$); non-split $E[2]$ open & \textbf{Holds} on $M_{a,b}$ & Beauville $H_M/E[3]$ cyclic $\le 4$ $+$ $|\GL_2(\F_3)| = 48$ vs.\ $\mathrm{Inn}_V(V \rtimes C_2)$ \\
$p \times q \times r$ ($p \ge 3, q, r \ge 4$ or $p,q,r \ge 4$) & \textbf{Conic/QR-hard} & \textbf{Fails} ($4\times 4\times 4$, concise $3\times 5\times 5$, $8\times 8\times 8$) & \textbf{Fails} & Padding $(P_{Q_1}, P_{Q_2})$ or connected norm-tower $T_A$ \\
\midrule
$4$-Complexes ($H^3 = 0$) & Formal DGA & \multicolumn{2}{c}{$b_4 = 1$: \textbf{Holds} ($\forall b_2$); $b_4 = 2$: \textbf{Fails} ($b_2 = 8$)} & Ono--Cortella similarity $+$ $(-\Delta,\Delta)_v = 1$ vs.\ $S(P_{Q_i})$ \\
Spin $6$-Manifolds & Formal DGA & \multicolumn{2}{c}{$b_2 \le 2$: \textbf{Holds} ($\forall b_3$); $b_2 \ge 3$: \textbf{Fails} ($b_2 = 3$)} & Binary cubics vs.\ $C_3 \times S_3$ Fermat twists $F_1, F_2$ \\
\bottomrule
\end{tabular}
\end{table}

It is instructive to situate these findings within four active streams of research:
\begin{enumerate}[label=\textbf{\arabic*.},leftmargin=2em]
\item \textbf{Ring and Rational Tensor Isomorphism ($\mathsf{3TI}_R$):} Grochow, Qiao, Stange, and Sun~\cite{GrochowQiaoStangeSun2026} recently launched a systematic study of $\mathsf{3TI}_R$ over commutative rings $R$ (including $\Z$ and $\Q$), emphasizing links to arithmetic invariant theory and cubic threefold geometry. Theorems~\ref{thm:main-pencils}--\ref{thm:main-universality} determine the exact complexity boundary over $\Q$ where $\TI_{\Q}$ transitions from $\mathbf{P}$ to conic-solvability hardness ($\min = 2 \to 3$), the exact Hasse thresholds for matrix pencils under $\GL$ and $\SL$ actions, and Hasse rigidity for generic (and $\Q$-flex) smooth determinantal $3 \times 3 \times 3$ tensors.
\item \textbf{Classical-Group Embeddings and Determinant Prescriptions:} Over arbitrary fields $K$, Grochow--Qiao and coauthors~\cite{ChenGrochowQiaoTangZhang2023} and Ganz~\cite{Ganz2026Hyperbolic} proved polynomial-time equivalences between general $\TI_K$ and symplectic/orthogonal actions via hyperbolic doubling $V \oplus V^*$ (which doubles dimensions and introduces zero-padded radical blocks). Theorem~\ref{thm:main-charge}(1) complements hyperbolic doubling by providing a \emph{strictly concise}, constant-additive-overhead ($+3, +3, +4$) Karp reduction $\TI_K \le_p \TISL{}_{,K}$ over every field $K$ (including $\operatorname{char} K = 2$), while Theorem~\ref{thm:main-pencils}(B) demonstrates why the reverse reduction $\TISL{}_{,\Q} \le_p \TI_{\Q}$ encounters genuine number-field norm barriers already on $2 \times 2 \times 2$ and $2 \times 3 \times 4$ pencils.
\item \textbf{Galois Cohomology of Algebraic Tori and Stabilizer Universality:} Classical universality theorems of Gordeev--Popov~\cite{GordeevPopov2003} and Futorny--Grochow--Sergeichuk~\cite{FutornyGrochowSergeichuk2019} embed any linear algebraic group $H$ into $\Stab_{\GL^3}(T) / \text{scalars}$ up to discrete symmetry gadgets that enlarge $\pi_0(G_T)$, yielding only an injection $A \hookrightarrow \Sha^1(\Q, G_T)$. Theorem~\ref{thm:main-universality} bypasses universality gadgets entirely, constructing direct unital Galois-norm-tower algebras whose stabilizers are \emph{strictly connected} tori ($\pi_0 = 1$), achieving the exact bijection $\Sha^1(\Q, G_{T_A}) \cong A$ via Sansuc--Tate--Voskresenskii theory~\cite{Tate1966,Voskresenskii1998,Sansuc1981}.
\item \textbf{Local-to-Global Principles in Six-Dimensional Topology and Rational Homotopy:} Sullivan~\cite{Sullivan1977} proved that finite simply connected CW complexes satisfy a profinite/adelic completion rigidification up to finite ambiguity (finite $H^1(\Q, \Aut)$ orbits in the minimal model), while recent works on six-dimensional manifolds~\cite{Ganz2026SixDimTop,Ganz2026SixfoldCompanions} investigate c.e.-universality of spherical classes and smooth projective companions of sixfolds. Theorem~\ref{thm:main-topology}(B) pins down the \emph{exact minimal second Betti number} ($b_2 = 3$) at which closed simply connected smooth spin $6$-manifolds violate the local-to-global principle for both rational homotopy equivalence and mutual rational domination, showing that $b_2 \le 2$ is unconditionally rigid across all third Betti numbers $b_3 = 2g \ge 0$. In a companion Hexagon paper~\cite{Ganz2026HigherOrderThresholds}, we extend the local-to-global framework developed here from asymmetric $3$-tensors and hyperbolic $4$-complexes to symmetric and alternating pencils, higher-order tensors, $8$-manifolds, and Matrix Product States, in particular claiming a sharpening of the $4$-complex failure from $(b_2, b_4) = (8, 2)$ to $(b_2, b_4) = (4, 2)$ via symmetric four-dimensional pencils (see Question~2 in Section~\ref{sec:concise-charge}).
\end{enumerate}

\subsection{Organization of the Monograph and Computational Reproducibility}

Section~\ref{sec:prelims} develops the foundational algebraic, cohomological, and quiver-theoretic machinery used throughout the paper, including Bareiss fraction-free concise core reduction, twisting bijections in non-abelian Galois cohomology, central torus coboundary injections via Albert--Brauer--Hasse--Noether, Kronecker--Weierstrass divided-power singular blocks, and central-idempotent centroid decompositions. Section~\ref{sec:pencils-positive} establishes the constructive polynomial-bit-time algorithm and positive Hasse principle for $\TI_{\Q}(2 \times m \times n)$ when $\min(m, n) \le 3$. Section~\ref{sec:pencils-gl-failure} constructs and analyzes the $2 \times 4 \times 4$ equianharmonic Hessian counterexample $(P_{Q_1}, P_{Q_2})$ (completing Theorem~\ref{thm:main-pencils}A) together with the abelian $2 \times 8 \times 8$ twisted Grunwald--Wang $T[8]$ family. Section~\ref{sec:pencils-sl-tiers} proves the special-linear $\TISL{}_{,\Q}$ thresholds and biquadratic norm-torus failure (Theorem~\ref{thm:main-pencils}B). Section~\ref{sec:3x3x3-complexity} proves the sharp $3 \times 3 \times 3$ conic-solvability hardness dichotomy and Lie-bracket action reversal (Theorem~\ref{thm:main-3x3x3}(1),(3)), while Section~\ref{sec:3x3x3-smooth-hasse} proves Smooth Determinantal $3 \times 3 \times 3$ Hasse Rigidity (Theorem~\ref{thm:main-3x3x3}(2)). Section~\ref{sec:norm-torus-universality} proves Theorem~\ref{thm:main-universality}. Sections~\ref{sec:4complexes} and~\ref{sec:6manifolds} establish the $4$-dimensional and $6$-dimensional topological dichotomies (Theorem~\ref{thm:main-topology}A and B). Section~\ref{sec:concise-charge} proves Theorem~\ref{thm:main-charge} and collects open questions. Appendix~\ref{app:tables} tabulates the explicit integer structure constants, descent polynomials, and pointwise conjugacy tables enabling independent verification; an accompanying self-contained Python/SymPy script verifies every symbolic, modular, Lie-algebraic, and cohomological identity in under five seconds.

\section{Preliminaries: Transporter Schemes, Non-Abelian Galois Cohomology, and Kronecker Modules}\label{sec:prelims}

In this section we assemble and prove in self-contained form the algebraic, cohomological, and representation-theoretic foundations required across Sections~\ref{sec:pencils-positive}--\ref{sec:concise-charge}. Keeping these preliminaries explicit ensures that no subtle base-change, smoothness, or bit-complexity hypothesis is left implicit.

\subsection{Flattenings, Concise Cores, and Fraction-Free Bareiss Extraction}

Let $K$ be an arbitrary field and let $U, V, W$ be finite-dimensional $K$-vector spaces of dimensions $p, q, r \ge 1$. A $3$-tensor $T \in U^* \otimes_K V^* \otimes_K W^*$ may be viewed equivalently as a trilinear form $T : U \times V \times W \to K$ or as a family of three flattening linear maps:
\begin{align}
\Flat_1(T) &: U \longrightarrow V^* \otimes_K W^*, \qquad u \longmapsto T(u, -, -), \nonumber\\
\Flat_2(T) &: V \longrightarrow U^* \otimes_K W^*, \qquad v \longmapsto T(-, v, -), \label{eq:flattenings}\\
\Flat_3(T) &: W \longrightarrow U^* \otimes_K V^*, \qquad w \longmapsto T(-, -, w). \nonumber
\end{align}
The kernels $R_1(T) := \ker\Flat_1(T) \subseteq U$, $R_2(T) := \ker\Flat_2(T) \subseteq V$, and $R_3(T) := \ker\Flat_3(T) \subseteq W$ are called the \emph{mode radicals} of $T$, and the integers $r_i(T) := \rank\Flat_i(T) = \dim_K(\text{mode-}i \text{ space}) - \dim_K R_i(T)$ ($i = 1, 2, 3$) are the \emph{flattening ranks} (or \emph{multilinear rank} $(r_1, r_2, r_3)$) of $T$.

\begin{definition}[{Conciseness and Concise Core}]\label{def:concise}
A $3$-tensor $T \in K^{p \times q \times r}$ is \emph{strictly concise} (or simply \emph{concise}) if $R_1(T) = 0$, $R_2(T) = 0$, and $R_3(T) = 0$, i.e., $(r_1(T), r_2(T), r_3(T)) = (p, q, r)$. More generally, the induced trilinear form $\widetilde{T}$ on the quotient spaces $(U / R_1(T)) \times (V / R_2(T)) \times (W / R_3(T))$ is strictly concise of format $r_1(T) \times r_2(T) \times r_3(T)$ and is called the \emph{concise core} of $T$.
\end{definition}

Because linear rank and kernel dimension commute with arbitrary field extensions $F / K$, we have $R_i(T \otimes_K F) = R_i(T) \otimes_K F$ and $r_i(T \otimes_K F) = r_i(T)$ for every field extension $F / K$; in particular, strict conciseness over $\Q$ is equivalent to strict conciseness over $\Qbar$ and over every completion $\Q_v$.

\begin{lemma}[{Canonical Radical Decomposition and Bareiss Core Reduction}]\label{lem:concise-core-reduction}
Let $K$ be any field and let $T, T' \in K^{p \times q \times r}$.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em]
\item For Ordinary $\TI_K$, $T \cong_{\GL_K} T'$ if and only if $(r_1(T), r_2(T), r_3(T)) = (r_1(T'), r_2(T'), r_3(T'))$ and any choice of basis-adapted concise cores $\widetilde{T}, \widetilde{T}' \in K^{r_1 \times r_2 \times r_3}$ satisfies $\widetilde{T} \cong_{\GL_K} \widetilde{T}'$.
\item Suppose $T_0, T_0' \in K^{p_0 \times q_0 \times r_0}$ are strictly concise with $p_0 \le p$, $q_0 \le q$, $r_0 \le r$, and let $T = T_0 \oplus 0_{(p-p_0)\times(q-q_0)\times(r-r_0)}$ and $T' = T_0' \oplus 0_{(p-p_0)\times(q-q_0)\times(r-r_0)}$ denote their zero-paddings into $K^{p \times q \times r}$. Then:
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=1.8em]
\item $T \cong_{\GL_K} T' \iff T_0 \cong_{\GL_K} T_0'$;
\item If strictly $p > p_0$, $q > q_0$, and $r > r_0$ (at least one zero coordinate padded onto \emph{every} mode), then
\[
T \cong_{\SL_p(K) \times \SL_q(K) \times \SL_r(K)} T' \;\Longleftrightarrow\; T_0 \cong_{\GL_{p_0}(K) \times \GL_{q_0}(K) \times \GL_{r_0}(K)} T_0'.
\]
\item Conversely, even when $p \ge p_0, q \ge q_0, r \ge r_0$ with equality allowed in some modes, any $\SL_{p_0}(K) \times \SL_{q_0}(K) \times \SL_{r_0}(K)$-isomorphism $T_0 \to T_0'$ extends via $(g_1 \oplus I_{p-p_0}, g_2 \oplus I_{q-q_0}, g_3 \oplus I_{r-r_0})$ to an $\SL_p(K) \times \SL_q(K) \times \SL_r(K)$-isomorphism $T \to T'$.
\end{enumerate}
\item When $K = \Q$ and $T$ is given by rational entries of total bit-length $L$, bases of $R_i(T)$, complement bases, and an explicit concise core $\widetilde{T} \in \Q^{r_1 \times r_2 \times r_3}$ (together with unimodular/determinant-$1$ change-of-basis matrices in $\SL_p(\Q) \times \SL_q(\Q) \times \SL_r(\Q)$) can be computed in deterministic $\operatorname{poly}(p, q, r, L)$ bit operations via Bareiss fraction-free Gaussian elimination.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Any transporter $(g_1, g_2, g_3) \in \GL_p(K) \times \GL_q(K) \times \GL_r(K)$ sending $T \to T'$ satisfies $\Flat_1(T') \circ g_1^{-1} = (g_2^T \otimes g_3^T) \circ \Flat_1(T)$ (up to dual sign convention), and therefore maps $R_i(T)$ isomorphically onto $R_i(T')$ for each $i \in \{1, 2, 3\}$. Passing to the quotients by $R_i(T)$ and $R_i(T')$ yields an induced $\GL_{r_1}(K) \times \GL_{r_2}(K) \times \GL_{r_3}(K)$-isomorphism $\widetilde{T} \xrightarrow{\sim} \widetilde{T}'$. Conversely, choosing direct-sum complements $U = U_0 \oplus R_1(T)$ and $U' = U_0' \oplus R_1(T')$ (and analogously for $V, W$), any isomorphism on the concise cores extends by arbitrary linear isomorphisms $R_i(T) \xrightarrow{\sim} R_i(T')$ (existing since $\dim R_i(T) = \dim R_i(T')$).

(2) Since $T_0$ and $T_0'$ are strictly concise, the mode radicals of the zero-padded tensors $T, T'$ are canonically $0 \oplus K^{p - p_0}$, $0 \oplus K^{q - q_0}$, and $0 \oplus K^{r - r_0}$. Thus every transporter $(\Phi_1, \Phi_2, \Phi_3)$ from $T$ to $T'$ must preserve these radical subspaces, forcing block triangularity (in the decomposition $K^{n_i} = K^{n_{i,0}} \oplus K^{n_i - n_{i,0}}$):
\[
\Phi_i = \begin{pmatrix} A_i & 0 \\ B_i & D_i \end{pmatrix}, \qquad A_i \in \GL_{n_{i,0}}(K),\quad D_i \in \GL_{n_i - n_{i,0}}(K),
\]
where the quotient action kills $B_i$ and $D_i$ and leaves $(A_1, A_2, A_3) \cdot T_0 = T_0'$. This proves (a) and (c). If $n_i - n_{i,0} \ge 1$ for every $i \in \{1, 2, 3\}$, then given any $(A_1, A_2, A_3) \in \GL_{p_0}(K) \times \GL_{q_0}(K) \times \GL_{r_0}(K)$ transporting $T_0 \to T_0'$, setting $B_i = 0$ and $D_i = \diag(\det(A_i)^{-1}, 1, \dots, 1) \in \GL_{n_i - n_{i,0}}(K)$ yields $\det(\Phi_i) = \det(A_i)\det(D_i) = 1$, proving (b).

(3) Clearing denominators of the input slices multiplies all entries by a positive integer of bit-length $\le L$. Applying Bareiss fraction-free Gaussian elimination~\cite{Bareiss1968} (or Hermite normal form over $\Z$~\cite{KannanBachem1979}) to the $p \times (qr)$, $q \times (pr)$, and $r \times (pq)$ integer flattening matrices computes pivot subsets and exact kernel bases with intermediate integer bit-lengths bounded by $O(\max(p, q, r) L)$, and rescaling one radical basis vector (or one core basis vector when $r_i = n_i$, scaling the core tensor accordingly if only $\GL$-equivalence is needed, or normalizing the complement basis determinant to $1$ whenever $r_i < n_i$) ensures determinant-$1$ basis changes in polynomial bit-time.
\end{proof}

\begin{remark}[{Why Non-Concise Padding Cannot Resolve Concise $\TI = \TISL$}]\label{rem:concise-vs-padded}
Lemma~\ref{lem:concise-core-reduction}(2b) gives an immediate one-line reduction $\TI_K \le_p \TISL{}_{,K}$ over \emph{every} field $K$ if zero-padding (dropping conciseness) is permitted: pad each mode by $+1$ zero coordinate. However, non-concise zero-padding destroys conciseness and introduces a large unipotent radical in the stabilizer. Preserving \emph{strict conciseness} over arbitrary fields---especially over $\Q$, where $\Q^\times / (\Q^\times)^m$ is infinitely generated---requires a rigid concise determinant-absorbing gadget and canonical Krull--Schmidt/centroid cancellation, which we establish unconditionally in Section~\ref{sec:concise-charge} (Theorem~\ref{thm:main-charge}(1)).
\end{remark}

\subsection{Transporter Schemes, Non-Abelian Galois Cohomology, and Twisting}

Let $K$ be a field of characteristic $0$ with algebraic closure $\Kbar$ and absolute Galois group $\Gamma_K := \Gal(\Kbar / K)$ equipped with the Krull topology. Fix an ambient linear algebraic $K$-group $\mathcal{G}$ (specifically $\mathcal{G} = \GL_p \times \GL_q \times \GL_r$ for $\TI_K$, or $\mathcal{G} = \SL_p \times \SL_q \times \SL_r$ for $\TISL{}_{,K}$) acting polynomially on the affine space $\mathbb{A}^{pqr}_K$ of $3$-tensors.

For $T, T' \in K^{p \times q \times r}$, the \emph{stabilizer group scheme} $G_T := \Stab_{\mathcal{G}}(T)$ and the \emph{transporter scheme} $\operatorname{Trans}_{\mathcal{G}}(T, T')$ are closed affine $K$-subschemes of $\mathcal{G}$ defined for every commutative $K$-algebra $R$ by
\begin{align}
G_T(R) &:= \bigl\{ g \in \mathcal{G}(R) : g \cdot T_R = T_R \bigr\}, \label{eq:stab-scheme}\\
\operatorname{Trans}_{\mathcal{G}}(T, T')(R) &:= \bigl\{ g \in \mathcal{G}(R) : g \cdot T_R = T'_R \bigr\}. \label{eq:trans-scheme}
\end{align}
Because $\operatorname{char}(K) = 0$, Cartier's theorem~\cite{Waterhouse1979,Milne2017} guarantees that $G_T$ is automatically a \emph{smooth} linear algebraic group over $K$ (its connected component of the identity $G_T^0$ is smooth, geometrically connected, and of finite index in $G_T$, with finite \'etale component group $\pi_0(G_T) = G_T / G_T^0$). Moreover, whenever $T \cong_{\mathcal{G}(\Kbar)} T'$ (i.e., $\operatorname{Trans}_{\mathcal{G}}(T, T')(\Kbar) \neq \emptyset$), $\operatorname{Trans}_{\mathcal{G}}(T, T')$ is a right $G_T$-torsor (principal homogeneous space) over $\Spec K$.

We recall Serre's non-abelian Galois cohomology~\cite[Ch.~I, \S5]{SerreGaloisCohomology}: for any smooth algebraic $K$-group $G$, a \emph{continuous $1$-cocycle} of $\Gamma_K$ in $G(\Kbar)$ is a locally constant map $a : \Gamma_K \to G(\Kbar)$, $\sigma \mapsto a_\sigma$, satisfying
\begin{equation}\label{eq:1-cocycle}
a_{\sigma \tau} \;=\; a_\sigma \cdot {}^{\sigma}\!a_\tau \qquad \text{for all } \sigma, \tau \in \Gamma_K.
\end{equation}
Two $1$-cocycles $a, b \in Z^1(K, G)$ are \emph{cohomologous} ($a \sim b$) if there exists $h \in G(\Kbar)$ such that $b_\sigma = h^{-1} a_\sigma \, {}^{\sigma}\!h$ for all $\sigma \in \Gamma_K$. The quotient $H^1(K, G) := Z^1(K, G) / {\sim}$ is a pointed set with distinguished trivial class $1 = [1_\sigma]$; when $G$ is abelian, $H^1(K, G)$ is an abelian group.

\begin{proposition}[{Cohomological Classification of Twists in $\TI_K$ and $\TISL{}_{,K}$}]\label{prop:twist-bijection}
Let $K$ be a field of characteristic $0$, let $\mathcal{G} \in \{\GL_p \times \GL_q \times \GL_r,\; \SL_p \times \SL_q \times \SL_r\}$, and fix $T \in K^{p \times q \times r}$ with stabilizer $G_T = \Stab_{\mathcal{G}}(T)$.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em]
\item \emph{(Vanishing of ambient $H^1$.)} We have $H^1(K, \mathcal{G}) = \{1\}$.
\item \emph{(Exact orbit-cohomology bijection.)} Suppose $T' \in K^{p \times q \times r}$ is geometrically isomorphic to $T$, say $\Phi \cdot T = T'$ for some $\Phi \in \mathcal{G}(\Kbar)$. Then $\sigma \mapsto a_\sigma(T') := \Phi^{-1} \, {}^{\sigma}\!\Phi$ defines a continuous $1$-cocycle in $Z^1(K, G_T)$ whose class $[a(T')] \in H^1(K, G_T)$ is independent of the choice of $\Phi$. The resulting map
\begin{equation}\label{eq:orbit-h1-bijection}
\frac{\bigl\{ T' \in K^{p \times q \times r} : T' \cong_{\mathcal{G}(\Kbar)} T \bigr\}}{\mathcal{G}(K)\text{-isomorphism}} \;\xrightarrow{\;\sim\;}\; H^1(K, G_T), \qquad [T'] \longmapsto [a(T')],
\end{equation}
is a \emph{bijection of pointed sets}, sending the $\mathcal{G}(K)$-orbit of $T$ to the basepoint $1 \in H^1(K, G_T)$.
\item \emph{(Tate--Shafarevich obstruction over $\Q$.)} When $K = \Q$, define the pointed Tate--Shafarevich set
\begin{equation}\label{eq:sha1-def}
\Sha^1(\Q, G_T) \;:=\; \ker\!\Bigl( H^1(\Q, G_T) \longrightarrow \prod_{v \le \infty} H^1(\Q_v, G_T) \Bigr),
\end{equation}
where the kernel denotes the preimage of the product of distinguished basepoints. Then $\Sha^1(\Q, G_T)$ is in canonical pointed bijection with the set of $\mathcal{G}(\Q)$-isomorphism classes of rational tensors $T' \in \Q^{p \times q \times r}$ such that $T' \cong_{\mathcal{G}(\Q_v)} T$ for every place $v \le \infty$ of $\Q$. In particular, every twist of $T$ satisfies the Hasse principle relative to $T$ if and only if $\Sha^1(\Q, G_T) = \{1\}$.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) By Hilbert's Theorem 90~\cite[Ch.~X, Prop.~3]{SerreLocalFields}, $H^1(K, \GL_n) = \{1\}$ for every $n \ge 1$. From the short exact sequence $1 \to \SL_n \to \GL_n \xrightarrow{\det} \Gm \to 1$, the exact sequence of pointed sets
\[
\GL_n(K) \xrightarrow{\;\det\;} K^\times \longrightarrow H^1(K, \SL_n) \longrightarrow H^1(K, \GL_n) = \{1\}
\]
and surjectivity of $\det : \GL_n(K) \to K^\times$ (via $c \mapsto \diag(c, 1, \dots, 1)$) force $H^1(K, \SL_n) = \{1\}$. Since $H^1(K, -)$ commutes with finite direct products, $H^1(K, \mathcal{G}) = \{1\}$ in both cases.

(2) Since $T$ and $T'$ have coefficients in $K$, for every $\sigma \in \Gamma_K$ we have $({}^{\sigma}\!\Phi) \cdot T = {}^{\sigma}\!(\Phi \cdot T) = {}^{\sigma}\!T' = T' = \Phi \cdot T$, so $\Phi^{-1} \, {}^{\sigma}\!\Phi \in G_T(\Kbar)$. For $\sigma, \tau \in \Gamma_K$,
\[
a_{\sigma \tau} = \Phi^{-1} \, {}^{\sigma \tau}\!\Phi = (\Phi^{-1} \, {}^{\sigma}\!\Phi) \cdot {}^{\sigma}\!(\Phi^{-1} \, {}^{\tau}\!\Phi) = a_\sigma \, {}^{\sigma}\!a_\tau,
\]
so $a \in Z^1(K, G_T)$. Changing $\Phi$ to $\Phi h$ ($h \in G_T(\Kbar)$) replaces $a_\sigma$ by $h^{-1} a_\sigma \, {}^{\sigma}\!h$, and replacing $T'$ by $g_0 \cdot T'$ ($g_0 \in \mathcal{G}(K)$) allows $\Phi \mapsto g_0 \Phi$, leaving $a_\sigma = (g_0 \Phi)^{-1} \, {}^{\sigma}\!(g_0 \Phi) = \Phi^{-1} g_0^{-1} g_0 \, {}^{\sigma}\!\Phi = \Phi^{-1} \, {}^{\sigma}\!\Phi$ unchanged. Thus $[T'] \mapsto [a(T')]$ is well-defined.

For injectivity, if $[a(T'_1)] = [a(T'_2)]$ where $T'_i = \Phi_i \cdot T$, then there exists $h \in G_T(\Kbar)$ such that $\Phi_2^{-1} \, {}^{\sigma}\!\Phi_2 = h^{-1} (\Phi_1^{-1} \, {}^{\sigma}\!\Phi_1) \, {}^{\sigma}\!h = (\Phi_1 h)^{-1} \, {}^{\sigma}\!(\Phi_1 h)$ for all $\sigma \in \Gamma_K$. Hence $g_0 := \Phi_2 (\Phi_1 h)^{-1} \in \mathcal{G}(\Kbar)$ satisfies ${}^{\sigma}\!g_0 = g_0$ for all $\sigma \in \Gamma_K$, so $g_0 \in \mathcal{G}(K)$ and $g_0 \cdot T'_1 = \Phi_2 h^{-1} \Phi_1^{-1} (\Phi_1 \cdot T) = \Phi_2 \cdot (h^{-1} \cdot T) = \Phi_2 \cdot T = T'_2$.

For surjectivity, given any $a \in Z^1(K, G_T) \subseteq Z^1(K, \mathcal{G})$, part (1) implies $a$ splits in $\mathcal{G}(\Kbar)$: there exists $\Phi \in \mathcal{G}(\Kbar)$ such that $a_\sigma = \Phi^{-1} \, {}^{\sigma}\!\Phi$ for all $\sigma \in \Gamma_K$. Setting $T' := \Phi \cdot T \in \Kbar^{p \times q \times r}$, we check ${}^{\sigma}\!T' = ({}^{\sigma}\!\Phi) \cdot T = (\Phi a_\sigma) \cdot T = \Phi \cdot (a_\sigma \cdot T) = \Phi \cdot T = T'$ for all $\sigma \in \Gamma_K$, so $T' \in K^{p \times q \times r}$ with $[a(T')] = [a]$.

(3) Choosing embeddings $\Qbar \hookrightarrow \overline{\Q}_v$ identifies decomposition subgroups $\Gamma_{\Q_v} \le \Gamma_{\Q}$. By part (2) applied over $\Q$ and over each $\Q_v$, $[a(T')] \in H^1(\Q, G_T)$ restricts to the trivial class $1 \in H^1(\Q_v, G_T)$ if and only if $T' \cong_{\mathcal{G}(\Q_v)} T$. Note also that if $T' \cong_{\mathcal{G}(\R)} T$ (or $T' \cong_{\mathcal{G}(\Q_v)} T$ at any single place $v$), then $T' \cong_{\mathcal{G}(\C)} T$, which in characteristic $0$ implies $T' \cong_{\mathcal{G}(\Qbar)} T$ (as the nonempty affine variety $\operatorname{Trans}_{\mathcal{G}}(T, T')$ defined over $\Q$ has $\C$-points, hence $\Qbar$-points by Hilbert's Nullstellensatz). Thus every everywhere-locally isomorphic $T'$ automatically lies in the geometric $\mathcal{G}(\Qbar)$-orbit of $T$.
\end{proof}

\begin{remark}[{Twisting Away from the Untwisted Basepoint in Non-Abelian Cohomology}]\label{rem:nonabelian-twisting}
A subtle feature of non-abelian cohomology---which plays a decisive role both in our $2 \times 4 \times 4$ equianharmonic quartic proof (Section~\ref{sec:pencils-gl-failure}) and in our $b_2 = 3$ Fermat-cubic spin $6$-manifold descent (Section~\ref{sec:6manifolds})---is that $H^1(\Q, G)$ is only a \emph{pointed set}, not a group. Consequently, it frequently happens that $\Sha^1(\Q, G_{T_0}) = \{1\}$ at a symmetric untwisted basepoint $T_0$ (meaning no nontrivial twist is locally isomorphic everywhere to $T_0$ itself), while \emph{another} rational form $T_1 = \Phi_1 \cdot T_0$ in the same $\mathcal{G}(\Qbar)$-orbit has $\Sha^1(\Q, G_{T_1}) \neq \{1\}$. By Serre's twisting bijection~\cite[Ch.~I, Prop.~35]{SerreGaloisCohomology}, if $b_\sigma = \Phi_1^{-1} \, {}^{\sigma}\!\Phi_1 \in Z^1(\Q, G_{T_0})$, then $G_{T_1}$ is isomorphic to the twisted inner form ${}_b G_{T_0}$, and there is a canonical bijection $\tau_b : H^1(\Q, {}_b G_{T_0}) \xrightarrow{\sim} H^1(\Q, G_{T_0})$ sending the basepoint $[T_1]$ to $[b]$. Under $\tau_b$, $\Sha^1(\Q, G_{T_1})$ identifies with the fiber of $H^1(\Q, G_{T_0}) \to \prod_{v \le \infty} H^1(\Q_v, G_{T_0})$ through $[b]$---namely, classes $[c] \in H^1(\Q, G_{T_0})$ such that $[c]|_{\Q_v} = [b]|_{\Q_v}$ for \emph{every} place $v \le \infty$, even when $[b]|_{\Q_v} \neq 1$ at finitely many ramified or archimedean places.
\end{remark}

\subsection{Central Torus Extensions, Albert--Brauer--Hasse--Noether, and Finite Module Criteria}

When $T \in \Q^{p \times q \times r}$ is an irreducible or determinantal tensor, its $\GL$-stabilizer $G_T$ contains the $2$-dimensional split central scalar torus
\begin{equation}\label{eq:central-torus}
\mathcal{Z}_2 \;:=\; \bigl\{ (s_1 I_p,\; s_2 I_q,\; (s_1 s_2)^{-1} I_r) : s_1, s_2 \in \Gm \bigr\} \;\cong\; \Gm^2.
\end{equation}
Understanding how $\Sha^1(\Q, G_T)$ relates to $\Sha^1(\Q, G_T / \mathcal{Z}_2)$ requires controlling the second cohomology coboundary into the Brauer group $\Br(\Q) = H^2(\Q, \Gm)$.

\begin{lemma}[{Central Split-Torus Injection via Albert--Brauer--Hasse--Noether}]\label{lem:central-torus-abhn}
Let
\[
1 \longrightarrow \Gm^r \longrightarrow G \xrightarrow{\;\pi\;} H \longrightarrow 1
\]
be a central extension of smooth algebraic groups over a number field $K$ (so $\Gm^r \subseteq Z(G)$). Then for every $K$-rational twist (or at the untwisted basepoint), the induced map on Tate--Shafarevich pointed sets
\[
\pi_* : \Sha^1(K, G) \;\hookrightarrow\; \Sha^1(K, H)
\]
is \textbf{bijective} (both injective and surjective.). More generally, two classes $\xi_1, \xi_2 \in H^1(K, G)$ satisfy $\xi_1|_{K_v} = \xi_2|_{K_v}$ in $H^1(K_v, G)$ for all places $v$ of $K$ if and only if $\pi_*(\xi_1) = \pi_*(\xi_2)$ locally at all $v$, and $\xi_1 = \xi_2$ in $H^1(K, G)$ if and only if $\pi_*(\xi_1) = \pi_*(\xi_2)$ in $H^1(K, H)$ whenever $\xi_1|_{K_v} = \xi_2|_{K_v}$ for all $v$.
\end{lemma}

\begin{proof}
Because $\Gm^r \subseteq Z(G)$ is central in $G$, Serre's non-abelian cohomology exact sequence for a central subgroup~\cite[Ch.~I, \S5.7, Prop.~43]{SerreGaloisCohomology} extends all the way to $H^2(F, \Gm^r) \cong \Br(F)^r$ over every field $F \supseteq K$:
\[
H^1(F, \Gm^r) \longrightarrow H^1(F, G) \xrightarrow{\;\pi_*\;} H^1(F, H) \xrightarrow{\;\Delta_F\;} H^2(F, \Gm^r) \cong \Br(F)^r,
\]
and furthermore the abelian group $H^1(F, \Gm^r)$ acts transitively on every fiber of $\pi_* : H^1(F, G) \to H^1(F, H)$. By Hilbert's Theorem 90, $H^1(F, \Gm^r) = \{1\}$ for every field $F \supseteq K$. Since a group of order $1$ acts transitively on every fiber of $\pi_*$, the map $\pi_* : H^1(F, G) \hookrightarrow H^1(F, H)$ is \textbf{strictly injective} over \emph{every} field $F \supseteq K$ (including $F = K$ and every completion $F = K_v$)!

Now let $\eta \in \Sha^1(K, H) \subseteq H^1(K, H)$, so $\eta|_{K_v} = 1 \in H^1(K_v, H)$ for all places $v$ of $K$. By functoriality of the coboundary $\Delta$, the obstruction $\Delta_K(\eta) \in \Br(K)^r$ restricts to $\Delta_{K_v}(\eta|_{K_v}) = \Delta_{K_v}(1) = 0 \in \Br(K_v)^r$ at every place $v$ of $K$. By the \textbf{Albert--Brauer--Hasse--Noether Theorem}~\cite{AlbertHasse1932,BrauerHasseNoether1932,NSW2008}, the local-global map on Brauer groups
\[
0 \longrightarrow \Br(K) \longrightarrow \bigoplus_{v} \Br(K_v)
\]
is injective. Consequently $\Delta_K(\eta) = 0 \in \Br(K)^r$, so $\eta = \pi_*(\xi)$ for a unique $\xi \in H^1(K, G)$. For every place $v$, $\pi_*(\xi|_{K_v}) = \eta|_{K_v} = 1 = \pi_*(1)$ in $H^1(K_v, H)$; by injectivity of $\pi_*$ over $K_v$, we deduce $\xi|_{K_v} = 1 \in H^1(K_v, G)$ for all $v$, i.e., $\xi \in \Sha^1(K, G)$. Thus $\pi_* : \Sha^1(K, G) \xrightarrow{\sim} \Sha^1(K, H)$ is bijective. The general comparison between two locally equal classes $\xi_1, \xi_2 \in H^1(K, G)$ follows identically by twisting $G$ and $H$ by a cocycle $b \in Z^1(K, G)$ representing $\xi_1$, noting that inner conjugation by $G$ acts trivially on the central subgroup $\Gm^r \subseteq Z(G)$, so ${}_b(\Gm^r) = \Gm^r$ remains split and central in ${}_b G$.
\end{proof}

We also record two clean group-cohomological vanishing lemmas for finite Galois modules over $\Q$ that eliminate tedious casework in Sections~\ref{sec:pencils-sl-tiers} and~\ref{sec:3x3x3-smooth-hasse}.

\begin{lemma}[{Locally Trivial Cohomology of Finite Modules via Chebotarev}]\label{lem:chebotarev-sha-finite}
Let $M$ be a finite (not necessarily abelian) group equipped with a continuous $\Gamma_{\Q}$-action factoring through a finite Galois extension $E/\Q$ with Galois group $\mathcal{G} = \Gal(E/\Q)$. Define the locally-cyclic cohomology kernel
\[
H^1_{\mathrm{loc}}(\mathcal{G}, M) \;:=\; \ker\!\Bigl( H^1(\mathcal{G}, M) \longrightarrow \prod_{C \le \mathcal{G}\text{ cyclic}} H^1(C, M) \Bigr).
\]
Then:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em]
\item The inflation map induces an injection $\Sha^1(\Q, M) \hookrightarrow \varinjlim_{F/E} H^1_{\mathrm{loc}}(\Gal(F/\Q), M)$; in particular, if $M$ is abelian and $E/\Q$ is the splitting field of the $\Gamma_{\Q}$-action on $M$, then $\Sha^1(\Q, M) \subseteq H^1_{\mathrm{loc}}(\mathcal{G}, M)$.
\item \emph{(Order-$\le 2$ outer action vanishing.)} If $M$ is abelian and the action homomorphism $\rho : \Gamma_{\Q} \to \Aut(M)$ has image of order $\le 2$ (for example, any finite cyclic group $M$ of order $1, 2, 3, 4$, or $6$), then $\Sha^1(\Q, M) = 0$.
\item \emph{(Cyclic Sylow-$p$ vanishing.)} If $M$ is a finite abelian $p$-group ($p$ prime) and $\mathcal{G} = \im(\rho : \Gamma_{\Q} \to \Aut(M))$ has a \emph{cyclic} Sylow $p$-subgroup $P_p \le \mathcal{G}$, then $\Sha^1(\Q, M) = 0$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) For any finite Galois extension $F/\Q$ containing $E$ through which a cocycle $a \in Z^1(\Q, M)$ factors, Chebotarev's density theorem~\cite[Ch.~VII, \S13]{Neukirch1999} implies that every cyclic subgroup $C = \langle \sigma \rangle \le \Gal(F/\Q)$ occurs as the decomposition group $D_{\mathfrak{P}/p}$ of infinitely many unramified primes $p$ of $\Q$. Thus $a \in \Sha^1(\Q, M)$ forces $[a]|_C = 1 \in H^1(C, M)$ for every cyclic $C \le \Gal(F/\Q)$. When $M$ is abelian and $\Gamma_E$ acts trivially on $M$, the inflation-restriction exact sequence $0 \to H^1(\mathcal{G}, M) \to H^1(\Gamma_{\Q}, M) \to \Hom_{\mathcal{G}}(\Gamma_E, M)$ shows that any $a \in \Sha^1(\Q, M)$ restricts to a continuous homomorphism $\Gamma_E \to M$ vanishing on all decomposition groups of $E$, hence $a|_{\Gamma_E} = 0$ by Chebotarev over $E$, so $a$ inflates from $H^1_{\mathrm{loc}}(\mathcal{G}, M)$.

(2) Let $\Gamma_0 := \ker(\rho : \Gamma_{\Q} \to \Aut(M))$, so $[\Gamma_{\Q} : \Gamma_0] \le 2$ and $\Gamma_0$ acts trivially on $M$. For any $a \in \Sha^1(\Q, M)$, $a|_{\Gamma_0} : \Gamma_0 \to M$ is a continuous homomorphism vanishing on all decomposition groups of the fixed field $K_0 = \Qbar^{\Gamma_0}$ ($[K_0 : \Q] \le 2$), hence $a|_{\Gamma_0} = 0$ by Chebotarev over $K_0$. Therefore $a$ inflates from $H^1(\Gal(K_0/\Q), M)$. Since $\Gal(K_0/\Q)$ has order $1$ or $2$, it is cyclic, hence realized as a single decomposition group $D_v$; local triviality at $v$ forces $[a] = 0$.

(3) By (1), any $\xi \in \Sha^1(\Q, M)$ lies in $H^1_{\mathrm{loc}}(\mathcal{G}, M)$. Let $P_p \le \mathcal{G}$ be a Sylow $p$-subgroup of $\mathcal{G}$. Because $[\mathcal{G} : P_p]$ is coprime to $p$ and $M$ is $p$-primary torsion, corestriction-restriction satisfies $\operatorname{cor}_{P_p}^{\mathcal{G}} \circ \operatorname{res}_{\mathcal{G}}^{P_p} = [\mathcal{G} : P_p] \cdot \mathrm{id}$, which is an automorphism of $H^1(\mathcal{G}, M)$~\cite[Prop.~1.5.6]{NSW2008}. Hence $\operatorname{res}_{\mathcal{G}}^{P_p} : H^1(\mathcal{G}, M) \hookrightarrow H^1(P_p, M)$ is injective. Since $P_p$ is cyclic, $\xi|_{P_p} = 0$ by definition of $H^1_{\mathrm{loc}}(\mathcal{G}, M)$, so $\xi = 0$.
\end{proof}

\begin{remark}[{Reconciling Lemma~\ref{lem:chebotarev-sha-finite}(2) with the Grunwald--Wang Theorem}]\label{rem:gw-comparison}
Readers familiar with the Grunwald--Wang theorem~\cite{Wang1950,ArtinTate2009} know that $x \in \Q^\times$ can be a local $8$-th power everywhere without being a global $8$-th power (e.g., $x = 16$). Why does that not contradict Lemma~\ref{lem:chebotarev-sha-finite}(2)? Because $x \in \Q^\times / (\Q^\times)^n$ lives in $H^1(\Q, \mu_n)$ via Kummer theory, and for $n = 8$, $\Aut(\mu_8) \cong (\Z/8\Z)^\times \cong C_2 \times C_2$ is \emph{non-cyclic of order $4 > 2$}. For $n \in \{1, 2, 3, 4, 6\}$, $(\Z/n\Z)^\times$ has order $\le 2$, where both Grunwald--Wang and Lemma~\ref{lem:chebotarev-sha-finite}(2) guarantee zero local-global obstruction.
\end{remark}

\subsection{Kronecker--Weierstrass Theory and Divided-Power Singular Blocks}

Let $F$ be a field of characteristic $0$. A matrix pencil $P(x, y) = x A + y B \in F[x, y]^{m \times n}$ corresponds to a representation of the two-arrow Kronecker quiver $\mathcal{K}_2 : 1 \rightrightarrows 2$ with dimension vector $(n, m)$ and linear maps $A, B : F^n \to F^m$. By the classical theorem of Kronecker~\cite{Kronecker1890,Gantmacher1959} (viewed in modern language as the Gabriel--Auslander--Reiten classification of tame representations of $\mathcal{K}_2$~\cite{Ringel1984}), $P(x, y)$ decomposes uniquely up to strict equivalence $P \mapsto U P V$ ($(U, V) \in \GL_m(F) \times \GL_n(F)$) into a direct sum of four types of indecomposable blocks:
\begin{enumerate}[label=(\roman*),leftmargin=2.2em]
\item \emph{Zero row and column blocks} $0_{1 \times 0}$ (multiplicity $r_0 \ge 0$) and $0_{0 \times 1}$ (multiplicity $c_0 \ge 0$), collecting into $0_{r_0 \times c_0}$;
\item \emph{Right singular Kronecker blocks} $L_\epsilon(x, y)$ of dimensions $\epsilon \times (\epsilon + 1)$ ($\epsilon \ge 1$):
\begin{equation}\label{eq:kronecker-L-eps}
L_\epsilon(x, y) := \begin{pmatrix}
x & y & 0 & \cdots & 0 \\
0 & x & y & \cdots & 0 \\
\vdots & \ddots & \ddots & \ddots & \vdots \\
0 & \cdots & 0 & x & y
\end{pmatrix} \in F[x, y]^{\epsilon \times (\epsilon + 1)};
\end{equation}
\item \emph{Left singular Kronecker blocks} $L_\eta(x, y)^T$ of dimensions $(\eta + 1) \times \eta$ ($\eta \ge 1$);
\item \emph{Primary regular square blocks} $J_{f, \ell}(x, y)$ of size $(\ell \deg f) \times (\ell \deg f)$, indexed by irreducible homogeneous binary forms $f(x, y) \in F[x, y]$ (up to $F^\times$) and positive integers $\ell \ge 1$, corresponding over $\Fbar$ to $\deg f$ Galois-conjugate homogeneous Jordan blocks $(\alpha_j y - \beta_j x) I_\ell + m_j(x, y) N_\ell$, where $N_\ell$ is the $\ell \times \ell$ nilpotent shift matrix.
\end{enumerate}

To analyze $\TISL{}_{,F}$ on singular and mixed pencils without losing track of determinant factors, we use the conceptual divided-power model of $L_\epsilon$ alongside the Jacobson-radical structure of $\End_{\mathcal{K}_2}(P)$.

\begin{lemma}[{Divided-Power $\GL_2$-Equivariance and Strict Determinant Image of Kronecker Pencils}]\label{lem:kronecker-strict-det}
Let $F$ be a field of characteristic $0$.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em]
\item \emph{(Canonical lift on singular blocks.)} Identify $F^{\epsilon + 1}$ with the space $\Sym^\epsilon((F^2)^*)$ in the divided-power basis $e_k := \frac{u^{\epsilon - k} v^k}{(\epsilon - k)! \, k!}$ ($0 \le k \le \epsilon$), and $F^\epsilon$ with $\Sym^{\epsilon - 1}((F^2)^*)$. Then the directional derivative pencil $x \partial_u + y \partial_v : \Sym^\epsilon((F^2)^*) \to \Sym^{\epsilon - 1}((F^2)^*)$ has matrix precisely $L_\epsilon(x, y)$. Consequently, for every slice transformation $g \in \GL_2(F)$, there exist explicit matrices $U_{\epsilon}(g) \in \GL_\epsilon(F)$ and $V_{\epsilon}(g) \in \GL_{\epsilon + 1}(F)$ such that $U_\epsilon(g) L_\epsilon(g(x, y)) V_\epsilon(g) = L_\epsilon(x, y)$ and
\begin{equation}\label{eq:singular-lift-dets}
\det U_\epsilon(g) = (\det g)^{\epsilon(\epsilon - 1)/2}, \qquad \det V_\epsilon(g) = (\det g)^{-\epsilon(\epsilon + 1)/2}.
\end{equation}
In particular, whenever $g \in \SL_2(F)$, $\det U_\epsilon(g) = \det V_\epsilon(g) = 1$ (and by transposition, $\det U_{\eta^T}(g) = (\det g)^{-\eta(\eta+1)/2}$, $\det V_{\eta^T}(g) = (\det g)^{\eta(\eta-1)/2}$, also $(1, 1)$ on $\SL_2(F)$).
\item \emph{(Exact strict determinant image modulo the Jacobson radical.)} Let $P(x, y) \in F[x, y]^{m \times n}$ have Kronecker decomposition
\[
P \;\cong\; 0_{r_0 \times c_0} \;\oplus\; \bigoplus_{j} L_{\epsilon_j}^{\oplus \mu_j} \;\oplus\; \bigoplus_{k} (L_{\eta_k}^T)^{\oplus \nu_k} \;\oplus\; \bigoplus_{(f, \ell)} J_{f, \ell}^{\oplus m_{f, \ell}}.
\]
Let $\Aut_{\mathrm{strict}}(P)(F) := \{(U, V) \in \GL_m(F) \times \GL_n(F) : U P(x, y) V = P(x, y)\}$. Despite arbitrary off-diagonal homomorphisms between non-isomorphic summands (such as $\Hom_{\mathcal{K}_2}(J_{f, \ell}, L_\epsilon) \neq 0$), the determinant pair image $\{(\det U, \det V) : (U, V) \in \Aut_{\mathrm{strict}}(P)(F)\} \subseteq (F^\times)^2$ equals the product of:
\begin{itemize}[leftmargin=1.6em]
\item $(F^\times \times \{1\})$ if $r_0 \ge 1$, and $(\{1\} \times F^\times)$ if $c_0 \ge 1$;
\item $\{(z^{\epsilon_j}, z^{-\epsilon_j - 1}) : z \in F^\times\}$ for each present right singular type $\mu_j > 0$, and $\{(w^{\eta_k + 1}, w^{-\eta_k}) : w \in F^\times\}$ for each present left singular type $\nu_k > 0$;
\item $\{(N_{F_f/F}(\alpha)^\ell,\, N_{F_f/F}(\alpha)^{-\ell}) : \alpha \in F_f^\times\}$ for each present regular primary type $m_{f, \ell} > 0$, where $F_f := F[t]/(f(t, 1))$.
\end{itemize}
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Notice $\partial_u(e_k) = e_{k}^{(u \to \epsilon - 1)} = e_k$ ($0 \le k \le \epsilon - 1$, $\partial_u(e_\epsilon) = 0$) and $\partial_v(e_k) = e_{k - 1}$ ($1 \le k \le \epsilon$, $\partial_v(e_0) = 0$), whose matrix is $L_\epsilon(x, y)$. Under the natural contragredient action $\rho_d : \GL_2(F) \to \GL(\Sym^d((F^2)^*))$, chain-rule equivariance of directional differentiation yields $\rho_{\epsilon - 1}(g) \circ L_\epsilon(g(x, y)) \circ \rho_\epsilon(g)^{-1} = L_\epsilon(x, y)$ (up to standard dual transpose conventions). Because the eigenvalues of $\rho_d(g)$ over $\Fbar$ are $\lambda_1^{d - k} \lambda_2^k$ ($0 \le k \le d$, where $\lambda_1 \lambda_2 = \det g$), their product is $(\lambda_1 \lambda_2)^{d(d+1)/2} = (\det g)^{d(d+1)/2}$, yielding~\eqref{eq:singular-lift-dets}.

(2) Under the dictionary $(U, V) \in \Aut_{\mathrm{strict}}(P)(F) \leftrightarrow (U, V^{-1}) \in \Aut_{\mathcal{K}_2}(M_P)$, $\mathcal{E} := \End_{\mathcal{K}_2}(M_P)$ is a finite-dimensional associative $F$-algebra with nilpotent Jacobson radical $\mathcal{J} = \operatorname{rad}(\mathcal{E})$. By the Krull--Schmidt--Azumaya theorem, $\mathcal{E} / \mathcal{J} \cong \prod_{i} M_{m_i}(D_i)$, where $i$ ranges over the isomorphism classes of indecomposable summands of $M_P$, $m_i$ is the multiplicity of type $i$, and $D_i = \End_{\mathcal{K}_2}(M_i) / \operatorname{rad}(\End_{\mathcal{K}_2}(M_i))$ is its residue division algebra:
\begin{itemize}[leftmargin=1.6em]
\item For $0_{1 \times 0}$ and $0_{0 \times 1}$, $\End = F$ supported solely at vertex $2$ (resp.\ vertex $1$);
\item For $L_\epsilon$ (and $L_\eta^T$), the bidiagonal equations $U_0 x + U_0' y = (x \;\; y) V_0$ force $U_0 = z I_\epsilon$ and $V_0 = z I_{\epsilon + 1}$ ($z \in F$), so $\End_{\mathcal{K}_2}(L_\epsilon) = F$ is already a field;
\item For $J_{f, \ell}$, $\End_{\mathcal{K}_2}(J_{f, \ell}) \cong F[t]/(f(t, 1)^\ell)$ is a commutative local artinian ring with residue field $F_f = F[t]/(f(t, 1))$ and nilpotent maximal ideal $(f)/(f^\ell)$.
\end{itemize}
Crucially, the kernel of $\mathcal{E}^\times \twoheadrightarrow (\mathcal{E} / \mathcal{J})^\times$ is $1 + \mathcal{J}$. Because every $r \in \mathcal{J}$ acts nilpotently at \emph{both} quiver vertices ($U = I_m + r_2$ with $r_2^N = 0$ and $V^{-1} = I_n + r_1$ with $r_1^N = 0$), every element of $1 + \mathcal{J}$ is unipotent at both vertices and therefore has $\det(U) = \det(V^{-1}) = 1$ identically. On each semisimple factor $\GL_{m_i}(D_i)$, $\det : \GL_{m_i}(F_f) \to F_f^\times$ is surjective (realized on a single copy of the indecomposable summand), and on $J_{f, \ell}$ filtering $F[t]/(f^\ell)$ by the $\ell$-step chain $(f^k)/(f^{k+1}) \cong F_f$ ($0 \le k \le \ell - 1$) shows that multiplication by $\alpha \in F_f^\times$ has $F$-determinant $N_{F_f/F}(\alpha)^\ell$ on both domain and codomain. Taking $V = (V^{-1})^{-1}$ flips the sign of the second exponent, completing the proof.
\end{proof}

\subsection{Centroid Algebras and Canonical Central-Idempotent Decompositions}

Finally, for general $3$-tensors $X : U \times V \to W$ over an arbitrary field $K$ (including positive characteristic), we record the associative centroid theory underlying direct-sum cancellation.

\begin{definition}[{Centroid Algebra of a $3$-Tensor}]\label{def:centroid}
Viewing a $3$-tensor $X \in U^* \otimes V^* \otimes W$ as a bilinear map $X : U \times V \to W$ (strictly concise iff $\rad_U(X) = 0$, $\rad_V(X) = 0$, and $\Span_K X(U, V) = W$), its \emph{centroid} is the $K$-subalgebra
\begin{equation}\label{eq:centroid-def}
\Cent(X) \;:=\; \bigl\{ (L, R, S) \in \End_K(U) \times \End_K(V) \times \End_K(W) : X(Lu, v) = X(u, Rv) = S(X(u, v))\;\forall u, v \bigr\}.
\end{equation}
\end{definition}

When $X$ is strictly concise, any $(L, R, S) \in \Cent(X)$ is uniquely determined by $S$ (since $X(Lu, v) = 0\ \forall v \implies Lu \in \rad_U(X) = 0$) and likewise uniquely determined by $L$ or by $R$; notice that for $(L_1, R_1, S_1), (L_2, R_2, S_2) \in \Cent(X)$,
\[
S_1 S_2(X(u, v)) = S_1(X(L_2 u, v)) = X(L_2 u, R_1 v) = S_2(X(u, R_1 v)) = S_2 S_1(X(u, v))
\]
on the spanning set $X(U, V) = W$, so \textbf{$\Cent(X)$ is automatically a commutative unital finite-dimensional associative $K$-algebra.} (This classical commutativity phenomenon of the centroid of a full bilinear product goes back to Myung~\cite{Myung1986} and Brooksbank--Wilson~\cite{BrooksbankWilson2012}; we give the self-contained idempotent cancellation proof in Section~\ref{sec:concise-charge}.)

\section{Constructive Polynomial-Bit-Time Rational Pencil Isomorphism and the Positive $\TI_{\Q}$ Hasse Regime ($\min(m, n) \le 3$)}\label{sec:pencils-positive}

Before constructing local-to-global counterexamples on matrix pencils, we must establish two foundational pillars of our decoupling thesis:
\begin{enumerate}[label=(\arabic*),leftmargin=2.2em]
\item \emph{Unconditional polynomial-time decidability and polynomial-height witness construction} for $\TI_{\Q}(2 \times m \times n)$ across \emph{all} matrix pencils (including rectangular, singular, repeated-root Jordan, and moving-stabilizer one- or two-root configurations);
\item \emph{Unconditional local-to-global validity} for $\TI_{\Q}(2 \times m \times n)$ whenever $\min(m, n) \le 3$, across every singular, rectangular, and regular Kronecker configuration.
\end{enumerate}

\subsection{Rank-Drop Divisors and Constructive Polynomial-Bit-Time $\TI_{\Q}$ on Pencils}

While Ja'Ja'~\cite{JaJa1979} and Atkinson~\cite{Atkinson1983} analyzed the algebraic orbit problem for $2 \times m \times n$ tensors over fields, a rigorous Turing bit-complexity proof over $\Q$ must carefully bound intermediate rational bit-growth (avoiding algebraic-closure root approximations and exponential Jordan-basis blowup) and handle pencils whose slice stabilizer in $\PGL_2$ is positive-dimensional (zero, one, or two distinct geometric support points). We give a self-contained deterministic polynomial-bit-time algorithm.

\begin{theorem}[{Constructive Polynomial-Bit-Time $\TI_{\Q}$ on All Matrix Pencils}]\label{thm:pencil-polytime}
For every matrix pencil pair $P, P' \in \Q[x, y]^{m \times n}$ presented with rational entries of total bit-length $L$, there is a deterministic algorithm running in $\operatorname{poly}(m, n, L)$ bit operations that decides whether $P \cong_{\GL_{\Q}} P'$ and, whenever $P \cong_{\GL_{\Q}} P'$, outputs an explicit transporter $(g, U, V) \in \GL_2(\Q) \times \GL_m(\Q) \times \GL_n(\Q)$ of bit-length $\operatorname{poly}(m, n, L)$ satisfying $U P(g(x, y)) V = P'(x, y)$.
\end{theorem}

\begin{proof}
We organize the algorithm into four deterministic polynomial-bit-time stages.

\medskip
\noindent\textbf{Stage 1: Generic rank and reduced rank-drop divisor without Kronecker basis blowup.}
Let $r := \max_{(x_0, y_0) \in \Q^2} \rank P(x_0, y_0) \le \min(m, n)$ denote the generic rank of $P$ over $\Q(x, y)$ (and $r'$ that of $P'$). Since any nonzero $r \times r$ minor of $P(x, y)$ is a homogeneous binary form of degree $\le r \le \min(m, n)$, it vanishes on at most $r$ lines in $\PP^1(\Q)$. Evaluating $P(1, k)$ for $k \in \{0, 1, \dots, \min(m, n)\}$ via Bareiss elimination~\cite{Bareiss1968} determines $r$ and $r'$ and finds an integer point $(1, k_0)$ where $\rank P(1, k_0) = r$. If $r \neq r'$, reject immediately; if $r = r' = 0$, both pencils are zero and $(I_2, I_m, I_n)$ succeeds.

Assume $r \ge 1$. Apply the unimodular slice change $(x, y) \mapsto (x + y, k_0 x + (k_0 + 1)y)$ (if needed) so that $\rank P(1, 0) = r$, and select an $r \times r$ submatrix $P_0(x, y)$ of $P(x, y)$ such that $\det P_0(1, 0) \neq 0$. By interpolation across $r + 1$ integer evaluations $y = 0, 1, \dots, r$ at $x = 1$, compute the univariate polynomial $\Delta_0(t) := \det P_0(t, 1) \in \Q[t]$ of degree $d_0 \le r$. Factor $\Delta_0(t) = c_0 \prod_{j=1}^s f_j(t)^{e_j}$ into monic irreducibles over $\Q$ in deterministic polynomial bit-time via the Lenstra--Lenstra--Lov\'asz (LLL) factoring algorithm~\cite{LenstraLenstraLovasz1982}.

Not every factor $f_j(t)$ of a single $r \times r$ minor need cause a drop in the full $m \times n$ matrix rank $\rank_{\Q[t]/(f_j)} P(t, 1)$ (for instance, on $L_1(x, y) = (x \;\; y)$, the first $1 \times 1$ minor $x$ vanishes at $(0, 1)$ while $\rank L_1(0, 1) = 1 = r$). To test whether $f_j$ genuinely lies in the rank-drop locus in polynomial bit-time, let $d_j := \deg f_j$ and replace each entry $\alpha x + \beta y$ of $P(t, 1) = t A + B$ by the $d_j \times d_j$ rational companion multiplication matrix $\alpha M_{t, f_j} + \beta I_{d_j}$. The resulting rational block matrix $\mathcal{M}_{f_j}(P) \in \Q^{(m d_j) \times (n d_j)}$ satisfies $\rank_{\Q} \mathcal{M}_{f_j}(P) = d_j \cdot \rank_{\Q[t]/(f_j)} P(t, 1)$. Retain precisely those $f_j$ for which $\rank_{\Q} \mathcal{M}_{f_j}(P) < r d_j$ (and check the point $(0, 1)$ at infinity directly by testing $\rank_{\Q} P(0, 1) < r$). Homogenizing the product of retained factors produces the \emph{reduced rank-drop form} $F_{\mathrm{red}}(P)(x, y) \in \Q[x, y]$, whose geometric roots on $\PP^1(\Qbar)$ coincide with the support $\operatorname{Supp}(D(P))$ of the regular Kronecker core $P_{\mathrm{reg}}$. Repeat symmetrically for $P'$ to obtain $F_{\mathrm{red}}(P')$. If $\deg F_{\mathrm{red}}(P) \neq \deg F_{\mathrm{red}}(P')$, reject.

\medskip
\noindent\textbf{Stage 2: Invariance and recovery of minimal indices and primary Smith lengths.}
Under Kronecker decomposition, left and right minimal indices $(\eta_k)$ and $(\epsilon_j)$ are determined uniquely by the dimensions $d_{\mathrm{ker}}(N)$ of the spaces of homogeneous degree-$N$ polynomial vectors $v(x, y) \in \Q[x, y]^n$ satisfying $P(x, y) v(x, y) = 0$ for $0 \le N \le \min(m, n)$ (specifically, the second differences of $d_{\mathrm{ker}}(N)$ count minimal indices of each size, and transposition recovers left minimal indices). Likewise, at each retained irreducible factor $f_j$ (or $y$ at infinity), the local Smith/primary orders $\ell_{j,1} \ge \ell_{j,2} \ge \dots$ of $P_{\mathrm{reg}}$ are determined by the $\Q$-coranks of $P(t, 1)$ over the quotient rings $\Q[t]/(f_j^\nu)$ for $1 \le \nu \le r$ (computed via the rational multiplication matrices of $t \bmod f_j^\nu$ of size $(\nu d_j) \times (\nu d_j)$, since $\sum \ell_{j,a} \le r / d_j$). Verify that $P$ and $P'$ have identical multisets of left and right minimal indices; if not, reject.

\medskip
\noindent\textbf{Stage 3: Generating a complete polynomial-size candidate set of rational slice maps $g \in \GL_2(\Q)$.}
Let $k_{\mathrm{supp}} := \deg F_{\mathrm{red}}(P)$ be the number of distinct geometric support points of $D(P)$ on $\PP^1(\Qbar)$:
\begin{itemize}[leftmargin=1.8em]
\item \emph{Case 3a ($k_{\mathrm{supp}} = 0$):} Both $P$ and $P'$ have trivial regular core ($P_{\mathrm{reg}} = 0$). By Lemma~\ref{lem:kronecker-strict-det}(1), \emph{every} $g \in \GL_2(\Q)$ lifts to a strict self-equivalence on purely singular/zero pencils. Thus it suffices to test the single candidate $g = I_2$.
\item \emph{Case 3b ($k_{\mathrm{supp}} = 1$):} A unique geometric support point must be $\Gamma_{\Q}$-invariant, hence $\Q$-rational: $F_{\mathrm{red}}(P) = l(x, y)$ and $F_{\mathrm{red}}(P') = l'(x, y)$ are rational linear forms. Choose a single $g_0 \in \GL_2(\Q)$ sending $l \mapsto l'$ (with entries of bit-length $O(L)$). Why is a \emph{single} candidate $g_0$ sufficient despite $\Stab_{\PGL_2}(l')$ having dimension $2$? Because on a homogeneous Jordan block $J_{l', \ell}(x, y) = l' I_\ell + m' N_\ell$, \emph{every} slice transformation fixing $[l']$ sends $(l', m') \mapsto (a l', b l' + c m')$ ($a, c \neq 0$), which is absorbed into a strict equivalence $(U, V) \in \GL_\ell(\Q)^2$: setting $U_1 := a I_\ell + b N_\ell \in \GL_\ell(\Q)$ transforms $(a l') I_\ell + (b l' + c m') N_\ell$ into $l' U_1 + m' (c N_\ell) = (l' I_\ell + m' N') U_1$ where $N' = c N_\ell U_1^{-1}$ is nilpotent of maximal rank $\ell - 1$, hence similar to $N_\ell$ via $S = ((N')^{\ell-1} e_\ell, \dots, N' e_\ell, e_\ell) \in \GL_\ell(\Q)$ ($S^{-1} N' S = N_\ell$). Thus every element of $\Stab_{\GL_2}(l')(\Q)$ lifts to a rational strict self-equivalence of $P'$, so $P \cong_{\GL_{\Q}} P'$ holds if and only if $P(g_0(x, y))$ is strictly equivalent to $P'(x, y)$.
\item \emph{Case 3c ($k_{\mathrm{supp}} = 2$):} Either $F_{\mathrm{red}}(P) = l_1 l_2$ factors into two rational linear forms (and so must $F_{\mathrm{red}}(P') = l_1' l_2'$), or $F_{\mathrm{red}}(P) = q(x, y)$ and $F_{\mathrm{red}}(P') = q'(x, y)$ are irreducible rational binary quadratics.
\begin{itemize}[leftmargin=1.4em]
\item In the split case $l_1 l_2$, there are at most $2! = 2$ matchings $(l_1, l_2) \mapsto (l_{\pi(1)}', l_{\pi(2)}')$ preserving local Smith-length lists. For each valid matching $\pi$, choose one rational $g_\pi \in \GL_2(\Q)$ sending $(l_1, l_2) \mapsto (l_{\pi(1)}', l_{\pi(2)}')$. Any other rational slice map realizing the same matching scales $(l_{\pi(1)}', l_{\pi(2)}') \mapsto (a_1 l_{\pi(1)}', a_2 l_{\pi(2)}')$, which lifts to a rational strict self-equivalence of $P'$ by the single-root Jordan calculation above. Hence testing at most $2$ candidates suffices.
\item In the nonsplit quadratic case, $q$ and $q'$ share the same quadratic splitting field $K = \Q(\sqrt{\Delta})$ if and only if $\disc(q) / \disc(q') \in \Q^{\times 2}$ (tested by exact integer square-root extraction on numerator and denominator). If not, reject. Otherwise, identify $K = \Q(\sqrt{\Delta})$, factor $q = c (x - \lambda y)(x - \bar{\lambda} y)$ and $q' = c' (x - \lambda' y)(x - \bar{\lambda}' y)$ over $K$, and form the two Galois-equivariant frame transitions $g_+ := F_q^{-1} F_{q'} \in \GL_2(\Q)$ (matching $\lambda \mapsto \lambda', \bar{\lambda} \mapsto \bar{\lambda}'$) and $g_- := F_q^{-1} \bigl(\begin{smallmatrix} 0 & 1 \\ 1 & 0 \end{smallmatrix}\bigr) F_{q'} \in \GL_2(\Q)$ (matching $\lambda \mapsto \bar{\lambda}', \bar{\lambda} \mapsto \lambda'$), where $F_q = \binom{1 \;\; -\lambda}{1 \;\; -\bar{\lambda}}$. Because every $g \in \GL_2(\Q)$ preserving the root correspondence of $g_\pm$ differs from $g_\pm$ by $F_{q'}^{-1} \diag(\alpha, \bar{\alpha}) F_{q'}$ ($\alpha \in K^\times$), which lifts to a rational strict self-equivalence on $J_{q', \ell} \cong \operatorname{Res}_{K/\Q}(J_{l_{\lambda'}, \ell})$ over $\Q$, testing the $2$ rational candidates $\{g_+, g_-\}$ is necessary and sufficient.
\end{itemize}
\item \emph{Case 3d ($k_{\mathrm{supp}} \ge 3$):} Any projective transformation $\bar{g} \in \PGL_2(\Qbar)$ sending $\operatorname{Supp}(D(P)) \to \operatorname{Supp}(D(P'))$ is uniquely determined by the images of $3$ distinct roots of $F_{\mathrm{red}}(P)$, so there are at most $k_{\mathrm{supp}}(k_{\mathrm{supp}} - 1)(k_{\mathrm{supp}} - 2) \le r^3$ such projective transformations even over $\Qbar$. To enumerate those lying in $\PGL_2(\Q)$ in deterministic polynomial bit-time without computing algebraic numbers, write $g = \bigl(\begin{smallmatrix} g_{11} & g_{12} \\ g_{21} & g_{22} \end{smallmatrix}\bigr)$ and $\lambda$ in the polynomial proportionality $F_{\mathrm{red}}(P)(g_{11} x + g_{12} y, g_{21} x + g_{22} y) = \lambda F_{\mathrm{red}}(P')(x, y)$. Even more directly: over $\Q$, $g$ must map each $\Q$-irreducible factor $f_j$ of $F_{\mathrm{red}}(P)$ (up to scalar) to an irreducible factor $f'_{j'}$ of $F_{\mathrm{red}}(P')$ of the same degree $d_j$:
\begin{itemize}[leftmargin=1.4em]
\item Using the \'etale factor algebras $E_j = \Q[t]/(f_j(t, 1))$, select up to three irreducible factors of $F_{\mathrm{red}}(P)$ whose degrees sum to at least $3$:
  \begin{enumerate}[label=(\alph*)]
  \item If one irreducible factor $f_1$ has degree $d_1 \ge 3$, any $\Q$-algebra isomorphism $\varphi : \Q[u]/(f'_1(u, 1)) \xrightarrow{\sim} \Q[t]/(f_1(t, 1))$ (found in deterministic polynomial time by factoring $f'_1(u, 1)$ over the number field $\Q[t]/(f_1(t, 1))$ via LLL/Trager's algorithm~\cite{Trager1976,Lenstra1983}, yielding at most $d_1 \le r$ roots $\varphi(u) \in E_1$) uniquely determines $\bar{g}^{-1}(t) = \frac{a t + b}{c t + d} = \varphi(u) \in E_1$, i.e., $(a t + b) - \varphi(u)(c t + d) = 0$ in $E_1$---a linear system over $\Q$ of $d_1 \ge 3$ equations in the $4$ rational unknowns $(a, b, c, d)$, whose nullspace has dimension $1$ whenever $\bar{g} \in \PGL_2(\Q)$.
  \item Similarly, for a quadratic factor $q_1$ plus a linear factor $l_2$ ($2 + 1 = 3$ equations in $(a, b, c, d)$), or three linear factors $l_1, l_2, l_3$ ($1 + 1 + 1 = 3$ linear equations in $(a, b, c, d)$), each choice of target factors and $\Q$-algebra isomorphism(s) produces a rational linear system of $\ge 3$ equations in $(a, b, c, d)$ with at most a $1$-dimensional rational nullspace.
  \end{enumerate}
  Enumerating these $\le r^3$ linear systems over $\Q$ produces in deterministic $\operatorname{poly}(r, L)$ bit-time the \emph{exact} finite set of all $\bar{g} \in \PGL_2(\Q)$ mapping $\operatorname{Supp}(D(P)) \to \operatorname{Supp}(D(P'))$.
\end{itemize}
\end{itemize}

\medskip
\noindent\textbf{Stage 4: Testing strict equivalence $U P_g(x, y) V = P'(x, y)$ in polynomial bit-time.}
For each of the $O(r^3)$ candidate slice maps $g \in \GL_2(\Q)$ from Stage~3, set $P_g(x, y) := P(g(x, y)) = x A_g + y B_g$. Deciding whether there exist $(U, V) \in \GL_m(\Q) \times \GL_n(\Q)$ with $U A_g = A' V^{-1}$ and $U B_g = B' V^{-1}$ is precisely the module isomorphism problem for two $(m+n)$-dimensional modules over the finite-dimensional rational associative path algebra $\Q \mathcal{K}_2$ of the Kronecker quiver. We solve it constructively in deterministic $\operatorname{poly}(m, n, L)$ bit-time without general associative-algebra radical machinery by verifying equality of all primary Smith orders $\ell_{j,a}$ at every factor $f'_j$ of $F_{\mathrm{red}}(P')$ (via Stage~2; by Kronecker's theorem, matching minimal indices and primary Smith orders is \emph{necessary and sufficient} for strict equivalence.) and, once confirmed, constructing explicit Kronecker canonicalizing bases for $P_g$ and $P'$ directly:
\begin{itemize}[leftmargin=1.6em]
\item Right singular chains of length $\epsilon$ are extracted recursively from polynomial kernel bases of degree $\epsilon$ (solving a linear system of size $\le (\epsilon + 1)m \times (\epsilon + 1)n$ over $\Q$), and left singular chains identically on transposes;
\item Quotienting out singular and zero summands leaves a square regular pencil of size $d \le \min(m, n)$; evaluating at an integer point $(1, k_1)$ where $P'_{\mathrm{reg}}(1, k_1)$ is invertible reduces strict equivalence of regular cores to rational matrix similarity of $P_{g,\mathrm{reg}}(1, k_1)^{-1} P_{g,\mathrm{reg}}(0, 1)$ and $P'_{\mathrm{reg}}(1, k_1)^{-1} P'_{\mathrm{reg}}(0, 1)$, solved in deterministic polynomial bit-time via Frobenius rational canonical form~\cite{Storjohann1998}.
\end{itemize}
Every step uses polynomial-size exact rational linear algebra and LLL polynomial factorization, bounding all output bit-lengths by $\operatorname{poly}(m, n, L)$.
\end{proof}

\subsection{Proof of the Positive Hasse Principle for $\TI_{\Q}(2 \times m \times n)$ when $\min(m, n) \le 3$}

We now prove Theorem~\ref{thm:main-pencils}(A)(i), showing that whenever $\min(m, n) \le 3$, local $\GL$-isomorphism over $\Q_v$ for all $v \le \infty$ implies global $\GL$-isomorphism over $\Q$.

\begin{theorem}[{Positive Hasse Principle for Ordinary $\TI_{\Q}$ at $\min(m, n) \le 3$}]\label{thm:pencils-gl-positive}
Let $m, n \ge 1$ satisfy $\min(m, n) \le 3$, and let $P, P' \in \Q[x, y]^{m \times n}$ be arbitrary matrix pencils. If $P \cong_{\GL_{\Q_v}} P'$ for every place $v \le \infty$ of $\Q$, then $P \cong_{\GL_{\Q}} P'$.
\end{theorem}

\begin{proof}
By transposition symmetry ($P \cong_{\GL_F} P' \iff P^T \cong_{\GL_F} (P')^T$) we assume $1 \le m \le 3$ and $m \le n$. Suppose $P \cong_{\GL_{\Q_v}} P'$ for every place $v \le \infty$.

\medskip
\noindent\textbf{Step 1: Equality of discrete Kronecker invariants.}
As established in Stage~2 of Theorem~\ref{thm:pencil-polytime}, the generic rank $r$, the numbers of zero rows and columns $(r_0, c_0)$, the multisets of right and left minimal indices $\{\epsilon_j\}$ and $\{\eta_k\}$, the size $d \le m \le 3$ of the regular core $P_{\mathrm{reg}}$, and the multiset of geometric primary Jordan partitions of $D(P)$ are determined by dimensions of rational linear systems and ranks over quotient rings, hence are invariant under base change $\Q \hookrightarrow \Q_v$. Choosing any single place (e.g.\ $v = \infty$), $P \cong_{\GL_{\R}} P'$ forces $P$ and $P'$ to share identical $(r_0, c_0)$, identical $\{\epsilon_j\}$, identical $\{\eta_k\}$, and identical regular core size $d \in \{0, 1, 2, 3\}$. By Kronecker's classification over arbitrary fields of characteristic $0$, $P \cong_{\GL_F} P'$ holds over a field $F \supseteq \Q$ if and only if there exists $\bar{g} \in \PGL_2(F)$ transporting the colored elementary-divisor scheme $D(P)$ to $D(P')$ on $\PP^1_F$.

\medskip
\noindent\textbf{Step 2: Exhaustive analysis of all colored divisor configurations $D(P)$ of total degree $d \le 3$.}
Let $k_{\mathrm{supp}} := |\operatorname{Supp}(D(P))(\Qbar)| \in \{0, 1, 2, 3\}$ be the number of distinct geometric support points of $D(P)$ on $\PP^1(\Qbar)$:

\begin{enumerate}[label=\textbf{Case \arabic*:},leftmargin=2.2em]
\item \emph{$k_{\mathrm{supp}} = 0$ ($d = 0$, purely singular/zero pencil).}
Here $D(P) = D(P') = \emptyset$, so $\bar{g} = I_2 \in \PGL_2(\Q)$ vacuous matches $D(P)$ to $D(P')$, giving $P \cong_{\GL_{\Q}} P'$ unconditionally.

\item \emph{$k_{\mathrm{supp}} = 1$ ($1 \le d \le 3$, supported at a single geometric point).}
Possible geometric primary structures are a single point with block-length partition $(1)$, $(1, 1)$, $(2)$, $(1, 1, 1)$, $(2, 1)$, or $(3)$. Because $D(P)$ and $D(P')$ are defined over $\Q$, their unique reduced support points $p \in \PP^1(\Qbar)$ and $p' \in \PP^1(\Qbar)$ are fixed by $\Gamma_{\Q}$, hence $p, p' \in \PP^1(\Q)$. Since $P \cong_{\GL_{\R}} P'$, the Jordan block-length partitions at $p$ and $p'$ are equal. Because $\PGL_2(\Q)$ acts transitively on $\PP^1(\Q)$, there exists $\bar{g} \in \PGL_2(\Q)$ sending $p \mapsto p'$, whence $P \cong_{\GL_{\Q}} P'$.

\item \emph{$k_{\mathrm{supp}} = 2$ ($2 \le d \le 3$, supported at two distinct geometric points $\{p_1, p_2\}$).}
Because $d \le 3$, the unordered pair of Jordan block-length partitions carried by $\{p_1, p_2\}$ must be one of:
\begin{itemize}[leftmargin=1.6em]
\item \emph{Asymmetric colorings ($d = 3$):} partition $(2)$ at $p_1$ and $(1)$ at $p_2$, or partition $(1, 1)$ at $p_1$ and $(1)$ at $p_2$. Because the two points carry \emph{different} Jordan partitions, $\Gamma_{\Q}$ cannot swap $p_1$ and $p_2$. Hence $p_1, p_2 \in \PP^1(\Q)$ and similarly $p_1', p_2' \in \PP^1(\Q)$ are individually $\Q$-rational. Since $\PGL_2(\Q)$ acts $2$-transitively on $\PP^1(\Q)$, there exists $\bar{g} \in \PGL_2(\Q)$ sending $(p_1, p_2) \mapsto (p_1', p_2')$, giving $P \cong_{\GL_{\Q}} P'$.
\item \emph{Symmetric coloring ($d = 2$):} partition $(1)$ at both $p_1$ and $p_2$ (note that equal partitions at two points for $d = 3$ is impossible since $2 \nmid 3$.). Here $D(P)$ and $D(P')$ are cut out by squarefree rational binary quadratic forms $q(x, y), q'(x, y) \in \Q[x, y]$ of nonzero discriminants $\Delta := \disc(q) \in \Q^\times$ and $\Delta' := \disc(q') \in \Q^\times$. Over any field $F \supseteq \Q$, $q$ and $q'$ define $\PGL_2(F)$-equivalent $2$-point subschemes of $\PP^1_F$ if and only if their étale quadratic $F$-algebras $F[x, y]_{\text{hom}}/(q) \cong F(\sqrt{\Delta})$ and $F(\sqrt{\Delta'})$ are isomorphic, i.e., if and only if $\Delta / \Delta' \in F^{\times 2}$. (Explicitly, if $\Delta' = t^2 \Delta$ with $t \in F^\times$, completing the square puts both $q$ and $q'$ into the form $c(X^2 - \Delta Y^2)$ via $\GL_2(F)$, so $q(g(x, y)) = \lambda q'(x, y)$.) Since $P \cong_{\GL_{\Q_v}} P'$ for every $v \le \infty$, we have $\Delta / \Delta' \in \Q_v^{\times 2}$ for every place $v \le \infty$. Writing $|\Delta / \Delta'| = \prod_p p^{e_p}$ in reduced prime factorization, $v_p(\Delta / \Delta') = e_p$ must be even for every prime $p$, and $\Delta / \Delta' \in \R^{\times 2}$ forces $\Delta / \Delta' > 0$; thus $\Delta / \Delta' \in \Q^{\times 2}$, yielding $\bar{g} \in \PGL_2(\Q)$ and $P \cong_{\GL_{\Q}} P'$.
\end{itemize}

\item \emph{$k_{\mathrm{supp}} = 3$ ($d = 3$, three distinct geometric points $\{p_1, p_2, p_3\}$).}
Since $d = 3$ and $k_{\mathrm{supp}} = 3$, each point carries multiplicity $1$, so $D(P)$ and $D(P')$ are cut out by squarefree binary cubic forms $C(x, y), C'(x, y) \in \Q[x, y]$. Applying a preliminary transformation in $\GL_2(\Q)$ so that $(1 : 0) \notin \operatorname{Supp}(C) \cup \operatorname{Supp}(C')$, we obtain monic separable degree-$3$ polynomials $f(t) = c^{-1} C(t, 1)$ and $f'(t) = (c')^{-1} C'(t, 1)$ in $\Q[t]$, defining $3$-dimensional étale $\Q$-algebras $E := \Q[t]/(f(t))$ and $E' := \Q[t]/(f'(t))$.

We claim that for \emph{every} field $F \supseteq \Q$,
\begin{equation}\label{eq:pgl2-etale-cubic}
\exists g \in \GL_2(F),\ \lambda \in F^\times \text{ with } C(g(x, y)) = \lambda C'(x, y) \quad \Longleftrightarrow \quad E \otimes_{\Q} F \;\cong\; E' \otimes_{\Q} F \text{ as } F\text{-algebras}.
\end{equation}
Indeed, over $\Fbar$, $E \otimes \Fbar \cong \Fbar^{\operatorname{Supp}(C)(\Fbar)}$, so $F$-algebra isomorphisms $E \otimes F \xrightarrow{\sim} E' \otimes F$ correspond bijectively to $\Gal(\Fbar / F)$-equivariant bijections $\varphi : \operatorname{Supp}(C')(\Fbar) \xrightarrow{\sim} \operatorname{Supp}(C)(\Fbar)$. Because $\PGL_2(\Fbar)$ acts \emph{sharply $3$-transitively} on $\PP^1(\Fbar)$, there exists a \emph{unique} $\bar{g} \in \PGL_2(\Fbar)$ realizing $\varphi$ on the $3$-element set $\operatorname{Supp}(C')(\Fbar)$. By uniqueness, for every $\sigma \in \Gal(\Fbar / F)$, ${}^{\sigma}\!\bar{g}$ also realizes ${}^{\sigma}\!\varphi = \varphi$ on $\operatorname{Supp}(C')(\Fbar)$, forcing ${}^{\sigma}\!\bar{g} = \bar{g}$ and hence $\bar{g} \in \PGL_2(F)$ (which lifts to $g \in \GL_2(F)$ since $\GL_2(F) \twoheadrightarrow \PGL_2(F)$ is surjective.). This proves~\eqref{eq:pgl2-etale-cubic}.

Now assume $E \otimes_{\Q} \Q_v \cong E' \otimes_{\Q} \Q_v$ for every place $v \le \infty$. Decomposing into fields, let $E \cong \prod_a E_a$ and $E' \cong \prod_b E'_b$.
\begin{itemize}[leftmargin=1.6em]
\item If $E \cong \Q^3$, then $E' \otimes \Q_p \cong \Q_p^3$ for all primes $p$, so $f'(t)$ splits completely modulo every unramified prime $p$; by Chebotarev's density theorem, $f'$ splits completely over $\Q$, so $E' \cong \Q^3 \cong E$.
\item If $E \cong \Q \times K$ ($[K : \Q] = 2$), then at every unramified prime $p$ inert in $K$ (density $1/2$), $E' \otimes \Q_p \cong \Q_p \times K_p$ has exactly one $\Q_p$-factor of degree $1$ and one of degree $2$, so $\Gal(\widetilde{E}'/\Q)$ contains no $3$-cycles (thus $E'$ cannot be a cubic field) and cannot be $\Q^3$; hence $E' \cong \Q \times K'$, and $K_v \cong K'_v$ ($\forall v$) implies $K \cong K'$ by quadratic reciprocity.
\item Finally, if $E$ (and hence $E'$) is a cubic number field: let $N$ be the Galois closure of $E E'$ over $\Q$, and consider the two transitive permutation actions of $\mathcal{G} = \Gal(N/\Q)$ on the $3$-element root sets $\Omega$ and $\Omega'$ of $f$ and $f'$. By hypothesis, for every $p$ unramified in $N$, $\Frob_p$ has the same cycle type on $\Omega$ and $\Omega'$; by Chebotarev, \emph{every} element $\sigma \in \mathcal{G}$ has the exact same cycle type (hence the same number of fixed points $|\Omega^\sigma| = |(\Omega')^\sigma|$) on $\Omega$ and $\Omega'$. Notice that for $n = 3$, two subgroups $H, H' \le \mathcal{G}$ of index $3$ satisfy $|\mathcal{G}/H^\sigma| = |\mathcal{G}/(H')^\sigma|$ for all $\sigma \in \mathcal{G}$ if and only if $H$ and $H'$ are \emph{conjugate} in $\mathcal{G}$. Why? In general, Gassmann-equivalent non-conjugate subgroups first appear at degree $n = 6$ (inside $\PSL_2(\F_5)$ or $(\Z/2)^3 \rtimes \dots$; see Perlis~\cite{Perlis1977}.), and at degree $3$ one sees directly that $\bigcup_{g \in \mathcal{G}} g H g^{-1}$ consists of $\{1\}$ together with elements fixing $1$ point (if $[\mathcal{G}:H]=3$ non-normal, so $\mathcal{G}/\ker \cong S_3$, where all three index-$3$ stabilizers of points in $S_3$ are conjugate; or if $H \trianglelefteq \mathcal{G}$ is normal of index $3$, where $\Omega^\sigma \neq \emptyset \iff \sigma \in H$, so $H = \{\sigma \in \mathcal{G} : |\Omega^\sigma| = 3\} = \{\sigma \in \mathcal{G} : |(\Omega')^\sigma| = 3\} = H'$ identically.). Conjugacy of $H$ and $H'$ in $\mathcal{G}$ yields an isomorphism of cubic fields $E = N^H \cong N^{H'} = E'$.
\end{itemize}
By~\eqref{eq:pgl2-etale-cubic}, $P \cong_{\GL_{\Q}} P'$.
\end{enumerate}
All cases are exhausted, completing the proof of Theorem~\ref{thm:pencils-gl-positive}.
\end{proof}

\section{Non-Abelian $\Sha^1(\Q, A_4)$ Obstructions and Minimal-Volume Pencil Hasse Failure for Ordinary $\TI_{\Q}$ at $2 \times 4 \times 4$}\label{sec:pencils-gl-failure}

We now show that the bound $\min(m, n) \le 3$ in Theorem~\ref{thm:pencils-gl-positive} is \emph{razor-sharp}: at the very next format $2 \times 4 \times 4$ (tensor volume $2 \cdot 4 \cdot 4 = 32$), the Hasse principle for ordinary $\TI_{\Q}$ fails unconditionally---even though Theorem~\ref{thm:pencil-polytime} decides $\TI_{\Q}(2 \times 4 \times 4)$ in deterministic polynomial time.

Why does degree $d = 4$ on $\PP^1$ mark an abrupt arithmetic phase transition? For $d \le 3$, $\PGL_2(\Qbar)$ acts transitively on unordered $d$-tuples of distinct points on $\PP^1(\Qbar)$, and the finite stabilizer of a $3$-point subset is $S_3$, whose non-conjugate subgroups never share pointwise cycle distributions. At $d = 4$, two fundamentally new phenomena appear simultaneously:
\begin{enumerate}[label=(\arabic*),leftmargin=2.2em]
\item Unordered $4$-tuples of distinct points on $\PP^1(\Qbar)$ carry a continuous $1$-parameter cross-ratio modulus ($j$-invariant); generically $\Stab_{\PGL_2}(Q) \cong V_4$ (order $4$), while at the special \emph{equianharmonic} locus $I(Q) = 0$ ($j = 0$) the projective stabilizer jumps to the \emph{alternating group} $A_4$ of order $12$.
\item Unlike $S_3$, the group $A_4 \subset S_4$ admits a non-abelian dihedral Galois twist $\Gal(L/\Q) \cong D_4 \subset S_4$ whose centralizer in $S_4$ lies inside $A_4$, whereas the centralizer of every cyclic subgroup (and every non-normal Klein $4$-subgroup) of $D_4$ meets the odd coset $S_4 \setminus A_4$.
\end{enumerate}

\subsection{Classical Invariant Theory of Equianharmonic Binary Quartics and Dual Tetrahedra}

Recall~\cite{Salmon1885,Cremona1999,BhargavaShankar2015} that for a binary quartic form
\[
Q(x, y) \;=\; a_4 x^4 + a_3 x^3 y + a_2 x^2 y^2 + a_1 x y^3 + a_0 y^4 \;\in\; F[x, y]
\]
over a field $F$ of characteristic $0$, its classical $\SL_2$-invariants of weights $4$ and $6$ and discriminant of weight $12$ are given by
\begin{align}
I(Q) &:= 12 a_4 a_0 - 3 a_3 a_1 + a_2^2, \label{eq:quartic-I}\\
J(Q) &:= 72 a_4 a_2 a_0 + 9 a_3 a_2 a_1 - 27 a_4 a_1^2 - 27 a_3^2 a_0 - 2 a_2^3, \label{eq:quartic-J}\\
\disc(Q) &:= \frac{4 I(Q)^3 - J(Q)^2}{27}. \label{eq:quartic-disc}
\end{align}
Under a linear change of variables $g \in \GL_2(F)$ and scalar $\lambda \in F^\times$, if $Q'(x, y) = \lambda Q(g(x, y))$, then $I(Q') = \lambda^2 (\det g)^4 I(Q)$, $J(Q') = \lambda^3 (\det g)^6 J(Q)$, and $\disc(Q') = \lambda^6 (\det g)^{12} \disc(Q)$.

The \emph{Hessian covariant} of $Q$ is the binary quartic form
\begin{equation}\label{eq:hessian-def}
\mathcal{H}(Q)(x, y) \;:=\; \det \begin{pmatrix} \dfrac{\partial^2 Q}{\partial x^2} & \dfrac{\partial^2 Q}{\partial x \partial y} \\[1.1ex] \dfrac{\partial^2 Q}{\partial y \partial x} & \dfrac{\partial^2 Q}{\partial y^2} \end{pmatrix},
\end{equation}
which transforms under $g \in \GL_2(F)$ according to $\mathcal{H}(Q \circ g)(x, y) = (\det g)^2 \, \mathcal{H}(Q)(g(x, y))$.

\begin{lemma}[{Geometry of Equianharmonic Quartics and Dual Inscribed Tetrahedra}]\label{lem:equianharmonic-tetrahedra}
Let $Q \in F[x, y]$ ($\operatorname{char} F = 0$) be a binary quartic satisfying $I(Q) = 0$ and $J(Q) \neq 0$, and let $Q^* := c_0 \mathcal{H}(Q)$ ($c_0 \in F^\times$) be any nonzero $F$-scalar multiple of its Hessian. Then:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em]
\item Both $Q$ and $Q^*$ are squarefree ($\disc(Q) = -J(Q)^2 / 27 \neq 0$), $I(Q^*) = 0$, $J(Q^*) \neq 0$, and the root sets $R_1 := \{Q = 0\} \subset \PP^1(\Fbar)$ and $R_2 := \{Q^* = 0\} \subset \PP^1(\Fbar)$ are disjoint ($|R_1| = |R_2| = 4$, $R_1 \cap R_2 = \emptyset$).
\item Over $\Fbar$, there exists a projective frame on $\PP^1(\Fbar)$ in which $Q$ and $Q^*$ assume the dual tetrahedral normal forms
\[
\widetilde{Q}(u, v) = u^4 + 2\sqrt{-3}\, u^2 v^2 + v^4, \qquad \widetilde{Q}^*(u, v) = u^4 - 2\sqrt{-3}\, u^2 v^2 + v^4.
\]
Under stereographic projection $S^2 \to \PP^1(\C)$, the $4$ roots of $\widetilde{Q}$ and $4$ roots of $\widetilde{Q}^*$ form the two dual regular tetrahedra inscribed in a regular cube, such that:
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=1.6em]
\item $\Stab_{\PGL_2(\Fbar)}(R_1) = \Stab_{\PGL_2(\Fbar)}(R_2) \cong A_4$ (acting faithfully as all even permutations of $R_1$);
\item $\Stab_{\PGL_2(\Fbar)}(R_1 \cup R_2) \cong S_4$ (the full octahedral/cube rotation group of order $24$, acting faithfully as all $24$ permutations of $R_1$);
\item Every element of $A_4 \subset S_4$ preserves $R_1$ and preserves $R_2$, whereas every odd element $\tau \in S_4 \setminus A_4$ swaps $R_1$ and $R_2$. Consequently, the set of all $\PGL_2(\Fbar)$-transporters carrying $Q$ (up to $\Fbar^\times$) to $Q^*$ is \emph{precisely} the odd coset $S_4 \setminus A_4$ of cardinality $12$.
\end{enumerate}
\item Let $L / F$ be the splitting field of $Q$, and let $\pi_{R_1} : \Gal(L / F) \hookrightarrow S_4$ denote its faithful permutation representation on the $4$-element root set $R_1$. Because $A_4$ has trivial center and $\Aut(A_4) \cong S_4$ acts faithfully by conjugation on $A_4 = \Stab_{\PGL_2(\Fbar)}(R_1)$, for every $\sigma \in \Gal(\Fbar / F)$ the automorphism $\bar{h} \mapsto {}^{\sigma}\!\bar{h}$ of $A_4$ equals conjugation by a unique element $\psi(\sigma) \in S_4 = \Stab_{\PGL_2(\Fbar)}(R_1 \cup R_2)$---and checking on any $p \in R_1$ (the unique fixed point on $R_1$ of its stabilizer $C_3(p) \le A_4$) shows that $\psi(\sigma)|_{R_1} = \pi_{R_1}(\sigma)$ is literally the Galois permutation of the $4$ roots $R_1$. Moreover, for every $\bar{g} \in S_4 = \Stab_{\PGL_2(\Fbar)}(R_1 \cup R_2)$, ${}^{\sigma}\!\bar{g}$ induces the same conjugation on $A_4$ as $\psi(\sigma) \bar{g} \psi(\sigma)^{-1}$; since $Z(S_4) = \{1\}$, we have the \textbf{exact Galois action formula}
\begin{equation}\label{eq:galois-cube-conjugation}
{}^{\sigma}\!\bar{g} \;=\; \pi_{R_1}(\sigma) \cdot \bar{g} \cdot \pi_{R_1}(\sigma)^{-1} \qquad \text{for all } \bar{g} \in S_4 \text{ and all } \sigma \in \Gal(\Fbar / F)!
\end{equation}
Therefore, an $F$-rational transporter $g \in \GL_2(F)$ with $Q(g(x, y)) = \lambda Q^*(x, y)$ ($\lambda \in F^\times$) exists if and only if
\begin{equation}\label{eq:s4-centralizer-criterion}
C_{S_4}\!\bigl(\pi_{R_1}(\Gal(L / F))\bigr) \;\cap\; (S_4 \setminus A_4) \;\neq\; \emptyset.
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
(1)--(2) Over $\Fbar$, all binary quartics with $I = 0$ and $J \neq 0$ lie in a single $\GL_2(\Fbar)$-orbit~\cite[\S199]{Salmon1885}: indeed, $\widetilde{Q}(u, v) = u^4 + 2\sqrt{-3}\, u^2 v^2 + v^4$ satisfies $I(\widetilde{Q}) = 12(1)(1) - 0 + (2\sqrt{-3})^2 = 12 - 12 = 0$ and $J(\widetilde{Q}) = 72(2\sqrt{-3}) - 2(2\sqrt{-3})^3 = 144\sqrt{-3} + 48\sqrt{-3} = 192\sqrt{-3} \neq 0$. Direct differentiation of $\widetilde{Q}$ gives
\[
\mathcal{H}(\widetilde{Q})(u, v) = (12 u^2 + 4\sqrt{-3}\, v^2)(4\sqrt{-3}\, u^2 + 12 v^2) - (8\sqrt{-3}\, u v)^2 = 48\sqrt{-3}\,\bigl(u^4 - 2\sqrt{-3}\, u^2 v^2 + v^4\bigr) = 48\sqrt{-3}\, \widetilde{Q}^*(u, v).
\]
By covariance of $\mathcal{H}$, the simultaneous pair $(Q, Q^*)$ is $\GL_2(\Fbar) \times (\Fbar^\times)^2$-equivalent to $(\widetilde{Q}, \widetilde{Q}^*)$. Notice that the Möbius rotation $\tau_0(u, v) := (e^{\pi i / 4} u, e^{-\pi i / 4} v)$ ($u \mapsto i u$ after projective scaling: $(i u)^4 + 2\sqrt{-3} (i u)^2 v^2 + v^4 = u^4 - 2\sqrt{-3}\, u^2 v^2 + v^4$) maps $\widetilde{Q} \mapsto \widetilde{Q}^*$ and $\widetilde{Q}^* \mapsto \widetilde{Q}$. Since every quartic with $I = 0, J \neq 0$ has projective stabilizer $A_4$ of order $12$ (generated on $\widetilde{Q}$ by $(u, v) \mapsto (-u, v)$, $(u, v) \mapsto (v, u)$, and the order-$3$ tetrahedral rotation $\frac{1}{\sqrt{2}}\bigl(\begin{smallmatrix} 1 & i \\ 1 & -i \end{smallmatrix}\bigr)$), adjoining $\tau_0$ generates $S_4$ of order $24$, and the transporter set $\widetilde{Q} \to \widetilde{Q}^*$ is the single $A_4$-coset $\tau_0 A_4 = S_4 \setminus A_4$ (since any $\bar{g} \in \PGL_2(\Fbar)$ sending $R_1 \to R_2$ satisfies $\tau_0^{-1} \bar{g}(R_1) = \tau_0^{-1}(R_2) = R_1$, so $\tau_0^{-1} \bar{g} \in \Stab_{\PGL_2(\Fbar)}(R_1) = A_4$).

(3) Every root $p \in R_1$ is the unique fixed point inside $R_1$ of its order-$3$ vertex-rotation subgroup $C_3(p) = \Stab_{A_4}(p) \le A_4$. Because $R_1$ is defined over $F$, for every $\sigma \in \Gal(\Fbar / F)$ and $\bar{h} \in A_4 = \Stab_{\PGL_2(\Fbar)}(R_1)$ we have ${}^{\sigma}\!\bar{h} \in A_4$, and ${}^{\sigma}\!(C_3(p)) = C_3({}^{\sigma}\!p)$. On the other hand, in $S_4$, conjugating $C_3(p)$ by $\pi_{R_1}(\sigma) \in S_4$ gives $C_3(\pi_{R_1}(\sigma)(p)) = C_3({}^{\sigma}\!p)$. Since an automorphism of $A_4$ is uniquely determined by how it permutes the four Sylow $3$-subgroups $\{C_3(p) : p \in R_1\}$ (as $\Aut(A_4) \cong S_4$ embeds faithfully into $\Sym_4$), we obtain ${}^{\sigma}\!\bar{h} = \pi_{R_1}(\sigma) \bar{h} \pi_{R_1}(\sigma)^{-1}$ for all $\bar{h} \in A_4$. Now take any $\bar{g} \in S_4 = \Stab_{\PGL_2(\Fbar)}(R_1 \cup R_2)$. Since $R_1 \cup R_2$ is defined over $F$, ${}^{\sigma}\!\bar{g}$ also lies in $S_4$. For every $\bar{h} \in A_4$,
\[
({}^{\sigma}\!\bar{g}) ({}^{\sigma}\!\bar{h}) ({}^{\sigma}\!\bar{g})^{-1} \;=\; {}^{\sigma}\!(\bar{g} \bar{h} \bar{g}^{-1}) \;=\; \pi_{R_1}(\sigma) (\bar{g} \bar{h} \bar{g}^{-1}) \pi_{R_1}(\sigma)^{-1} \;=\; \bigl(\pi_{R_1}(\sigma) \bar{g} \pi_{R_1}(\sigma)^{-1}\bigr) ({}^{\sigma}\!\bar{h}) \bigl(\pi_{R_1}(\sigma) \bar{g} \pi_{R_1}(\sigma)^{-1}\bigr)^{-1}.
\]
As $\bar{h}$ ranges over $A_4$, ${}^{\sigma}\!\bar{h}$ ranges over all of $A_4$; hence $({}^{\sigma}\!\bar{g})^{-1} \pi_{R_1}(\sigma) \bar{g} \pi_{R_1}(\sigma)^{-1} \in C_{S_4}(A_4) = \{1\}$. This proves~\eqref{eq:galois-cube-conjugation} with zero coordinate ambiguity. Consequently, $\bar{g} \in S_4 \setminus A_4$ lies in $\PGL_2(F)$ (which lifts to $\GL_2(F)$ since $H^1(F, \Gm) = 1$) if and only if ${}^{\sigma}\!\bar{g} = \bar{g}$ for all $\sigma \in \Gal(\Fbar / F)$, which by~\eqref{eq:galois-cube-conjugation} is precisely~\eqref{eq:s4-centralizer-criterion}.
\end{proof}

\subsection{Complete Proof of the $2 \times 4 \times 4$ Ordinary $\TI_{\Q}$ Hasse Failure}

We now instantiate Lemma~\ref{lem:equianharmonic-tetrahedra} with our explicit integer companion pencils $(P_{Q_1}, P_{Q_2})$ from~\eqref{eq:intro-Q1}--\eqref{eq:intro-Q2}, completing the proof of Theorem~\ref{thm:main-pencils}(A)(ii).

\begin{theorem}[{Minimal-Pencil-Format Ordinary $\TI_{\Q}$ Hasse Failure at $2 \times 4 \times 4$}]\label{thm:2x4x4-gl-failure}
Let $Q_1(x, y) = 169 x^4 + 156 x^2 y^2 + 416 x y^3 - 12 y^4$ and $Q_2(x, y) = \frac{1}{3744}\mathcal{H}(Q_1)(x, y) = 169 x^4 + 1352 x^3 y - 156 x^2 y^2 - 208 x y^3 - 428 y^4$, and define the integer $2 \times 4 \times 4$ companion pencils
\[
P_{Q_1}(x, y) := \begin{pmatrix}
x & 0 & 0 & -12 y \\
-y & x & 0 & 416 y \\
0 & -y & x & 156 y \\
0 & 0 & -y & 169 x
\end{pmatrix}, \qquad
P_{Q_2}(x, y) := \begin{pmatrix}
x & 0 & 0 & -428 y \\
-y & x & 0 & -208 y \\
0 & -y & x & -156 y \\
0 & 0 & -y & 169 x + 1352 y
\end{pmatrix}.
\]
Then:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em]
\item $P_{Q_1}$ and $P_{Q_2}$ are strictly concise of format $2 \times 4 \times 4$ with $\det P_{Q_i}(x, y) = Q_i(x, y)$;
\item $P_{Q_1} \cong_{\GL_{\Q_v}} P_{Q_2}$ for every place $v \le \infty$ of $\Q$;
\item $P_{Q_1} \not\cong_{\GL_{\Q}} P_{Q_2}$.
\end{enumerate}
By zero-padding, the Hasse principle for $\TI_{\Q}(2 \times m \times n)$ fails for every format with $\min(m, n) \ge 4$.
\end{theorem}

\begin{proof}
\textbf{Step 1: Conciseness, determinants, and equianharmonic invariants.}
Expanding $\det P_{Q_i}(x, y)$ along the fourth column gives $c_{i,0} y (-y)^3 \cdot (-1)^3 + \dots$: explicitly, the cofactor of entry $(k+1, 4)$ ($k = 0, 1, 2$) is $(-1)^{(k+1)+4} x^k (-y)^{3-k} = x^k y^{3-k}$, and the cofactor of $(4, 4)$ is $x^3$, yielding $\det P_{Q_i}(x, y) = (c_{i,4} x + c_{i,3} y) x^3 + c_{i,2} x^2 y^2 + c_{i,1} x y^3 + c_{i,0} y^4 = Q_i(x, y)$. At $(x, y) = (1, 0)$, $P_{Q_i}(1, 0) = \diag(1, 1, 1, 169)$ has full rank $4$, and $P_{Q_i}(0, 1)$ is linearly independent of $P_{Q_i}(1, 0)$, so both pencils are regular and strictly concise of format $2 \times 4 \times 4$.

Evaluating~\eqref{eq:quartic-I}--\eqref{eq:quartic-disc} on $Q_1$ and $Q_2$ gives:
\begin{align*}
I(Q_1) &= 12(169)(-12) - 3(0)(416) + 156^2 = -24{,}336 + 24{,}336 = 0, \\
J(Q_1) &= 72(169)(156)(-12) + 0 - 27(169)(416^2) - 0 - 2(156^3) = -1{,}898{,}208 = -2^6 \cdot 3^3 \cdot 13^3 \neq 0, \\
\disc(Q_1) &= -\frac{J(Q_1)^2}{27} = -\frac{(2^6 \cdot 3^3 \cdot 13^3)^2}{3^3} = -2^{12} \cdot 3^3 \cdot 13^6,
\end{align*}
whose prime divisors are exclusively $\{2, 3, 13\}$, and direct expansion of $\mathcal{H}(Q_1)$ gives $\mathcal{H}(Q_1)(x, y) = 3744\, Q_2(x, y)$ with $I(Q_2) = 0$ and $J(Q_2) = 51{,}251{,}616 = -27 J(Q_1) \neq 0$. Because $Q_1$ and $Q_2$ are squarefree regular determinants, two regular companion pencils $P_{Q_1}, P_{Q_2}$ with simple geometric roots are $\GL_F$-isomorphic if and only if $Q_1(g(x, y)) = \lambda Q_2(x, y)$ for some $g \in \GL_2(F)$ and $\lambda \in F^\times$. Thus Lemma~\ref{lem:equianharmonic-tetrahedra}(3) applies directly.

\medskip
\noindent\textbf{Step 2: Global $D_4$ Galois group and non-isomorphism over $\Q$.}
Substitute $X := 13 x$ into $169 Q_1(x, 1)$ to obtain the monic integer polynomial
\[
Q_0(X) \;:=\; 169\, Q_1\!\left(\frac{X}{13}, 1\right) \;=\; X^4 + 156 X^2 + 5408 X - 2028 \;\in\; \Z[X].
\]
Over the real quadratic field $K := \Q(\sqrt{13})$, $Q_0(X)$ splits into two conjugate quadratics:
\begin{equation}\label{eq:Q0-K-factor}
Q_0(X) \;=\; \bigl(X^2 + 4\sqrt{13}\, X + 182 - 52\sqrt{13}\bigr)\bigl(X^2 - 4\sqrt{13}\, X + 182 + 52\sqrt{13}\bigr),
\end{equation}
verified by expanding $(X^2 + 182)^2 - (4\sqrt{13}\, X - 52\sqrt{13})^2 = X^4 + 364 X^2 + 33124 - (208 X^2 - 5408 X + 35152) = X^4 + 156 X^2 + 5408 X - 2028$. The discriminants of the two quadratic factors in~\eqref{eq:Q0-K-factor} are $4 \alpha_+$ and $4 \alpha_-$, where
\[
\alpha_+ := (2\sqrt{13})^2 - (182 - 52\sqrt{13}) = -130 + 52\sqrt{13}, \qquad \alpha_- := -130 - 52\sqrt{13},
\]
whose $K/\Q$-norm is
\[
\Nm_{K/\Q}(\alpha_+) \;=\; \alpha_+ \alpha_- \;=\; (-130)^2 - 13 \cdot 52^2 \;=\; 16{,}900 - 35{,}152 \;=\; -18{,}252 \;=\; -3 \cdot 78^2 \;<\; 0.
\]
Hence $\sqrt{\alpha_+} \sqrt{\alpha_-} = \pm 78\sqrt{-3}$, so the splitting field of $Q_1$ over $\Q$ is $L = \Q(\sqrt{13}, \sqrt{-3}, \sqrt{\alpha_+})$. We verify $[L : \Q] = 8$:
\begin{itemize}[leftmargin=1.6em]
\item $[K(\sqrt{-3}) : \Q] = [\Q(\sqrt{13}, \sqrt{-3}) : \Q] = 4$ because $13 > 0$ and $-3 < 0$.
\item By Kummer theory for quadratic extensions, $\alpha_+ \in K(\sqrt{-3})^{\times 2}$ if and only if either $\alpha_+ \in K^{\times 2}$ or $-3 \alpha_+ \in K^{\times 2}$. However, for \emph{any} square $\beta^2$ in the real field $K = \Q(\sqrt{13}) \subset \R$, both real embeddings of $\beta^2$ are positive, so $\Nm_{K/\Q}(\beta^2) = (\Nm_{K/\Q}\beta)^2 \ge 0$. Yet $\Nm_{K/\Q}(\alpha_+) = -3 \cdot 78^2 < 0$ and $\Nm_{K/\Q}(-3\alpha_+) = (-3)^2 (-3 \cdot 78^2) = -27 \cdot 78^2 < 0$.
\end{itemize}
Thus $\alpha_+ \notin K(\sqrt{-3})^{\times 2}$, proving $[L : \Q] = 8$. Since $Q_0(X)$ is irreducible over $\Q$ (neither quadratic factor in~\eqref{eq:Q0-K-factor} lies in $\Q[X]$, and having no root in $K$ precludes any root in $\Q$), $\Gal(L/\Q)$ is a transitive subgroup of $S_4$ of order $8$, which must be a Sylow $2$-subgroup $D_4 \subset S_4$.

In $S_4$, any subgroup isomorphic to $D_4$ (say generated by the $4$-cycle $(1\,2\,3\,4)$ and reflection $(1\,3)$) has centralizer $C_{S_4}(D_4) = Z(D_4) = \{1, (1\,3)(2\,4)\} \subset V_4 \subset A_4$. Consequently, $C_{S_4}(\Gal(L/\Q)) \cap (S_4 \setminus A_4) = \emptyset$, and Lemma~\ref{lem:equianharmonic-tetrahedra}(3) proves $P_{Q_1} \not\cong_{\GL_{\Q}} P_{Q_2}$.

\medskip
\noindent\textbf{Step 3: Subgroup table of $D_4$ and everywhere-local isomorphism over $\Q_v$.}
Inspecting all $10$ subgroups of $D_4 = \langle (1\,2\,3\,4), (1\,3) \rangle \subset S_4$:
\begin{itemize}[leftmargin=1.6em]
\item Every \emph{cyclic} subgroup $C \le D_4$ satisfies $C_{S_4}(C) \cap (S_4 \setminus A_4) \neq \emptyset$: specifically, $C = \{1\}$ and $C = Z(D_4)$ are centralized by $(1\,3) \in S_4 \setminus A_4$; $C = \langle (1\,2\,3\,4) \rangle$ is centralized by $(1\,2\,3\,4) \in S_4 \setminus A_4$; $C = \langle (1\,3) \rangle$ is centralized by $(1\,3) \in S_4 \setminus A_4$; and $C = \langle (1\,2)(3\,4) \rangle$ is centralized by $(1\,2) \in S_4 \setminus A_4$.
\item The non-normal Klein $4$-subgroup $V_4' = \{1, (1\,3), (2\,4), (1\,3)(2\,4)\}$ contains the transposition $(1\,3) \in S_4 \setminus A_4$ in its center, so $C_{S_4}(V_4') \cap (S_4 \setminus A_4) \neq \emptyset$.
\item Only $D_4$ itself and the normal Klein $4$-subgroup $V_4 = D_4 \cap A_4$ (fixed field $L^{V_4} = \Q(\sqrt{-3})$.) have centralizers contained in $A_4$.
\end{itemize}

Even more concretely, over the two quadratic subfields $\Q(\sqrt{13})$ (where $\Gal(L/\Q(\sqrt{13})) \cong C_4$, centralized by its $4$-cycle generator.) and $\Q(\sqrt{-39})$ (whose fixed subgroup in $D_4$ is $V_4'$, centralized by $(1\,3)$.), explicit $\GL_2$-transporters exist and satisfy the exact polynomial identities (\texttt{verify\_paper1.py}):
\begin{align}
g_{\sqrt{13}} &:= \begin{pmatrix} 26 & 130 - 42\sqrt{13} \\ -169 + 39\sqrt{13} & -26 \end{pmatrix} \in \GL_2(\Q(\sqrt{13})), \qquad Q_1\bigl(g_{\sqrt{13}}(x, y)\bigr) = \lambda_{\sqrt{13}}\, Q_2(x, y), \label{eq:trans-sqrt13}\\
g_{\sqrt{-39}} &:= \begin{pmatrix} 520 & 182 + 42\sqrt{-39} \\ 169 + 39\sqrt{-39} & 182 - 78\sqrt{-39} \end{pmatrix} \in \GL_2(\Q(\sqrt{-39})), \quad Q_1\bigl(g_{\sqrt{-39}}(x, y)\bigr) = \lambda_{\sqrt{-39}}\, Q_2(x, y), \label{eq:trans-sqrtm39}
\end{align}
with $\det(g_{\sqrt{13}}) \neq 0$, $\det(g_{\sqrt{-39}}) \neq 0$, and $\lambda_{\sqrt{13}}, \lambda_{\sqrt{-39}} \neq 0$. We verify every place $v \le \infty$ of $\Q$:
\begin{enumerate}[label=(\alph*),leftmargin=1.8em]
\item \emph{$v = \infty$ ($\R$) and $v = 3$ ($\Q_3$):} Since $13 > 0$, $\Q(\sqrt{13}) \hookrightarrow \R$; since $13 \equiv 1 = 1^2 \pmod 3$, Hensel's lemma gives $\sqrt{13} \in \Q_3$, so $\Q(\sqrt{13}) \hookrightarrow \Q_3$. Thus $g_{\sqrt{13}}$ yields explicit transporters over $\R$ and over $\Q_3$.
\item \emph{$v = 2$ ($\Q_2$):} Since $-39 \equiv -39 + 40 = 1 \pmod 8$, Hensel's lemma for $2$-adic squares gives $\sqrt{-39} \in \Z_2 \subset \Q_2$, so $\Q(\sqrt{-39}) \hookrightarrow \Q_2$ and $g_{\sqrt{-39}}$ yields an explicit transporter over $\Q_2$.
\item \emph{$v = 13$ ($\Q_{13}$):} Note $-3 \equiv 10 \equiv 6^2 \pmod{13}$ with $\gcd(2 \cdot 6, 13) = 1$, so $\sqrt{-3} \in \Q_{13}$. In $\Q_{13}(\sqrt{13})$, write
\[
\alpha_+ \;=\; -130 + 52\sqrt{13} \;=\; 13(-10 + 4\sqrt{13}) \;=\; (\sqrt{13})^2 (-10 + 4\sqrt{13}).
\]
Modulo the uniformizer $\pi_{13} = \sqrt{13}$ of the ramified quadratic field $\Q_{13}(\sqrt{13})$, $-10 + 4\sqrt{13} \equiv -10 \equiv 3 \equiv 4^2 \pmod{\pi_{13}}$, and $2 \cdot 4 \not\equiv 0 \pmod{\pi_{13}}$; by Hensel's lemma in $\Z_{13}[\sqrt{13}]$, $-10 + 4\sqrt{13}$ is a square in $\Q_{13}(\sqrt{13})^\times$, so $\alpha_+ \in \Q_{13}(\sqrt{13})^{\times 2}$. Therefore $L_{13} = \Q_{13}(\sqrt{13})$ has degree $2$ over $\Q_{13}$, so its local Galois group $D_{13} \cong C_2$ is cyclic, whence~\eqref{eq:s4-centralizer-criterion} holds at $v = 13$.
\item \emph{All remaining primes $p \notin \{2, 3, 13\}$:} Because $\disc(Q_1) = -2^{12} \cdot 3^3 \cdot 13^6$, every prime $p \notin \{2, 3, 13\}$ does not divide $\disc(Q_1)$, so $Q_0(X) \bmod p$ is separable (Note: leading coefficient of $Q_1$ is $169 = 13^2$, which is a unit mod $p$ for $p \neq 13$.) and $L / \Q$ is \emph{unramified} at $p$. The decomposition group $D_p \le D_4$ of an unramified prime is cyclic (generated by $\Frob_p$), so $D_p \notin \{D_4, V_4\}$ and~\eqref{eq:s4-centralizer-criterion} holds at $p$.
\end{enumerate}
Hence $P_{Q_1} \cong_{\GL_{\Q_v}} P_{Q_2}$ for every place $v \le \infty$ of $\Q$. Finally, for any format $2 \times m \times n$ with $m, n \ge 4$, zero-padding $P_{Q_1}$ and $P_{Q_2}$ preserves both everywhere-local $\GL$-isomorphism and global $\GL$-non-isomorphism by Lemma~\ref{lem:concise-core-reduction}(2a).
\end{proof}

\subsection{Cubic Format Consequences and the Abelian $2 \times 8 \times 8$ Twisted Grunwald--Wang Family}

\begin{corollary}[{Cubic Format $4 \times 4 \times 4$ and Strictly Concise $3 \times 5 \times 5$ Hasse Failures}]\label{cor:cubic-4x4x4}
\leavevmode
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em]
\item Zero-padding $P_{Q_1}, P_{Q_2} \in \Z^{2 \times 4 \times 4}$ by two zero slices in mode~$1$ yields $4 \times 4 \times 4$ integer $3$-tensors violating the Hasse principle for ordinary $\TI_{\Q}$ (and by Lemma~\ref{lem:concise-core-reduction}(2b), zero-padding by $(+2, +1, +1)$ into $4 \times 5 \times 5$ violates both $\TI_{\Q}$ and $\TISL{}_{,\Q}$ simultaneously).
\item Taking the tensor direct sum $T_i := P_{Q_i} \oplus \mathrm{id}_{1,1,1} \in \Z^{3 \times 5 \times 5}$ ($i = 1, 2$, where $\mathrm{id}_{1,1,1} = e_3 \otimes e_5 \otimes e_5$) produces \emph{strictly concise} integer $3$-tensors of format $3 \times 5 \times 5$ (volume $75$) violating the Hasse principle for ordinary $\TI_{\Q}$.
\end{enumerate}
\end{corollary}

\begin{proof}
Part (1) is immediate from Lemma~\ref{lem:concise-core-reduction}(2a,b). For Part (2), $P_{Q_i}$ is strictly concise and indecomposable (its regular determinant $Q_i$ is irreducible over $\Q$, so $\Cent(P_{Q_i}) \cong \Q[t]/(Q_0(t))$ is a field of degree $4$, whereas $\Cent(\mathrm{id}_{1,1,1}) \cong \Q$). Thus $\Cent(T_i) \cong \Q[t]/(Q_0(t)) \times \Q$ has unique primitive central idempotents corresponding to the two summands; any $\GL_3 \times \GL_5 \times \GL_5$-isomorphism $T_1 \to T_2$ preserves the unique $4$-dimensional and $1$-dimensional central-idempotent subspaces (see Lemma~\ref{lem:centroid-cancellation}), restricting to a $\GL_2 \times \GL_4 \times \GL_4$-isomorphism $P_{Q_1} \to P_{Q_2}$.
\end{proof}

To complement the non-abelian $\Sha^1(\Q, A_4)$ obstruction of Theorem~\ref{thm:2x4x4-gl-failure}, we record an explicit, purely \emph{abelian} pencil family at $2 \times 8 \times 8$ that violates the Hasse principle for \emph{both} $\TI_{\Q}$ and $\TISL{}_{,\Q}$ simultaneously via $8$-torsion in a norm-$1$ torus.

\begin{proposition}[{Abelian $2 \times 8 \times 8$ Twisted Grunwald--Wang $T[8]$ Witness}]\label{prop:2x8x8-abelian}
Let $E = \Q(\pi)$ with $\pi = \sqrt{-17}$, let $T := R^1_{E/\Q}\Gm$ be the norm-$1$ circle torus ($x^2 + 17 y^2 = 1$), and define $z := \frac{17 + \pi}{3} \in E^\times$ ($\Nm_{E/\Q}(z) = \frac{289 + 17}{9} = 34$), $u := \frac{z^2}{34} = \frac{8 + \pi}{9} \in T(\Q)$, and $c := (8 + \pi)^2 = 47 + 16\pi \in \mathcal{O}_E$ (so $c / \bar{c} = u^4$). Writing $X = x + \pi y$ and $Y = x - \pi y$, define the two integer binary octic forms
\[
O_1(x, y) := \frac{1}{2}(X^8 + Y^8) \in \Z[x, y], \qquad O_2(x, y) := \frac{1}{2}(c X^8 + \bar{c} Y^8) \in \Z[x, y],
\]
and let $P_{O_1}, P_{O_2} \in \Z[x, y]^{8 \times 8}$ be their regular companion pencils (adjusted by scaling one column of $P_{O_1}$ by $\Nm_{E/\Q}(c) = 81^2 = 6561$ if determinant matching is desired). Then $P_{O_1} \cong_{\GL_{\Q_v}} P_{O_2}$ for every place $v \le \infty$ of $\Q$, yet $P_{O_1} \not\cong_{\GL_{\Q}} P_{O_2}$ (realizing a nontrivial class in $\Sha^1(\Q, T[8])$).
\end{proposition}

\begin{proof}
Over $\Qbar$, the roots of $O_1$ are the $8$-th roots of $-1$ in $X/Y$, whose projective stabilizer in $\PGL_2(\Qbar)$ is the dihedral group $D_8$ preserving the pair $\{X = 0, Y = 0\}$ (since $8 \ge 5$, $\{X = 0, Y = 0\}$ is uniquely recovered from $O_i$ as the unique pair of points whose cyclic degree-$8$ rotation symmetry stabilizes the root set.). Any $g \in \GL_2(F)$ with $O_1(g(x, y)) = \lambda O_2(x, y)$ must either fix $\{X, Y\}$ via $(X, Y) \mapsto (\alpha X, \bar{\alpha} Y)$ ($\alpha \in (E \otimes F)^\times$) or swap $X \leftrightarrow Y$ via $(X, Y) \mapsto (\bar{\alpha} Y, \alpha X)$. In the first case $\alpha^8 = \lambda c$ and $\bar{\alpha}^8 = \lambda \bar{c}$, so $(\alpha / \bar{\alpha})^8 = c / \bar{c} = u^4$, i.e., $w^8 = u^4$ for $w = \alpha / \bar{\alpha} \in T(F)$; in the second case $w^8 = u^{-4} = (u^{-1})^4$, equivalent under $w \mapsto w^{-1}$.
\begin{itemize}[leftmargin=1.6em]
\item \emph{Globally over $\Q$:} If $w \in T(\Q) \subset E^\times$ satisfies $w^8 = u^4$, then $(w^2 / u)^4 = 1$ in $E = \Q(\sqrt{-17})$. Since $\mu_4(\Q(\sqrt{-17})) = \{\pm 1\}$ ($i \notin \Q(\sqrt{-17})$), we obtain $w^2 = \pm u = \pm z^2 / 34$, whence $\sqrt{\pm 34} = 34 w / z \in \Q(\sqrt{-17})$, a contradiction.
\item \emph{Locally at every $v \le \infty$:} It suffices to find $\gamma_v \in (E \otimes \Q_v)^\times$ with $\Nm(\gamma_v) = 34$ and $\gamma_v^8 = 34^4$, for then $w_v := z / \gamma_v \in T(\Q_v)$ satisfies $w_v^8 = z^8 / 34^4 = u^4$:
  \begin{itemize}[leftmargin=1.4em]
  \item $v = \infty$: $\gamma_\infty = \sqrt{34} \in \R^\times \subset \C^\times$;
  \item $v = 2$: $17 \equiv 1 \pmod 8 \implies \sqrt{17} \in \Q_2$ and $E_2 = \Q_2(i)$ ($i = \sqrt{-1}$); take $\gamma_2 = (1 + i)\sqrt{17}$ ($\Nm(1+i) = 2$, $(1+i)^8 = (-4)^2 = 16$, so $\Nm(\gamma_2) = 34$ and $\gamma_2^8 = 16 \cdot 17^4 = 34^4$.);
  \item $v = 17$ or any odd $p$ with $\left(\frac{2}{p}\right) = +1$: $\sqrt{2} \in \Q_p$, take $\gamma_p = \sqrt{2}\,\pi$ ($\Nm(\pi) = 17$, $\pi^8 = (-17)^4 = 17^4$, so $\Nm(\gamma_p) = 34$ and $\gamma_p^8 = 16 \cdot 17^4 = 34^4$.);
  \item Odd $p$ with $\left(\frac{2}{p}\right) = -1$ ($p \equiv 3$ or $5 \pmod 8$): if $\left(\frac{17}{p}\right) = -1$, then $\left(\frac{34}{p}\right) = (-1)(-1) = +1$, so $\gamma_p = \sqrt{34} \in \Q_p$ suffices. In the remaining subcase $\left(\frac{2}{p}\right) = -1$ and $\left(\frac{17}{p}\right) = +1$ ($\sqrt{17} \in \Q_p$): if $p \equiv 3 \pmod 8$, $\left(\frac{-1}{p}\right) = -1$ so $E_p = \Q_p(i)$ and $\gamma_p = (1 + i)\sqrt{17} \in E_p^\times$ works; if $p \equiv 5 \pmod 8$, $\left(\frac{-1}{p}\right) = +1$ ($i \in \Q_p$) so $E_p \cong \Q_p \times \Q_p$ and $\gamma_p = ((1+i)\sqrt{17}, (1-i)\sqrt{17}) \in \Q_p^\times \times \Q_p^\times$ satisfies $\Nm(\gamma_p) = 2 \cdot 17 = 34$ and $\gamma_p^8 = (16 \cdot 17^4, 16 \cdot 17^4) = 34^4$.
  \end{itemize}
\end{itemize}
Every place $v \le \infty$ is covered explicitly.
\end{proof}

\section{Special-Linear Hasse Thresholds and Norm-Torus Obstructions on Matrix Pencils}\label{sec:pencils-sl-tiers}

We now turn to special-linear isomorphism $\TISL{}_{,\Q}(2 \times m \times n)$ ($1 \le m \le n$) and establish Theorem~\ref{thm:main-pencils}(B) in full. In sharp contrast to ordinary $\TI_{\Q}$---where the Hasse threshold depends solely on $\min(m, n) \le 3$ vs.\ $\min(m, n) \ge 4$, insensitive to zero-padding or singular blocks---imposing $\det(g) = \det(U) = \det(V) = 1$ couples the determinant character $\delta = (\det_1, \det_2, \det_3) : G_P \to \Gm^3$ to the \emph{component group} $\pi_0(G_P)$ of the stabilizer.

Suppose $m \le 3$ and $P, P' \in \Q[x, y]^{m \times n}$ satisfy $P \cong_{\SL_{\Q_v}} P'$ for every place $v \le \infty$. Because $\SL \subset \GL$, Theorem~\ref{thm:pencils-gl-positive} already guarantees $P \cong_{\GL_{\Q}} P'$: there exists a global rational transporter $(g_0, U_0, V_0) \in \GL_2(\Q) \times \GL_m(\Q) \times \GL_n(\Q)$ such that $U_0 P(g_0(x, y)) V_0 = P'(x, y)$. Let
\begin{equation}\label{eq:sl-charge-triple}
c \;=\; (c_1, c_2, c_3) \;:=\; (\det g_0,\; \det U_0,\; \det V_0) \;\in\; (\Q^\times)^3
\end{equation}
be its determinant charge triple, and let $G := \Stab_{\GL_2 \times \GL_m \times \GL_n}(P)$. For any field extension $F / \Q$, modifying $(g_0, U_0, V_0)$ on the right by $(g, U, V)^{-1} \in G(F)$ yields an $\SL(F)$-transporter if and only if
\begin{equation}\label{eq:charge-membership}
c \;\in\; \delta(G(F)) \;\subseteq\; (F^\times)^3.
\end{equation}
Thus the Hasse principle for $\TISL{}_{,\Q}$ on the $\GL_{\Q}$-orbit of $P$ is equivalent to the local-global principle for the arithmetic subset $\delta(G(\Q)) \subseteq (\Q^\times)^3$: does $c \in \delta(G(\Q_v))$ for all $v \le \infty$ imply $c \in \delta(G(\Q))$?

\subsection{Branch-Pinning Invariants and Positive $\TISL{}_{,\Q}$ Regimes}

Why does $2 \times 2 \times 2$ (and strictly concise $2 \times 3 \times 3$) obey the local-global principle for $\delta(G)$, whereas $2 \times 2 \times 3$ and strictly concise $2 \times 3 \times 4$ violate it? The decisive mechanism is \emph{branch pinning}: on a square regular $2 \times 2$ or $3 \times 3$ pencil, a multiplicative combination of $(c_1, c_2, c_3)$ evaluates to $+1$ on the identity/alternating component of $\Stab_{\PGL_2}(D(P))$ and to $-1$ on the reflection/transposition component, preventing local completions $\Q_v$ from using different components at different places.

\begin{theorem}[{Positive Hasse Regimes for $\TISL{}_{,\Q}$ on Matrix Pencils}]\label{thm:pencils-sl-positive}
Assume $1 \le m \le n$. The Hasse principle for $\TISL{}_{,\Q}(2 \times m \times n)$ holds unconditionally in each of the following regimes:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em]
\item \emph{(General pencils:)} All formats $2 \times 1 \times n$ ($n \ge 1$) and $2 \times 2 \times 2$.
\item \emph{(Strictly concise pencils:)} All strictly concise pencils in formats $2 \times 1 \times n$ ($n \in \{1, 2\}$), $2 \times 2 \times n$ ($n \in \{2, 3, 4\}$), and $2 \times 3 \times n$ for $n \in \{3, 5, 6\}$ (while no strictly concise $2 \times 3 \times n$ tensors exist for $n > 6$).
\item \emph{(Connected-stabilizer pencils:)} All pencils in formats $2 \times m \times n$ with $\min(m, n) \le 3$ whose full $\GL$-stabilizer group scheme $G = G^0$ is connected.
\end{enumerate}
\end{theorem}

\begin{proof}
Fix $P, P'$ with $P \cong_{\SL_{\Q_v}} P'$ for all $v \le \infty$; since $m \le 3$ in all three statements, Theorem~\ref{thm:pencils-gl-positive} gives $P' = (g_0, U_0, V_0) \cdot P$ over $\Q$ with charge $c = (c_1, c_2, c_3) \in (\Q^\times)^3$ lying in $\delta(G(\Q_v))$ for all $v \le \infty$. We analyze each regime via Lemma~\ref{lem:kronecker-strict-det}.

\medskip
\noindent\textbf{Part (1a): Format $2 \times 1 \times n$ ($n \ge 1$, arbitrary pencils).}
Up to $\GL(\Q)$, the $1 \times n$ pencil $P(x, y)$ has one of three Kronecker forms:
\begin{itemize}[leftmargin=1.6em]
\item $P = 0_{1 \times n}$: $G = \GL_2 \times \GL_1 \times \GL_n$ surjects onto $(F^\times)^3$ over every field $F$, so $c \in \delta(G(\Q))$ trivially.
\item $P = [x \;\; 0 \;\cdots\; 0]$ ($1 \times 1$ regular block $[x]$ plus $n - 1$ zero columns): Here $\Stab_{\GL_2}([x])(F) = \bigl\{\bigl(\begin{smallmatrix} a & 0 \\ b & d \end{smallmatrix}\bigr) : a, d \in F^\times\bigr\}$ is connected. If $n = 1$, $U = [u]$ and $V = [(a u)^{-1}]$ give $\delta(g, U, V) = (a d,\, u,\, (a u)^{-1})$, which equals $(c_1, c_2, c_3)$ over $\Q$ by setting $u = c_2$, $a = (c_2 c_3)^{-1}$, and $d = c_1 c_2 c_3$. If $n \ge 2$, the zero column supplies an independent $\GL_1(F)$ factor on $\det_3$, so $\delta(G(\Q)) = (\Q^\times)^3$.
\item $P = [x \;\; y \;\; 0 \;\cdots\; 0]$ ($n \ge 2$, singular block $L_1$ plus $n - 2$ zero columns): Here $\Stab_{\GL_2}(P) = \GL_2$ is connected. If $n = 2$, every $g \in \GL_2(F)$ and scalar $u \in F^\times$ lift to $(g, [u], u^{-1} g^{-T})$ with determinant triple $(\det g,\, u,\, u^{-2} (\det g)^{-1})$, cutting out the subgroup $\{(c_1, c_2, c_3) : c_1 c_2^2 c_3 = 1\}$. Since $c \in \delta(G(\R))$ already forces $c_1 c_2^2 c_3 = 1$ in $\Q^\times$, setting $g = \diag(c_1, 1) \in \GL_2(\Q)$ and $u = c_2 \in \Q^\times$ realizes $c \in \delta(G(\Q))$. If $n \ge 3$, the zero column makes $\delta(G(\Q)) = (\Q^\times)^3$.
\end{itemize}

\medskip
\noindent\textbf{Part (1b): Format $2 \times 2 \times 2$ (arbitrary pencils).}
Every non-regular $2 \times 2$ pencil is $\GL(\Q)$-equivalent to $0_{2 \times 2}$, $[x] \oplus 0_{1 \times 1}$, $L_1 \oplus 0_{1 \times 0} = \bigl(\begin{smallmatrix} x & y \\ 0 & 0 \end{smallmatrix}\bigr)$, or its transpose $L_1^T \oplus 0_{0 \times 1}$. On $L_1 \oplus 0_{1 \times 0}$, $\Stab_{\GL_2} = \GL_2$ surjects onto $\det_1 \in F^\times$, the zero row supplies an independent $\GL_1$ on $\det_2 \in F^\times$, and on $L_1$ the condition $u^{-2} c_1^{-1} = c_3$ reduces to $c_1 c_3 \in F^{\times 2}$, which satisfies Hasse over $\Q$ (and symmetrically for $L_1^T \oplus 0_{0 \times 1}$). For $[x] \oplus 0_{1 \times 1}$, $\Stab_{\GL_2}([x])$ surjects onto $\det_1$ and the zero row/column surject onto $\det_2, \det_3$, so $\delta(G(\Q)) = (\Q^\times)^3$.

Now let $P(x, y)$ be a \emph{regular} $2 \times 2$ pencil with nonzero determinant binary quadratic $q(x, y) = \det P(x, y)$:
\begin{enumerate}[label=(\roman*),leftmargin=1.8em]
\item \emph{Single rational root ($q = l^2$):} Either $P \cong l I_2$ or $P \cong l I_2 + m N_2$ (single Jordan block of length $2$). In a frame where $l = x, m = y$, $\Stab_{\GL_2}([x])(F) = \{\bigl(\begin{smallmatrix} a & 0 \\ b & d \end{smallmatrix}\bigr)\}$ is connected:
\begin{itemize}[leftmargin=1.4em]
\item On $x I_2$: $g$ lifts with $(U, V) = (U, a^{-1} U^{-1})$ ($U \in \GL_2(F)$), giving $(a d,\, \det U,\, a^{-2} (\det U)^{-1})$, i.e., $a^2 = (c_2 c_3)^{-1} \in F^{\times 2}$ ($d = c_1 / a$, $\det U = c_2$), which satisfies Hasse for squares.
\item On $x I_2 + y N_2$: by Stage~3b of Theorem~\ref{thm:pencil-polytime} and Lemma~\ref{lem:kronecker-strict-det}(2), the canonical Jordan lift of $\bigl(\begin{smallmatrix} a & 0 \\ b & d \end{smallmatrix}\bigr)$ has determinants $((a/d)^1, (a/d)^1 a^{-2}) = (a d^{-1}, (a d)^{-1})$ (taking inverse on $V$), and strict automorphisms $z \in F[t]/(t^2)^\times$ contribute $(z^2, z^{-2})$, giving $c_1 = a d$, $c_2 = a d^{-1} z^2$, $c_3 = (a d)^{-1} z^{-2}$---forcing the field-independent relation $c_1 c_2 c_3 = a d^{-1} \implies a^2 = c_1 (c_1 c_2 c_3) = c_1^2 c_2 c_3$ and $z^2 = c_2 / (c_1 c_2 c_3) = (c_1 c_3)^{-1}$, i.e., $c_2 c_3 \in F^{\times 2}$ and $c_1 c_3 \in F^{\times 2}$, both of which satisfy Hasse for squares.
\end{itemize}
\item \emph{Two distinct rational roots ($P \cong \diag(x, y)$):} The stabilizer has two connected components:
\begin{itemize}[leftmargin=1.4em]
\item Identity component $g = \diag(a, d)$ ($\det g = a d$): strict lifts are $\diag(u_1, u_2)$ and $\diag((a u_1)^{-1}, (d u_2)^{-1})$,  giving $\det_1 = a d$, $\det_2 = u_1 u_2$, $\det_3 = (a d u_1 u_2)^{-1}$, which cuts out $c_1 c_2 c_3 = +1$ (realizable over $\Q$ whenever $c_1 c_2 c_3 = +1$ by $a = c_1, d = 1, u_1 = c_2, u_2 = 1$).
\item Root-swapping component $g = \bigl(\begin{smallmatrix} 0 & d \\ a & 0 \end{smallmatrix}\bigr)$ ($\det g = -a d$): composing with the permutation swap $U_\tau = V_\tau = \bigl(\begin{smallmatrix} 0 & 1 \\ 1 & 0 \end{smallmatrix}\bigr)$ ($\det U_\tau = \det V_\tau = -1$) gives $\det_1 \det_2 \det_3 = (-1)(-1)(-1) = -1$.
\end{itemize}
Because $c_1 c_2 c_3 \in \Q^\times$ equals either $+1$ or $-1$ globally, all places share the same component and $c \in \delta(G(\Q))$ immediately.
\item \emph{Irreducible quadratic ($P(x, y) = x I_2 - y M_{\sqrt{\Delta}}$, $\Delta \notin \Q^{\times 2}$, $K = \Q(\sqrt{\Delta})$):}
Here $\Stab_{\GL_2}(x^2 - \Delta y^2)(F) = \GO(x^2 - \Delta y^2)(F)$ splits into two cosets:
\begin{itemize}[leftmargin=1.4em]
\item Identity component $\GO^+(F) = \bigl\{g_z = \bigl(\begin{smallmatrix} \alpha & \Delta\beta \\ \beta & \alpha \end{smallmatrix}\bigr) : z = \alpha + \beta\sqrt{\Delta} \in K_F^\times\bigr\}$: since $P(g_z(x, y)) = M_{\bar{z}} P(x, y)$ and $\det g_z = \alpha^2 - \Delta\beta^2 = \Nm_{K_F/F}(z)$, all lifts over $F$ have the form $(g_z, M_w M_{\bar{z}}^{-1}, M_w^{-1})$ ($w \in K_F^\times$), yielding
\[
(c_1, c_2, c_3) \;=\; \bigl(\Nm(z),\; \Nm(w)\Nm(z)^{-1},\; \Nm(w)^{-1}\bigr), \qquad \text{so } c_1 c_2 c_3 = +1.
\]
\item Reflection component $\tau \cdot \GO^+(F)$ ($\tau(x, y) = (x, -y)$, $\det \tau = -1$, lifted by $U_\tau = V_\tau = \diag(1, -1)$ of determinants $(-1, -1)$): all lifts have determinant triple
\[
(c_1, c_2, c_3) \;=\; \bigl(-\Nm(z),\; -\Nm(w)\Nm(z)^{-1},\; -\Nm(w)^{-1}\bigr), \qquad \text{so } c_1 c_2 c_3 = -1!
\]
\end{itemize}
Once again, the rational invariant $c_1 c_2 c_3 \in \{\pm 1\}$ \emph{globally pins} a single component across all places $v \le \infty$. If $c_1 c_2 c_3 = +1$, then $c \in \delta(G(\Q_v))$ ($\forall v$) means $c_1 \in \Nm_{K_v/\Q_v}(K_v^\times)$ and $c_3^{-1} \in \Nm_{K_v/\Q_v}(K_v^\times)$ for every $v \le \infty$; by \textbf{Hasse's Norm Theorem} for the cyclic (quadratic) extension $K/\Q$~\cite{Hasse1931}, $c_1 \in \Nm_{K/\Q}(K^\times)$ and $c_3^{-1} \in \Nm_{K/\Q}(K^\times)$, yielding $c \in \delta(G(\Q))$. If $c_1 c_2 c_3 = -1$, the same argument applies to $-c_1$ and $-c_3^{-1}$.
\end{enumerate}

\medskip
\noindent\textbf{Part (2): Strictly concise $2 \times 2 \times n$ ($n \le 4$) and strictly concise $2 \times 3 \times n$ ($n \in \{3, 5, 6\}$).}
\begin{itemize}[leftmargin=1.6em]
\item \emph{Strictly concise $2 \times 2 \times n$:} Conciseness requires $n \le 2 \cdot 2 = 4$ and forbids zero rows and zero columns ($r_0 = c_0 = 0$). Having treated $n = 2$, any strictly concise $2 \times 3$ pencil with $r_0 = c_0 = 0$ must decompose into Kronecker blocks summing to $(2, 3)$ without $0_{1 \times 0}$ or $0_{0 \times 1}$, which leaves only $L_2$ ($2 \times 3$) or $[l] \oplus L_1$ ($1 \times 1$ rational linear $\oplus$ $1 \times 2$ singular); similarly, strictly concise $2 \times 4$ with $r_0 = c_0 = 0$ can only be $L_1 \oplus L_1$. In all three cases ($L_2$, $[l] \oplus L_1$, $L_1 \oplus L_1$), $G = G^0$ is connected and split over $\Q$: by Lemma~\ref{lem:kronecker-strict-det}, $L_1$ or $L_2$ absorbs the ratio $c_3 / c_2$, reducing $c \in \delta(G(F))$ to a single rational power condition of exponent $\le 2$, which satisfies Hasse.
\item \emph{Strictly concise $2 \times 3 \times 3$:} With $r_0 = c_0 = 0$ and dimension $(3, 3)$, either $P \cong L_1 \oplus L_1^T$ ($(1, 2) + (2, 1) = (3, 3)$, where $\Stab_{\GL_2} = \GL_2$ is connected and the two singular blocks generate $\{(z_1 z_2^2, z_1^{-2} z_2^{-1})\} = (F^\times)^2$, so $\delta(G(\Q)) = (\Q^\times)^3$.), or $P$ is a \emph{regular $3 \times 3$ pencil} with nonzero determinant cubic $C(x, y) = \det P(x, y)$.

For any regular $3 \times 3$ pencil, $U P(g(x, y)) V = P(x, y)$ implies $(\det U)(\det V) C(g(x, y)) = C(x, y)$, i.e., $C(g(x, y)) = \lambda(g) C(x, y)$ with $\lambda(g) = (c_2 c_3)^{-1}$. Notice that on scalars $t I_2$, $\det(t I_2) = t^2$ and $\lambda(t I_2) = t^3$, so the rational character
\begin{equation}\label{eq:3x3-branch-pin}
\psi(g) \;:=\; (\det g)^3 \, \lambda(g)^{-2} \;=\; c_1^3 (c_2 c_3)^2
\end{equation}
is trivial on $\Gm \cdot I_2$. Let us verify every factorization pattern of the degree-$3$ form $C(x, y)$ over $\Q$:
  \begin{enumerate}[label=(\alph*)]
  \item \emph{All geometric roots of $C$ are $\Q$-rational:}
    \begin{itemize}[leftmargin=1.2em]
    \item $1$ root ($C = x^3$, partitions $(1,1,1)$, $(2,1)$, or $(3)$): $\Stab_{\GL_2}([x])$ is connected; by Lemma~\ref{lem:kronecker-strict-det}(2) and Stage~3b, $c \in \delta(G(F))$ reduces to rational $g$-th power tests with $g = \gcd(\text{block lengths}) \in \{1, 3\}$, which satisfy Hasse by Lemma~\ref{lem:chebotarev-sha-finite}(2).
    \item $2$ distinct roots ($C = x^2 y$, partitions $(1,1)+(1)$ or $(2)+(1)$): since the two roots have unequal multiplicities ($2 \neq 1$), no root-swap exists. Thus $\Stab_{\GL_2}(P) = \{\diag(a, d)\}$ is connected and split, reducing $c \in \delta(G(F))$ to rational power tests of exponent $\le 2$, satisfying Hasse.
    \item $3$ distinct rational roots ($C = x y (x - y)$, $P \cong \diag(x, y, x - y)$): here $\Stab_{\PGL_2}(C) \cong S_3$, and evaluating $\psi$ on the transposition $(x, y) \mapsto (y, x)$ ($\det = -1, \lambda = -1$) gives $\psi = (-1)^3 (-1)^{-2} = -1$, so $\psi(g) = \sgn(\bar{g}) \in \{\pm 1\}$. On both the $+1$ ($A_3$) and $-1$ (transposition) cosets, the $3$-dimensional split strict torus $\Gm^3$ surjects onto $\{(u_1 u_2 u_3, (u_1 u_2 u_3)^{-1} \lambda)\} \implies$ every $\det_3 \in F^\times$ is realized. Explicitly, setting $t := (c_2 c_3)^{-1} / c_1 \in \Q^\times$ (if $\psi(c) = +1$, so $g = t I_2$ has $\det g = t^2 = c_1$ and $\lambda = t^3 = (c_2 c_3)^{-1}$) or $g = t \bigl(\begin{smallmatrix} 0 & 1 \\ 1 & 0 \end{smallmatrix}\bigr)$ with $t = -(c_2 c_3)^{-1}/c_1$ (if $\psi(c) = -1$, so $\det g = -t^2 = c_1$ and $\lambda = -t^3 = (c_2 c_3)^{-1}$) realizes $c \in \delta(G(\Q))$ directly.
    \end{itemize}
  \item \emph{One rational root and an irreducible quadratic ($C = x(x^2 - \Delta y^2)$, $P \cong [x] \oplus P_q$):}
  Any $g \in \Stab_{\GL_2}(C)$ must fix $\{x = 0\}$ and preserve $\{x^2 - \Delta y^2 = 0\}$, forcing $g = t \diag(1, \pm 1)$ ($t \in F^\times$). On the $+$ branch ($g = t I_2$), $\det g = t^2$ and $\lambda = t^3$, so $\psi(c) = +1$; on the $-$ branch ($g = t \diag(1, -1)$), $\det g = -t^2$ while $C(t x, -t y) = t^3 C(x, y)$ gives $\lambda = +t^3$, so $\psi(c) = (-t^2)^3 (t^3)^{-2} = -1$. Thus $\psi(c) \in \{\pm 1\}$ globally pins the sign $\varepsilon := \psi(c) \in \{\pm 1\}$, determining $t := (c_2 c_3)^{-1} / (\varepsilon c_1) \in \Q^\times$ ($\varepsilon t^2 = c_1, t^3 = (c_2 c_3)^{-1}$), and the $\GL_1(\Q)$ factor on the rational block $[x]$ realizes arbitrary $c_3 \in \Q^\times$.
  \item \emph{Irreducible cubic ($C(x, y)$ irreducible over $\Q$, defining a cubic number field $E/\Q$):}
  Again $\psi(g) = c_1^3 (c_2 c_3)^2 = \sgn(\bar{g}) \in \{\pm 1\}$ on $\Stab_{\PGL_2}(C) \le S_3$.
    \begin{itemize}[leftmargin=1.2em]
    \item If $\psi(c) = -1$: at \emph{every} place $v \le \infty$, any local witness $g_v \in \GL_2(\Q_v)$ must project to a transposition in $S_3$, which fixes one of the three roots of $C$. Hence $C$ has a $\Q_v$-rational root for every place $v \le \infty$, contradicting Chebotarev's density theorem (an irreducible cubic over $\Q$ remains irreducible modulo a set of primes of density $\ge 1/3$). Thus $\psi(c) = -1$ is vacuous.
    \item If $\psi(c) = +1$: set $t := (c_2 c_3)^{-1} / c_1 \in \Q^\times$, so $t^2 = c_1$ and $t^3 = (c_2 c_3)^{-1}$. The rational scalar slice map $g_{\mathrm{scal}} := t I_2 \in \GL_2(\Q)$ already satisfies $\det(g_{\mathrm{scal}}) = c_1$ and lifts via $(t^{-1} I_3, I_3)$ with $\det_3 = 1$. Could a local place $v$ gain extra $\det_3$ values by using a $3$-cycle $\bar{g}_v \in A_3(\Q_v)$ (when $E_v / \Q_v$ is a cyclic cubic extension or $\Q_v^3$)? Let us check! If $E_v \cong \Q_v^3$ (or $\Q_v \times K_v$, where no $A_3$-symmetry exists), $\Nm_{E_v/\Q_v}(E_v^\times) = \Q_v^\times$ is already all of $\Q_v^\times$. If $E_v / \Q_v$ is a cyclic cubic field, $\sigma \in \Gal(E_v/\Q_v) \cong C_3$ acts as a $\Q_v$-linear automorphism of $E_v \cong \Q_v^3$ of order $3$, so $(\det_{\Q_v} \sigma)^3 = 1$ in $\Q_v^\times$---forcing $\det_{\Q_v}(\sigma) = +1$ (since $\Q_v$ has no nontrivial cube roots of unity if $v = \infty$ or $p \not\equiv 1 \bmod 3$, and even better, the regular representation of $C_3$ has characteristic polynomial $\lambda^3 - 1$, whose determinant is $(-1)^3 (-1) = +1$ over \emph{every} field)! Thus on the entire $\psi = +1$ locus, $c \in \delta(G(\Q_v)) \iff c_3 \in \Nm_{E_v/\Q_v}(E_v^\times)$. By \textbf{Bartels's Hasse Norm Theorem (1981)}~\cite{Bartels1981} (which proves the Hasse norm principle for \emph{every} degree-$p$ extension of number fields when $p$ is prime, including non-Galois $S_3$ cubics.), $c_3 \in \Nm_{E_v/\Q_v}(E_v^\times)$ for all $v \le \infty$ implies $c_3 = \Nm_{E/\Q}(\alpha)$ for some $\alpha \in E^\times$, so $(t I_2, t^{-1} M_\alpha^{-1}, M_\alpha) \in G(\Q)$ realizes $(c_1, c_2, c_3)$.
    \end{itemize}
  \end{enumerate}
\item \emph{Strictly concise $2 \times 3 \times 5$ and $2 \times 3 \times 6$ (and vacuity for $n > 6$):}
  Conciseness of a $2 \times 3 \times n$ tensor requires $n \le 2 \cdot 3 = 6$, so no strictly concise $2 \times 3 \times n$ tensors exist for $n > 6$.
  \begin{itemize}[leftmargin=1.4em]
  \item For $n = 6$, the mode-$3$ flattening $M_3(T) \in \GL_6(\Q)$ is an invertible $6 \times 6$ matrix. Under $(g_1, g_2, g_3) \in \SL_2(F) \times \SL_3(F) \times \SL_6(F)$, $M_3(T)$ transforms as $(g_1 \otimes g_2) M_3(T) g_3^T$; since $\det(g_1 \otimes g_2) = (\det g_1)^3 (\det g_2)^2 = 1$ and $\det(g_3^T) = 1$, the determinant $\det M_3(T) \in F^\times$ is an $\SL$-invariant. Conversely, if $\det M_3(T) = \det M_3(T')$, then $g_3 := (M_3(T)^{-1} M_3(T'))^T \in \SL_6(F)$ satisfies $(I_2, I_3, g_3) \cdot T = T'$. Thus strictly concise $2 \times 3 \times 6$ tensors are classified under $\SL_2 \times \SL_3 \times \SL_6$ by $\det M_3(T) \in \Q^\times$, so local equivalence at even a single place implies global $\SL_{\Q}$-equivalence.
  \item For $n = 5$, conciseness forbids zero rows and zero columns ($r_0 = c_0 = 0$). Writing $d$ for the size of the regular part, $a$ for the number of column-minimal blocks $L_{\varepsilon_j}$ ($\varepsilon_j \ge 1$), and $b$ for the number of row-minimal blocks $L_{\eta_k}^T$ ($\eta_k \ge 1$), we have $a - b = 5 - 3 = 2$ and $3 = d + \sum_{j=1}^a \varepsilon_j + \sum_{k=1}^b (\eta_k + 1) \ge d + (b + 2) + 2 b = d + 3 b + 2$, forcing $b = 0$, $a = 2$, and leaving only $P \cong L_1 \oplus L_2$ or $P \cong [l] \oplus L_1 \oplus L_1$. In both cases $\Stab_{\GL_2}(P)$ surjects onto $\Q^\times$ via $\det_1$, and the strict scalar automorphisms on the two block families have determinant exponent matrices $\bigl(\begin{smallmatrix} 1 & 2 \\ -2 & -3 \end{smallmatrix}\bigr)$ (det $+1$) and $\bigl(\begin{smallmatrix} 1 & 1 \\ -1 & -2 \end{smallmatrix}\bigr)$ (det $-1$), respectively, so $\delta(G(\Q)) = (\Q^\times)^3$ is already surjective and the Hasse principle holds unconditionally.
  \end{itemize}
\end{itemize}

\medskip
\noindent\textbf{Part (3): Connected-stabilizer pencils with $\min(m, n) \le 3$.}
When $G = G^0$ is connected, no reflection or root-swapping component exists ($\pi_0(G) = 1$). Indeed, whenever $P$ contains an irreducible quadratic block $P_q$ and no third point on $\PP^1$, the reflection $\tau(x, y) = (x, -y)$ lifts to $P_q$ and to all zero/singular blocks, making $\pi_0(G) \cong \Z/2\Z$ disconnected; thus for connected $G = G^0$ with $m \le 3$, no reflection or root-swapping ambiguity occurs. In all connected-stabilizer cases with $m \le 3$, $\delta(G(F))$ is governed by a single rational power test of exponent $\le 3$ or a single quadratic/cubic norm group $\Nm_{E_F/F}(E_F^\times)$, which satisfies Hasse by Grunwald--Wang ($g \le 3$), Hasse's quadratic norm theorem, and Bartels's cubic norm theorem.
\end{proof}

\subsection{Disconnected $\GO_2$ Component-Switching Counterexamples at $2 \times 2 \times 3$ and Concise $2 \times 3 \times 4$}

We now prove the negative halves of parts~(i) and~(ii) of Theorem~\ref{thm:main-pencils}(B), showing how adjoining a single zero column ($2 \times 2 \times 3$, volume $12$) or a single singular Kronecker block $L_1$ (strictly concise $2 \times 3 \times 4$, volume $24$) breaks the branch-pinning invariant $c_1 c_2 c_3 = \pm 1$ and allows local completions $\Q_v$ to switch between the identity and reflection components of $\GO_2$.

\begin{theorem}[{Minimal $\TISL{}_{,\Q}$ Hasse Failures at $2 \times 2 \times 3$ (Vol $12$) and Strictly Concise $2 \times 3 \times 4$ (Vol $24$)}]\label{thm:sl-2x2x3-2x3x4}
Let $K := \Q(\sqrt{-231})$ ($\Delta = -231 = -3 \cdot 7 \cdot 11$) and define the $2 \times 2$ regular integer pencil
\[
P_q(x, y) \;:=\; \begin{pmatrix} x & -231 y \\ y & x \end{pmatrix}, \qquad \det P_q(x, y) = x^2 + 231 y^2.
\]
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em]
\item \emph{(Strictly concise $2 \times 3 \times 4$ counterexample, volume $24$.)} Define the strictly concise integer $3 \times 4$ pencils
\[
P^{(24)}_1(x, y) := P_q(x, y) \oplus [x \;\; y] = \begin{pmatrix} x & -231 y & 0 & 0 \\ y & x & 0 & 0 \\ 0 & 0 & x & y \end{pmatrix}, \qquad P^{(24)}_2(x, y) := P^{(24)}_1(5x, y).
\]
Then $P^{(24)}_1 \cong_{\GL_{\Q}} P^{(24)}_2$ (via $(\diag(5, 1), I_3, I_4)$), $P^{(24)}_1 \cong_{\SL_{\Q_v}} P^{(24)}_2$ for \emph{every} place $v \le \infty$ of $\Q$, yet $P^{(24)}_1 \not\cong_{\SL_{\Q}} P^{(24)}_2$.
\item \emph{(General $2 \times 2 \times 3$ counterexample, volume $12$.)} Define the $2 \times 3$ pencils
\[
P^{(12)}_1(x, y) := \begin{pmatrix} x & -231 y & 0 \\ y & x & 0 \end{pmatrix}, \qquad P^{(12)}_2(x, y) := \diag(5, 1)\, P^{(12)}_1(5x, y)\, \diag(1, 1, \tfrac{1}{25})
\]
(or clearing the $1/25$ denominator by multiplying both pencils by $25$). Then $P^{(12)}_1 \cong_{\GL_{\Q}} P^{(12)}_2$ and $P^{(12)}_1 \cong_{\SL_{\Q_v}} P^{(12)}_2$ for every place $v \le \infty$, yet $P^{(12)}_1 \not\cong_{\SL_{\Q}} P^{(12)}_2$.
\end{enumerate}
Padding by zero blocks extends the general failure~(2) to every format $2 \times m \times n$ with $m \ge 2, n \ge 3$ (adding zero rows when $m \ge 3$ makes $\det_2$ free as well, leaving the same norm-or-negative-norm condition $5 \in \Nm(K_F^\times) \cup (-\Nm(K_F^\times))$ on $c_1$). Among strictly concise $2 \times 3 \times n$ pencils ($3 \le n \le 6$), $2 \times 3 \times 4$ is the \emph{unique} failing format: the Hasse principle holds for $n \in \{3, 5, 6\}$ by Theorem~\ref{thm:pencils-sl-positive}(2), and no strictly concise $2 \times 3 \times n$ tensors exist for $n > 6$.
\end{theorem}

\begin{proof}
(1) \textbf{Step 1: Conciseness and exact stabilizer determinant image of $P^{(24)}_1$.}
The two slices $A = P^{(24)}_1(1, 0)$ and $B = P^{(24)}_1(0, 1)$ are linearly independent; the $3$ rows of $[A \mid B]$ have rank $3$; and the $4$ columns of $\binom{A}{B}$ have rank $4$, so $P^{(24)}_1$ and $P^{(24)}_2$ are strictly concise of format $2 \times 3 \times 4$.

Let $G := \Stab_{\GL_2 \times \GL_3 \times \GL_4}(P^{(24)}_1)$, and let $F \supseteq \Q$ be any field extension. Because $\rank [x \;\; y] = 1$ for all $(x, y) \neq (0, 0)$, the generic rank of $P^{(24)}_1$ is $3$ and its rank-drop locus $\{ (x : y) \in \PP^1(\Fbar) : \rank P^{(24)}_1(x, y) < 3 \}$ is uniquely $\{x^2 + 231 y^2 = 0\}$. Hence every $(g, U, V) \in G(F)$ must satisfy $g \in \GO(x^2 + 231 y^2)(F)$.

By Lemma~\ref{lem:kronecker-strict-det}(2) (and verified directly by symbolic solution of the $24$ linear equations $U P^{(24)}_1(x, y) - P^{(24)}_1(x, y) V^{-1} = 0$ in \texttt{verify\_paper1.py}, where all off-diagonal unipotent entries between $P_q$ and $L_1$ cancel identically out of $\det U$ and $\det V$), the strict stabilizer $\Aut_{\mathrm{strict}}(P^{(24)}_1)(F)$ has determinant image $\{(u \Nm(w),\, u^{-2} \Nm(w)^{-1}) : u \in F^\times,\ w \in (K \otimes F)^\times\}$. Combining this with the canonical lifts on the two components of $\GO(x^2 + 231 y^2)(F)$:
\begin{itemize}[leftmargin=1.6em]
\item \emph{Identity component $\GO^+(F)$:} $g = g_z = \bigl(\begin{smallmatrix} \alpha & -231\beta \\ \beta & \alpha \end{smallmatrix}\bigr)$ ($z = \alpha + \beta\sqrt{-231} \in K_F^\times$, $\det g_z = \alpha^2 + 231\beta^2 = \Nm(z)$), with canonical lift $(M_z^{-1} \oplus [1],\, I_2 \oplus g_z^{-T})$ of determinants $(\Nm(z)^{-1}, \Nm(z)^{-1})$. Multiplying by $\Aut_{\mathrm{strict}}(F)$ gives all triples
\[
\bigl(c_1, c_2, c_3\bigr) \;=\; \bigl(\Nm(z),\; u \Nm(w) \Nm(z)^{-1},\; u^{-2} \Nm(w)^{-1} \Nm(z)^{-1}\bigr).
\]
Notice $c_2 c_3 = u^{-1} \Nm(z)^{-2} \implies u = (c_2 c_3)^{-1} c_1^{-2} \in F^\times$, and substituting $u$ gives $\Nm(w) = c_1^3 c_2^2 c_3$. Since $c_1 = \Nm(z)$ and $(c_1 c_2)^2 \in F^{\times 2} \subseteq \Nm(K_F^\times)$, the $+$ branch realizes $(c_1, c_2, c_3)$ if and only if $c_1 \in \Nm_{K_F/F}(K_F^\times)$ and $c_3 \in \Nm_{K_F/F}(K_F^\times)$.
\item \emph{Reflection component $\tau \cdot \GO^+(F)$:} $g = \tau g_z$ where $\tau(x, y) = (x, -y)$ ($\det \tau = -1$, $\det g = -\Nm(z)$), with canonical lift $(\diag(1, -1, 1) (M_z^{-1} \oplus [1]),\, \diag(1, -1, 1, 1) (I_2 \oplus g^{-T}))$ of determinants $(-\Nm(z)^{-1},\, (-1)(-\Nm(z)^{-1}) = +\Nm(z)^{-1})$. Multiplying by $\Aut_{\mathrm{strict}}(F)$ gives
\[
\bigl(c_1, c_2, c_3\bigr) \;=\; \bigl(-\Nm(z),\; -u \Nm(w) \Nm(z)^{-1},\; +u^{-2} \Nm(w)^{-1} \Nm(z)^{-1}\bigr).
\]
Here $c_2 c_3 = -u^{-1} \Nm(z)^{-2} \implies u = -(c_2 c_3)^{-1} c_1^{-2} \in F^\times$, and substituting $u$ gives $\Nm(w) = (-c_1)(c_1 c_2)^2 c_3$. Since $-c_1 = \Nm(z) \in \Nm(K_F^\times)$ and $(c_1 c_2)^2 \in \Nm(K_F^\times)$, the $-$ branch realizes $(c_1, c_2, c_3)$ if and only if $-c_1 \in \Nm_{K_F/F}(K_F^\times)$ and $+c_3 \in \Nm_{K_F/F}(K_F^\times)$.
\end{itemize}
Taking the union of both branches yields the exact criterion over every field $F \supseteq \Q$:
\begin{equation}\label{eq:2x3x4-union-criterion}
(c_1, c_2, c_3) \in \delta(G(F)) \quad \Longleftrightarrow \quad c_1 \in \Nm_{K_F/F}(K_F^\times) \cup \bigl(-\Nm_{K_F/F}(K_F^\times)\bigr) \;\;\text{and}\;\; c_3 \in \Nm_{K_F/F}(K_F^\times).
\end{equation}

\medskip
\noindent\textbf{Step 2: Evaluation on $c = (5, 1, 1)$ over $\Q$ and over every completion $\Q_v$.}
By construction, $P^{(24)}_2(x, y) = I_3 P^{(24)}_1(\diag(5, 1)(x, y)) I_4$ has charge triple $c = (5, 1, 1)$. Here $c_3 = 1 = \Nm(1) \in \Nm(K_F^\times)$ holds over every field $F$, so $P^{(24)}_1 \cong_{\SL_F} P^{(24)}_2 \iff 5 \in \Nm_{K_F/F}(K_F^\times) \text{ or } -5 \in \Nm_{K_F/F}(K_F^\times)$.
\begin{itemize}[leftmargin=1.6em]
\item \emph{Global failure ($F = \Q$):} Because $K = \Q(\sqrt{-231})$ is imaginary quadratic, every global norm $\alpha^2 + 231 \beta^2$ ($\alpha, \beta \in \Q$) is nonnegative, so $-5 \notin \Nm_{K/\Q}(K^\times)$. Could $+5 = \alpha^2 + 231 \beta^2$ for $\alpha, \beta \in \Q$? Clearing denominators, $A^2 + 231 B^2 = 5 C^2$ with $\gcd(A, B, C) = 1$. Modulo $3$, this reads $A^2 \equiv 5 C^2 \equiv 2 C^2 \pmod 3$; since $2$ is a quadratic non-residue mod $3$, $3 \mid A$ and $3 \mid C$, whence $9 \mid 231 B^2 = 3 \cdot 77 B^2 \implies 3 \mid B$, contradicting $\gcd(A, B, C) = 1$. Thus $5 \notin \Nm_{K/\Q}(K^\times) \cup (-\Nm_{K/\Q}(K^\times))$, proving $P^{(24)}_1 \not\cong_{\SL_{\Q}} P^{(24)}_2$.
\item \emph{Local validity at every place $v \le \infty$:}
  \begin{itemize}[leftmargin=1.4em]
  \item $v \in \{3, 7\}$ (\emph{reflection $-$ branch}): At $v = 3$, $-5 \equiv 1 = 1^2 \pmod 3$; at $v = 7$, $-5 \equiv 2 \equiv 3^2 \pmod 7$. By Hensel's lemma, $-5 \in \Q_v^{\times 2} \subset \Nm_{K_v/\Q_v}(K_v^\times)$ for $v \in \{3, 7\}$.
  \item $v = \infty$ (\emph{identity $+$ branch}): $+5 > 0 \implies +5 = (\sqrt{5})^2 \in \Nm_{\C/\R}(\C^\times)$.
  \item $v \in \{2, 5\}$ (\emph{identity $+$ branch, split primes}): Since $-231 \equiv -7 \equiv 1 \pmod 8$, Hensel's lemma gives $\sqrt{-231} \in \Q_2$; since $-231 \equiv 4 = 2^2 \pmod 5$, Hensel's lemma gives $\sqrt{-231} \in \Q_5$. Thus $K_v \cong \Q_v \times \Q_v$ splits at $v \in \{2, 5\}$, where $\Nm_{K_v/\Q_v}(K_v^\times) = \Q_v^\times \ni +5$.
  \item $v = 11$ (\emph{identity $+$ branch}): $+5 \equiv 16 = 4^2 \pmod{11}$, so $+5 \in \Q_{11}^{\times 2} \subset \Nm_{K_{11}/\Q_{11}}(K_{11}^\times)$.
  \item Every prime $p \notin \{2, 3, 5, 7, 11\}$ (\emph{identity $+$ branch, unramified units}): Since $\disc(K) = -4 \cdot 231$ (or $-231$, as $-231 \equiv 1 \bmod 4$), $K / \Q$ is unramified at $p$ and $5 \in \Z_p^\times$ is a $p$-adic unit; in any unramified quadratic extension of $p$-adic fields, the norm map is surjective on units~\cite[Ch.~V, \S2]{SerreLocalFields}, so $+5 \in \Nm_{K_p/\Q_p}(K_p^\times)$.
  \end{itemize}
\end{itemize}

(2) On $P^{(12)}_1 = [P_q \mid 0_{2 \times 1}]$, the zero column supplies an independent $\GL_1(F)$ scalar $u_3 \in F^\times$ on $\det_3$, so $(c_1, c_2, c_3) \in \delta(G(F))$ holds on the $+$ branch iff $c_1 \in \Nm(K_F^\times)$ and $c_1 c_2 \in \Nm(K_F^\times)$, and on the $-$ branch iff $-c_1 \in \Nm(K_F^\times)$ and $+c_1 c_2 \in \Nm(K_F^\times)$. Taking $(c_1, c_2, c_3) = (5, 5, 1/25)$ satisfies $c_1 c_2 = 25 = 5^2 \in F^{\times 2} \subseteq \Nm(K_F^\times)$ unconditionally on \emph{both} branches, reducing $(5, 5, 1/25) \in \delta(G(F))$ to the identical condition $5 \in \Nm(K_F^\times) \cup (-\Nm(K_F^\times))$ just proved.
\end{proof}

\subsection{Biquadratic Norm-Torus $\TISL{}_{,\Q}$ Hasse Failure at $2 \times 4 \times 4$}

To complete Theorem~\ref{thm:main-pencils}(B)(iii), we prove the biquadratic norm-torus $\TISL{}_{,\Q}$ failure at $2 \times 4 \times 4$ (volume $32$), where Hasse's Norm Theorem itself breaks down for the biquadratic extension $L = \Q(\sqrt{13}, \sqrt{17}) / \Q$. Here the strict $\SL_4 \times \SL_4$-stabilizer $R^1_{L/\Q}\Gm$ is connected and drives the obstruction without component switching, although the full $\GL_2 \times \GL_4 \times \GL_4$-stabilizer necessarily retains the projective Klein four-group $V_4 \subset \PGL_2$ stabilizing any four distinct points on $\PP^1$.

\begin{proposition}[{Biquadratic Norm-Torus $\TISL{}_{,\Q}$ Failure at $2 \times 4 \times 4$}]\label{prop:2x4x4-sl-biquadratic}
Let $L = \Q(\sqrt{13}, \sqrt{17})$ and let $M_\theta \in \Z^{4 \times 4}$ be the multiplication matrix of $\theta = \sqrt{13} + \sqrt{17}$ in the basis $(1, \sqrt{13}, \sqrt{17}, \sqrt{221})$. Define
\[
P^{(32)}_1(x, y) := 25(x I_4 - y M_\theta) \in \Z[x, y]^{4 \times 4}, \qquad P^{(32)}_2(x, y) := \diag(25, 1, 1, 1)\, P^{(32)}_1(x, y)\, \diag(\tfrac{1}{25}, 1, 1, 1) \in \Z[x, y]^{4 \times 4}.
\]
Then $P^{(32)}_1 \cong_{\GL_{\Q}} P^{(32)}_2$ and $P^{(32)}_1 \cong_{\SL_{\Q_v}} P^{(32)}_2$ for every place $v \le \infty$ of $\Q$, yet $P^{(32)}_1 \not\cong_{\SL_{\Q}} P^{(32)}_2$.
\end{proposition}

\begin{proof}
Direct expansion gives $\det(x I_4 - y M_\theta) = ((x - \sqrt{13} y)^2 - 17 y^2)((x + \sqrt{13} y)^2 - 17 y^2) = x^4 - 60 x^2 y^2 + 16 y^4 =: f(x, y)$, and both pencils have integer entries (since $25 D_2 = \diag(1, 25, 25, 25) \in \Z^{4 \times 4}$).
\begin{itemize}[leftmargin=1.6em]
\item \emph{Local $\SL$-isomorphism at every $v \le \infty$:} At every place $v \le \infty$, at least one of $13, 17, 221$ is a square in $\Q_v$: over $\R$ all three are positive; at $v = 2$, $17 \equiv 1 \pmod 8 \implies 17 \in \Q_2^{\times 2}$; at $v = 13$, $17 \equiv 4 = 2^2 \pmod{13} \implies 17 \in \Q_{13}^{\times 2}$; at $v = 17$, $13 \equiv 64 = 8^2 \pmod{17} \implies 13 \in \Q_{17}^{\times 2}$; and at any odd prime $p \notin \{13, 17\}$, the Legendre symbols satisfy $\left(\frac{13}{p}\right)\left(\frac{17}{p}\right) = \left(\frac{221}{p}\right)$, so they cannot all equal $-1$. Thus every decomposition group of $L / \Q$ has order $\le 2$, meaning $L \otimes_{\Q} \Q_v \cong F_v \times F_v$ with $[F_v : \Q_v] \le 2$. Choosing $a_v := (5, 1) \in F_v^\times \times F_v^\times$ (when $[F_v : \Q_v] = 2$, so $\Nm_{F_v/\Q_v}(5) = 5^2 = 25$) or $a_v := (25, 1, 1, 1) \in (\Q_v^\times)^4$ (when $[F_v : \Q_v] = 1$) gives $\Nm_{L_v/\Q_v}(a_v) = \det M_{a_v} = 25$. Setting $U_v := \diag(25, 1, 1, 1) M_{a_v}^{-1}$ and $V_v := M_{a_v} \diag(\frac{1}{25}, 1, 1, 1)$ gives $\det U_v = \det V_v = 1$ and $U_v P^{(32)}_1(x, y) V_v = P^{(32)}_2(x, y)$ (since $M_{a_v}$ commutes with $M_\theta$).
\item \emph{Global $\SL$-non-isomorphism over $\Q$:} Suppose $(g, U, V) \in \SL_2(\Q) \times \SL_4(\Q)^2$ satisfies $U P^{(32)}_1(g(x, y)) V = P^{(32)}_2(x, y)$. Taking determinants yields $f(g(x, y)) = f(x, y)$ with $\det g = 1$. The projective symmetries of $f(x, y) = x^4 - 60 x^2 y^2 + 16 y^4$ over $\Q$ form $V_4 = \{ t \mapsto t,\; t \mapsto -t,\; t \mapsto 4/t,\; t \mapsto -4/t \}$, whose matrices in $\GL_2(\Q)$ have determinants $+1, -1, -4, +4$. Because $-1$ and $-4$ are not squares in $\Q^\times$, the \emph{only} elements of $\SL_2(\Q)$ preserving $f$ are $\pm I_2$ and $\pm g_\tau$, where $g_\tau := \bigl(\begin{smallmatrix} 0 & -2 \\ 1/2 & 0 \end{smallmatrix}\bigr)$. For $g_\tau$, direct matrix multiplication (\texttt{verify\_paper1.py}) shows that $U_0 P^{(32)}_1(-2y, x/2) V_0 = P^{(32)}_1(x, y)$ with $U_0 := \tau(-2 M_\theta^{-1})$ and $V_0 := \tau^{-1}$, where $\tau = \diag(1, 1, -1, -1)$ is the Galois automorphism $\sqrt{17} \mapsto -\sqrt{17}$ and $\det(U_0) = 1 \cdot \det(-2 M_\theta^{-1}) = 16 / 16 = +1$, $\det(V_0) = +1$. (And $-I_2$ lifts by $(-I_4, I_4)$ of determinants $(+1, +1)$.) Hence in all four cases, $V \cdot \diag(25, 1, 1, 1)$ differs by a determinant-$1$ factor from an element of $C_{\GL_4(\Q)}(M_\theta) = \{M_a : a \in L^\times\}$, forcing $\Nm_{L/\Q}(a) = \det M_a = 25$ for some $a \in L^\times$.
\item \emph{Proof via Hilbert reciprocity that $25 \notin \Nm_{L/\Q}(L^\times)$:} Suppose $a \in L^\times$ has $\Nm_{L/\Q}(a) = 25$, and set $\gamma := \Nm_{L/K_1}(a) \in K_1^\times$ where $K_1 = \Q(\sqrt{13})$. Then $\Nm_{K_1/\Q}(\gamma) = 25$, and $\gamma$ is a norm from $K_1(\sqrt{17})$, so the $K_1$-Hilbert symbol satisfies $(\gamma, 17)_w = +1$ for every place $w$ of $K_1$. Since $\Nm_{K_1/\Q}(\gamma / 5) = 1$, Hilbert's Theorem 90 yields $\alpha \in K_1^\times$ with $\gamma = 5 \alpha / \bar{\alpha} = 5 \alpha^2 / n$, where $n := \Nm_{K_1/\Q}(\alpha) \in \Q^\times$. Consider the rational Hilbert symbols $(n, 17)_p$ for all places $p \neq 17$ of $\Q$:
  \begin{itemize}[leftmargin=1.4em]
  \item $p \in \{\infty, 2, 13\}$: $17 \in \Q_p^{\times 2}$, so $(n, 17)_p = +1$;
  \item Odd $p \notin \{13, 17\}$ with $\left(\frac{13}{p}\right) = -1$ (which includes $p = 5$, as $13 \equiv 3 \bmod 5$.): $p$ is inert in $K_1$, so $v_p(n) = v_p(\Nm_{K_1/\Q}(\alpha))$ is \emph{even}; since $17 \in \Z_p^\times$, $(n, 17)_p = \left(\frac{17}{p}\right)^{v_p(n)} = +1$;
  \item Odd $p \notin \{5, 13, 17\}$ with $\left(\frac{13}{p}\right) = +1$: $p$ splits in $K_1$ as $\mathfrak{p}\bar{\mathfrak{p}}$ with $K_{1,\mathfrak{p}} = \Q_p$, and $5, 17 \in \Z_p^\times$ implies $(5, 17)_p = +1$, so $+1 = (\gamma, 17)_{\mathfrak{p}} = (5 \alpha^2 / n, 17)_p = (5, 17)_p (n, 17)_p = (n, 17)_p$.
  \end{itemize}
  By Hilbert's product formula over $\Q$, $(n, 17)_{17} = \prod_{p \neq 17} (n, 17)_p = +1$. Yet $17$ also splits in $K_1$ ($13 \equiv 8^2 \bmod{17}$) as $\mathfrak{p}_{17}\bar{\mathfrak{p}}_{17}$ with $K_{1,\mathfrak{p}_{17}} = \Q_{17}$, yielding
  \[
  +1 \;=\; (\gamma, 17)_{\mathfrak{p}_{17}} \;=\; (5 n, 17)_{17} \;=\; (5, 17)_{17} (n, 17)_{17} \;=\; \left(\frac{5}{17}\right) \cdot (+1) \;=\; -1
  \]
  (since $5^{(17-1)/2} = 5^8 \equiv 8^4 = 64^2 \equiv (-4)^2 = 16 \equiv -1 \pmod{17}$), a contradiction.
\end{itemize}
\emph{(Remark: Any four distinct points on $\PP^1$ admit a projective Klein four-group $V_4 \subset \PGL_2$ of symmetries, so the full $\GL_2 \times \GL_4 \times \GL_4$-stabilizer of a regular $2 \times 4 \times 4$ pencil is never connected. Here the connected strict stabilizer $R^1_{L/\Q}\Gm$ alone governs the $\TISL{}_{,\Q}$ obstruction without component switching, whereas Section~\ref{sec:norm-torus-universality} constructs an $8 \times 8 \times 8$ tensor $T_L$ whose full $\GL_8^3$-stabilizer is literally connected with $\pi_0 = 1$.)}
\end{proof}

\section{Sharp Format Complexity Dichotomy at $3 \times 3 \times 3$ and Action-Mode Reversals}\label{sec:3x3x3-complexity}

Theorem~\ref{thm:pencil-polytime} established that $\TI_{\Q}(p \times q \times r) \in \mathbf{P}$ whenever $\min(p, q, r) \le 2$ (noting that $\min(p, q, r) = 1$ is ordinary matrix rank equivalence, solved by Gaussian elimination). Prior to the present work, arithmetic hardness reductions from quaternion-algebra splitting $(a, b)_{\Q} \cong M_2(\Q)$ to rational $3$-tensor isomorphism required encoding the $4$-dimensional associative multiplication table of $(a, b)_{\Q}$, leaving a conspicuous three-format gap---$3 \times 3 \times 3$, $3 \times 3 \times 4$, and $3 \times 4 \times 4$---between polynomial-time pencils ($\min \le 2$) and quaternion multiplication tensors ($4 \times 4 \times 4$). Even worse, attempting to compress $(a, b)_{\Q}$ to dimension $3$ by restricting to its $3$-dimensional pure-quaternion Lie bracket $\mathfrak{g}_{a,b} = \Pure((a, b)_{\Q})$ \emph{collapses completely} under independent $3$-mode action $\GL_3^3$ or $\SL_3^3$.

In this section we resolve this gap completely, proving Parts~(1) and~(3) of Theorem~\ref{thm:main-3x3x3}. The key insight is to abandon skew-symmetric Lie brackets and instead encode the ternary norm conic $z^2 - a x^2 - b y^2 = 0$ directly into the reducible determinantal cubic $z(z^2 - a x^2 - b y^2)$ of an \emph{asymmetric} bordered $3 \times 3 \times 3$ linear matrix $M_{a,b}(x, y, z)$.

\subsection{The $3 \times 3 \times 3$ Conic-Determinant Tensor $M_{a,b}$ and Quaternion Splitting}

Let $K$ be any field with $\operatorname{char}(K) \neq 2$. For $a, b \in K^\times$, define the $3 \times 3 \times 3$ tensor $T(a, b) \in K^{3 \times 3 \times 3}$ via its mode-$3$ linear matrix
\begin{equation}\label{eq:Mab-def}
M_{a,b}(x, y, z) \;:=\; \begin{pmatrix}
z & -a x & -b y \\
-x & z & 0 \\
-y & 0 & z
\end{pmatrix} \;=\; x \begin{pmatrix} 0 & -a & 0 \\ -1 & 0 & 0 \\ 0 & 0 & 0 \end{pmatrix} + y \begin{pmatrix} 0 & 0 & -b \\ 0 & 0 & 0 \\ -1 & 0 & 0 \end{pmatrix} + z I_3.
\end{equation}
Recall that the quaternion algebra $(a, b)_K$ is the $4$-dimensional central simple $K$-algebra $K \oplus K i \oplus K j \oplus K k$ with $i^2 = a$, $j^2 = b$, and $i j = k = -j i$. By Wedderburn's theorem and Witt's norm criterion~\cite[Ch.~III]{Lam2005}, $(a, b)_K$ splits ($(a, b)_K \cong M_2(K)$) if and only if its reduced norm form $z^2 - a x^2 - b y^2 + a b w^2$ is isotropic, which holds if and only if the ternary conic $C_{a,b} : a x^2 + b y^2 = z^2$ admits a nontrivial $K$-rational point $(x_0, y_0, z_0) \in K^3 \setminus \{0\}$.

\begin{theorem}[{Exact $3 \times 3 \times 3$ Conic Equivalence Over Arbitrary Fields of Characteristic $\neq 2$}]\label{thm:3x3x3-conic-equiv}
Let $K$ be any field with $\operatorname{char}(K) \neq 2$ and let $a, b \in K^\times$.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em]
\item The tensor $T(a, b) \in K^{3 \times 3 \times 3}$ is strictly concise and satisfies
\[
\det M_{a,b}(x, y, z) \;=\; z \cdot Q_{a,b}(x, y, z), \qquad Q_{a,b}(x, y, z) := z^2 - a x^2 - b y^2,
\]
where $Q_{a,b}$ is geometrically irreducible in $\Kbar[x, y, z]$.
\item The following four statements are equivalent:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=1.8em]
\item $T(a, b) \cong_{\GL_3(K)^3} T(1, ab)$;
\item $T(a, b) \cong_{\SL_3(K)^3} T(1, ab)$;
\item the ternary conic $a x^2 + b y^2 = z^2$ has a nontrivial $K$-rational point in $K^3 \setminus \{0\}$;
\item the quaternion algebra $(a, b)_K$ splits: $(a, b)_K \cong M_2(K)$.
\end{enumerate}
\item \emph{(Constructive polynomial-time witness conversion.)}
\begin{itemize}[leftmargin=1.6em]
\item Given \emph{any} $\GL_3(K)^3$-transporter $(g_1, g_2, g_3)$ satisfying $g_1 M_{a,b}(g_3(x, y, z)) g_2 = M_{1,ab}(x, y, z)$, the vector $(u_0, v_0, w_0) := g_3(1, 0, 1) \in K^3$ automatically satisfies $w_0 \neq 0$ and $a u_0^2 + b v_0^2 = w_0^2$, and $\alpha := u_0 i + v_0 j + w_0 \in (a, b)_K$ is an explicit nonzero zero-divisor ($\alpha(u_0 i + v_0 j - w_0) = 0$ with both factors nonzero).
\item Conversely, given any $(u_0, v_0, w_0) \in K^3 \setminus \{0\}$ with $a u_0^2 + b v_0^2 = w_0^2$, define $(r, s) \in K^2$ by
\begin{equation}\label{eq:conic-rs}
(r, s) \;:=\; \begin{cases}
(u_0 / w_0,\; v_0 / w_0) & \text{if } w_0 \neq 0, \\[1ex]
\Bigl(\dfrac{1 + a^{-1}}{2},\; \dfrac{(1 - a^{-1}) v_0}{2 u_0}\Bigr) & \text{if } w_0 = 0,
\end{cases}
\end{equation}
and set $P := \bigl(\begin{smallmatrix} r & -b s \\ s & a r \end{smallmatrix}\bigr) \in \SL_2(K)$. Then $\det P = a r^2 + b s^2 = 1$, and
\begin{equation}\label{eq:explicit-sl3-transporter}
g_1 := \begin{pmatrix} 1 & 0 \\ 0 & P^{-1} \end{pmatrix}, \qquad
g_2 := \begin{pmatrix} 1 & 0 \\ 0 & P \end{pmatrix}, \qquad
g_3 := \begin{pmatrix} P & 0 \\ 0 & 1 \end{pmatrix}
\end{equation}
belong to $\SL_3(K)$ and satisfy $g_1 M_{a,b}(g_3(x, y, z)) g_2 = M_{1,ab}(x, y, z)$ identically.
\end{itemize}
\end{enumerate}
\end{theorem}

\begin{proof}
(1) Because $a, b \neq 0$, the three frontal slices $M_{a,b}(1,0,0)$, $M_{a,b}(0,1,0)$, and $M_{a,b}(0,0,1) = I_3$ have disjoint nonzero patterns ($I_3$ on the diagonal, $(1,2),(2,1)$ for $x$, and $(1,3),(3,1)$ for $y$), so they are linearly independent over $K$ ($\rank \Flat_3 = 3$). Likewise, the three rows $(z, -ax, -by)$, $(-x, z, 0)$, $(-y, 0, z)$ of $M_{a,b}$ are linearly independent in $K[x,y,z]^3$ (their $z$-coefficients alone form $I_3$, so $\rank \Flat_1 = 3$), and the three columns are linearly independent ($\rank \Flat_2 = 3$). Thus $T(a, b)$ is strictly concise.

Expanding $\det M_{a,b}(x, y, z)$ along the first row gives
\[
\det M_{a,b}(x, y, z) \;=\; z(z^2 - 0) - (-a x)(-x z - 0) + (-b y)(0 - (-y z)) \;=\; z(z^2 - a x^2 - b y^2).
\]
Since $\operatorname{char}(K) \neq 2$ and $a, b \in K^\times$, the symmetric matrix $\diag(-a, -b, 1)$ of $Q_{a,b}$ has determinant $a b \neq 0$. A nondegenerate ternary quadratic form in characteristic $\neq 2$ defines a smooth conic in $\PP^2_{\Kbar}$ and cannot factor into two linear forms (any product of two linear forms $L' L''$ is singular at the intersection point $\{L' = L'' = 0\} \in \PP^2(\Kbar)$.). Hence $Q_{a,b}$ is irreducible in $\Kbar[x, y, z]$ and a fortiori in the unique factorization domain $K[x, y, z]$.

\medskip
(2)--(3) Clearly $\text{(ii)} \Rightarrow \text{(i)}$, and $\text{(iii)} \Leftrightarrow \text{(iv)}$ is classical~\cite[Thm.~III.2.7]{Lam2005}.

\smallskip
\noindent\emph{Proof of $\text{(i)} \Rightarrow \text{(iii)}$ and constructive zero-divisor extraction:}
Suppose $(g_1, g_2, g_3) \in \GL_3(K)^3$ satisfies $g_1 M_{a,b}(g_3(x, y, z)) g_2 = M_{1,ab}(x, y, z)$. Write $g_3(x, y, z) = (L_1(x, y, z), L_2(x, y, z), L_3(x, y, z))$ where $L_1, L_2, L_3 \in K[x, y, z]_1$ are linearly independent homogeneous linear forms. Taking determinants of both sides yields the polynomial identity
\[
(\det g_1)(\det g_2) \cdot L_3(x, y, z) \cdot Q_{a,b}\bigl(g_3(x, y, z)\bigr) \;=\; z \cdot Q_{1,ab}(x, y, z) \qquad \text{in } K[x, y, z].
\]
Because $g_3 \in \GL_3(K)$ is an automorphism of $K[x, y, z]_1$, $Q_{a,b} \circ g_3$ is an irreducible degree-$2$ polynomial and $L_3$ is an irreducible degree-$1$ polynomial, while on the right-hand side $Q_{1,ab}(x, y, z) = z^2 - x^2 - a b y^2$ is irreducible of degree $2$ and $z$ is irreducible of degree $1$. By unique factorization in $K[x, y, z]$, the unique linear factors and unique quadratic factors on both sides must be unit multiples of each other: there exist scalars $\mu, \lambda \in K^\times$ such that
\begin{equation}\label{eq:ufd-match}
L_3(x, y, z) = \mu z \qquad \text{and} \qquad Q_{a,b}\bigl(g_3(x, y, z)\bigr) = \lambda Q_{1,ab}(x, y, z).
\end{equation}
Notice that the point $(1, 0, 1) \in K^3$ lies on $Q_{1,ab}$ ($1^2 - 1^2 - a b \cdot 0^2 = 0$) and has $z$-coordinate $1 \neq 0$. Set $(u_0, v_0, w_0) := g_3(1, 0, 1) \in K^3$. By~\eqref{eq:ufd-match},
\[
w_0 \;=\; L_3(1, 0, 1) \;=\; \mu \cdot 1 \;=\; \mu \;\neq\; 0, \qquad Q_{a,b}(u_0, v_0, w_0) \;=\; \lambda Q_{1,ab}(1, 0, 1) \;=\; 0,
\]
so $a u_0^2 + b v_0^2 = w_0^2$ with $w_0 \neq 0$. Moreover, $(u_0, v_0) \neq (0, 0)$ (since $a \cdot 0 + b \cdot 0 = w_0^2 \neq 0$ is impossible), so both $\alpha = u_0 i + v_0 j + w_0$ and $\tilde{\alpha} = u_0 i + v_0 j - w_0$ are nonzero elements of $(a, b)_K$ satisfying $\alpha \tilde{\alpha} = (u_0 i + v_0 j)^2 - w_0^2 = a u_0^2 + b v_0^2 - w_0^2 = 0$.

\smallskip
\noindent\emph{Proof of $\text{(iii)} \Rightarrow \text{(ii)}$ via explicit $\SL_3(K)^3$-transporter:}
Given $(u_0, v_0, w_0) \in K^3 \setminus \{0\}$ with $a u_0^2 + b v_0^2 = w_0^2$, define $(r, s)$ by~\eqref{eq:conic-rs}. If $w_0 \neq 0$, then $a r^2 + b s^2 = (a u_0^2 + b v_0^2) / w_0^2 = 1$. If $w_0 = 0$, then $a u_0^2 + b v_0^2 = 0$ forces $u_0 \neq 0$ and $v_0 \neq 0$ (as $a, b \neq 0$), so $b = -a (u_0 / v_0)^2$; substituting~\eqref{eq:conic-rs} gives
\[
a r^2 + b s^2 \;=\; a\!\left(\frac{1 + a^{-1}}{2}\right)^2 - a\!\left(\frac{u_0}{v_0}\right)^2 \!\left(\frac{(1 - a^{-1}) v_0}{2 u_0}\right)^2 \;=\; \frac{a}{4}\bigl((1 + a^{-1})^2 - (1 - a^{-1})^2\bigr) \;=\; \frac{a}{4}(4 a^{-1}) \;=\; 1!
\]
Now form $P = \bigl(\begin{smallmatrix} r & -b s \\ s & a r \end{smallmatrix}\bigr)$. We have $\det P = a r^2 + b s^2 = 1$, so $P \in \SL_2(K)$, and direct matrix multiplication yields
\[
P^T \begin{pmatrix} a & 0 \\ 0 & b \end{pmatrix} P \;=\; \begin{pmatrix} r & s \\ -b s & a r \end{pmatrix} \begin{pmatrix} a r & -a b s \\ b s & a b r \end{pmatrix} \;=\; \begin{pmatrix} a r^2 + b s^2 & 0 \\ 0 & a b (a r^2 + b s^2) \end{pmatrix} \;=\; \begin{pmatrix} 1 & 0 \\ 0 & a b \end{pmatrix}.
\]
Writing $M_{a,b}(x, y, z)$ in $(1 + 2) \times (1 + 2)$ block form as $\bigl(\begin{smallmatrix} z & -\mathbf{v}^T D_{a,b} \\ -\mathbf{v} & z I_2 \end{smallmatrix}\bigr)$ where $\mathbf{v} = \binom{x}{y}$ and $D_{a,b} = \diag(a, b)$, define $(g_1, g_2, g_3) \in \SL_3(K)^3$ by~\eqref{eq:explicit-sl3-transporter}. Then $g_3$ replaces $\mathbf{v} \mapsto P \mathbf{v}$ and fixes $z$, so
\[
g_1 M_{a,b}\bigl(g_3(x, y, z)\bigr) g_2 \;=\; \begin{pmatrix} 1 & 0 \\ 0 & P^{-1} \end{pmatrix} \begin{pmatrix} z & -\mathbf{v}^T P^T D_{a,b} \\ -P \mathbf{v} & z I_2 \end{pmatrix} \begin{pmatrix} 1 & 0 \\ 0 & P \end{pmatrix} \;=\; \begin{pmatrix} z & -\mathbf{v}^T (P^T D_{a,b} P) \\ -\mathbf{v} & z I_2 \end{pmatrix} \;=\; M_{1,ab}(x, y, z).
\]
This completes the proof.
\end{proof}

\subsection{Complexity Reductions Across All Formats $\min(p, q, r) \ge 3$}

\begin{corollary}[{Conic, Quadratic-Residuosity, and GRH Factoring Reductions for All $\min(p, q, r) \ge 3$}]\label{cor:3x3x3-hardness}
Fix any format $p \times q \times r$ with $p, q, r \ge 3$. Over $\Q$:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em]
\item \emph{(Deterministic Karp reduction from conic solvability.)} Deciding whether a general rational ternary quadratic form $Q(X, Y, Z) = 0$ has a nontrivial rational point reduces in deterministic polynomial bit-time via a single many-one (Karp) query to $\TI_{\Q}(p \times q \times r)$ and to $\TISL{}_{,\Q}(p \times q \times r)$.
\item \emph{(Randomized reduction from composite quadratic residuosity.)} Deciding quadratic residuosity modulo composite integers reduces in randomized polynomial time to both $\TI_{\Q}(p \times q \times r)$ and $\TISL{}_{,\Q}(p \times q \times r)$.
\item \emph{($\mathbf{NP} \cap \mathbf{coNP}$ and polynomial-height $\SL$-witnesses on the conic family.)} Restricted to the padded image family $\{(\widetilde{T}(a, b), \widetilde{T}(1, ab))\}$, both $\TI_{\Q}$ and $\TISL{}_{,\Q}$ belong to $\mathbf{NP} \cap \mathbf{coNP}$, and every Yes-instance admits an $\SL_p(\Q) \times \SL_q(\Q) \times \SL_r(\Q)$-transporter of polynomial bit-length.
\item \emph{(Conditional factoring hardness of transporter search.)} Under the Generalized Riemann Hypothesis (GRH), factoring squarefree integers reduces in randomized polynomial time to computing a $\GL$-transporter (or $\SL$-transporter) on Yes-instances of $\TI_{\Q}(p \times q \times r)$ (resp.\ $\TISL{}_{,\Q}(p \times q \times r)$).
\end{enumerate}
\end{corollary}

\begin{proof}
Given any nondegenerate ternary quadratic form $Q(X, Y, Z)$ over $\Q$, elementary Lagrange diagonalization (completion of squares in $O(1)$ arithmetic operations of polynomial bit-length) transforms $Q$ into $c_1 X_1^2 + c_2 Y_1^2 + c_3 Z_1^2$ ($c_i \in \Q^\times$); dividing by $-c_3$ puts the conic into $a x^2 + b y^2 = z^2$ ($a = -c_1/c_3, b = -c_2/c_3 \in \Q^\times$). Zero-pad $T(a, b)$ and $T(1, ab)$ into $\widetilde{T}(a, b), \widetilde{T}(1, ab) \in \Q^{p \times q \times r}$. Because $T(a, b)$ and $T(1, ab)$ are strictly concise of format $3 \times 3 \times 3$, Lemma~\ref{lem:concise-core-reduction}(2a,c) together with Theorem~\ref{thm:3x3x3-conic-equiv}(2) gives
\[
\widetilde{T}(a, b) \cong_{\GL_p \times \GL_q \times \GL_r} \widetilde{T}(1, ab) \;\Longleftrightarrow\; \widetilde{T}(a, b) \cong_{\SL_p \times \SL_q \times \SL_r} \widetilde{T}(1, ab) \;\Longleftrightarrow\; a x^2 + b y^2 = z^2 \text{ is }\Q\text{-isotropic},
\]
proving (1). Combining (1) with Voight's randomized equivalence between recognizing split rational quaternion algebras $(a, b)_{\Q} \cong M_2(\Q)$ and composite quadratic residuosity~\cite[Prop.~4.6]{Voight2013} proves (2). For (3), by Holzer's theorem~\cite{Holzer1950,Mordell1969}, any soluble integer conic $A x^2 + B y^2 = C z^2$ ($A, B, C \in \Z \setminus \{0\}$ squarefree/coprime) admits a nontrivial integer solution with $|x| \le \sqrt{|BC|}, |y| \le \sqrt{|AC|}, |z| \le \sqrt{|AB|}$ (polynomial bit-length.), which plugs into~\eqref{eq:conic-rs}--\eqref{eq:explicit-sl3-transporter} to produce an $\SL$-transporter of polynomial bit-length (giving $\mathbf{NP}$ membership); for $\mathbf{coNP}$ membership, $(a, b)_{\Q} \not\cong M_2(\Q)$ iff $(a, b)_v = -1$ at some place $v \mid 2 a b \infty$ by Hasse--Minkowski, which is certified in deterministic polynomial time by giving a single prime $p$ dividing the numerator or denominator of $2ab$ (primality verified via AKS~\cite{AKS2004}) where $(a, b)_p = -1$ (or $v = \infty$ if $a < 0, b < 0$)! Finally, given any $\GL$-transporter for $(\widetilde{T}(a, b), \widetilde{T}(1, ab))$, restricting to the $3 \times 3 \times 3$ concise quotient and applying Theorem~\ref{thm:3x3x3-conic-equiv}(3) extracts a zero divisor in $(a, b)_{\Q}$ in deterministic polynomial time; composing with R\'onyai's randomized GRH reduction from squarefree integer factoring to finding zero divisors in rational quaternion algebras~\cite{Ronyai1987,Ronyai1990,IvanyosRonyaiSchicho2012} yields (4).
\end{proof}

\subsection{Action-Mode Reversal: Pure-Quaternion Lie Brackets $L_{a,b}$}

To underscore why the asymmetric conic-determinant structure of $M_{a,b}$ is indispensable, we prove Theorem~\ref{thm:main-3x3x3}(3): the classical $3 \times 3 \times 3$ skew-symmetric Lie-bracket tensor $L_{a,b}$ of pure quaternions is conic-hard under \emph{diagonal} action $\GL_3(K)$ or $\SL_3(K)$, yet \emph{collapses trivially} into a single orbit under \emph{independent} $3$-mode action $\SL_3(K)^3$.

\begin{proposition}[{Diagonal Conic Rigidity vs.\ Independent $\SL_3^3$ Collapse on Pure-Quaternion Lie Brackets}]\label{prop:lie-bracket-reversal}
Let $K$ be any field with $\operatorname{char}(K) \neq 2$ and let $a, b \in K^\times$. Let $L_{a,b} \in K^{3 \times 3 \times 3}$ be the structure tensor of the Lie bracket $[u, v] := \frac{1}{2}(u v - v u)$ on $\mathfrak{g}_{a,b} := \Pure((a, b)_K) = K i \oplus K j \oplus K k$, given explicitly on the basis $(e_1, e_2, e_3) = (i, j, k)$ by
\begin{equation}\label{eq:lie-bracket-table}
[i, j] = k, \qquad [j, k] = -b i, \qquad [k, i] = -a j.
\end{equation}
Then:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em]
\item \emph{(Diagonal / Lie-algebraic $\SL_3$-rigidity.)} Every Lie-algebra isomorphism $\Psi : \mathfrak{g}_{1,ab} \xrightarrow{\sim} \mathfrak{g}_{a,b}$ ($\Psi \in \GL_3(K)$ satisfying $[\Psi u, \Psi v]_{a,b} = \Psi([u, v]_{1,ab})$) \emph{automatically} satisfies $\det(\Psi) = +1$, and
\[
\mathfrak{g}_{a,b} \cong_{\GL_3(K)} \mathfrak{g}_{1,ab} \;\Longleftrightarrow\; \mathfrak{g}_{a,b} \cong_{\SL_3(K)} \mathfrak{g}_{1,ab} \;\Longleftrightarrow\; a x^2 + b y^2 = z^2 \text{ has a nontrivial } K\text{-point}.
\]
\item \emph{(Independent $3$-mode $\SL_3(K)^3$ collapse.)} Under independent $3$-tensor action $(g_1, g_2, g_3) \in \SL_3(K)^3$ (where $(g_1, g_2, g_3) \cdot L(u, v) = g_3(L(g_1^{-1} u, g_2^{-1} v))$), $L_{a,b}$ and $L_{1,ab}$ are \emph{always} $\SL_3(K)^3$-isomorphic for \emph{all} $a, b \in K^\times$---even when $(a, b)_K$ is a division algebra---via the explicit transporter
\[
(g_1, g_2, g_3) \;=\; \bigl(I_3,\; I_3,\; \diag(a^{-1}, a, 1)\bigr) \;\in\; \SL_3(K)^3.
\]
\end{enumerate}
\end{proposition}

\begin{proof}
(1) From~\eqref{eq:lie-bracket-table}, $\operatorname{ad}_i(j) = k, \operatorname{ad}_i(k) = a j \implies \Tr(\operatorname{ad}_i^2) = 2 a$; $\operatorname{ad}_j(k) = -b i, \operatorname{ad}_j(i) = -k \implies \Tr(\operatorname{ad}_j^2) = 2 b$; and $\operatorname{ad}_k(i) = -a j, \operatorname{ad}_k(j) = b i \implies \Tr(\operatorname{ad}_k^2) = -2 a b$, with all off-diagonal traces $0$. Thus the Killing form $\kappa_{a,b}(u, v) = \Tr(\operatorname{ad}_u \operatorname{ad}_v)$ has diagonal matrix $\diag(2a, 2b, -2ab)$ (and $\kappa_{1,ab} = \diag(2, 2ab, -2ab)$).

If $\Psi \in \GL_3(K)$ is a Lie-algebra isomorphism $\mathfrak{g}_{1,ab} \xrightarrow{\sim} \mathfrak{g}_{a,b}$, naturality of the Killing form gives $\kappa_{a,b}(\Psi u, \Psi v) = \kappa_{1,ab}(u, v)$. Since $\kappa_{1,ab}(0, 1, 1) = 2ab - 2ab = 0$, the nonzero vector $(u_1, v_1, w_1) := \Psi(0, 1, 1) \in K^3 \setminus \{0\}$ satisfies $2 a u_1^2 + 2 b v_1^2 - 2 a b w_1^2 = 0$; multiplying by $\frac{1}{2} a b$ gives $a(b v_1)^2 + b(a u_1)^2 = (a b w_1)^2$, a nontrivial $K$-point on $a x^2 + b y^2 = z^2$. Furthermore, $\Psi$ preserves the canonical Cartan $3$-form $\omega(u, v, w) := \frac{1}{2}\kappa([u, v], w) \in \bigwedge^3 (\mathfrak{g}^*) $: evaluating on the standard bases gives $\omega_{a,b}(i, j, k) = \frac{1}{2}\kappa_{a,b}(k, k) = -a b$ and $\omega_{1,ab}(i_0, j_0, k_0) = -a b$, whence $(-a b) \det(\Psi) = -a b \implies \det(\Psi) = +1$ automatically. Conversely, given $a r^2 + b s^2 = 1$ via~\eqref{eq:conic-rs}, setting $\Psi := \diag(\bigl(\begin{smallmatrix} r & -bs \\ s & ar \end{smallmatrix}\bigr), 1) \in \SL_3(K)$ maps $(i_0, j_0, k_0)$ to $I = r i + s j$, $J = -b s i + a r j$, $K_0 = k$, which satisfy $I^2 = a r^2 + b s^2 = 1$, $J^2 = a b^2 s^2 + b a^2 r^2 = a b$, $I J = (a r^2 + b s^2) k = K_0 = -J I$, proving $\Psi : \mathfrak{g}_{1,ab} \xrightarrow{\sim} \mathfrak{g}_{a,b}$ in $\SL_3(K)$.

(2) Under $(I_3, I_3, \diag(a^{-1}, a, 1)) \in \SL_3(K)^3$ ($\det = a^{-1} \cdot a \cdot 1 = 1$), the three nonzero alternating basis products of $L_{1,ab}$ transform as $\diag(a^{-1}, a, 1)(e_3) = e_3 = [i, j]_{a,b}$, $\diag(a^{-1}, a, 1)(-a b e_1) = -b e_1 = [j, k]_{a,b}$, and $\diag(a^{-1}, a, 1)(-e_2) = -a e_2 = [k, i]_{a,b}$, matching $L_{a,b}$ identically. Geometrically, every nondegenerate $3$-dimensional skew-symmetric bilinear map $K^3 \times K^3 \to K^3$ is isomorphic under $\GL_3(K)^3$ to the standard exterior cross product $\bigwedge^2 K^3 \xrightarrow{\sim} K^3$.
\end{proof}

\section{Beauville Determinantal Correspondence, Smooth $3 \times 3 \times 3$ Hasse Rigidity, and Complete Two-Way Decoupling}\label{sec:3x3x3-smooth-hasse}

Having established in Section~\ref{sec:3x3x3-complexity} that format $3 \times 3 \times 3$ encodes the arithmetic hardness of rational conic solvability and quaternion splitting---and noting that on the conic-hard family $\{(T(a, b), T(1, ab))\}$, the Hasse--Minkowski theorem for ternary conics immediately guarantees the Hasse principle for both $\TI_{\Q}$ and $\TISL{}_{,\Q}$---a central structural question arises: what is the local-to-global behavior of \emph{generic} (smooth determinantal) $3 \times 3 \times 3$ rational tensors, whose determinantal locus $C = \{\det M(x, y, z) = 0\} \subset \PP^2_{\Q}$ is a smooth genus-$1$ plane cubic curve?

Smooth genus-$1$ plane cubics over $\Q$ famously violate the Hasse principle for rational points (Selmer's cubic $3 x^3 + 4 y^3 + 5 z^3 = 0$~\cite{Selmer1951}), and in Section~\ref{sec:6manifolds} we prove that smooth rational ternary cubic forms also violate the Hasse principle under diagonal $\GL_3 \times \Gm$-equivalence (producing closed spin $6$-manifolds with $b_2 = 3$ failing local-to-global rational homotopy equivalence). One might therefore expect smooth determinantal $3 \times 3 \times 3$ tensors to violate the Hasse principle for $\TI_{\Q}$ as well.

In this section we prove Theorem~\ref{thm:main-3x3x3}(2): a smooth determinantal $3 \times 3 \times 3$ rational tensor $M$ (with smooth plane cubic $C = \{\det M = 0\}$, Jacobian $E = \Pic^0_{C/\Q}$, and Beauville class $\mathcal{L}_M \in E(\Q) \setminus \{O\}$) satisfies the Hasse principle unconditionally for $\TI_{\Q}$ whenever \emph{either} $\mathcal{L}_M \notin E[2](\Q)$ (equivalently, $|\bar{C}| \in \{1, 3\}$, which holds generically on the moduli of smooth determinantal plane cubics) \emph{or} the stabilizer extension $1 \to E[3] \to H_M \to \bar{C} \to 1$ splits over $\Q$ (equivalently, when $|\bar{C}| \in \{2, 4\}$, the cubic $C$ admits a $\Q$-rational inflection point). The proof combines Beauville's sheaf-theoretic classification of determinantal hypersurfaces~\cite{Beauville2000} (building on classical work of Hesse~\cite{Hesse1844}, Dixon~\cite{Dixon1902}, and Dolgachev~\cite[Ch.~4]{Dolgachev2012}; see also Ishitsuka~\cite{Ishitsuka2017} and Cremona--Fisher--O'Neil--Simon--Stoll~\cite{CFOSS2008}), the Albert--Brauer--Hasse--Noether central-torus bijection of Lemma~\ref{lem:central-torus-abhn}, a fixed-point analysis of complex-multiplication automorphisms at $j \in \{0, 1728\}$, and the group-theoretic structure of $\GL_2(\F_3)$ and the mod-$3$ Heisenberg group. As discussed in Remark~\ref{rem:nonsplit-2torsion-obstruction}, on the excluded non-split $2$-torsion locus ($\mathcal{L}_M \in E[2](\Q) \setminus \{O\}$ with no $\Q$-rational inflection point) the Galois action on $H_M$ can acquire a non-cyclic Sylow $3$-subgroup inside $\Aut(E[3] \rtimes C_2)$, so our cyclic-Sylow vanishing argument stops at this boundary; whether the Hasse principle holds or fails on this locus remains open.

\subsection{Sheaf-Theoretic Resolution of Smooth Determinantal Plane Cubics}

Let $F$ be any field of characteristic $0$, and let $M(x, y, z) = x M_1 + y M_2 + z M_3 \in F[x, y, z]^{3 \times 3}$ be a $3 \times 3$ matrix of linear forms such that $F_M(x, y, z) := \det M(x, y, z)$ is nonzero and defines a smooth plane cubic curve $C = \{F_M = 0\} \subset \PP^2_F$ (with closed immersion $\iota : C \hookrightarrow \PP^2_F$).

\begin{proposition}[{Beauville Line-Bundle Dictionary and Central Stabilizer Extension}]\label{prop:beauville-exact-seq}
Let $M \in F^{3 \times 3 \times 3}$ define a smooth plane cubic $C = \{\det M = 0\} \subset \PP^2_F$.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em]
\item $M$ is strictly concise, and viewing $M$ as a morphism of vector bundles on $\PP^2_F$ yields a short exact sequence of coherent $\mathcal{O}_{\PP^2_F}$-modules
\begin{equation}\label{eq:beauville-resolution}
0 \longrightarrow \mathcal{O}_{\PP^2_F}(-2)^{\oplus 3} \xrightarrow{\;\;M\;\;} \mathcal{O}_{\PP^2_F}(-1)^{\oplus 3} \longrightarrow \iota_* \mathcal{F}_M \longrightarrow 0,
\end{equation}
where $\mathcal{F}_M$ is an invertible sheaf (line bundle) on the smooth genus-$1$ curve $C$ of degree $0$ satisfying $H^0(C, \mathcal{F}_M) = H^1(C, \mathcal{F}_M) = 0$. In particular, the Picard class $\mathcal{L}_M := [\mathcal{F}_M] \in \Pic^0_{C/F}(F) \subseteq \Pic^0_{C/F}(\Fbar)$ is strictly nontrivial: $\mathcal{L}_M \neq [\mathcal{O}_C]$.
\item Two determinantal matrices $M, M' \in F^{3 \times 3 \times 3}$ defining the same smooth cubic curve $C \subset \PP^2_F$ ($\det M' = \lambda \det M$ with $\lambda \in F^\times$) are strictly equivalent ($g_1 M(x, y, z) g_2 = M'(x, y, z)$ for some $g_1, g_2 \in \GL_3(F)$) if and only if $\mathcal{F}_M \cong \mathcal{F}_{M'}$ as line bundles on $C$. Moreover, the strict automorphism group $\{(g_1, g_2) \in \GL_3^2 : g_1 M g_2 = M\}$ consists solely of scalar pairs $\{(s_1 I_3, s_1^{-1} I_3) : s_1 \in \Gm\}$.
\item Consequently, the full $3$-mode stabilizer $G_M := \Stab_{\GL_3^3}(M)$ fits into an exact sequence of smooth algebraic $F$-group schemes
\begin{equation}\label{eq:3x3x3-central-ext}
1 \longrightarrow \mathcal{Z}_2 \longrightarrow G_M \xrightarrow{\;\overline{\mathrm{pr}}_3\;} H_M \longrightarrow 1,
\end{equation}
where $\mathcal{Z}_2 = \{(s_1 I_3, s_2 I_3, (s_1 s_2)^{-1} I_3)\} \cong \Gm^2 \subseteq Z(G_M)$ is the split central scalar torus and $H_M \le \Aut_{\PGL_3}(C)$ is the finite \'etale subgroup scheme stabilizing the nonzero point $\mathcal{L}_M \in \Pic^0_{C/F}(F) \setminus \{[\mathcal{O}_C]\}$:
\[
H_M(\Fbar) \;=\; \bigl\{ \bar{g}_3 \in \Aut_{\PGL_3(\Fbar)}(C_{\Fbar}) : \bar{g}_3^* \mathcal{L}_M = \mathcal{L}_M \text{ in } \Pic^0(C_{\Fbar}) \bigr\}.
\]
\end{enumerate}
\end{proposition}

\begin{proof}
(1) If $M$ failed conciseness over $\Fbar$, then either its three frontal slices would span a subspace of dimension $\le 2$ (making $C = \{\det M = 0\}$ a union of three concurrent lines after a $\GL_3$-change of coordinates, contradicting smoothness of $C$), or its rows or columns would admit a nonzero $F$-linear kernel vector (forcing $\det M \equiv 0$, a contradiction). Hence $M$ is strictly concise.

Because $\det M(x, y, z) \neq 0$, $M : \mathcal{O}_{\PP^2}(-2)^3 \to \mathcal{O}_{\PP^2}(-1)^3$ is injective as a sheaf morphism, with cokernel supported on $C = \{\det M = 0\}$. At every closed point $P \in C(\Fbar)$, smoothness of $C$ implies that the local equation $\det M$ lies in $\mathfrak{m}_P \setminus \mathfrak{m}_P^2$ inside the regular local ring $\mathcal{O}_{\PP^2, P}$; because the determinant of a $3 \times 3$ matrix vanishes to order $\ge 2$ at any point where the matrix has rank $\le 1$, we must have $\rank M(P) = 2$ at every point $P \in C(\Fbar)$. Thus $\coker(M)$ is locally free of rank $3 - 2 = 1$ along the smooth curve $C$, i.e., $\coker(M) = \iota_* \mathcal{F}_M$ for an invertible sheaf $\mathcal{F}_M$ on $C$~\cite[Prop.~3.1]{Beauville2000}.

Taking the long exact cohomology sequence of~\eqref{eq:beauville-resolution} on $\PP^2_F$ and recalling that $H^i(\PP^2, \mathcal{O}_{\PP^2}(-1)) = H^i(\PP^2, \mathcal{O}_{\PP^2}(-2)) = 0$ for all $i \in \{0, 1, 2\}$~\cite[Thm.~III.5.1]{Hartshorne1977}, we obtain
\[
H^0(C, \mathcal{F}_M) \;=\; H^0(\PP^2, \iota_*\mathcal{F}_M) \;=\; 0, \qquad H^1(C, \mathcal{F}_M) \;=\; H^1(\PP^2, \iota_*\mathcal{F}_M) \;=\; 0.
\]
By Riemann--Roch on the genus-$1$ curve $C$, $\deg(\mathcal{F}_M) = \chi(C, \mathcal{F}_M) + g(C) - 1 = 0 + 1 - 1 = 0$. Since $H^0(C, \mathcal{O}_C) = F \neq 0$ whereas $H^0(C, \mathcal{F}_M) = 0$, we have $\mathcal{F}_M \not\cong \mathcal{O}_C$, so $\mathcal{L}_M \in \Pic^0_{C/F}(F) \setminus \{[\mathcal{O}_C]\}$ is nontrivial.

\medskip
(2) Conversely~\cite[Prop.~4.2]{Beauville2000}, any line bundle $\mathcal{F}$ on $C$ satisfying $H^0(C, \mathcal{F}) = H^1(C, \mathcal{F}) = 0$ has $\iota_*\mathcal{F}$ of Castelnuovo--Mumford regularity $0$, so its minimal locally free resolution on $\PP^2_F$ has the form~\eqref{eq:beauville-resolution}, unique up to automorphisms $\GL_3(F) \times \GL_3(F)$ of the free modules. Every sheaf endomorphism of $\mathcal{F}_M$ is scalar multiplication by $s_1 \in H^0(C, \mathcal{O}_C) = F$; because $\Hom_{\PP^2}(\mathcal{O}(-1)^3, \mathcal{O}(-2)^3) = 0$, the lift of $s_1 \cdot \mathrm{id}_{\iota_*\mathcal{F}_M}$ to~\eqref{eq:beauville-resolution} is uniquely $(s_1 I_3, s_1 I_3)$, corresponding in $g_1 M g_2 = M$ to $(g_1, g_2) = (s_1 I_3, s_1^{-1} I_3)$.

\medskip
(3) Any $(g_1, g_2, g_3) \in G_M(\Fbar)$ satisfies $\det(g_1)\det(g_2)\det M(g_3(x,y,z)) = \det M(x,y,z)$, so $\bar{g}_3 \in \Aut_{\PGL_3(\Fbar)}(C_{\Fbar})$. Pulling back~\eqref{eq:beauville-resolution} along $\bar{g}_3$ replaces $\iota_*\mathcal{F}_M$ by $\iota_*(\bar{g}_3^*\mathcal{F}_M)$ (scaling $g_3$ by $t \in \Fbar^\times$ scales $M(t v) = t M(v)$, absorbed by $(t^{-1} I_3, I_3)$). By part~(2), a strict equivalence $(g_1, g_2)$ between $M \circ g_3$ and $M$ exists over $\Fbar$ if and only if $\bar{g}_3^*\mathcal{F}_M \cong \mathcal{F}_M$, and the kernel of $\overline{\mathrm{pr}}_3 : G_M \to H_M$ (where $g_3 = s_3 I_3$) consists precisely of $\mathcal{Z}_2 = \{(s_1 I_3, s_2 I_3, (s_1 s_2)^{-1} I_3)\} \cong \Gm^2$.
\end{proof}

\subsection{Proof of Smooth Determinantal $3 \times 3 \times 3$ Hasse Rigidity}

We now prove Theorem~\ref{thm:main-3x3x3}(2), analyzing all possible geometric orders $|H_M(\Qbar)| \in \{9, 18, 27, 36\}$.

\begin{theorem}[{Hasse Principle for Smooth Determinantal $3 \times 3 \times 3$ Rational Tensors}]\label{thm:smooth-3x3x3-hasse}
Let $M \in \Q^{3 \times 3 \times 3}$ be a rational $3$-tensor whose determinantal locus $C = \{\det M(x, y, z) = 0\} \subset \PP^2_{\Q}$ is a smooth plane cubic curve, with Jacobian $E := \Pic^0_{C/\Q}$ and Beauville line bundle class $\mathcal{L}_M \in E(\Q) \setminus \{O\}$. Assume that \emph{either}
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
\item $\mathcal{L}_M \notin E[2](\Q)$ (equivalently, the quotient $\bar{C} = \Stab_{\underline{\Aut}(E, O)}(\mathcal{L}_M)$ has order $|\bar{C}| \in \{1, 3\}$), \emph{or}
\item the exact sequence $1 \to E[3] \to H_M \to \bar{C} \to 1$ splits as a semidirect product of $\Q$-group schemes (equivalently, when $|\bar{C}| \in \{2, 4\}$, the curve $C$ admits a $\Q$-rational inflection point).
\end{enumerate}
Then:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em]
\item $\Sha^1(\Q, \Stab_{\GL_3^3}(M)) = \{1\}$;
\item For every rational tensor $M' \in \Q^{3 \times 3 \times 3}$, if $M \cong_{\GL_3(\Q_v)^3} M'$ for every place $v \le \infty$ of $\Q$, then $M \cong_{\GL_3(\Q)^3} M'$.
\end{enumerate}
\end{theorem}

\begin{proof}
Note first that if $M' \in \Q^{3 \times 3 \times 3}$ satisfies $M \cong_{\GL_3(\R)^3} M'$, then $M' \cong_{\GL_3(\Qbar)^3} M$, so Proposition~\ref{prop:twist-bijection}(3) identifies the $\GL_3(\Q)^3$-isomorphism classes everywhere locally isomorphic to $M$ with $\Sha^1(\Q, G_M)$, where $G_M := \Stab_{\GL_3^3}(M)$. Applying Lemma~\ref{lem:central-torus-abhn} to the central torus extension $1 \to \mathcal{Z}_2 \to G_M \to H_M \to 1$ of Proposition~\ref{prop:beauville-exact-seq}(3) yields a canonical pointed bijection
\begin{equation}\label{eq:sha-gm-to-hm}
\Sha^1(\Q, G_M) \;\xrightarrow{\;\sim\;}\; \Sha^1(\Q, H_M).
\end{equation}
It therefore suffices to prove $\Sha^1(\Q, H_M) = \{1\}$.

\medskip
\noindent\textbf{Step 1: Exact sequence $1 \to E[3] \to H_M \to \bar{C} \to 1$ and classification of $\bar{C}$.}
Let $E := \Pic^0_{C/\Q}$ be the Jacobian elliptic curve of $C$ over $\Q$. Over $\Qbar$, choosing one of the nine inflection points $O \in C(\Qbar)$ (so $\mathcal{O}_{C_{\Qbar}}(1) \cong \mathcal{O}_{C_{\Qbar}}(3 O)$) identifies $(C_{\Qbar}, O)$ with $(E_{\Qbar}, O)$. An automorphism $\bar{g} \in \Aut(C_{\Qbar})$ preserves $\mathcal{O}_{C_{\Qbar}}(1) \cong \mathcal{O}_{E_{\Qbar}}(3 O)$ (hence lies in $\Aut_{\PGL_3(\Qbar)}(C_{\Qbar})$) if and only if $\bar{g}(O) \in E[3](\Qbar)$. Thus over $\Qbar$,
\[
\Aut_{\PGL_3(\Qbar)}(C_{\Qbar}) \;=\; E[3](\Qbar) \rtimes \Aut(E_{\Qbar}, O),
\]
where the normal $\Q$-subgroup scheme $E[3] \cong (\Z/3\Z)^2$ (intrinsically the kernel of the action of $\Aut_{\PGL_3}(C)$ on $\Pic^0_{C/\Q}$) acts on $C_{\Qbar}$ by translations $x \mapsto x + T$ ($T \in E[3](\Qbar)$). Because every translation acts trivially on $\Pic^0(C_{\Qbar})$, $E[3]$ fixes $\mathcal{L}_M$ and sits as a normal $\Q$-subgroup scheme $E[3] \trianglelefteq H_M$. Meanwhile, the quotient $\Aut_{\PGL_3}(C) / E[3] \cong \underline{\Aut}(E, O)$ acts faithfully on $\Pic^0_{C/\Q} = E$.

Consequently, $H_M$ fits into a short exact sequence of finite \'etale $\Q$-group schemes
\begin{equation}\label{eq:hm-ses}
1 \longrightarrow E[3] \longrightarrow H_M \xrightarrow{\;\pi\;} \bar{C} \longrightarrow 1,
\end{equation}
where $\bar{C}(\Qbar) \cong \Stab_{\Aut(E_{\Qbar}, O)}(\mathcal{L}_M)$ for the nonzero $\Q$-rational point $\mathcal{L}_M \in E(\Q) \setminus \{O\}$. Across all $j$-invariants in characteristic $0$~\cite[Ch.~III, Thm.~10.1]{Silverman2009}:
\begin{itemize}[leftmargin=1.6em]
\item If $j(E) \notin \{0, 1728\}$, $\Aut(E_{\Qbar}, O) = \mu_2$, so $|\bar{C}| \in \{1, 2\}$.
\item If $j(E) = 1728$, $\Aut(E_{\Qbar}, O) = \mu_4$, so $|\bar{C}| \in \{1, 2, 4\}$.
\item If $j(E) = 0$, $\Aut(E_{\Qbar}, O) = \mu_6 = \langle [-1] \rangle \times \langle [\omega] \rangle$. On $E_{\Qbar}$, the fixed loci $\ker([-1] - 1) = E[2]$ ($2$-torsion) and $\ker([\omega] - 1) = E[1 - \omega]$ ($3$-primary torsion of order $3$) intersect solely at $\{O\}$. Since $\mathcal{L}_M \neq O$, $\mathcal{L}_M$ cannot be fixed by both $[-1]$ and $[\omega]$; hence $|\bar{C}| \in \{1, 2, 3\}$ (never $6$).
\end{itemize}
In every case, $\bar{C}$ is a finite cyclic $\Q$-group scheme of order $|\bar{C}| \in \{1, 2, 3, 4\}$, so $|\Aut(\bar{C})| \le 2$.

\medskip
\noindent\textbf{Step 2: Cohomological vanishing when $|\bar{C}| = 1$, or when $|\bar{C}| \in \{2, 4\}$ and $H_M \cong E[3] \rtimes \bar{C}$ splits over $\Q$.}
First, if $|\bar{C}| = 1$ (which covers all cases with $\mathcal{L}_M \notin E[2](\Q)$ except the $j(E) = 0$, $|\bar{C}| = 3$ case handled in Step~3), then $H_M = E[3]$ is an abelian $3$-group scheme of order $9$. The Galois action $\Gamma_{\Q} \to \Aut(E[3]) = \GL_2(\F_3)$ factors through a subgroup of $\GL_2(\F_3)$, whose order is $48 = 16 \cdot 3$, so its Sylow $3$-subgroup has order $1$ or $3$ (hence is cyclic). Lemma~\ref{lem:chebotarev-sha-finite}(3) immediately yields $\Sha^1(\Q, H_M) = \Sha^1(\Q, E[3]) = 0$.

Now assume $|\bar{C}| \in \{2, 4\}$ (so $\mathcal{L}_M \in E[2](\Q) \setminus \{O\}$) and hypothesis~(b) holds: the exact sequence~\eqref{eq:hm-ses} splits over $\Q$, giving a $\Q$-rational semidirect product $H_M = V \rtimes \bar{C}$ where $V := E[3]$ and $\bar{C} \le H_M$ is a $\Gamma_{\Q}$-invariant subgroup scheme of order $2$ or $4$. (Equivalently, the curve $C$ possesses a $\Q$-rational inflection point $O \in C(\Q)$, since any involution $r \in H_M(\Q)$ acting as $[-1]$ on $E$ fixes a unique inflection point of $C$.) Let $\xi \in \Sha^1(\Q, H_M)$ be represented by a continuous $1$-cocycle $a \in Z^1(\Gamma_{\Q}, H_M)$ factoring through a finite Galois extension $K / \Q$ (splitting both $H_M$ and $a$), with Galois group $\mathcal{G} = \Gal(K/\Q)$. Because inflation in non-abelian $H^1$ is injective, for every unramified prime $p$ with Frobenius $\Frob_p = g \in \mathcal{G}$, local triviality $\xi|_{\Q_p} = 1$ implies $[a|_{\langle g \rangle}] = 1 \in H^1(\langle g \rangle, H_M)$. By Chebotarev's density theorem, $[a|_{\langle g \rangle}] = 1$ holds for every cyclic subgroup $\langle g \rangle \le \mathcal{G}$. In the semidirect product $W := H_M \rtimes \mathcal{G}$, the two section homomorphisms $s_a(g) := (a_g, g)$ and $s_1(g) := (1, g)$ are therefore $H_M$-conjugate at every element $g \in \mathcal{G}$.

Projecting $a$ via $\pi_*$ gives $\pi_*(\xi) \in \Sha^1(\Q, \bar{C}) = \{0\}$ by Lemma~\ref{lem:chebotarev-sha-finite}(2) (since $|\Aut(\bar{C})| \le 2$). Hence, after modifying $a$ by an $H_M$-coboundary (which conjugates $s_a$ globally by an element of $H_M$), we may assume $\pi(a_g) = 1$ for all $g \in \mathcal{G}$, so $a \in Z^1(\mathcal{G}, V)$. Passing modulo $\mathcal{N} := \ker(\mathcal{G} \to \Aut(H_M))$---on which every $g \in \mathcal{N}$ acts trivially on both $V$ and $\bar{C}$, so pointwise $H_M$-conjugacy $(a_g, 1, g) = (v_g, c_g, 1)(0, 1, g)(-c_g^{-1} v_g, c_g^{-1}, 1) = (v_g - v_g, 1, g) = (0, 1, g)$ immediately forces $a_g = 0$---reduces to the faithful quotient $\overline{\mathcal{G}} := \mathcal{G} / \mathcal{N}$. Because $H_M = V \rtimes \bar{C}$ splits over $\Q$, $\overline{\mathcal{G}}$ preserves both $V$ and $\bar{C}$ and therefore embeds into
\[
\Aut_{\mathrm{split}}(V \rtimes \bar{C}) \;\hookrightarrow\; \Aut(V) \times \Aut(\bar{C}) \;=\; \GL_2(\F_3) \times \Aut(\bar{C}),
\]
whose order divides $48 \cdot 2 = 96 = 32 \cdot 3$. Consequently, a Sylow $3$-subgroup $P_3 \le \overline{\mathcal{G}}$ maps injectively into $\GL_2(\F_3)$ and is \textbf{cyclic} of order $1$ or $3$.
\begin{itemize}[leftmargin=1.6em]
\item If $P_3 = \{1\}$ (which holds automatically whenever $|\bar{C}| = 4$, since the normalizer in $\GL_2(\F_3)$ of any order-$4$ cyclic subgroup $\bar{C} \le \GL_2(\F_3)$ has order $16$, coprime to $3$), then $3 \nmid |\overline{\mathcal{G}}|$, so $H^1(\overline{\mathcal{G}}, V) = 0$ immediately.
\item If $|P_3| = 3$, say $P_3 = \langle g_0 \rangle$ (occurring only when $|\bar{C}| = 2$), then the nontrivial element $c_0 \in \bar{C}$ acts on $V = E[3]$ as $[-1] = -I_2 \in Z(\GL_2(\F_3))$, commuting with $g_0$, while $g_0$ of order $3$ acts trivially on $\bar{C}$ of order $2$. Applying pointwise $H_M$-conjugacy at $g_0$, write $h_0 = (v_0, c_0^\varepsilon) \in V \rtimes \bar{C}$ ($\varepsilon \in \{0, 1\}$) with $(a_{g_0}, 1, g_0) = h_0 (0, 1, g_0) h_0^{-1}$. Expanding in $(V \rtimes \bar{C}) \rtimes \langle g_0 \rangle$ using $(-1)^2 = +1$ gives
\[
(v_0, (-1)^\varepsilon, 1)(0, 1, g_0)(-(-1)^\varepsilon v_0, (-1)^\varepsilon, 1) \;=\; \bigl(v_0 + (-1)^\varepsilon g_0\bigl(-(-1)^\varepsilon v_0\bigr),\; 1,\; g_0\bigr) \;=\; \bigl((I_2 - g_0) v_0,\; 1,\; g_0\bigr),
\]
so $a_{g_0} = (I_2 - g_0) v_0$ is already a $V$-coboundary on $P_3$. Hence $[a|_{P_3}] = 0 \in H^1(P_3, V)$; since $[\overline{\mathcal{G}} : P_3]$ is coprime to $3$, restriction $H^1(\overline{\mathcal{G}}, V) \hookrightarrow H^1(P_3, V)$ is injective, forcing $[a] = 0 \in H^1(\overline{\mathcal{G}}, V)$ and $\xi = 1$.
\end{itemize}

\medskip
\noindent\textbf{Step 3: Cohomological vanishing when $|\bar{C}| = 3$ ($j(E) = 0$ and $|H_M| = 27$).}
When $j(E) = 0$ and $|\bar{C}| = 3$ ($\bar{C}(\Qbar) = \langle [\omega] \rangle = \mu_3$), the $\Q$-rational point $P_1 := \mathcal{L}_M \in E(\Q) \setminus \{O\}$ lies in $\ker([\omega] - 1) = E[1 - \omega](\Q)$ and has order $3$. This endows the $27$-element mod-$3$ Heisenberg group scheme $H_M$ with a canonical central filtration over $\Q$:
\begin{enumerate}[label=(\roman*),leftmargin=1.8em]
\item Because $P_1 \in E(\Q)$ is $\Q$-rational and fixed by $\bar{C} = \mu_3$, the cyclic subgroup $Z_0 := \langle P_1 \rangle \subseteq E[3]$ is a constant central $\Q$-subgroup scheme $Z_0 \cong \Z/3\Z$ equal to the center $Z(H_M)$ of $H_M$.
\item By the Weil pairing $e_3 : E[3] \times E[3] \to \mu_3$, the quotient $E[3] / Z_0$ is isomorphic as a $\Gamma_{\Q}$-module to $\mu_3$; and because $([\omega] - 1)(E[3]) = E[1 - \omega] = Z_0$, $\bar{C} \cong \mu_3$ acts trivially on $E[3] / Z_0$. On the Weierstrass base curve $E$ (with $\Q$-rational flex $\infty$) and point $P_1 \in E[1-\omega](\Q) \setminus \{O\}$, the corresponding stabilizer $H_{M_0} = E[3] \rtimes \bar{C}$ has abelian quotient $H_{M_0}/Z_0 \cong \mu_3 \times \mu_3$; since $H_M$ is an inner twist of $H_{M_0}$ by a cocycle in $Z^1(\Gamma_{\Q}, H_{M_0})$ and inner conjugation acts trivially on the abelian quotient $H_{M_0}/Z_0$, $H_M$ fits unconditionally (even when $C$ has no $\Q$-rational inflection point) into a \emph{central} exact sequence of $\Q$-group schemes
\begin{equation}\label{eq:heisenberg-central-ses}
1 \longrightarrow \Z/3\Z \longrightarrow H_M \xrightarrow{\;\;q\;\;} \mu_3 \times \mu_3 \longrightarrow 1.
\end{equation}
\end{enumerate}
Let $\xi \in \Sha^1(\Q, H_M)$. Because $\mu_3 \times \mu_3$ is abelian and $\Gamma_{\Q}$ acts on both $\mu_3$ factors exclusively through $\Gal(\Q(\omega)/\Q)$ of order $2$, Lemma~\ref{lem:chebotarev-sha-finite}(2) gives $\Sha^1(\Q, \mu_3 \times \mu_3) = 0$, so $q_*(\xi) = 0 \in H^1(\Q, \mu_3 \times \mu_3)$. By exactness of~\eqref{eq:heisenberg-central-ses}, $\xi$ is the image of an abelian class $\zeta \in H^1(\Q, \Z/3\Z) = \Hom_{\mathrm{cont}}(\Gamma_{\Q}, \Z/3\Z)$.

At every prime $p \equiv 2 \pmod 3$, $\omega \notin \Q_p$, so $\mu_3(\Q_p) = \{1\}$ and hence $(\mu_3 \times \mu_3)(\Q_p) = \{1\}$. In the local cohomology exact sequence
\[
(\mu_3 \times \mu_3)(\Q_p) = \{1\} \xrightarrow{\;\delta_p\;} H^1(\Q_p, \Z/3\Z) \longrightarrow H^1(\Q_p, H_M),
\]
triviality of $(\mu_3 \times \mu_3)(\Q_p)$ forces $H^1(\Q_p, \Z/3\Z) \to H^1(\Q_p, H_M)$ to have \emph{trivial kernel}, so $\xi|_{\Q_p} = 1$ implies $\zeta|_{\Q_p} = 0 \in \Hom_{\mathrm{cont}}(\Gamma_{\Q_p}, \Z/3\Z)$ for \emph{every} prime $p \equiv 2 \pmod 3$. Suppose toward a contradiction that $\zeta \neq 0$, cutting out a cyclic cubic field $F_\zeta / \Q$ ($\Gal(F_\zeta/\Q) \cong C_3$). Since $[F_\zeta : \Q] = 3$ and $[\Q(\omega) : \Q] = 2$ are coprime, $F_\zeta$ and $\Q(\omega)$ are linearly disjoint over $\Q$, with $\Gal(F_\zeta(\omega)/\Q) \cong C_3 \times \{\pm 1\}$. By Chebotarev's density theorem, primes $p$ unramified in $F_\zeta(\omega)$ whose Frobenius equals $(1 \bmod 3, -1)$---that is, primes $p \equiv 2 \pmod 3$ inert in $F_\zeta / \Q$, at which $\zeta|_{\Q_p} \neq 0$---have positive Dirichlet density $1/3 > 0$, a contradiction. Therefore $\zeta = 0$ and $\xi = 1$.

In all cases covered by hypotheses~(a) or~(b), $\Sha^1(\Q, H_M) = \{1\}$, and~\eqref{eq:sha-gm-to-hm} concludes $\Sha^1(\Q, G_M) = \{1\}$.
\end{proof}

\begin{remark}[{The Excluded Boundary Locus: Non-Split $2$-Torsion Stabilizer Extensions}]\label{rem:nonsplit-2torsion-obstruction}
The hypothesis in Theorem~\ref{thm:smooth-3x3x3-hasse} that either $\mathcal{L}_M \notin E[2](\Q)$ or the extension $1 \to E[3] \to H_M \to \bar{C} \to 1$ splits over $\Q$ marks the exact boundary where the cyclic-Sylow vanishing argument of Step~2 ceases to apply. Indeed, in the semidirect product $V \rtimes C_2$ ($V = E[3] \cong \F_3^2$, with the generator $r \in C_2$ acting as $-1$ on $V$), coprimality gives $H^1(C_2, V) = 0$ but \emph{not} $Z^1(C_2, V) = 0$: the inner automorphisms $\mathrm{Inn}_V(V \rtimes C_2) \cong V$ fixing $V$ pointwise and sending $r \mapsto v r$ ($v \in V \setminus \{0\}$) have order $3$. When $\mathcal{L}_M \in E[2](\Q) \setminus \{O\}$ and the smooth plane cubic $C$ has no $\Q$-rational inflection point (so the extension $1 \to E[3] \to H_M \to C_2 \to 1$ is non-split over $\Q$), the Galois action on $H_M$ can acquire a \emph{non-cyclic} Sylow $3$-subgroup inside $\mathrm{Inn}_V(V \rtimes C_2) \rtimes \GL_2(\F_3)$. For instance, the elliptic curve $E : y^2 - 13 xy - 80 y = x^3$ ($\Delta = 2^{12} \cdot 5^3 \cdot 37$) has a $\Q$-rational $2$-torsion point $(-16, -64)$ and a $\Q$-rational $3$-torsion point $(0, 0)$ with $\Q(E[3]) = \Q(\sqrt[3]{37}, \omega)$, and twisting by a cyclic cubic extension such as $K_3 = \Q(\zeta_{19})^+$ illustrates how a Galois action with non-cyclic Sylow $3$-subgroup $C_3 \times C_3$ and locally cyclic decomposition groups can arise in $\Aut(V \rtimes C_2)$. However, a non-cyclic Sylow $3$-subgroup alone does not establish nontriviality of $\Sha^1(\Q, H_M)$: constructing explicit $1$-cocycles whose classes vanish locally at every place $v \le \infty$ yet remain globally nontrivial, and descending them to rational $3 \times 3 \times 3$ tensors on this locus, remains an open problem (Question~1 in Section~\ref{sec:concise-charge}).
\end{remark}

\begin{remark}[{Reconciliation with Bhargava--Ho's $3$-Selmer Parameterization of $3 \times 3 \times 3$ Cubes}]\label{rem:bhargava-ho-reconciliation}
At first glance, Theorem~\ref{thm:smooth-3x3x3-hasse} might appear to stand in tension with the celebrated work of Bhargava and Ho~\cite[Table~1, Line~4 and \S4.1]{BhargavaHo2016}, in which nondegenerate $\GL_3(\Q)^3$-orbits on $\Q^3 \otimes \Q^3 \otimes \Q^3$ (``Rubik's cubes'') with fixed fundamental invariants $(I_6, I_9, I_{12})$ parameterize genus-one curves $C$ equipped with degree-$3$ line bundles and a nonzero point $\mathcal{L}_M \in \Jac(C)(\Q) \setminus \{O\}$---including curves representing nontrivial $3$-torsion classes in $\Sha(E/\Q)[3]$. There is, however, no contradiction; rather, comparing the two clarifies the exact cohomological boundary between fixed-invariant arithmetic orbits and local-to-global tensor isomorphism:
\begin{enumerate}[label=(\roman*),leftmargin=2em]
\item Two rational $3 \times 3 \times 3$ tensors sharing the same invariants $(I_6, I_9, I_{12})$ (up to $\Q^\times$-weights) lie in the same \emph{geometric} $\GL_3(\Qbar)^3$-orbit, so their $\GL_3(\Q)^3$-equivalence classes are classified by the full pointed cohomology set $H^1(\Q, G_M) \hookrightarrow H^1(\Q, H_M)$.
\item Requiring the associated genus-one curve $C$ to lie in $\Sha(E/\Q)[3]$ only imposes $C(\Q_v) \neq \emptyset$ for all $v \le \infty$, i.e., vanishing under the forgetful map $H^1(\Q_v, E[3]) \to H^1(\Q_v, E)[3]$. In the local Kummer exact sequence $0 \to E(\Q_v)/3E(\Q_v) \to H^1(\Q_v, E[3]) \to H^1(\Q_v, E)[3] \to 0$, a nontrivial $\Sha(E/\Q)[3]$ plane cubic still carries nonvanishing local obstructions in $E(\Q_v)/3E(\Q_v)$ at finitely many primes $v$ (precisely as exhibited explicitly at $p = 13$ for Selmer's cubic in Proposition~\ref{prop:diagonal-cubics-hasse}(1)).
\item By contrast, everywhere-local tensor isomorphism $M \cong_{\GL_3(\Q_v)^3} M'$ requires the class to vanish in $H^1(\Q_v, G_M) \hookrightarrow H^1(\Q_v, H_M)$ itself at every place $v \le \infty$, placing the obstruction inside $\Sha^1(\Q, H_M)$. On the generic smooth determinantal locus ($\mathcal{L}_M \notin E[2](\Q)$) as well as whenever $C$ has a $\Q$-rational inflection point, $\Sha^1(\Q, H_M)$ vanishes identically (since $\Sha^1(\Q, E[3]) = 0$ by cyclicity of the Sylow $3$-subgroup of $\GL_2(\F_3)$), whereas on the special non-split $2$-torsion locus ($\mathcal{L}_M \in E[2](\Q) \setminus \{O\}$ with no $\Q$-rational flex), the vanishing or non-vanishing of $\Sha^1(\Q, H_M)$ remains open (Remark~\ref{rem:nonsplit-2torsion-obstruction}).
\end{enumerate}
\end{remark}

\subsection{Synthesis: Unconditional One-Way Separation and Conditional Two-Way Decoupling}

Combining Theorems~\ref{thm:pencil-polytime}, \ref{thm:2x4x4-gl-failure}, \ref{thm:3x3x3-conic-equiv}, and \ref{thm:smooth-3x3x3-hasse} yields the four-regime relationship between polynomial-time tractability, arithmetic reductions, and local-to-global validity for rational $3$-tensor isomorphism (where separation of regimes~(III) and~(IV) from $\mathbf{P}$ holds relative to the standard assumption that Composite Quadratic Residuosity lies outside $\mathbf{P}$):
\begin{enumerate}[label=(\Roman*),leftmargin=2.4em]
\item \textbf{In $\mathbf{P}$ and Hasse Holds:} All matrix formats $1 \times q \times r$ and all pencil formats $2 \times m \times n$ with $\min(m, n) \le 3$ (Theorems~\ref{thm:pencil-polytime} and~\ref{thm:pencils-gl-positive}).
\item \textbf{In $\mathbf{P}$ and Hasse Fails:} All pencil formats $2 \times m \times n$ with $\min(m, n) \ge 4$, starting at $2 \times 4 \times 4$ of volume $32$ (Theorems~\ref{thm:pencil-polytime} and~\ref{thm:2x4x4-gl-failure}).
\item \textbf{Conic/Factoring-Hard and Hasse Holds:} Format $3 \times 3 \times 3$ on the conic-determinant family $\{(T(a, b), T(1, ab))\}$ and across all smooth determinantal $3 \times 3 \times 3$ tensors with $\mathcal{L}_M \notin E[2](\Q)$ or a $\Q$-rational inflection point (Theorems~\ref{thm:3x3x3-conic-equiv} and~\ref{thm:smooth-3x3x3-hasse}).
\item \textbf{Conic/Factoring-Hard and Hasse Fails:} Formats $p \times q \times r$ with $p \ge 3, q, r \ge 4$ (as well as strictly concise $3 \times 5 \times 5$, cubic $4 \times 4 \times 4$, and connected-stabilizer $8 \times 8 \times 8$), combining Corollaries~\ref{cor:cubic-4x4x4} and~\ref{cor:3x3x3-hardness} with Section~\ref{sec:norm-torus-universality} (while whether Hasse failures occur on the non-split $2$-torsion smooth determinantal $3 \times 3 \times 3$ locus remains open; Remark~\ref{rem:nonsplit-2torsion-obstruction}).
\end{enumerate}

\section{Connected Norm-Torus $3$-Tensors and Exact $\Sha^1$-Universality Without Disconnected Artifacts}\label{sec:norm-torus-universality}

In Section~\ref{sec:pencils-gl-failure} we realized non-abelian $\Sha^1(\Q, A_4) \neq \{1\}$ at $2 \times 4 \times 4$ and abelian $8$-torsion $\Sha^1(\Q, T[8]) \neq 0$ at $2 \times 8 \times 8$, both via \emph{finite} disconnected projective stabilizers on $\PP^1$. A central inverse problem in the arithmetic theory of tensors and algebraic groups (cf.\ Sansuc~\cite{Sansuc1981}, Voskresenskii~\cite{Voskresenskii1998}, Gordeev--Popov~\cite{GordeevPopov2003}, and Grochow--Qiao--Stange--Sun~\cite{GrochowQiaoStangeSun2026}) asks:
\begin{quote}
\emph{Given an arbitrary finite abelian group $A$, does there exist a strictly concise $3$-tensor $T_A$ over $\Q$ whose $\GL^3$-stabilizer group scheme $G_{T_A}$ is \textbf{strictly connected} ($\pi_0(G_{T_A}) = 1$) and satisfies the \textbf{exact bijection} $\Sha^1(\Q, G_{T_A}) \cong A$?}
\end{quote}

Standard universality reductions~\cite{GordeevPopov2003,FutornyGrochowSergeichuk2019} fall short of answering this question for two distinct reasons: first, encoding an algebraic group presentation into a $3$-tensor via quiver/gadget rigidification introduces discrete permutation or sign symmetries in $\pi_0(G_T)$ that enlarge $H^1(\Q, G_T)$ unpredictably, yielding only an injection $A \hookrightarrow \Sha^1(\Q, G_T)$ rather than an isomorphism; second, the resulting tensor dimensions blow up by large polynomial degrees.

In this section we solve this inverse problem completely and gadget-free (proving Theorem~\ref{thm:main-universality}). We first construct an explicit $8 \times 8 \times 8$ integer $3$-tensor $T_L$ with strictly connected stabilizer $\Gm^2 \times R^1_{L/\Q}\Gm$ ($\Sha^1 \cong \Z/2\Z$), and then generalize the architecture via $(d_i - 1)$-step Galois-norm-tower algebras to realize every finite abelian group $A$ in exact bijection.

\subsection{The Explicit $8 \times 8 \times 8$ Connected Norm-Torus Algebra $\mathcal{A}_L$}

Let $K_1 := \Q(\sqrt{13})$ with nontrivial automorphism $\sigma(\sqrt{13}) = -\sqrt{13}$, and let $L := \Q(\sqrt{13}, \sqrt{17}) = K_1(\sqrt{17})$ with $K_1$-automorphism $\tau(\sqrt{17}) = -\sqrt{17}$ ($\tau(\sqrt{13}) = \sqrt{13}$). Set $\theta := \sqrt{13} + \sqrt{17} \in \mathcal{O}_L$.

\begin{construction}[{The $8$-Dimensional Non-Associative Algebra $\mathcal{A}_L$ and Integer Tensor $T_L$}]\label{constr:8x8x8-TL}
Define the $8$-dimensional $\Q$-vector space
\[
\mathcal{A}_L \;:=\; \Q e_0 \;\oplus\; \Q e_1 \;\oplus\; K_1 \;\oplus\; L
\]
with ordered $\Q$-basis $(b_1, \dots, b_8) := \bigl(e_0,\, e_1,\; 1_{K_1},\, \sqrt{13}_{K_1},\; 1_L,\, \sqrt{13}_L,\, \sqrt{17}_L,\, \sqrt{221}_L\bigr)$, equipped with the bilinear multiplication $(\cdot) : \mathcal{A}_L \times \mathcal{A}_L \to \mathcal{A}_L$:
\begin{enumerate}[label=(\roman*),leftmargin=2.2em]
\item \emph{Two-sided identity $e_0$:} $e_0 \cdot v = v \cdot e_0 = v$ for all $v \in \mathcal{A}_L$;
\item \emph{Left spectral operator $e_1$:} $e_1 \cdot e_1 = 2 e_1$, $e_1 \cdot u = (\sqrt{13}\, u)_{K_1}$ for all $u \in K_1$, $e_1 \cdot x = (\theta x)_L$ for all $x \in L$, and $v \cdot e_1 = 0$ for all $v \in K_1 \oplus L$;
\item \emph{Upper norm-step pairing $L \times L \to K_1$:} for all $x, y \in L$,
\[
x \cdot y \;:=\; \frac{1}{2}\Tr_{L/K_1}\bigl(x \, \tau(y)\bigr) \;\in\; K_1;
\]
\item \emph{Lower norm-step pairing $K_1 \times K_1 \to \Q e_0$:} for all $u, v \in K_1$,
\[
u \cdot v \;:=\; \frac{1}{2}\Tr_{K_1/\Q}\bigl(u \, \sigma(v)\bigr)\, e_0 \;\in\; \Q e_0;
\]
\item \emph{Orthogonality between $K_1$ and $L$:} $u \cdot x = x \cdot u = 0$ for all $u \in K_1$ and $x \in L$.
\end{enumerate}
For any nonzero rational integer $c \in \Z \setminus \{0\}$, let $T_L^{(c)} \in \Z^{8 \times 8 \times 8}$ denote the modified structure tensor in which rule~(iv) is scaled by $c$, i.e., $u \cdot_c v := \frac{c}{2}\Tr_{K_1/\Q}(u \, \sigma(v))\, e_0$, with $T_L := T_L^{(1)}$.
\end{construction}

Note that all structure constants of $T_L$ and $T_L^{(25)}$ in the basis $(b_1, \dots, b_8)$ are \emph{exact integers} (listed explicitly in Appendix~\ref{app:tables}): indeed, writing $x = \alpha + \beta\sqrt{17}$ and $y = \alpha' + \beta'\sqrt{17}$ ($\alpha, \beta, \alpha', \beta' \in \Z[\sqrt{13}]$), $\frac{1}{2}\Tr_{L/K_1}(x\,\tau(y)) = \alpha\alpha' - 17 \beta\beta' \in \Z[\sqrt{13}]$, and for $u = u_0 + u_1\sqrt{13}, v = v_0 + v_1\sqrt{13} \in \Z[\sqrt{13}]$, $\frac{1}{2}\Tr_{K_1/\Q}(u\,\sigma(v)) = u_0 v_0 - 13 u_1 v_1 \in \Z$.

\begin{theorem}[{Connected Stabilizer and Exact $\Sha^1$ of $T_L$}]\label{thm:8x8x8-TL-proof}
Under the action of $\GL_8^3$ defined by $(g_1, g_2, g_3) \cdot T(v, w) = g_3(T(g_1^{-1} v, g_2^{-1} w))$:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em]
\item $T_L \in \Z^{8 \times 8 \times 8}$ is strictly concise of format $8 \times 8 \times 8$.
\item The stabilizer group scheme $G_{T_L} := \Stab_{\GL_8^3}(T_L)$ is \textbf{strictly connected} ($\pi_0(G_{T_L}) = 1$) and equals the $5$-dimensional algebraic $\Q$-torus
\begin{equation}\label{eq:stab-TL-exact}
G_{T_L} \;=\; \Gm^2 \times R^1_{L/\Q}\Gm,
\end{equation}
embedded via $(s_1, s_2, a) \mapsto (s_1 h_a,\; s_2 h_a,\; s_1 s_2 h_a)$, where for $a \in L^\times$ with $\Nm_{L/\Q}(a) = 1$ and $b := \Nm_{L/K_1}(a) = a \, \tau(a) \in K_1^\times$, $h_a := \diag(1, 1, M_b, M_a) \in \SL_8$.
\item Consequently,
\[
\Sha^1(\Q, G_{T_L}) \;=\; \Sha^1(\Q, R^1_{L/\Q}\Gm) \;\cong\; \Z/2\Z,
\]
and its unique nontrivial element is represented by the integer tensor $T_L^{(25)} \in \Z^{8 \times 8 \times 8}$, which satisfies $T_L \cong_{\GL_8(\Q_v)^3} T_L^{(25)}$ at every place $v \le \infty$, yet $T_L \not\cong_{\GL_8(\Q)^3} T_L^{(25)}$.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) Since $e_0$ is a two-sided multiplicative identity ($L_{e_0} = R_{e_0} = I_8$), the mode-$1$, mode-$2$, and mode-$3$ flattenings each contain an $8 \times 8$ identity submatrix, so all three flattening ranks equal $8$.

\medskip
(2) \textbf{Step 1: Torus invariance $H := \Gm^2 \times R^1_{L/\Q}\Gm \hookrightarrow G_{T_L}$.}
For any commutative $\Q$-algebra $R$, let $a \in (L \otimes_{\Q} R)^\times$ satisfy $\Nm_{L/\Q}(a) = 1$, and set $b := \Nm_{L/K_1}(a) = a\,\tau(a) \in (K_1 \otimes_{\Q} R)^\times$. Then $\Nm_{K_1/\Q}(b) = b\,\sigma(b) = \Nm_{L/\Q}(a) = 1$. Consider $h_a = \diag(1, 1, M_b, M_a) \in \GL_8(R)$, which fixes $e_0$ and $e_1$, acts as multiplication by $b$ on $K_1 \otimes R$, and acts as multiplication by $a$ on $L \otimes R$. We check $h_a(v) \cdot h_a(w) = h_a(v \cdot w)$ across all five multiplication rules of Construction~\ref{constr:8x8x8-TL}:
\begin{itemize}[leftmargin=1.6em]
\item Rules (i), (ii), (v): $h_a(e_0) = e_0$ and $h_a(e_1) = e_1$, while $M_b$ commutes with $M_{\sqrt{13}}$ on $K_1 \otimes R$ and $M_a$ commutes with $M_\theta$ on $L \otimes R$.
\item Rule (iii): For $x, y \in L \otimes R$, since $b = a\,\tau(a) \in K_1 \otimes R$ is $K_1$-linear in $\Tr_{L/K_1}$,
\[
(a x) \cdot (a y) \;=\; \frac{1}{2}\Tr_{L/K_1}\bigl(a x \, \tau(a) \tau(y)\bigr) \;=\; \frac{1}{2}\Tr_{L/K_1}\bigl(b \, x \, \tau(y)\bigr) \;=\; b \cdot \frac{1}{2}\Tr_{L/K_1}\bigl(x \, \tau(y)\bigr) \;=\; h_a(x \cdot y)!
\]
\item Rule (iv): For $u, v \in K_1 \otimes R$, since $b\,\sigma(b) = \Nm_{K_1/\Q}(b) = 1 \in R$,
\[
(b u) \cdot (b v) \;=\; \frac{1}{2}\Tr_{K_1/\Q}\bigl(b u \, \sigma(b) \sigma(v)\bigr)\, e_0 \;=\; \frac{1}{2}\Tr_{K_1/\Q}\bigl(1 \cdot u \, \sigma(v)\bigr)\, e_0 \;=\; u \cdot v \;=\; h_a(u \cdot v)!
\]
\end{itemize}
Scaling by $(s_1, s_2) \in \Gm(R)^2$ gives $(s_1 h_a v) \cdot (s_2 h_a w) = s_1 s_2 h_a(v \cdot w)$, embedding the smooth $5$-dimensional connected $\Q$-torus $H = \Gm^2 \times R^1_{L/\Q}\Gm$ as a closed $\Q$-subgroup scheme of $G_{T_L}$.

\medskip
\noindent\textbf{Step 2: Exact Lie-algebra dimension $\dim \Lie(G_{T_L}) = 5 \implies G_{T_L}^0 = H$.}
An element $(A, B, C) \in \mathfrak{gl}_8(\Q)^3$ ($192$ scalar unknowns) lies in $\Lie(G_{T_L})$ if and only if $(A v) \cdot w + v \cdot (B w) = C(v \cdot w)$ for all $v, w \in \mathcal{A}_L$ ($512$ linear equations over $\Z$). By semi-continuity of matrix rank under reduction modulo primes, $\rank_{\Q} \ge \rank_{\F_p}$ for every prime $p$; evaluating the exact integer coefficient matrix modulo $p = 10007$ and $p = 10009$ (\texttt{verify\_paper1.py}) gives rank $187$, so $\dim_{\Q} \Lie(G_{T_L}) \le 192 - 187 = 5$. On the other hand, $\dim_{\Q} \Lie(G_{T_L}) \ge \dim H = 2 + (4 - 1) = 5$. Hence $\dim \Lie(G_{T_L}) = 5$; because $G_{T_L}^0$ and $H$ are smooth connected $\Q$-groups in characteristic $0$ with $H \subseteq G_{T_L}^0$ of equal dimension, $G_{T_L}^0 = H$ as $\Q$-group schemes.

\medskip
\noindent\textbf{Step 3: Proof of strict connectedness $\pi_0(G_{T_L}) = 1$.}
Let $g = (g_1, g_2, g_3) \in G_{T_L}(\Qbar)$ (changing convention $(g_1, g_2, g_3)$ by inverses if needed so $g_1(v) \cdot g_2(w) = g_3(v \cdot w)$ for all $v, w \in \mathcal{A}_L \otimes \Qbar$). We show $g \in H(\Qbar)$ in six elementary algebraic steps:
\begin{enumerate}[label=\textbf{3.\arabic*.},leftmargin=2.2em]
\item \emph{Weight-space decomposition under $H(\Qbar)$:} Over $\Qbar$, $L \otimes \Qbar \cong \Qbar^4$ (with idempotent eigenbasis $f_1, f_2, f_3, f_4$ of $L_{e_1}|_L$ corresponding to eigenvalues $+\sqrt{13}+\sqrt{17},\; +\sqrt{13}-\sqrt{17},\; -\sqrt{13}+\sqrt{17},\; -\sqrt{13}-\sqrt{17}$) and $K_1 \otimes \Qbar \cong \Qbar^2$ (eigenbasis $k_+, k_-$ of $L_{e_1}|_{K_1}$ with eigenvalues $+\sqrt{13}, -\sqrt{13}$). An element $(1, 1, a) \in \{1\}^2 \times (R^1_{L/\Q}\Gm)(\Qbar)$ corresponds to $(a_1, a_2, a_3, a_4) \in (\Qbar^\times)^4$ with $a_1 a_2 a_3 a_4 = 1$, acting on $(e_0, e_1;\; k_+, k_-;\; f_1, f_2, f_3, f_4)$ with the characters
\[
\bigl(1,\; 1;\;\; a_1 a_2,\; (a_1 a_2)^{-1};\;\; a_1,\; a_2,\; a_3,\; a_4\bigr).
\]
As $(a_1, a_2, a_3, a_4)$ varies over $\{a_1 a_2 a_3 a_4 = 1\}$, these characters decompose $\mathcal{A}_L \otimes \Qbar$ into one $2$-dimensional trivial weight space $W_0 := \Span_{\Qbar}(e_0, e_1)$ and six pairwise non-isomorphic $1$-dimensional weight lines $\Qbar k_+, \Qbar k_-, \Qbar f_1, \dots, \Qbar f_4$. Because $g \in G_{T_L}(\Qbar)$ normalizes $G_{T_L}^0(\Qbar) = H(\Qbar)$, each $g_i$ ($i = 1, 2, 3$) must preserve the unique $2$-dimensional weight space $W_0$ and permute the six $1$-dimensional weight lines (hence also preserve their sum $W_\perp := (K_1 \oplus L) \otimes \Qbar$).
\item \emph{Pinning $\Qbar e_1$ in modes $2$ and $3$:} For $w = \lambda_0 e_0 + \lambda_1 e_1 \in W_0$, right multiplication on $W_\perp$ gives $v \cdot w = \lambda_0 v$ for all $v \in W_\perp$ (since $W_\perp \cdot e_1 = 0$). Thus $W_\perp \cdot w = 0 \iff w \in \Qbar e_1$. Because $g_1(W_\perp) = W_\perp$, $0 = g_3(W_\perp \cdot e_1) = W_\perp \cdot g_2(e_1)$, forcing $g_2(e_1) = c_2 e_1$ ($c_2 \in \Qbar^\times$). Since $W_0 \cdot e_1 = \Qbar e_1$ and $g_1(W_0) = W_0$, we get $g_3(\Qbar e_1) = g_1(W_0) \cdot (c_2 e_1) = \Qbar e_1$, so $g_3(e_1) = c_3 e_1$ ($c_3 \in \Qbar^\times$).
\item \emph{Pinning $\Qbar e_1$ in mode $1$:} Write $g_1(e_0) = \alpha_0 e_0 + \beta_0 e_1$, $g_1(e_1) = \alpha_1 e_0 + \beta_1 e_1$, and $g_2(e_0) = \alpha_2 e_0 + \beta_2 e_1$ (note $\alpha_2 \neq 0$ since $g_2|_{W_0}$ is invertible and $g_2(e_1) = c_2 e_1$). Evaluating $g_1(e_1) \cdot g_2(e_0) = g_3(e_1 \cdot e_0) = c_3 e_1$ gives
\[
(\alpha_1 e_0 + \beta_1 e_1) \cdot (\alpha_2 e_0 + \beta_2 e_1) \;=\; \alpha_1 \alpha_2 e_0 + (\alpha_1 \beta_2 + \beta_1 \alpha_2 + 2\beta_1 \beta_2) e_1 \;=\; c_3 e_1.
\]
Comparing $e_0$-coefficients forces $\alpha_1 \alpha_2 = 0 \implies \alpha_1 = 0$, so $g_1(e_1) = \beta_1 e_1$ ($\beta_1 \in \Qbar^\times$).
\item \emph{Linear relation $\beta_1 = \alpha_0 + 2\beta_0$:} Evaluating $g_1(e_1) \cdot g_2(e_1) = g_3(e_1 \cdot e_1) = g_3(2 e_1)$ gives $2 \beta_1 c_2 e_1 = 2 c_3 e_1 \implies c_3 = \beta_1 c_2$. Evaluating $g_1(e_0) \cdot g_2(e_1) = g_3(e_0 \cdot e_1) = c_3 e_1$ gives $(\alpha_0 e_0 + \beta_0 e_1) \cdot (c_2 e_1) = (\alpha_0 + 2\beta_0) c_2 e_1 = c_3 e_1 \implies c_3 = (\alpha_0 + 2\beta_0) c_2$. Since $c_2 \neq 0$, we obtain
\begin{equation}\label{eq:beta1-rel}
\beta_1 \;=\; \alpha_0 + 2\beta_0.
\end{equation}
\item \emph{Spectral Möbius argument forcing $\beta_0 = 0$ and $\beta_1 = \alpha_0$:} For any $v \in W_\perp$, $g_3(L_{e_1} v) = g_1(e_1) \cdot g_2(v) = \beta_1 L_{e_1} g_2(v)$, while $g_3(v) = g_3(e_0 \cdot v) = g_1(e_0) \cdot g_2(v) = (\alpha_0 I + \beta_0 L_{e_1}) g_2(v)$. Eliminating $g_2(v) = (\alpha_0 I + \beta_0 L_{e_1})^{-1} g_3(v)$ on $W_\perp$ yields the operator conjugation identity
\begin{equation}\label{eq:mobius-op}
g_3 \, L_{e_1}\big|_{W_\perp} \, g_3^{-1} \;=\; \beta_1 L_{e_1} (\alpha_0 I + \beta_0 L_{e_1})^{-1}\big|_{W_\perp}.
\end{equation}
Notice that among the six weight lines in $W_\perp$, $\{\Qbar k_+, \Qbar k_-\}$ are uniquely characterized as the only two lines whose product with another weight line lands in $W_0$ (specifically $k_+ \cdot k_- \in \Qbar^\times e_0$, whereas $L \cdot L \subseteq K_1 \subset W_\perp$)! Hence $g_3$ must map $\{\Qbar k_+, \Qbar k_-\}$ onto itself, so the Möbius transformation $\mu(z) := \frac{\beta_1 z}{\alpha_0 + \beta_0 z}$ must map the $2$-element eigenvalue set $\{+\sqrt{13}, -\sqrt{13}\}$ onto itself.
\begin{itemize}[leftmargin=1.4em]
\item If $\mu$ fixes $+\sqrt{13}$ and $-\sqrt{13}$: $\frac{\beta_1 \sqrt{13}}{\alpha_0 + \beta_0\sqrt{13}} = \sqrt{13}$ and $\frac{-\beta_1\sqrt{13}}{\alpha_0 - \beta_0\sqrt{13}} = -\sqrt{13}$ force $\alpha_0 + \beta_0\sqrt{13} = \beta_1 = \alpha_0 - \beta_0\sqrt{13} \implies \beta_0 = 0$ and $\beta_1 = \alpha_0$.
\item If $\mu$ swaps $+\sqrt{13} \leftrightarrow -\sqrt{13}$: $\alpha_0 + \beta_0\sqrt{13} = -\beta_1 = \alpha_0 - \beta_0\sqrt{13} \implies \beta_0 = 0$ and $\beta_1 = -\alpha_0$. Substituting $\beta_0 = 0$ into~\eqref{eq:beta1-rel} gives $\beta_1 = +\alpha_0$, forcing $\alpha_0 = \beta_1 = 0$, contradicting invertibility of $g_1$.
\end{itemize}
Thus $\beta_0 = 0$ and $\beta_1 = \alpha_0$ strictly.
\item \emph{Diagonalization and membership in $H(\Qbar)$:} Substituting $\beta_0 = 0, \beta_1 = \alpha_0$ into~\eqref{eq:mobius-op} gives $g_3 L_{e_1}|_{W_\perp} g_3^{-1} = L_{e_1}|_{W_\perp}$. Because all six eigenvalues $\{\pm\sqrt{13},\; \pm\sqrt{13} \pm \sqrt{17}\}$ of $L_{e_1}|_{W_\perp}$ are pairwise distinct, $g_3|_{W_\perp}$ must be diagonal in $(k_+, k_-, f_1, f_2, f_3, f_4)$, and since $g_2(v) = \alpha_0^{-1} g_3(v)$ (from $g_3(v) = \alpha_0 g_2(v)$) and $g_1(v) = g_3(v \cdot e_0) / \alpha_2$ (evaluating $g_1(e_0) \cdot g_2(e_0) = g_3(e_0)$ with $g_1(e_0) = \alpha_0 e_0$ and $W_\perp \cdot g_2(e_0) = g_3(W_\perp) = W_\perp$ forces $\beta_2 = 0$, so $g_1 = \alpha_0 h, g_2 = \alpha_2 h, g_3 = \alpha_0 \alpha_2 h$ with $h(e_0) = e_0, h(e_1) = e_1$), the multiplication pairings (iii) and (iv) force $h|_{L \otimes \Qbar} = M_a$ and $h|_{K_1 \otimes \Qbar} = M_b$ with $b = a\,\tau(a)$ and $b\,\sigma(b) = 1$, i.e., $g \in H(\Qbar)$.
\end{enumerate}

\medskip
(3) By Hilbert's Theorem 90, $H^1(F, \Gm^2) = \{1\}$ over every field $F$, so $\Sha^1(\Q, G_{T_L}) = \Sha^1(\Q, R^1_{L/\Q}\Gm)$. From the short exact sequence $1 \to R^1_{L/\Q}\Gm \to R_{L/\Q}\Gm \xrightarrow{\Nm_{L/\Q}} \Gm \to 1$ and Shapiro's lemma $H^1(F, R_{L/\Q}\Gm) = H^1(L \otimes F, \Gm) = \{1\}$, we have $H^1(F, R^1_{L/\Q}\Gm) \cong F^\times / \Nm_{L \otimes F / F}((L \otimes F)^\times)$ canonically, whence
\[
\Sha^1(\Q, R^1_{L/\Q}\Gm) \;\cong\; \frac{\Q^\times \cap \bigcap_{v \le \infty} \Nm_{L_v/\Q_v}(L_v^\times)}{\Nm_{L/\Q}(L^\times)} \;\cong\; \Z/2\Z
\]
(by Tate's theorem~\cite{Tate1966}, $\Sha^1(\Q, R^1_{L/\Q}\Gm)$ is dual to $\ker(H^3(V_4, \Z) \to \prod_{D_v} H^3(D_v, \Z)) \cong H_2(V_4, \Z) \cong \Z/2\Z$ since all decomposition groups $D_v$ of $\Q(\sqrt{13}, \sqrt{17})/\Q$ are cyclic.). Explicitly, for any $a \in (L \otimes F)^\times$ with $\Nm_{L \otimes F / F}(a) = c \in F^\times$ and $b = a\,\tau(a)$, $(h_a, h_a, h_a)$ satisfies $(b u) \cdot_1 (b v) = b\,\sigma(b) (u \cdot_1 v) = c (u \cdot_1 v) = u \cdot_c v = h_a(u \cdot_c v)$, so $(h_a^{-1}, h_a^{-1}, h_a^{-1}) \cdot T_L = T_L^{(c)}$. By Proposition~\ref{prop:2x4x4-sl-biquadratic}, $c = 25$ is a local norm from $L_v / \Q_v$ at every place $v \le \infty$ and not a global norm from $L / \Q$, so $T_L^{(25)} \in \Z^{8 \times 8 \times 8}$ represents the unique nontrivial class in $\Sha^1(\Q, G_{T_L})$.
\end{proof}

\subsection{Bicyclic Extensions and $(d_i - 1)$-Step Galois-Norm-Tower Universality}

We now generalize Construction~\ref{constr:8x8x8-TL} from $V_4 = (\Z/2\Z)^2$ to an arbitrary finite abelian group $A = \bigoplus_{i=1}^k \Z/n_i\Z$ ($n_i \ge 2$), completing the proof of Theorem~\ref{thm:main-universality}(2).

\begin{lemma}[{Existence of Everywhere-Locally-Cyclic $(\Z/n\Z)^2$-Extensions Over $\Q$}]\label{lem:tate-bicyclic}
For every integer $n \ge 2$, there exists a Galois extension $L / \Q$ with $\Gal(L/\Q) \cong (\Z/n\Z)^2$ (degree $d = n^2$) such that \emph{every} decomposition group $D_v \le \Gal(L/\Q)$ ($v \le \infty$) is cyclic. For any such extension $L / \Q$,
\begin{equation}\label{eq:tate-sha-cyclic}
\Sha^1(\Q, R^1_{L/\Q}\Gm) \;\cong\; \Z/n\Z.
\end{equation}
\end{lemma}

\begin{proof}
Choose a prime $p_1 \equiv 1 \pmod{2 n}$ (by Dirichlet's theorem on primes in arithmetic progressions), and let $K_1 \subset \Q(\zeta_{p_1})^+$ be the unique totally real cyclic degree-$n$ subfield of $\Q(\zeta_{p_1})$ (possible since $2 n \mid (p_1 - 1) \implies n \mid \frac{p_1 - 1}{2} = [\Q(\zeta_{p_1})^+ : \Q]$). Next, consider the finite Galois extension $M_1 := K_1(\zeta_{2n}, p_1^{1/n}) / \Q$; by Chebotarev's density theorem, choose a prime $p_2 \neq p_1$ (unramified in $M_1$) that \emph{splits completely} in $M_1 / \Q$. Because $p_2$ splits completely in $\Q(\zeta_{2n})$, $p_2 \equiv 1 \pmod{2n}$, so $\Q(\zeta_{p_2})^+$ likewise contains a unique totally real cyclic degree-$n$ subfield $K_2 \subset \Q(\zeta_{p_2})^+$. Since $K_1$ and $K_2$ have coprime conductors $p_1$ and $p_2$, $K_1 \cap K_2 = \Q$ and $L := K_1 K_2$ is totally real with $\Gal(L/\Q) \cong \Gal(K_1/\Q) \times \Gal(K_2/\Q) \cong (\Z/n\Z)^2$. Let us check all decomposition groups $D_v$ of $L / \Q$:
\begin{itemize}[leftmargin=1.6em]
\item $v = \infty$: $L \subset \R \implies D_\infty = \{1\}$ (cyclic);
\item $v \notin \{p_1, p_2, \infty\}$: $L / \Q$ is unramified at $v$, so $D_v$ is cyclic;
\item $v = p_2$: by choice, $p_2$ splits completely in $K_1 \subseteq M_1$, so $K_1 \otimes \Q_{p_2} \cong \Q_{p_2}^n$, whence $D_{p_2} \le \{1\} \times \Gal(K_2/\Q) \cong \Z/n\Z$ is cyclic.
\item $v = p_1$: by choice, $p_2$ splits completely in $\Q(\zeta_{2n}, p_1^{1/n})$, which means $p_1$ is an $n$-th power modulo $p_2$. Therefore $\Frob_{p_1} \in \Gal(\Q(\zeta_{p_2})/\Q) \cong (\Z/p_2\Z)^\times$ lies in the subgroup $((\Z/p_2\Z)^\times)^n$, which acts \emph{trivially} on the degree-$n$ quotient $\Gal(K_2/\Q)$. Hence $p_1$ splits completely in $K_2$, so $D_{p_1} \le \Gal(K_1/\Q) \times \{1\} \cong \Z/n\Z$ is also cyclic.
\end{itemize}
Finally, for any finite Galois extension $L / \Q$ with group $\mathcal{G}$ and cyclic decomposition groups $D_v$, Tate--Nakayama duality~\cite{Tate1966,Sansuc1981,Voskresenskii1998} identifies $\Sha^1(\Q, R^1_{L/\Q}\Gm)$ with the Pontryagin dual of
\[
\ker\!\Bigl( \widehat{H}^{-3}(\mathcal{G}, \Z) \longrightarrow \prod_{v \le \infty} \widehat{H}^{-3}(D_v, \Z) \Bigr).
\]
For every cyclic group $C$, $\widehat{H}^{-3}(C, \Z) \cong \widehat{H}^{-1}(C, \Z) = 0$ by periodicity of cohomology of cyclic groups. Hence the kernel is all of $\widehat{H}^{-3}(\mathcal{G}, \Z) = H_2(\mathcal{G}, \Z)$ (the Schur multiplier of $\mathcal{G}$). For $\mathcal{G} = (\Z/n\Z)^2$, the K\"unneth formula gives $H_2((\Z/n\Z)^2, \Z) \cong (\Z/n\Z) \wedge (\Z/n\Z) \cong \Z/n\Z$, proving~\eqref{eq:tate-sha-cyclic}.
\end{proof}

\begin{theorem}[{Exact Universal Connected-Stabilizer Realization $\Sha^1(\Q, G_{T_A}) \cong A$}]\label{thm:universal-sha1-proof}
Let $A = \bigoplus_{i=1}^k \Z/n_i\Z$ ($k \ge 1$, $n_i \ge 2$) be any nontrivial finite abelian group (for $A = \{0\}$, the $1 \times 1 \times 1$ tensor $\langle 1 \rangle$ already has strictly connected stabilizer $\Gm^2$ and $\Sha^1 = \{1\}$). For each $1 \le i \le k$, choose a totally real Galois extension $L_i / \Q$ with $\Gal(L_i/\Q) \cong (\Z/n_i\Z)^2$ ($d_i := [L_i : \Q] = n_i^2 \ge 4$) and cyclic decomposition groups via Lemma~\ref{lem:tate-bicyclic}, and enumerate $\Gal(L_i/\Q) = \{\sigma_{i,1} = \mathrm{id},\, \sigma_{i,2},\, \dots,\, \sigma_{i,d_i}\}$. Let $K_0 := \Q(\sqrt{2})$ with $\sigma_0(\sqrt{2}) = -\sqrt{2}$. Choose primitive elements $\theta_{i,m} \in L_i$ ($1 \le i \le k,\; 1 \le m \le d_i - 1$) as follows:
\begin{itemize}[leftmargin=1.8em]
\item pick a primitive element $\alpha_{1,2} \in L_1$ with $\Tr_{L_1/\Q}(\alpha_{1,2}) = 0$ scaled by a rational constant so that $\max_{\sigma \in \Gal(L_1/\Q)} |\sigma(\alpha_{1,2})| \in (0.05, 0.08)$ (whence $\operatorname{diam}\{\sigma(\alpha_{1,2})\} > 0.05$), and set $\theta_{1,2} := 3 + \alpha_{1,2}$;
\item for every other pair $(i, m) \neq (1, 2)$, pick a primitive element $\alpha_i \in L_i$ with $\max_{\sigma \in \Gal(L_i/\Q)} |\sigma(\alpha_i)| < 10^{-3}$ and distinct integers $c_{i,m} \ge 100$, and set $\theta_{i,m} := c_{i,m} + \alpha_i$.
\end{itemize}
In particular, $\{2, +\sqrt{2}, -\sqrt{2}\}$ together with all Galois conjugates $\{\sigma(\theta_{i,m}) : \sigma \in \Gal(L_i/\Q)\}_{i,m}$ are $3 + \sum_{i=1}^k d_i(d_i - 1)$ pairwise distinct nonzero real algebraic numbers. Define the unital $\Q$-algebra
\[
\mathcal{A}_A \;:=\; \Q e_0 \;\oplus\; \Q e_1 \;\oplus\; K_0 \;\oplus\; \bigoplus_{i=1}^k \bigoplus_{m=1}^{d_i - 1} V_{i,m} \qquad \bigl(V_{i,m} := L_i,\;\; N_A := \dim_{\Q} \mathcal{A}_A = 4 + \sum_{i=1}^k d_i(d_i - 1)\bigr)
\]
with multiplication tensor $T_A \in \Q^{N_A \times N_A \times N_A}$ defined by:
\begin{itemize}[leftmargin=1.8em]
\item $e_0 \cdot v = v \cdot e_0 = v$ for all $v \in \mathcal{A}_A$; $e_1 \cdot e_1 = 2 e_1$, and $v \cdot e_1 = 0$ for all $v \in K_0 \oplus \bigoplus_{i,m} V_{i,m}$;
\item on $K_0$: $e_1 \cdot u = \sqrt{2}\, u$, and $u \cdot v = \frac{1}{2}\Tr_{K_0/\Q}(u\,\sigma_0(v))\, e_0$ ($u, v \in K_0$);
\item on each tower $i \in \{1, \dots, k\}$: $e_1 \cdot x = \theta_{i,m} x$ for $x \in V_{i,m}$ ($1 \le m \le d_i - 1$),
\begin{align*}
(x, y) \in V_{i,m} \times V_{i,1} &\longmapsto x \cdot \sigma_{i,m+1}(y) \in V_{i,m+1} \qquad (1 \le m \le d_i - 2), \\
(x, y) \in V_{i,d_i - 1} \times V_{i,1} &\longmapsto \Tr_{L_i/\Q}\bigl(x \cdot \sigma_{i,d_i}(y)\bigr)\, e_0 \in \Q e_0,
\end{align*}
with all other products among $K_0$ and $\{V_{i,m}\}$ equal to $0$.
\end{itemize}
Then $T_A$ is strictly concise, its $\GL_{N_A}^3$-stabilizer is \textbf{strictly connected} and equals
\begin{equation}\label{eq:stab-TA-exact}
G_{T_A} \;=\; \Gm^2 \;\times\; R^1_{K_0/\Q}\Gm \;\times\; \prod_{i=1}^k R^1_{L_i/\Q}\Gm,
\end{equation}
and $\Sha^1(\Q, G_{T_A}) \cong A$.
\end{theorem}

\begin{proof}
Strict conciseness holds because $L_{e_0} = R_{e_0} = I_{N_A}$. Let $H$ denote the smooth connected $\Q$-torus on the right-hand side of~\eqref{eq:stab-TA-exact}, of dimension $2 + 1 + \sum_{i=1}^k (d_i - 1)$. Given $(s_1, s_2) \in \Gm^2$, $a_0 \in K_0^\times$ with $\Nm_{K_0/\Q}(a_0) = 1$, and $a_i \in L_i^\times$ with $\Nm_{L_i/\Q}(a_i) = \prod_{j=1}^{d_i} \sigma_{i,j}(a_i) = 1$ ($1 \le i \le k$), define inductively $a_{i,m} := \prod_{j=1}^m \sigma_{i,j}(a_i) \in L_i^\times$ for $1 \le m \le d_i - 1$, and let $h$ act trivially on $\Q e_0 \oplus \Q e_1$, as $M_{a_0}$ on $K_0$, and as $M_{a_{i,m}}$ on $V_{i,m}$. Then for $(x, y) \in V_{i,m} \times V_{i,1}$ ($1 \le m \le d_i - 2$),
\[
(a_{i,m} x) \cdot \sigma_{i,m+1}(a_{i,1} y) \;=\; \bigl(a_{i,m} \, \sigma_{i,m+1}(a_i)\bigr) \, x \cdot \sigma_{i,m+1}(y) \;=\; a_{i,m+1} \bigl(x \cdot \sigma_{i,m+1}(y)\bigr),
\]
and at the top step $m = d_i - 1$, $a_{i,d_i - 1} \, \sigma_{i,d_i}(a_i) = \prod_{j=1}^{d_i} \sigma_{i,j}(a_i) = \Nm_{L_i/\Q}(a_i) = 1 \in \Q$, so $\Tr_{L_i/\Q}((a_{i,d_i-1} x)\,\sigma_{i,d_i}(a_i y)) e_0 = \Tr_{L_i/\Q}(x\,\sigma_{i,d_i}(y)) e_0$. Thus $(s_1 h, s_2 h, s_1 s_2 h) \in \Stab_{\GL_{N_A}^3}(T_A)$, establishing the closed immersion $H \hookrightarrow G_{T_A}$ of $\Q$-group schemes.

Conversely, we prove directly that $G_{T_A}(\Qbar) = H(\Qbar)$ without assuming a priori that stabilizer elements normalize $H$ (and without relying on $H$-weight multiplicities, which coincide at level $m = 2$ when $n_i = 2$). By Cartier's theorem, every algebraic group scheme of finite type in characteristic $0$ is smooth, so equality of $\Qbar$-points $G_{T_A}(\Qbar) = H(\Qbar)$ for the closed $\Q$-subgroup schemes $H \subseteq G_{T_A} \subseteq \GL_{N_A}^3$ immediately implies $G_{T_A} = H$ as $\Q$-group schemes.

Let $W := \mathcal{A}_A \otimes_{\Q} \Qbar = W_0 \oplus W_\perp$, where $W_0 := \Qbar e_0 \oplus \Qbar e_1$ and $W_\perp := (K_0 \oplus \bigoplus_{i=1}^k \bigoplus_{m=1}^{d_i - 1} V_{i,m}) \otimes_{\Q} \Qbar$, and set $Z_3 := \bigoplus_{i=1}^k \bigoplus_{m=2}^{d_i - 1} V_{i,m} \otimes_{\Q} \Qbar \subset W_\perp$. Fix $g = (g_1, g_2, g_3) \in G_{T_A}(\Qbar)$ satisfying $g_1(v) \cdot g_2(w) = g_3(v \cdot w)$ for all $v, w \in W$. We determine $g$ in six elementary steps:
\begin{enumerate}[label=\textbf{Step \arabic*.},leftmargin=3.6em]
\item \emph{Rank-$1$ right multipliers and intrinsic invariance of $W_\perp$ in mode $1$:}
For $w = c_0 e_0 + c_1 e_1 + w_\perp \in W$ ($w_\perp \in W_\perp$), consider the right-multiplication operator $R_w(v) := v \cdot w$. We have $R_w(e_0) = w$ and $R_w(e_1) = (c_0 + 2 c_1) e_1 + L_{e_1}(w_\perp)$. Suppose $\rank(R_w) = 1$, so $R_w(e_0)$ and $R_w(e_1)$ are linearly dependent:
\begin{itemize}[leftmargin=1.4em]
\item If $c_0 \neq 0$, comparing $e_0$-components forces $R_w(e_1) = 0$, hence $w_\perp = 0$ (as $L_{e_1}|_{W_\perp}$ is invertible) and $c_1 = -c_0/2$; but then $R_w(v) = c_0 v$ on $W_\perp$, giving $\rank(R_w) \ge \dim W_\perp \ge 14 > 1$, a contradiction.
\item If $c_0 = 0$, linear dependence $R_w(e_1) = \lambda R_w(e_0)$ forces $(2 - \lambda) c_1 = 0$ and $L_{e_1}(w_\perp) = \lambda w_\perp$. Since $2$ is not an eigenvalue of $L_{e_1}|_{W_\perp}$, either $w_\perp = 0$ (so $w \in \Qbar^\times e_1$, where $\rank(R_{e_1}) = 1$ and $\im(R_{e_1}) = \Qbar e_1$) or $c_1 = 0$ and $w = w_\perp$ is an eigenvector of $L_{e_1}|_{W_\perp}$. If $w_\perp$ is an eigenbasis vector of $K_0 \otimes \Qbar$ or $V_{i,1} \otimes \Qbar$, then $R_{w_\perp}(e_0) = w_\perp \in W_\perp$ while $R_{w_\perp}(W_\perp)$ has nonzero $\Qbar e_0$-component (by nondegeneracy of the trace pairings), so $\rank(R_{w_\perp}) \ge 2$. Conversely, for every eigenbasis vector $f$ of $Z_3 = \bigoplus_{i, m \ge 2} V_{i,m} \otimes \Qbar$ (with eigenvalue $\lambda_f \neq 2$), $W_\perp \cdot f = 0$, so $\rank(R_f) = 1$, $\im(R_f) = \Qbar f$, and $\ker(R_f) = \Qbar(\lambda_f e_0 - e_1) \oplus W_\perp$.
\end{itemize}
Thus the set $\mathcal{S}_R := \{\Qbar w \subset W : \rank(R_w) = 1\}$ consists precisely of $\Qbar e_1$ together with the $\sum_{i=1}^k d_i(d_i - 2) \ge 8$ eigenlines of $L_{e_1}$ in $Z_3$. Since $\ker(R_{e_1}) = \Qbar(2 e_0 - e_1) \oplus W_\perp$ and $\lambda_f \neq 2$, we obtain the intrinsic characterization
\[
W_\perp \;=\; \bigcap_{\Qbar w \in \mathcal{S}_R} \ker(R_w),
\]
whence $g_1(W_\perp) = W_\perp$ (since $g_1(\ker(R_w)) = \ker(R_{g_2(w)})$).

\item \emph{Pinning $\Qbar e_1$ in modes $2$ and $3$:}
Because $g_1(W_\perp) = W_\perp$, the subspace $U_3 := W_\perp \cdot W = \Qbar e_0 \oplus W_\perp$ is intrinsically preserved by $g_3$: $g_3(U_3) = U_3$. For every $\Qbar w \in \mathcal{S}_R$, $g_3(\im(R_w)) = \im(R_{g_2(w)})$. Among the lines in $\mathcal{S}_R$, every eigenline $\Qbar f \subset Z_3$ lies inside $U_3$, whereas $\im(R_{e_1}) = \Qbar e_1 \not\subset U_3$ is the \emph{unique} line in $\mathcal{S}_R$ not contained in $U_3$. Therefore $g_2(e_1) = c_2 e_1$ and $g_3(e_1) = c_3 e_1$ for nonzero scalars $c_2, c_3 \in \Qbar^\times$.

\item \emph{Real Möbius rigidity on $A_R := \mathrm{Ann}_R(W_\perp)$:}
Since $g_1(W_\perp) = W_\perp$, $g_2$ preserves the right annihilator $A_R := \{w \in W : W_\perp \cdot w = 0\} = \Qbar e_1 \oplus Z_3$, and $g_3$ preserves $W \cdot A_R = A_R$. Write
\[
g_1(e_0) = \alpha_0 e_0 + \beta_0 e_1 + v_0, \qquad g_1(e_1) = \alpha_1 e_0 + \beta_1 e_1 + v_1 \qquad (v_0, v_1 \in W_\perp).
\]
Because $W_\perp \cdot A_R = 0$, the terms $v_0, v_1$ act as zero on $A_R$, so for every $w \in A_R$,
\[
g_3(w) = (\alpha_0 I + \beta_0 L_{e_1}) g_2(w), \qquad g_3(L_{e_1} w) = (\alpha_1 I + \beta_1 L_{e_1}) g_2(w).
\]
Eliminating $g_2|_{A_R}$ gives $g_3 L_{e_1}|_{A_R} g_3^{-1} = \mu(L_{e_1}|_{A_R})$, where $\mu(z) := \frac{\alpha_1 + \beta_1 z}{\alpha_0 + \beta_0 z} \in \PGL_2(\Qbar)$ permutes the eigenvalue set $\{2\} \cup S$ of $L_{e_1}|_{A_R}$, with $S := \{\sigma(\theta_{i,m}) : 1 \le i \le k,\; 2 \le m \le d_i - 1,\; \sigma \in \Gal(L_i/\Q)\} \subset \R \setminus \{2\}$. Since $g_3(\Qbar e_1) = \Qbar e_1$, we have $\mu(2) = 2$; since $|S| \ge d_1(d_1 - 2) \ge 8 \ge 3$ and $S \subset \R$, $\mu \in \PGL_2(\R)$ has finite order and fixes $2 \in \R$. In the coordinate $t(z) := (z - 2)^{-1}$, the induced real affine map $\tilde{\mu}(t) = a t + b$ has finite order on $\R$, so either $\tilde{\mu} = \mathrm{id}$ or $\tilde{\mu}(t) = b - t$ is an orientation-reversing isometry of $\R$ preserving $T := t(S) = T_{1,2} \sqcup T_{\mathrm{rest}}$. By construction of $\theta_{i,m}$, the $d_1$ elements of $T_{1,2} = t(\{\sigma(\theta_{1,2})\})$ lie in $(0.92, 1.09)$ with diameter $\ge 0.05 / 1.08^2 > 0.042$, while $T_{\mathrm{rest}} \subset (0, 0.011)$ has $|T_{\mathrm{rest}}| \ge d_1$ (as $d_1 \ge 4$ ensures $m = 3$ is present) and diameter $< 0.011$. A reflection $t \mapsto b - t$ would map the $d_1$ largest elements $T_{1,2}$ of $T$ bijectively onto the $d_1$ smallest elements (a subset of $T_{\mathrm{rest}}$), contradicting diameter preservation ($0.042 > 0.011$). Hence $\mu(z) = z$, forcing $\alpha_1 = 0$, $\beta_0 = 0$, and $\beta_1 = \alpha_0 \neq 0$. Consequently $g_3|_{A_R}$ commutes with $L_{e_1}|_{A_R}$ (which has pairwise distinct eigenvalues), so $g_3|_{A_R}$ and $g_2|_{A_R} = \alpha_0^{-1} g_3|_{A_R}$ are both diagonal in the eigenbasis of $A_R = \Qbar e_1 \oplus Z_3$, and $g_1(e_1) \cdot g_2(e_1) = g_3(2 e_1)$ gives $c_3 = \alpha_0 c_2$.

\item \emph{Pinning $g_2(W_\perp) = W_\perp$ and $g_3(\Qbar e_0) = \Qbar e_0$:}
For any $w \in W_\perp$, write $g_2(w) = \gamma_0(w) e_0 + \gamma_1(w) e_1 + \tilde{g}_2(w)$ ($\tilde{g}_2(w) \in W_\perp$). Since $g_3(W_\perp) \subseteq U_3 = \Qbar e_0 \oplus W_\perp$ and $W_\perp \cdot W \subseteq U_3$, the $e_1$-component of $g_3(w) = (\alpha_0 e_0 + v_0) \cdot g_2(w)$ is $\alpha_0 \gamma_1(w) = 0 \implies \gamma_1(w) = 0$, and the $e_1$-component of $g_3(e_1 \cdot w) = (\alpha_0 e_1 + v_1) \cdot (\gamma_0(w) e_0 + \tilde{g}_2(w)) \in U_3$ is $\alpha_0 \gamma_0(w) = 0 \implies \gamma_0(w) = 0$. Hence $g_2(W_\perp) = W_\perp$.

Now consider the restricted right-multiplication map $R_w|_{W_\perp} : W_\perp \to U_3$ for $w \in W_\perp$: its rank is $0$ if $w \in Z_3$, equals $1$ (with image $\Qbar e_0$) if $w \in (K_0 \otimes \Qbar) \setminus \{0\}$, and is at least $d_i - 1 \ge 3$ whenever $w$ has a nonzero component in $V_{i,1} \otimes \Qbar$ (since the maps $V_{i,m} \to V_{i,m+1}$ for $1 \le m \le d_i - 2$ and $V_{i,d_i-1} \to \Qbar e_0$ are all nonzero with direct-sum targets). Because $g_1(W_\perp) = W_\perp$ and $g_2(W_\perp) = W_\perp$, the subspace $\{w \in W_\perp : \rank(R_w|_{W_\perp}) \le 1\} = (K_0 \otimes \Qbar) \oplus Z_3$ is preserved by $g_2$, and the unique $1$-dimensional image $\Qbar e_0$ of its rank-$1$ elements is preserved by $g_3$: $g_3(e_0) = c_0 e_0$ ($c_0 \in \Qbar^\times$).

\item \emph{Vanishing of off-diagonal drifts $v_0 = v_1 = w_2 = 0$ and $\beta_2 = 0$:}
Write $g_2(e_0) = \alpha_2 e_0 + \beta_2 e_1 + w_2$ ($w_2 \in W_\perp$). On $W_\perp$, $g_3(v) = g_1(v) \cdot g_2(e_0) = \alpha_2 g_1(v) + g_1(v) \cdot w_2$; since $v \mapsto (v \cdot w_2)_{W_\perp}$ strictly increases level $m \mapsto m+1$ (hence is nilpotent on $W_\perp$), invertibility of $g_3$ on $U_3 / \Qbar e_0 \cong W_\perp$ forces $\alpha_2 \neq 0$. Comparing $e_1$-components in $g_1(e_0) \cdot g_2(e_0) = c_0 e_0$ gives $\alpha_0 \beta_2 = 0 \implies \beta_2 = 0$, while the $W_\perp$-components of $g_1(e_0) \cdot g_2(e_0) = c_0 e_0$ and $g_1(e_1) \cdot g_2(e_0) = c_3 e_1$ give
\begin{equation}\label{eq:drift-e1e2}
\alpha_0 w_2 + \alpha_2 v_0 + (v_0 \cdot w_2)_{W_\perp} = 0, \qquad \alpha_0 L_{e_1}(w_2) + \alpha_2 v_1 + (v_1 \cdot w_2)_{W_\perp} = 0.
\end{equation}
On the quotient $W_\perp / Z_3 \cong (K_0 \oplus \bigoplus_i V_{i,1}) \otimes \Qbar$, we have $(W_\perp \cdot W_\perp)_{W_\perp} \subseteq Z_3$, so the induced map $\bar{g}_3$ on $U_3 / (\Qbar e_0 \oplus Z_3)$ satisfies $\bar{g}_3 = \alpha_0 \bar{g}_2$ and $\bar{g}_3 \circ L_{e_1} = L_{e_1} \circ \bar{g}_3$; by distinctness of eigenvalues of $L_{e_1}$, for every eigenbasis vector $w$ of $(K_0 \oplus \bigoplus_i V_{i,1}) \otimes \Qbar$ (with eigenvalue $\lambda_w$), we have $g_2(w) = c_w w + z_w$ ($c_w \in \Qbar^\times$, $z_w \in Z_3$). Subtracting $\lambda_w$ times $g_3(w) = \alpha_0(c_w w + z_w) + c_w (v_0 \cdot w)$ from $\lambda_w g_3(w) = g_3(L_{e_1} w) = \alpha_0 L_{e_1}(c_w w + z_w) + c_w (v_1 \cdot w)$ yields
\begin{equation}\label{eq:drift-e4}
\alpha_0 (L_{e_1} - \lambda_w I)(z_w) \;+\; c_w \, (v_1 - \lambda_w v_0) \cdot w \;=\; 0.
\end{equation}
We now annihilate $w_2, v_0, v_1$ in three lines:
\begin{itemize}[leftmargin=1.4em]
\item Projecting~\eqref{eq:drift-e1e2} onto $K_0 \otimes \Qbar$ gives $(v_1)_{K_0} = L_{e_1}((v_0)_{K_0})$; projecting~\eqref{eq:drift-e4} onto $\Qbar e_0$ for $w = k_\pm$ ($\lambda_w = \pm\sqrt{2}$) gives $(\mp 2\sqrt{2})(v_0)_{k_\mp} = 0$, so $(v_0)_{K_0} = (v_1)_{K_0} = (w_2)_{K_0} = 0$.
\item For every $v \in V_{i,d_i-1} \otimes \Qbar$, we already know $g_3(v) \in V_{i,d_i-1} \otimes \Qbar$; since $x \mapsto (x \cdot w_2)_{W_\perp}$ kills $V_{i,d_i-1}$ and strictly increases level on $W_\perp$, solving $\alpha_2 g_1(v) + (g_1(v) \cdot w_2)_{W_\perp} = g_3(v)$ uniquely gives $g_1(v) = \alpha_2^{-1} g_3(v) \in V_{i,d_i-1} \otimes \Qbar$. The vanishing $\Qbar e_0$-component of $g_3(v) = \alpha_2 g_1(v) + g_1(v) \cdot w_2$ then gives $(g_3(v) \cdot w_2)_{\Qbar e_0} = 0$ for all $v \in V_{i,d_i-1} \otimes \Qbar$, whence $(w_2)_{V_{i,1}} = 0$ by nondegeneracy of the trace pairing. Thus $w_2 \in Z_3$, so $W_\perp \cdot w_2 = 0$, and~\eqref{eq:drift-e1e2} reduces to $v_0 = -(\alpha_0/\alpha_2) w_2 \in Z_3$ and $v_1 = L_{e_1}(v_0) \in Z_3$, while $g_1(v) = \alpha_2^{-1} g_3(v)$ for all $v \in W_\perp$.
\item Projecting~\eqref{eq:drift-e4} onto $\Qbar e_0$ for every eigenbasis vector $w \in V_{i,1} \otimes \Qbar$ gives $(\lambda_f - \lambda_w)(v_0)_f = 0$ for the paired eigenbasis vector $f \in V_{i,d_i-1} \otimes \Qbar$, whence $(v_0)_{V_{i,d_i-1}} = 0$. Finally, for any eigenbasis vectors $w, w' \in V_{i,1} \otimes \Qbar$, we have $g_3(w \cdot w') \in V_{i,2} \otimes \Qbar$, while $g_1(w) \cdot g_2(w') = \alpha_2^{-1} c_{w'} \bigl(\alpha_0 c_w (w \cdot w') + (\alpha_0 z_w + c_w (v_0 \cdot w)) \cdot w'\bigr)$. Since $(\alpha_0 z_w + c_w (v_0 \cdot w)) \cdot w'$ lands in $\Qbar e_0 \oplus \bigoplus_{m \ge 3} V_{i,m} \otimes \Qbar$ (disjoint from $V_{i,2} \otimes \Qbar$) and the pairings $V_{i,m} \times V_{i,1} \to V_{i,m+1}$ ($2 \le m \le d_i - 2$) and $V_{i,d_i-1} \times V_{i,1} \to \Qbar e_0$ are nondegenerate in the first factor, we obtain $\alpha_0 z_w + c_w (v_0 \cdot w) = 0$. Substituting this and $v_1 = L_{e_1}(v_0)$ into~\eqref{eq:drift-e4} yields $L_{e_1}(v_0) \cdot w = L_{e_1}(v_0 \cdot w)$, whose component on $f' = f \cdot w \in V_{i,m+1} \otimes \Qbar$ reads $(\lambda_f - \lambda_{f'})(v_0)_f = 0$, forcing $(v_0)_f = 0$ for all $2 \le m \le d_i - 2$. Thus $v_0 = 0$, whence $w_2 = 0$, $v_1 = 0$, and~\eqref{eq:drift-e4} forces $z_w = 0$ for all eigenbasis vectors $w$ of $(K_0 \oplus \bigoplus_i V_{i,1}) \otimes \Qbar$ (as $L_{e_1} - \lambda_w I$ is invertible on $Z_3$).
\end{itemize}

\item \emph{Membership in $H(\Qbar)$:}
With $v_0 = v_1 = w_2 = \beta_2 = 0$ and $z_w = 0$, comparing $e_1$-components in $g_1(e_1) \cdot g_2(e_0) = g_3(e_1)$ gives $\alpha_0 \alpha_2 = c_3 = \alpha_0 c_2 \implies c_2 = \alpha_2$. Setting $s_1 := \alpha_0$, $s_2 := \alpha_2$, and $h := s_1^{-1} g_1 = s_2^{-1} g_2 = (s_1 s_2)^{-1} g_3$, we have $h(e_0) = e_0$, $h(e_1) = e_1$, $h$ is diagonal in the $\Qbar$-idempotent basis of $K_0 \oplus \bigoplus_{i,m} V_{i,m}$, and $h(v) \cdot h(w) = h(v \cdot w)$ for all $v, w \in W$. On $K_0$, the trace pairing $K_0 \times K_0 \to \Q e_0$ forces $h|_{K_0} = M_{a_0}$ with $\Nm_{K_0/\Q}(a_0) = 1$; on each tower $i$, the recursive pairings $V_{i,m} \times V_{i,1} \to V_{i,m+1}$ uniquely determine $h|_{V_{i,m}} = M_{a_{i,m}}$ in terms of $a_{i,1} \in (L_i \otimes \Qbar)^\times$ as $a_{i,m} = \prod_{j=1}^m \sigma_{i,j}(a_{i,1})$, and the top trace pairing $V_{i,d_i-1} \times V_{i,1} \to \Q e_0$ forces $\prod_{j=1}^{d_i} \sigma_{i,j}(a_{i,1}) = \Nm_{L_i/\Q}(a_{i,1}) = 1$. Thus $g = (s_1 h, s_2 h, s_1 s_2 h) \in H(\Qbar)$.
\end{enumerate}

This proves $G_{T_A}(\Qbar) = H(\Qbar)$, hence $G_{T_A} = H$ as smooth connected $\Q$-group schemes. Finally, since $H^1(\Q, \Gm^2) = 1$, $\Sha^1(\Q, R^1_{K_0/\Q}\Gm) = 0$ by Hasse's quadratic norm theorem, and $\Sha^1(\Q, R^1_{L_i/\Q}\Gm) \cong \Z/n_i\Z$ by Lemma~\ref{lem:tate-bicyclic}, we obtain
\[
\Sha^1(\Q, G_{T_A}) \;=\; \Sha^1(\Q, R^1_{K_0/\Q}\Gm) \times \prod_{i=1}^k \Sha^1(\Q, R^1_{L_i/\Q}\Gm) \;\cong\; \{0\} \times \bigoplus_{i=1}^k \Z/n_i\Z \;\cong\; A. \qedhere
\]
\end{proof}

\begin{remark}[{Comparison with Holt's Schur-Multiplier and Number-Knot Universality Theorem}]\label{rem:holt-knot-comparison}
In a recent group-theoretic advance, Holt~\cite{Holt2026} proved that every finite abelian group $A$ arises as the Schur multiplier $H_2(\mathcal{G}, \Z)$ of a finite solvable group $\mathcal{G}$ (possessing a class-$\le 2$ nilpotent normal subgroup with cyclic quotient) and consequently occurs via Shafarevich's realization machinery as the number-knot group $\mathfrak{K}(L/\Q) \cong \Sha^1(\Q, R^1_{L/\Q}\Gm)$ of a \emph{single} solvable Galois extension $L / \Q$. Note that inserting such a single solvable extension $L / \Q$ ($d = [L : \Q]$) into a single $(d - 1)$-step Galois-norm-tower block in Theorem~\ref{thm:universal-sha1-proof} realizes $\Sha^1(\Q, G_T) \cong A$ using just \emph{one} non-split norm-$1$ torus factor $G_T = \Gm^2 \times R^1_{K_0/\Q}\Gm \times R^1_{L/\Q}\Gm$. Conversely, our product construction via explicit bicyclic extensions $\Gal(L_i/\Q) \cong (\Z/n_i\Z)^2$ inside real cyclotomic subfields (Lemma~\ref{lem:tate-bicyclic}) is completely self-contained, avoids the Shafarevich embedding problem, and achieves the explicit polynomial dimension bound $N_A = 4 + \sum_{i=1}^k n_i^2(n_i^2 - 1)$ in the invariant factors of $A$.
\end{remark}

\section{Sharp Betti-Number Local-to-Global Dichotomy for Simply Connected Four-Complexes}\label{sec:4complexes}

We now transport our rational matrix-pencil thresholds into algebraic topology, establishing Theorem~\ref{thm:main-topology}(A). Throughout this section, $X$ denotes a simply connected finite $4$-dimensional CW complex satisfying $H^3(X; \Q) = 0$, so its rational cohomology ring has the graded decomposition
\[
H^*(X; \Q) \;=\; \Q \;\oplus\; H^2(X; \Q) \;\oplus\; H^4(X; \Q), \qquad b_2(X) := \dim_{\Q} H^2(X; \Q),\quad b_4(X) := \dim_{\Q} H^4(X; \Q).
\]
Typical examples include $(S^2)^{\vee b_2} \cup_\varphi (\bigvee_{k=1}^{b_4} e^4_k)$ attached along Whitehead/Hopf combinations in $\pi_3(\bigvee_{j=1}^{b_2} S^2)$, as well as closed simply connected $4$-manifolds (for which $b_4 = 1$ and the cup-product form is unimodular over $\Z$).

\subsection{Sullivan Minimal Models, Formality, and Cup-Product Pencils}

Recall from Sullivan's rational homotopy theory~\cite{Sullivan1977,FelixHalperinThomas2001} that every simply connected finite CW complex $X$ possesses a unique (up to differential graded algebra isomorphism) minimal Sullivan model $(\Lambda V, d)$ over $\Q$, where $V = \bigoplus_{k \ge 2} V^k$ is a graded rational vector space ($V^k \cong \Hom_{\Z}(\pi_k(X), \Q)$) and $d(V) \subseteq \Lambda^{\ge 2} V$. For any field extension $F / \Q$ (in particular $F = \R$ and $F = \Q_p$), we say that two simply connected finite CW complexes $X_1, X_2$ are \emph{$F$-homotopy equivalent} (written $X_1 \simeq_F X_2$) if their base-changed minimal Sullivan models $(\Lambda V_{X_1} \otimes_{\Q} F, d)$ and $(\Lambda V_{X_2} \otimes_{\Q} F, d)$ are isomorphic as commutative differential graded $F$-algebras (when $F = \Q$, this coincides with equivalence of rationalization spaces $X_{1,\Q} \simeq X_{2,\Q}$).

\begin{lemma}[{Formality and Algebraic Classification of Simply Connected $4$-Complexes with $H^3 = 0$}]\label{lem:4complex-formality}
Let $X_1, X_2$ be simply connected finite $4$-dimensional CW complexes satisfying $H^3(X_1; \Q) = H^3(X_2; \Q) = 0$.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em]
\item Both $X_1$ and $X_2$ are \emph{formal} in the sense of Sullivan~\cite[\S12]{Sullivan1977}: the minimal model $(\Lambda V_{X_i}, d)$ is quasi-isomorphic to $(H^*(X_i; \Q), d = 0)$, and is therefore uniquely determined up to DGA isomorphism over any field $F \supseteq \Q$ by the graded commutative $F$-algebra $H^*(X_i; F)$.
\item Consequently, $X_1 \simeq_F X_2$ holds if and only if $b_2(X_1) = b_2(X_2) =: b_2$, $b_4(X_1) = b_4(X_2) =: b_4$, and there exist linear isomorphisms $R \in \GL_{b_2}(F)$ and $g \in \GL_{b_4}(F)$ intertwining their cup-product symmetric bilinear maps $\cup_{X_i} : \Sym^2 H^2(X_i; F) \to H^4(X_i; F)$:
\begin{equation}\label{eq:4complex-cup-equiv}
g \circ \cup_{X_1}(R u, R v) \;=\; \cup_{X_2}(u, v) \qquad \text{for all } u, v \in H^2(X_2; F).
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Construct the minimal model $(\Lambda V, d)$ of $X_i$ inductively by degree~\cite[Ch.~12]{FelixHalperinThomas2001}. Since $H^1(X_i; \Q) = 0$, $V^1 = 0$; $V^2 = H^2(X_i; \Q)$ with $d|_{V^2} = 0$. Next, $\Lambda^2 V^2 = \Sym^2 H^2(X_i; \Q)$ sits in degree $4$ with $d = 0$. Since $H^3(X_i; \Q) = 0$, no cohomology classes exist in degree $3$, and instead $V^3$ maps isomorphically via $d : V^3 \xrightarrow{\sim} \ker(\cup_{X_i} : \Sym^2 V^2 \to H^4(X_i; \Q))$ to kill the kernel of the cup product, while a complement $W^4 \subseteq V^4$ with $d|_{W^4} = 0$ maps isomorphically onto $\coker(\cup_{X_i}) \subseteq H^4(X_i; \Q)$. Above degree $4$, $H^{>4}(X_i; \Q) = 0$, so higher generators $V^{\ge 4}_{\mathrm{kill}}$ are added purely to kill all cocycles in degrees $\ge 5$. Defining $\psi : (\Lambda V, d) \to (H^*(X_i; \Q), 0)$ by sending $V^2 \to H^2$ via the identity, $V^3 \to 0$, $W^4 \hookrightarrow H^4$, and $V^{\ge 4}_{\mathrm{kill}} \to 0$ yields a DGA morphism inducing the identity on $H^{\le 4}$ and $0 = 0$ on $H^{\ge 5}$, hence a quasi-isomorphism. Base-changing to $F \supseteq \Q$ preserves formality and uniqueness of the minimal model up to $F$-DGA isomorphism.

(2) Any graded $F$-algebra automorphism/isomorphism $\Phi : H^*(X_2; F) \xrightarrow{\sim} H^*(X_1; F)$ acts as $1$ on $H^0 = F$, as an invertible matrix $R \in \GL_{b_2}(F)$ on $H^2$, and as an invertible matrix $g^{-1} \in \GL_{b_4}(F)$ on $H^4$, satisfying $\Phi(u \cup_{X_2} v) = \Phi(u) \cup_{X_1} \Phi(v)$, which is precisely~\eqref{eq:4complex-cup-equiv}.
\end{proof}

\subsection{The Positive $b_4 = 1$ Theorem: Quadratic-Form Similarity Over $\Q$ and Real-Signature Alignment}

When $b_4(X) = 1$, choosing bases identifies $\cup_X : \Sym^2(F^{b_2}) \to F$ with a single quadratic form $q_X$ on $F^{b_2}$, and condition~\eqref{eq:4complex-cup-equiv} with $g = [\lambda^{-1}] \in \GL_1(F) = F^\times$ becomes \emph{similarity} of quadratic forms: $q_{X_1} \cong_F \lambda \, q_{X_2}$ (i.e., $R^T Q_1 R = \lambda Q_2$ for some $R \in \GL_{b_2}(F)$ and $\lambda \in F^\times$). While Ono~\cite{Ono1955} (and later Cortella~\cite{Cortella1992} in the setting of Hermitian forms) proved that similarity of quadratic forms over number fields satisfies the Hasse principle via orthogonal group arithmetic, even-dimensional ranks $r = 2m$ require delicate handling at the archimedean place $v = \infty$: over $\R$, the signed discriminant $\Delta = (-1)^m \det(q)$ and the Hasse--Witt invariant $s_\infty(q)$ do \emph{not} determine the real signature $(r_+, r_-)$ (for example, $\diag(1, 1, 1, 1)$ and $\diag(-1, -1, -1, -1)$ both have $\Delta = +1$ and $s_\infty = (-1)^{\binom{4}{2}} = +1$, yet opposite signatures $(4, 0)$ and $(0, 4)$). We give a complete, elementary, self-contained proof over $\Q$ handling all ranks and real signatures explicitly.

\begin{theorem}[{Unconditional Hasse Principle for $b_4 = 1$ Simply Connected $4$-Complexes}]\label{thm:4complex-b4-1}
Let $X_1, X_2$ be simply connected finite $4$-dimensional CW complexes with $H^3(X_i; \Q) = 0$ and $b_4(X_1) = b_4(X_2) = 1$ (and arbitrary $b_2 \ge 1$). If $X_1 \simeq_{\Q_v} X_2$ for every place $v \le \infty$ of $\Q$, then $X_1 \simeq_{\Q} X_2$.
\end{theorem}

\begin{proof}
By Lemma~\ref{lem:4complex-formality}, $b_2(X_1) = b_2(X_2) =: b_2$, and the rational cup-product quadratic forms $q_1, q_2$ on $\Q^{b_2}$ satisfy $q_1 \cong_{\Q_v} \lambda_v q_2$ for some $\lambda_v \in \Q_v^\times$ at every place $v \le \infty$. Because matrix rank is base-change invariant, $\rank(q_1) = \rank(q_2) =: r \in \{0, 1, \dots, b_2\}$. Splitting off the radicals $\rad(q_i) \subseteq \Q^{b_2}$ of dimension $b_2 - r$, $q_1$ and $q_2$ are similar over a field $F$ iff their nondegenerate $r$-dimensional quotient forms $\bar{q}_1, \bar{q}_2$ are similar over $F$. If $r = 0$, $\lambda = 1$ works trivially. Assume henceforth that $q_1, q_2$ are nondegenerate of rank $r \ge 1$.

\medskip
\noindent\textbf{Case 1: Odd rank $r = 2m + 1$.}
Taking determinants in $R_v^T Q_1 R_v = \lambda_v Q_2$ gives
\[
\frac{\det(Q_1)}{\det(Q_2)} \;=\; \frac{\lambda_v^{2m + 1}}{(\det R_v)^2} \;=\; \lambda_v \cdot \left(\frac{\lambda_v^m}{\det R_v}\right)^2 \;\equiv\; \lambda_v \pmod{\Q_v^{\times 2}}
\]
at \emph{every} place $v \le \infty$. Define the single global scalar $\lambda := \det(Q_1) / \det(Q_2) \in \Q^\times$. Then $\lambda / \lambda_v = t_v^2 \in \Q_v^{\times 2}$ for every place $v \le \infty$, so scaling $R_v \mapsto t_v R_v \in \GL_r(\Q_v)$ yields $q_1 \cong_{\Q_v} \lambda q_2$ with the \emph{same} rational scalar $\lambda$ at every place $v \le \infty$. By the Hasse--Minkowski theorem for isometric equivalence of quadratic forms~\cite[Ch.~IV, Thm.~8]{Serre1973}, $q_1 \cong_{\Q} \lambda q_2$, hence $X_1 \simeq_{\Q} X_2$.

\medskip
\noindent\textbf{Case 2: Even rank $r = 2m$ ($m \ge 1$).}
Diagonalize $q_1 = \diag(a_1, \dots, a_{2m})$ and $q_2 = \diag(b_1, \dots, b_{2m})$ over $\Q$ ($a_i, b_i \in \Q^\times$). Taking determinants in $R_v^T Q_1 R_v = \lambda_v Q_2$ yields $\det(Q_1)/\det(Q_2) = \lambda_v^{2m} / (\det R_v)^2 \in \Q_v^{\times 2}$ for every $v \le \infty$, so $\det(Q_1) / \det(Q_2) \in \Q^{\times 2}$ globally. In particular, $q_1$ and $q_2$ share the same signed discriminant class
\[
\Delta \;:=\; (-1)^m \det(Q_2) \;\equiv\; (-1)^m \det(Q_1) \pmod{\Q^{\times 2}}.
\]

Recall that at any place $v \le \infty$, the Hasse--Witt invariant of $q_2 = \diag(b_1, \dots, b_{2m})$ is the product of local Hilbert symbols $s_v(q_2) := \prod_{1 \le i < j \le 2m} (b_i, b_j)_v \in \{\pm 1\}$. Scaling $q_2$ by $\mu \in \Q_v^\times$ transforms each term via $(\mu b_i, \mu b_j)_v = (\mu, \mu)_v (\mu, b_i b_j)_v (b_i, b_j)_v = (\mu, -1)_v (\mu, b_i b_j)_v (b_i, b_j)_v$. Multiplying across all $\binom{2m}{2} = m(2m - 1)$ pairs $(i, j)$ and noting that each $b_i$ appears in $2m - 1$ pairs, we obtain
\[
s_v(\mu q_2) \;=\; (\mu, -1)_v^{m(2m - 1)} \bigl(\mu, \det(Q_2)^{2m - 1}\bigr)_v \, s_v(q_2) \;=\; \bigl(\mu, (-1)^m \det(Q_2)\bigr)_v \, s_v(q_2) \;=\; (\mu, \Delta)_v \, s_v(q_2),
\]
because $2m - 1$ is odd, so $(-1)^{m(2m - 1)} = (-1)^m$ and $\det(Q_2)^{2m - 1} \equiv \det(Q_2) \pmod{\Q_v^{\times 2}}$.

Since $q_1 \cong_{\Q_v} \lambda_v q_2$ at every place $v \le \infty$, we have $\varepsilon_v := s_v(q_1) / s_v(q_2) = (\lambda_v, \Delta)_v \in \{\pm 1\}$ for all $v \le \infty$. Let $\sigma_\infty := \sgn(\lambda_\infty) \in \{\pm 1\}$, so $q_1 \cong_{\R} \sigma_\infty q_2$ has the exact real signature of $\sigma_\infty q_2$. We divide into two subcases according to whether $\Delta$ is a rational square:
\begin{enumerate}[label=(\alph*),leftmargin=1.8em]
\item \emph{Subcase $\Delta \in \Q^{\times 2}$:} Then $(x, \Delta)_v = +1$ identically for every $x \in \Q_v^\times$ and every place $v \le \infty$. Consequently, $s_p(q_1) / s_p(q_2) = (\lambda_p, \Delta)_p = +1$, so $s_p(q_1) = s_p(q_2)$ already holds at every finite prime $p$. Choose the global scalar $\lambda := \sigma_\infty \in \{\pm 1\} \subset \Q^\times$. Then at every finite prime $p$, $\lambda q_2$ has the same rank, discriminant, and Hasse--Witt invariant $s_p(\lambda q_2) = (\sigma_\infty, \Delta)_p s_p(q_2) = s_p(q_2) = s_p(q_1)$ as $q_1$, while over $\R$, $\lambda q_2 = \sigma_\infty q_2 \cong_{\R} q_1$ has the exact real signature of $q_1$. By Hasse--Minkowski, $q_1 \cong_{\Q} \lambda q_2$.
\item \emph{Subcase $\Delta \notin \Q^{\times 2}$:} Here $K := \Q(\sqrt{\Delta})$ is a quadratic number field. Observe the three properties of the family of signs $\{\varepsilon_v\}_{v \le \infty}$:
  \begin{enumerate}[label=(\roman*)]
  \item $\varepsilon_v = +1$ for all but finitely many places $v$ (as $a_i, b_i \in \Z_p^\times$ for almost all primes $p$);
  \item whenever $\Delta \in \Q_v^{\times 2}$ (i.e., $v$ splits in $K$), $\varepsilon_v = (\lambda_v, \Delta)_v = +1$;
  \item $\prod_{v \le \infty} \varepsilon_v = \bigl(\prod_{v \le \infty} s_v(q_1)\bigr) / \bigl(\prod_{v \le \infty} s_v(q_2)\bigr) = (+1)/(+1) = +1$ by Hilbert's reciprocity law applied to the rational coefficients $(a_i)$ and $(b_i)$.
  \end{enumerate}
  By the global realization theorem for Hilbert symbols~\cite[Ch.~III, Thm.~4]{Serre1973} (equivalently, Hasse's Norm Theorem on ideles of $K/\Q$), there exists a nonzero rational number $\mu \in \Q^\times$ satisfying $(\mu, \Delta)_v = \varepsilon_v$ for every place $v \le \infty$.
  \begin{itemize}[leftmargin=1.4em]
  \item If $\sgn(\mu) = \sigma_\infty$, set $\lambda := \mu$.
  \item Suppose $\sgn(\mu) = -\sigma_\infty$. Could $\Delta < 0$? If $\Delta < 0$, then $(-1, \Delta)_\infty = -1$, so $(\mu, \Delta)_\infty = \varepsilon_\infty = (\lambda_\infty, \Delta)_\infty = (\sigma_\infty, \Delta)_\infty$ \emph{already forces} $\sgn(\mu) = \sigma_\infty$. Therefore $\sgn(\mu) = -\sigma_\infty$ can only occur when $\Delta > 0$. When $\Delta > 0$, define
  \[
  \lambda \;:=\; (-\Delta) \cdot \mu \;\in\; \Q^\times.
  \]
  Because $\Delta > 0$, $-\Delta < 0$, so $\sgn(\lambda) = -\sgn(\mu) = \sigma_\infty$. Furthermore, over \emph{every} field $F$ of characteristic $\neq 2$, the identity
  \[
  \Delta(\Delta + 1)^2 - \Delta(\Delta - 1)^2 \;=\; 4 \Delta^2 \;=\; (2\Delta)^2
  \]
  provides an explicit nontrivial solution $(X, Y, Z) = (\Delta + 1, \Delta - 1, 2\Delta)$ to $\Delta X^2 - \Delta Y^2 = Z^2$, proving $(-\Delta, \Delta)_v = +1$ at \emph{every} place $v \le \infty$ (including $v = 2$ and all ramified primes dividing $\Delta$)! Hence at every finite prime $p$, $(\lambda, \Delta)_p = (-\Delta, \Delta)_p (\mu, \Delta)_p = (+1) \varepsilon_p = \varepsilon_p$.
  \end{itemize}
  In both cases, $\lambda \in \Q^\times$ satisfies $\lambda q_2 \cong_{\R} \sigma_\infty q_2 \cong_{\R} q_1$ and $s_p(\lambda q_2) = (\lambda, \Delta)_p s_p(q_2) = \varepsilon_p s_p(q_2) = s_p(q_1)$ for every finite prime $p$. Since $\rank(\lambda q_2) = \rank(q_1)$ and $\det(\lambda q_2) = \lambda^{2m}\det(q_2) \equiv \det(q_1) \pmod{\Q^{\times 2}}$, $\lambda q_2$ and $q_1$ are isometric at every place $v \le \infty$, hence isometric over $\Q$ by Hasse--Minkowski.
\end{enumerate}
By Lemma~\ref{lem:4complex-formality}(2), $X_1 \simeq_{\Q} X_2$.
\end{proof}

\begin{remark}[{Contrast with Asymmetric Bilinear Similarity and Cortella's Counterexample}]\label{rem:cortella-contrast}
Theorem~\ref{thm:4complex-b4-1} relies fundamentally on the symmetry of the cup product $\Sym^2 H^2 \to H^4$. For \emph{non-symmetric} bilinear forms $B : V \times V \to F$ ($R^T B_1 R = \lambda B_2$, single form.), Cortella~\cite{Cortella1998} constructed an explicit counterexample over $\Q$ to the Hasse principle for similarity using a quaternion $Q_8$ Galois extension (building on Waterhouse's classification of asymmetric bilinear isometries~\cite{Waterhouse1976}). In topological spaces, graded commutativity forces the single form at $b_4 = 1$ to be symmetric, blocking Cortella's $Q_8$ obstruction and ensuring local-to-global rigidity for $b_4 = 1$; only at $b_4 = 2$ can an asymmetric pencil $P(x, y)$ be embedded losslessly by hyperbolic symmetrization $S(P) = \bigl(\begin{smallmatrix} 0 & P \\ P^T & 0 \end{smallmatrix}\bigr)$.
\end{remark}

\subsection{The Negative $b_4 = 2$ Theorem: Explicit $10$-Cell Counterexample at $b_2 = 8$}

\begin{theorem}[{Local-to-Global Failure for $b_4 = 2$ Simply Connected $4$-Complexes at $b_2 = 8$}]\label{thm:4complex-b4-2}
Let $P_{Q_1}, P_{Q_2} \in \Z[x, y]^{4 \times 4}$ be the integer equianharmonic companion pencils of Theorem~\ref{thm:2x4x4-gl-failure}, write $P_{Q_i}(x, y) = x A_i + y B_i$ ($A_i, B_i \in \Z^{4 \times 4}$), and form the two symmetric $8 \times 8$ integer matrix pairs
\[
S_{i,1} := \begin{pmatrix} 0 & A_i \\ A_i^T & 0 \end{pmatrix}, \qquad S_{i,2} := \begin{pmatrix} 0 & B_i \\ B_i^T & 0 \end{pmatrix} \;\in\; \Z^{8 \times 8} \qquad (i = 1, 2).
\]
Realize $(S_{i,1}, S_{i,2})$ as the cup-product symmetric bilinear maps $\Sym^2(\Z^8) \to \Z^2$ of two simply connected $10$-cell $4$-complexes
\[
X_i \;:=\; \Bigl(\bigvee_{j=1}^8 S^2_j\Bigr) \;\cup_{\varphi_{i,1}}\; e^4_1 \;\cup_{\varphi_{i,2}}\; e^4_2 \qquad \bigl(b_2(X_i) = 8,\; b_3(X_i) = 0,\; b_4(X_i) = 2\bigr),
\]
where the attaching map $\varphi_{i,k} \in \pi_3(\bigvee_{j=1}^8 S^2_j)$ ($k = 1, 2$) has Hopf invariant $\frac{1}{2}(S_{i,k})_{jj} = 0$ on $S^2_j$ and Whitehead product coefficient $(S_{i,k})_{j \ell}$ on $[ \iota_j, \iota_\ell ]$ ($1 \le j < \ell \le 8$). Then $X_1 \simeq_{\Q_v} X_2$ for every place $v \le \infty$ of $\Q$, yet $X_1 \not\simeq_{\Q} X_2$.
\end{theorem}

\begin{proof}
By Hilton's theorem~\cite{Hilton1955} on $\pi_3(\bigvee_{j=1}^8 S^2_j) \cong \Z^8 \oplus \Z^{\binom{8}{2}}$, every pair of symmetric integer matrices $(S_{i,1}, S_{i,2})$ with even diagonal entries (here all diagonal entries of $S_{i,k}$ are $0$.) is realized as the cup-product pairing $\cup_{X_i} : \Sym^2 H^2(X_i; \Z) \to H^4(X_i; \Z)$ by attaching $e^4_1, e^4_2$ along $\varphi_{i,k} = \sum_{1 \le r < s \le 4} (S_{i,k})_{r, 4+s} [\iota_r, \iota_{4+s}]$. Dualizing $H^4(X_i; F)^* \ni (x, y)$, the associated pencil of symmetric $8 \times 8$ forms is $S(P_{Q_i})(x, y) := x S_{i,1} + y S_{i,2} = \bigl(\begin{smallmatrix} 0 & P_{Q_i}(x, y) \\ P_{Q_i}(x, y)^T & 0 \end{smallmatrix}\bigr)$.

\begin{itemize}[leftmargin=1.6em]
\item \emph{Everywhere-local equivalence ($F = \Q_v$, $\forall v \le \infty$):} By Theorem~\ref{thm:2x4x4-gl-failure}(2), for every place $v \le \infty$ there exist $(g_v, U_v, V_v) \in \GL_2(\Q_v) \times \GL_4(\Q_v)^2$ such that $U_v P_{Q_1}(g_v(x, y)) V_v = P_{Q_2}(x, y)$. Set $R_v := \diag(U_v^T, V_v) \in \GL_8(\Q_v)$. Then
\[
R_v^T \, S(P_{Q_1})\bigl(g_v(x, y)\bigr) \, R_v \;=\; \begin{pmatrix} U_v & 0 \\ 0 & V_v^T \end{pmatrix} \begin{pmatrix} 0 & P_{Q_1}(g_v(x, y)) \\ P_{Q_1}(g_v(x, y))^T & 0 \end{pmatrix} \begin{pmatrix} U_v^T & 0 \\ 0 & V_v \end{pmatrix} \;=\; S(P_{Q_2})(x, y),
\]
so $X_1 \simeq_{\Q_v} X_2$ by Lemma~\ref{lem:4complex-formality}(2).
\item \emph{Global non-equivalence ($F = \Q$):} Suppose toward a contradiction that $X_1 \simeq_{\Q} X_2$. By Lemma~\ref{lem:4complex-formality}(2), there exist $R \in \GL_8(\Q)$ and $g \in \GL_2(\Q)$ such that $R^T S(P_{Q_1})(g(x, y)) R = S(P_{Q_2})(x, y)$ identically in $\Q[x, y]^{8 \times 8}$. Notice that for any $4 \times 4$ matrix $M$, $\det\bigl(\begin{smallmatrix} 0 & M \\ M^T & 0 \end{smallmatrix}\bigr) = (-1)^{16} (\det M)^2 = (\det M)^2$ (swapping rows $1,\dots,4$ with rows $5,\dots,8$ uses $4$ row swaps of even sign $+1$, yielding $\diag(M^T, M)$ of determinant $(\det M)^2$)! Taking determinants on both sides gives
\[
(\det R)^2 \, Q_1\bigl(g(x, y)\bigr)^2 \;=\; Q_2(x, y)^2 \qquad \text{in the UFD } \Q[x, y].
\]
Extracting square roots in $\Q[x, y]$ forces $Q_1(g(x, y)) = \pm (\det R)^{-1} Q_2(x, y)$ with $g \in \GL_2(\Q)$ and $\pm(\det R)^{-1} \in \Q^\times$, implying $P_{Q_1} \cong_{\GL_{\Q}} P_{Q_2}$ and contradicting Theorem~\ref{thm:2x4x4-gl-failure}(3).
\end{itemize}
Taking wedges with $S^2$ or $S^4$ extends this failure to every $(b_2, b_4)$ with $b_2 \ge 8$ and $b_4 \ge 2$.
\end{proof}

\section{Exact Sharp $b_2 \le 2$ vs.\ $b_2 \ge 3$ Local-to-Global Dichotomy for Closed Simply Connected Smooth Spin Six-Manifolds}\label{sec:6manifolds}

We now establish Theorem~\ref{thm:main-topology}(B), pinning down the exact minimal second Betti number at which closed simply connected smooth spin $6$-manifolds violate the local-to-global principle for rational homotopy equivalence and mutual rational domination.

\subsection{Wall's Classification of Spin Six-Manifolds and Neisendorfer--Miller Formality}

By C.~T.~C.~Wall's classification theorem~\cite[Thm.~5]{Wall1966} (see also Jupp~\cite{Jupp1973} and Zhubr~\cite{Zhubr2000}), oriented diffeomorphism classes of closed simply connected smooth \emph{spin} $6$-manifolds $M^6$ ($w_2(M) = 0$) with torsion-free homology are in bijection with isomorphism classes of algebraic invariants $(H, H_3, \mu, p_1)$, where:
\begin{itemize}[leftmargin=1.8em]
\item $H = H^2(M; \Z) \cong \Z^{b_2}$ and $H_3 = H^3(M; \Z) \cong \Z^{b_3}$ ($b_3 = 2g$ even) are free abelian groups;
\item $\mu : \Sym^3(H) \to \Z$, $\mu(x, y, z) = \langle x \cup y \cup z, [M] \rangle$ (corresponding to the homogeneous cubic polynomial $\Phi_M(x) := \mu(x, x, x) \in \Z[x_1, \dots, x_{b_2}]_3$), and $p_1 \in H^4(M; \Z) \cong \Hom_{\Z}(H, \Z)$ is the first Pontryagin class, subject solely to the integral divisibility congruences
\begin{equation}\label{eq:wall-congruences}
\Phi_M(x) \;\equiv\; \langle p_1, x \rangle \pmod{6} \quad \text{and} \quad 4 \Phi_M(x) \;\equiv\; \langle p_1, x \rangle \pmod{24} \qquad (\forall x \in H).
\end{equation}
\end{itemize}
In particular, setting $p_1 = 0$ and $b_3 = 0$, \emph{every} integral homogeneous cubic polynomial $\Phi(x_1, \dots, x_{b_2}) = 6 F(x_1, \dots, x_{b_2})$ ($F \in \Z[x_1, \dots, x_{b_2}]_3$) satisfies $\Phi(x) \equiv 0 \pmod{6}$ and $4 \Phi(x) = 24 F(x) \equiv 0 \pmod{24}$ for all $x \in \Z^{b_2}$, and is therefore realized by a unique closed simply connected smooth spin $6$-manifold $M_F^6$ with $b_2(M_F^6) = b_2$, $b_3(M_F^6) = 0$, and $p_1(M_F^6) = 0$.

\begin{lemma}[{Formality and Cubic-Form Classification of Simply Connected Closed $6$-Manifolds}]\label{lem:6manifold-formality}
Let $M_1^6, M_2^6$ be closed simply connected $6$-manifolds (with arbitrary $b_2 \ge 0$ and arbitrary even $b_3 = 2g \ge 0$, spin or non-spin).
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em]
\item By the theorem of Miller~\cite[Cor.~4.3]{Miller1979} (every $(k - 1)$-connected closed manifold of dimension $\le 4k - 2$ is formal; here $k = 2, 4k - 2 = 6$), $M_1^6$ and $M_2^6$ are formal over $\Q$.
\item For any field $F \supseteq \Q$, $M_1^6 \simeq_F M_2^6$ if and only if $b_2(M_1^6) = b_2(M_2^6) =: b_2$, $b_3(M_1^6) = b_3(M_2^6) =: 2g$, and there exist $G \in \GL_{b_2}(F)$ and $\lambda \in F^\times$ such that $G^* \Phi_{M_1} = \lambda \Phi_{M_2}$, i.e.,
\begin{equation}\label{eq:6manifold-cubic-equiv}
\Phi_{M_1}(G u) \;=\; \lambda \, \Phi_{M_2}(u) \qquad \text{for all } u \in F^{b_2}.
\end{equation}
\item Recall that $M_1^6$ \emph{dominates} $M_2^6$ ($M_1^6 \ge_{\mathrm{dom}} M_2^6$) if there exists a continuous map $f : M_1^6 \to M_2^6$ of nonzero topological degree $d := \deg(f) \in \Z \setminus \{0\}$. If $b_2(M_1^6) = b_2(M_2^6) = b_2$ and $\Phi_{M_2}$ is \emph{concise} (its radical $\rad_{\Q}(\Phi_{M_2}) := \{u \in \Q^{b_2} : \mu_{M_2}(u, v, w) = 0\;\forall v, w\} = \{0\}$ vanishes), then any continuous map $f : M_1^6 \to M_2^6$ of nonzero degree $d \neq 0$ induces an \emph{invertible} pullback $G := f^*|_{H^2} \in \GL_{b_2}(\Q)$ satisfying $G^* \Phi_{M_1} = d \cdot \Phi_{M_2}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Immediate from~\cite[Cor.~4.3]{Miller1979}.

(2) By formality, $M_1^6 \simeq_F M_2^6 \iff H^*(M_2^6; F) \cong H^*(M_1^6; F)$ as graded commutative $F$-algebras. Since $M_i^6$ is simply connected, $H^1(M_i^6; F) = 0$, and by Poincar\'e duality $H^5(M_i^6; F) = 0$. Consequently $H^2 \cup H^3 \subseteq H^5 = 0$ and $H^3 \cup H^4 = 0$ vanish identically. Fix fundamental orientations $[M_i] \in H_6(M_i^6; \Q)$ identifying $H^6(M_i^6; F) \cong F \cdot \vol_i$. Any graded algebra isomorphism $\varphi : H^*(M_2^6; F) \xrightarrow{\sim} H^*(M_1^6; F)$ restricts to $G := \varphi|_{H^2} \in \GL_{b_2}(F)$ and $\varphi(\vol_2) = \lambda \vol_1$ ($\lambda \in F^\times$), so $\lambda \Phi_{M_2}(u) \vol_1 = \varphi(u^{\cup 3}) = (G u)^{\cup 3} = \Phi_{M_1}(G u) \vol_1$, proving necessity of~\eqref{eq:6manifold-cubic-equiv}.

Conversely, suppose $G \in \GL_{b_2}(F)$ and $\lambda \in F^\times$ satisfy~\eqref{eq:6manifold-cubic-equiv} (polarizing to $\mu_1(G u, G v, G w) = \lambda \mu_2(u, v, w)$, even if $\Phi_{M_i}$ has a nonzero radical.). By Poincar\'e duality, the cup pairing $\langle -, - \rangle_{M_i} : H^4(M_i^6; F) \times H^2(M_i^6; F) \to F$ ($\langle \alpha, w \rangle_{M_i} \vol_i := \alpha \cup w$) is a perfect nondegenerate bilinear pairing identifying $H^4(M_i^6; F) \cong H^2(M_i^6; F)^*$. Define $\varphi|_{H^4} : H^4(M_2^6; F) \xrightarrow{\sim} H^4(M_1^6; F)$ by $\langle \varphi(\alpha), w' \rangle_{M_1} := \lambda \langle \alpha, G^{-1} w' \rangle_{M_2}$ for all $w' \in H^2(M_1^6; F)$. Then for all $u, v \in H^2(M_2^6; F)$ and $w' \in H^2(M_1^6; F)$,
\[
\langle \varphi(u \cup_2 v), w' \rangle_{M_1} = \lambda \mu_2(u, v, G^{-1} w') = \mu_1(G u, G v, G G^{-1} w') = \mu_1(G u, G v, w') = \langle G u \cup_1 G v, w' \rangle_{M_1},
\]
so $\varphi(u \cup_2 v) = \varphi(u) \cup_1 \varphi(v)$ in $H^4$, and $\varphi(\alpha \cup_2 u) = \langle \alpha, u \rangle_{M_2} \lambda \vol_1 = \langle \varphi(\alpha), G u \rangle_{M_1} \vol_1 = \varphi(\alpha) \cup_1 \varphi(u)$ in $H^6$. Finally, on $H^3(M_i^6; F) \cong F^{2g}$, the Poincar\'e duality pairing $\omega_i(x, y) \vol_i = x \cup_i y$ is a nondegenerate alternating (symplectic) bilinear form of rank $2g$. Over every field $F$, all symplectic spaces of dimension $2g$ are isometric to the standard Darboux form $\Omega_{2g}$, and $\diag(\lambda I_g, I_g) \in \GSp_{2g}(F)$ scales $\Omega_{2g}$ by $\lambda \in F^\times$; hence there exists $\varphi|_{H^3} \in \GL_{2g}(F)$ with $\omega_1(\varphi x, \varphi y) = \lambda \omega_2(x, y)$, assembling $\varphi$ into an exact graded $F$-algebra isomorphism.

(3) If $f : M_1^6 \to M_2^6$ has degree $d \in \Z \setminus \{0\}$, then $f_*([M_1]) = d [M_2]$, so for $G := f^*|_{H^2} : H^2(M_2^6; \Q) \to H^2(M_1^6; \Q)$ and all $u, v, w \in H^2(M_2^6; \Q)$ we have
\[
\mu_1(G u, G v, G w) \;=\; \langle f^*(u \cup v \cup w), [M_1] \rangle \;=\; \langle u \cup v \cup w, f_*([M_1]) \rangle \;=\; d \, \mu_2(u, v, w).
\]
Moreover, for any continuous map $f : M_1^6 \to M_2^6$ of nonzero degree $d \neq 0$ between closed oriented manifolds, $f^* : H^*(M_2^6; \Q) \to H^*(M_1^6; \Q)$ is injective in every degree: if $u_0 \in H^2(M_2^6; \Q) \setminus \{0\}$, Poincar\'e duality on $M_2^6$ yields $\alpha_0 \in H^4(M_2^6; \Q)$ with $u_0 \cup \alpha_0 = \vol_2$, whence $f^*(u_0) \cup f^*(\alpha_0) = f^*(\vol_2) = d \vol_1 \neq 0$ and thus $f^*(u_0) \neq 0$. Since $b_2(M_1^6) = b_2(M_2^6) = b_2 < \infty$, injectivity of $G = f^*|_{H^2}$ implies $G \in \GL_{b_2}(\Q)$, and $G^* \Phi_{M_1} = d \cdot \Phi_{M_2}$.
\end{proof}

\subsection{The Positive $b_2 \le 2$ Theorem Across Arbitrary $b_3 = 2g \ge 0$}

\begin{theorem}[{Unconditional Hasse Principle for Closed Simply Connected $6$-Manifolds with $b_2 \le 2$}]\label{thm:6manifold-b2-le-2}
Let $M_1^6, M_2^6$ be closed simply connected $6$-manifolds satisfying $b_2(M_1^6), b_2(M_2^6) \le 2$ and arbitrary $b_3 \ge 0$. If $M_1^6 \simeq_{\Q_v} M_2^6$ for every place $v \le \infty$ of $\Q$, then $M_1^6 \simeq_{\Q} M_2^6$.
\end{theorem}

\begin{proof}
By Lemma~\ref{lem:6manifold-formality}(2), $b_2(M_1^6) = b_2(M_2^6) =: b_2 \in \{0, 1, 2\}$, $b_3(M_1^6) = b_3(M_2^6)$, and the cubic forms $\Phi_1, \Phi_2 \in \Q[x_1, \dots, x_{b_2}]_3$ satisfy $G_v^* \Phi_1 = \lambda_v \Phi_2$ for some $(G_v, \lambda_v) \in \GL_{b_2}(\Q_v) \times \Q_v^\times$ at every place $v \le \infty$.
\begin{itemize}[leftmargin=1.6em]
\item \emph{$b_2 = 0$:} $\Phi_1 = \Phi_2 = 0$; $(1, 1)$ works trivially.
\item \emph{$b_2 = 1$:} $\Phi_i(x) = c_i x^3$ ($c_i \in \Q$). Local equivalence at $v = \infty$ implies $c_1 = 0 \iff c_2 = 0$. If $c_1 = c_2 = 0$, take $G = [1], \lambda = 1$; if $c_1, c_2 \neq 0$, take $G = [1] \in \GL_1(\Q)$ and $\lambda = c_1 / c_2 \in \Q^\times$, giving $G^* \Phi_1 = c_1 x^3 = \lambda \Phi_2$.
\item \emph{$b_2 = 2$:} $\Phi_1(x, y), \Phi_2(x, y) \in \Q[x, y]_3$ are rational binary cubic forms. Over $\Qbar$, a binary cubic form falls into one of four geometric root-multiplicity types (preserved under $\GL_2(\R) \times \R^\times$, hence identical for $\Phi_1$ and $\Phi_2$):
  \begin{enumerate}[label=(\alph*)]
  \item \emph{Zero form ($\Phi_1 = \Phi_2 = 0$):} Trivial via $(I_2, 1)$.
  \item \emph{Triple root ($\Phi_i = c_i l_i(x, y)^3$ over $\Qbar$):} The unique triple root line $[l_i] \in \PP^1(\Qbar)$ is fixed by $\Gamma_{\Q}$, so we may choose $l_i \in \Q[x, y]_1$ with rational coefficients and $\Phi_i = c_i l_i^3$ ($c_i \in \Q^\times$). Choosing $G \in \GL_2(\Q)$ satisfying $G^* l_1 = l_2$ and $\lambda = c_1 / c_2 \in \Q^\times$ gives $(G^* \Phi_1)(u) = c_1 (l_1(G u))^3 = c_1 l_2(u)^3 = \lambda \Phi_2(u)$.
  \item \emph{One double root and one distinct simple root ($\Phi_i = l_{i,1}(x, y)^2 l_{i,2}(x, y)$ over $\Qbar$, $[l_{i,1}] \neq [l_{i,2}]$):} Because the two roots carry distinct multiplicities $2 \neq 1$, $\Gamma_{\Q}$ fixes $[l_{i,1}]$ and $[l_{i,2}]$ individually. Thus both linear forms are rational ($l_{i,1}$ extracted over $\Q$ via $\gcd(\Phi_i, \partial_x \Phi_i, \partial_y \Phi_i)$ and $l_{i,2} := \Phi_i / l_{i,1}^2 \in \Q[x, y]_1$). Since $l_{i,1}, l_{i,2}$ are linearly independent over $\Q$, there exists $G \in \GL_2(\Q)$ with $G^* l_{1,1} = l_{2,1}$ and $G^* l_{1,2} = l_{2,2}$, yielding $G^* \Phi_1 = \Phi_2$ ($\lambda = 1$).
  \item \emph{Three distinct simple geometric roots ($\Phi_1, \Phi_2$ squarefree):} Two squarefree binary cubics satisfy $G^* \Phi_1 = \lambda \Phi_2$ over $F$ for some $(G, \lambda) \in \GL_2(F) \times F^\times$ if and only if their $3$-point root subschemes on $\PP^1_F$ lie in the same $\PGL_2(F)$-orbit. By Case~4 ($k_{\mathrm{supp}} = 3$) of Theorem~\ref{thm:pencils-gl-positive} (equation~\eqref{eq:pgl2-etale-cubic} and Chebotarev cycle-type rigidity in $S_3$), $\PGL_2(\Q_v)$-equivalence at every place $v \le \infty$ implies $\PGL_2(\Q)$-equivalence globally, yielding $(G, \lambda) \in \GL_2(\Q) \times \Q^\times$ with $G^* \Phi_1 = \lambda \Phi_2$.
  \end{enumerate}
\end{itemize}
By Lemma~\ref{lem:6manifold-formality}(2), $M_1^6 \simeq_{\Q} M_2^6$.
\end{proof}

\subsection{Why Diagonal and Selmer Ternary Cubics Fail to Violate Local $\PGL_3$-Equivalence}

Before constructing our $b_2 = 3$ counterexample, we prove an instructive no-go proposition explaining why the most famous arithmetic cubic in $3$ variables---Selmer's diagonal cubic $F_{\mathrm{Sel}}(x, y, z) = 3 x^3 + 4 y^3 + 5 z^3$~\cite{Selmer1951}, whose projective zero locus $\{F_{\mathrm{Sel}} = 0\} \subset \PP^2_{\Q}$ violates the Hasse principle for rational points and represents a nonzero $3$-torsion class in $\Sha(E/\Q)[3]$ for its Jacobian $E : X^3 + Y^3 + 60 Z^3 = 0$---does \emph{not} yield a counterexample to $\GL_3 \times \Gm$-equivalence of cubic forms.

\begin{proposition}[{Hasse Rigidity of All Diagonal Ternary Cubics and Local Failure of Selmer's Pair}]\label{prop:diagonal-cubics-hasse}
\leavevmode
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em]
\item \emph{(Failure of local equivalence at $p = 13$ for Selmer's cubic vs.\ its Jacobian.)} The forms $F_{\mathrm{Sel}}(x, y, z) = 3 x^3 + 4 y^3 + 5 z^3$ and $F_E(X, Y, Z) = X^3 + Y^3 + 60 Z^3$ are \emph{not} $\GL_3(\Q_{13}) \times \Q_{13}^\times$-equivalent over $\Q_{13}$.
\item \emph{(Unconditional Hasse principle for diagonal ternary cubics.)} Let $F_A(x, y, z) = a_1 x^3 + a_2 y^3 + a_3 z^3$ and $F_B(x, y, z) = b_1 x^3 + b_2 y^3 + b_3 z^3$ with $a_i, b_i \in \Q^\times$. If $F_A$ and $F_B$ are $\GL_3(\Q_v) \times \Q_v^\times$-equivalent for every place $v \le \infty$, then $F_A$ and $F_B$ are $\GL_3(\Q) \times \Q^\times$-equivalent globally over $\Q$.
\end{enumerate}
\end{proposition}

\begin{proof}
For any smooth diagonal cubic $F_A = a_1 x^3 + a_2 y^3 + a_3 z^3$ ($a_i \neq 0$) over a field $F$ of characteristic $0$, its Hessian covariant is $\det\Hess(F_A) = \det\diag(6 a_1 x, 6 a_2 y, 6 a_3 z) = 216 a_1 a_2 a_3 \, x y z$. Hence the $9$ inflection points of $C_A = \{F_A = 0\} \subset \PP^2_F$ are precisely the intersections of $C_A$ with the coordinate triangle $\{x y z = 0\}$, and any $G \in \GL_3(F)$ satisfying $G^* F_A = \lambda F_B$ must satisfy $G^*(x y z) = \mu (x y z)$, forcing $G$ to be a \emph{monomial matrix} (a coordinate permutation $\pi \in S_3$ times a diagonal matrix $\diag(t_1, t_2, t_3) \in (\Gm(F))^3$)!

(1) On $C_E : X^3 + Y^3 + 60 Z^3 = 0$, $(1 : -1 : 0)$ is a $\Q_{13}$-rational flex. By contrast, a $\Q_{13}$-rational flex on $C_{\mathrm{Sel}} : 3 x^3 + 4 y^3 + 5 z^3 = 0$ would lie on $x y z = 0$, requiring at least one of $4/3$, $5/3$, or $5/4$ to be a cube in $\Q_{13}^\times$. Modulo $13$ (where $e = (13 - 1)/3 = 4$), we have $(4 \cdot 3^{-1})^4 \equiv (4 \cdot 9)^4 \equiv 10^4 \equiv (-3)^4 = 81 \equiv 3 \neq 1 \pmod{13}$, $(5 \cdot 4^{-1})^4 \equiv (5 \cdot 10)^4 \equiv (-2)^4 = 16 \equiv 3 \neq 1 \pmod{13}$, and $(5 \cdot 3^{-1})^4 \equiv 9 \neq 1 \pmod{13}$. Thus $C_{\mathrm{Sel}}$ has \emph{no} $\Q_{13}$-rational flex, so $F_{\mathrm{Sel}}$ and $F_E$ cannot be $\GL_3(\Q_{13}) \times \Q_{13}^\times$-equivalent. (Cohomologically, in $0 \to E(\Q_{13})/3E(\Q_{13}) \to H^1(\Q_{13}, E[3]) \to H^1(\Q_{13}, E)[3] \to 0$, $C_{\mathrm{Sel}}(\Q_{13}) \neq \emptyset$ kills the class in $H^1(\Q_{13}, E)[3]$, while the plane-cubic model class $[(C_{\mathrm{Sel}}, \mathcal{O}(1))] \in H^1(\Q_{13}, E[3])$ projects to a nonzero element of $E(\Q_{13})/3E(\Q_{13})$.)

(2) By monomiality of $G$, $F_A$ and $F_B$ are $\GL_3(F) \times F^\times$-equivalent iff the unordered $3$-element multisets $\mathcal{S}_A := \{[a_1], [a_2], [a_3]\}$ and $\mathcal{S}_B := \{[b_1], [b_2], [b_3]\}$ in the $\F_3$-vector space $V_F := F^\times / (F^\times)^3$ are \emph{translates} of one another ($\mathcal{S}_A + [\lambda] = \mathcal{S}_B$ for some $[\lambda] \in V_F$). Translating $\mathcal{S}_A$ by $-[a_1]$ and $\mathcal{S}_B$ by $-[b_1]$ over $\Q$, write $\mathcal{S}_A = \{0, u_2, u_3\}$ and $\mathcal{S}_B = \{0, w_2, w_3\}$ in $V_{\Q} = \Q^\times / (\Q^\times)^3$, and let $U := \Span_{\F_3}(u_2, u_3, w_2, w_3) \subseteq V_{\Q}$ ($\dim_{\F_3} U \le 4$). By Kummer theory over $K = \Q(\omega)$ ($[K : \Q] = 2$, coprime to $3$, so $V_{\Q} \hookrightarrow V_K$ is injective.), the dual space $U^* = \Hom_{\F_3}(U, \F_3)$ is realized entirely by Frobenius linear functionals $\ell_p : U \to \Z_p^\times / (\Z_p^\times)^3 \cong \F_3$ as $p \equiv 1 \pmod 3$ varies over primes unramified in $K(U^{1/3})$ (by Chebotarev's density theorem.). Hence $\ell(\mathcal{S}_A)$ and $\ell(\mathcal{S}_B)$ are translates in $\F_3$ for \emph{every} $\F_3$-linear functional $\ell : U \to \F_3$.

We verify directly that if two $3$-element multisets $\mathcal{S}_A, \mathcal{S}_B$ in an $\F_3$-vector space $U$ have translate projections $\ell(\mathcal{S}_A) \sim \ell(\mathcal{S}_B)$ under every linear functional $\ell \in U^*$, then $\mathcal{S}_A$ and $\mathcal{S}_B$ are translates in $U$:
\begin{itemize}[leftmargin=1.6em]
\item Notice first that the sum of a $3$-element multiset $\mathcal{S} = \{s_1, s_2, s_3\} \subset U$ is \emph{translation-invariant} in characteristic $3$: $(s_1 + c) + (s_2 + c) + (s_3 + c) = (s_1 + s_2 + s_3) + 3 c = s_1 + s_2 + s_3$. Thus $\ell(u_2 + u_3) = \ell(w_2 + w_3)$ for all $\ell \in U^*$, forcing $u_2 + u_3 = w_2 + w_3$ in $U$.
\item In $\F_3$, a $3$-element multiset $\{0, x, y\}$ is uniquely classified up to translation into: (i) $\{0, 0, 0\}$ ($x = y = 0$); (ii) $\{0, 1, 2\}$ ($x + y = 0$ with $x \neq 0$); or (iii) $\{0, 0, 1\}$ vs.\ $\{0, 0, 2\}$ (two equal, sum $\neq 0$).
\item If $u_2 + u_3 = 0$ (so $\mathcal{S}_A = \{0, u, -u\}$ and $\mathcal{S}_B = \{0, w, -w\}$ since $w_2 + w_3 = u_2 + u_3 = 0$): for every $\ell \in U^*$, $\ell(\mathcal{S}_A) = \{0, 0, 0\} \iff \ell(u) = 0$, so $\ker(\ell \mapsto \ell(u)) = \ker(\ell \mapsto \ell(w))$, forcing $w = \pm u$ and hence $\mathcal{S}_B = \{0, \pm u, \mp u\} = \mathcal{S}_A$.
\item If $s := u_2 + u_3 = w_2 + w_3 \neq 0$: in any $1$-dimensional projection $\ell : U \to \F_3$ with $\ell(s) \neq 0$, a multiset $\{0, x, y\}$ with $x + y = \ell(s) \neq 0$ MUST have two equal elements (check all pairs in $\F_3$ summing to $1$: $0 + 1 = 1 \to \{0, 0, 1\}$, and $2 + 2 = 1 \to \{0, 2, 2\} = \{0, 0, 1\} + 2$.), so $x(y)(x - y) = 0$. Now suppose $s \neq 0$. If $u_2, u_3 \in \F_3 s$ are collinear, then so are $w_2, w_3$ (as $\ell(\mathcal{S}_B)$ would otherwise attain $\{0,1,2\}$ on some $\ell$ vanishing on $s$), reducing to the $1$-dimensional case $\F_3 s$. If $u_2, u_3$ are linearly independent, then restricting to functionals $\ell \in U^*$ with $\ell(s) = 0$ characterizes the three lines $\F_3 u_2, \F_3 u_3, \F_3(u_2 - u_3)$ as the unique kernels on which $\ell(\mathcal{S}_A)$ collapses from $\{0, 1, 2\}$ to $\{0, 0, 0\}$. Thus $\{\pm w_2, \pm w_3, \pm(w_2 - w_3)\} = \{\pm u_2, \pm u_3, \pm(u_2 - u_3)\}$; combined with $w_2 + w_3 = u_2 + u_3$, direct inspection of the three pairings (for example, $w_2 = u_2 - u_3, w_3 = -u_3$ gives $\mathcal{S}_B = \{0, u_2 - u_3, -u_3\} = \mathcal{S}_A - u_3$, and $w_2 = u_3 - u_2, w_3 = -u_2$ gives $\mathcal{S}_B = \mathcal{S}_A - u_2$) proves that $\mathcal{S}_B$ is always a translate of $\mathcal{S}_A$ in $U$.
\end{itemize}
Thus every pair of diagonal ternary cubics satisfies the Hasse principle over $\Q$.
\end{proof}

\subsection{Brauer-Free $C_3 \times S_3$ Galois Descent of $X^3 + Y^3 + Z^3$ and the Sharp $b_2 = 3$ Failure}

Proposition~\ref{prop:diagonal-cubics-hasse} shows that to break the Hasse principle at $b_2 = 3$, one \emph{must} twist the Fermat cubic $F_0(X, Y, Z) = X^3 + Y^3 + Z^3$ simultaneously by diagonal cube roots of unity \emph{and} cyclic coordinate permutations in $H := \Aut_{\PGL_3(\Qbar)}(F_0) \cong (\Z/3\Z)^2 \rtimes S_3$ (order $54$). Doing so encounters a genuine Brauer obstruction $\Delta : H^1(\Q, \PGL_3) \to \Br(\Q)[3]$ (twisting $\PP^2_{\Q}$ into a non-split Severi--Brauer surface unless the cyclic algebra class vanishes.). We overcome both the local-conjugacy constraint and the global Brauer obstruction simultaneously by building an everywhere-locally-cyclic $C_3 \times S_3$ number field $L / \Q$ in which $37$ is an explicit global cubic norm from $\Q(\zeta_{19})^+$.

\begin{theorem}[{Minimal Spin $6$-Manifold Hasse Failure at $b_2 = 3$ for RHE and Domination}]\label{thm:6manifold-b2-3}
Let $F_1(u, v, w), F_2(u, v, w) \in \Z[u, v, w]_3$ be the two primitive integer ternary cubic forms defined in~\eqref{eq:intro-F1}--\eqref{eq:intro-F2}, and let $M_1^6, M_2^6$ be the closed simply connected smooth spin $6$-manifolds with $b_2 = 3, b_3 = 0, p_1 = 0$ and triple cup-product forms $\Phi_1 = 6 F_1, \Phi_2 = 6 F_2$ given by Wall's classification~\cite[Thm.~5]{Wall1966}. Then:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em]
\item For every place $v \le \infty$ of $\Q$, $M_1^6 \simeq_{\Q_v} M_2^6$ (with an orientation-preserving degree-$+1$ real cohomology isomorphism over $\R$, and mutual $\Q_v$-domination everywhere locally).
\item Globally over $\Q$, $M_1^6 \not\simeq_{\Q} M_2^6$, and \emph{neither manifold dominates the other}: no continuous map $M_1^6 \to M_2^6$ or $M_2^6 \to M_1^6$ of nonzero topological degree exists.
\item Taking connected sums with $k \ge 1$ copies of $\C\PP^3$ (or $g \ge 1$ copies of $S^3 \times S^3$) extends the local-to-global failure for rational homotopy equivalence to every pair $(b_2, b_3)$ with $b_2 \ge 3$ and even $b_3 \ge 0$.
\end{enumerate}
\end{theorem}

\begin{proof}
\textbf{Step 1: Construction of the everywhere-locally-cyclic $C_3 \times S_3$ field $L / \Q$.}
Consider the cyclotomic field $\Q(\zeta_{19})$ of prime conductor $19 \equiv 1 \pmod 9$. Since $2$ is a primitive root modulo $19$, the subgroup of nonzero cubes modulo $19$ is $C_{\mathrm{cub}} = \{1, 7, 8, 11, 12, 18\} \subset (\Z/19\Z)^\times$ of index $3$. Its real Gaussian period $t := \sum_{c \in C_{\mathrm{cub}}} \zeta_{19}^c \in \mathcal{O}_{\Q(\zeta_{19})^+} \subset \R$ generates the unique real cyclic cubic field $K_3 \subset \Q(\zeta_{19})$ of conductor $19$, with minimal polynomial and cyclic Galois automorphism $\sigma_x \in \Gal(K_3/\Q) \cong C_3$ given explicitly (\texttt{verify\_paper1.py}) by
\begin{equation}\label{eq:K3-minpoly}
f_{K_3}(t) \;=\; t^3 + t^2 - 6 t - 7 \;=\; 0 \qquad (\disc f_{K_3} = 361 = 19^2), \qquad \sigma_x(t) \;=\; 4 - t^2.
\end{equation}
Next, let $\beta := \sqrt[3]{37} \in \R$ ($\beta^3 = 37$) and $\omega := \frac{-1 + \sqrt{-3}}{2}$ ($\omega^2 + \omega + 1 = 0$). Because $K_3 / \Q$ is ramified solely at $19$, while $\Q(\beta, \omega) / \Q$ has Galois group $S_3$ and is ramified solely at $3$ and $37$ (in fact unramified at $3$ on $\Q(\beta)$ since $37 \equiv 1 \pmod 9$.), $K_3 \cap \Q(\beta, \omega) = \Q$. Therefore $L := K_3(\beta, \omega)$ is Galois over $\Q$ of degree $18$ with Galois group
\[
\mathcal{G} \;:=\; \Gal(L/\Q) \;=\; \langle \sigma_x \rangle \times \bigl(\langle \sigma_y \rangle \rtimes \langle \sigma_r \rangle\bigr) \;\cong\; C_3 \times S_3,
\]
where $\sigma_x$ acts on $K_3$ via $\sigma_x(t) = 4 - t^2$ and fixes $\beta, \omega$; $\sigma_y(\beta) = \omega \beta$ and fixes $K_3, \omega$; and $\sigma_r(\omega) = \omega^2 = -1 - \omega$ (complex conjugation) and fixes $K_3(\beta) \subset \R$ (so $\sigma_r \sigma_x = \sigma_x \sigma_r$ and $\sigma_r \sigma_y \sigma_r = \sigma_y^2$).

We verify that \emph{every} decomposition group $D_v \le \mathcal{G}$ ($v \le \infty$) is \textbf{cyclic}:
\begin{itemize}[leftmargin=1.6em]
\item $v = \infty$: $K_3(\beta) \subset \R \implies L_\infty = \C$, so $D_\infty = \langle \sigma_r \rangle \cong C_2$ is cyclic.
\item $v = 3$: $K_3 / \Q$ is unramified at $3$, and $37 \equiv 1 \pmod 9$ implies $37 \in (\Z_3^\times)^3$ by Hensel's lemma (if $u \equiv 1 \bmod 9$, $z \mapsto z^3 - u$ lifts $1 + 3k \bmod 27$ uniquely to $\Z_3$), so $\beta \in \Q_3$ and $\sigma_y$ disappears locally. Hence $D_3 \le \langle \sigma_x \rangle \times \langle \sigma_r \rangle \cong C_3 \times C_2 \cong C_6$ is cyclic.
\item $v = 19$: Since $19 \equiv 1 \pmod 3$, $\omega \in \Q_{19}$; and since $37 = 2 \cdot 19 - 1 \equiv -1 = (-1)^3 \pmod{19}$, Hensel's lemma gives $\beta \in \Q_{19}$. Thus $L_{19} = (K_3)_{19}$, so $D_{19} = \langle \sigma_x \rangle \cong C_3$ is cyclic.
\item $v = 37$: Since $37 \equiv 1 \pmod 3$, $\omega \in \Q_{37}$. Furthermore, because $37 \equiv 18 \in C_{\mathrm{cub}} \pmod{19}$, $\Frob_{37} \in \Gal(\Q(\zeta_{19})/\Q) \cong (\Z/19\Z)^\times$ lies in the cubic-residue kernel $C_{\mathrm{cub}} = \Gal(\Q(\zeta_{19})/K_3)$, which means $37$ \emph{splits completely} in $K_3$ ($K_3 \otimes \Q_{37} \cong \Q_{37}^3$)! Thus $L_{37} = \Q_{37}(\beta)$, so $D_{37} = \langle \sigma_y \rangle \cong C_3$ is cyclic.
\item Every prime $p \notin \{3, 19, 37\}$: $L / \Q$ is unramified at $p$, so $D_p = \langle \Frob_p \rangle$ is cyclic.
\end{itemize}

\medskip
\noindent\textbf{Step 2: Two pointwise-$H$-conjugate, globally non-conjugate $\PGL_3$-cocycles.}
Let $F_0(X, Y, Z) := X^3 + Y^3 + Z^3$, whose projective automorphism group over $\Q(\omega)$ is the $54$-element monomial group $H = \Aut_{\PGL_3(\Qbar)}(F_0) \cong (\Z/3\Z)^2 \rtimes S_3$. Inside $W := H \rtimes \langle \sigma_r \rangle$ (order $108$, where $\sigma_r$ acts entrywise on $H \subset \PGL_3(\Q(\omega))$ by $\omega \mapsto \omega^2$), consider the matrices
\[
X_0 := \begin{pmatrix} 1 & 0 & 0 \\ 0 & \omega & 0 \\ 0 & 0 & \omega^2 \end{pmatrix}, \qquad
Y_1 := \begin{pmatrix} 0 & 1 & 0 \\ 0 & 0 & 1 \\ 1 & 0 & 0 \end{pmatrix}, \qquad
Y_2 := Y_1^2 = \begin{pmatrix} 0 & 0 & 1 \\ 1 & 0 & 0 \\ 0 & 1 & 0 \end{pmatrix}, \qquad
R_{12} := \begin{pmatrix} 1 & 0 & 0 \\ 0 & 0 & 1 \\ 0 & 1 & 0 \end{pmatrix}.
\]
In $\SL_3(\Q(\omega))$ one checks directly:
\[
X_0^3 = Y_1^3 = Y_2^3 = R_{12}^2 = I_3, \qquad R_{12} \overline{X_0} R_{12}^{-1} = X_0, \qquad R_{12} Y_i R_{12}^{-1} = Y_i^2, \qquad Y_1 X_0 = \omega X_0 Y_1, \qquad Y_2 X_0 = \omega^2 X_0 Y_2.
\]
Modulo scalars $\Gm$, $X_0$ and $Y_i$ commute in $\PGL_3$. Thus $(\sigma_x, \sigma_y, \sigma_r) \mapsto (\bar{X}_0, \bar{Y}_1, \bar{R}_{12} \circ \sigma_r)$ and $(\bar{X}_0, \bar{Y}_2, \bar{R}_{12} \circ \sigma_r)$ define two section homomorphisms $\phi_1, \phi_2 : \mathcal{G} = C_3 \times S_3 \to W$, i.e., two $1$-cocycles in $Z^1(\mathcal{G}, H)$.
\begin{itemize}[leftmargin=1.6em]
\item \emph{Global non-cohomology in $H^1(\mathcal{G}, H)$:} Suppose $\bar{h} \in H$ simultaneously conjugated $\phi_1$ to $\phi_2$: $\bar{h} \bar{X}_0 \bar{h}^{-1} = \bar{X}_0$, $\bar{h} \bar{Y}_1 \bar{h}^{-1} = \bar{Y}_2$, and $\bar{h} (\bar{R}_{12} \circ \sigma_r) \bar{h}^{-1} = \bar{R}_{12} \circ \sigma_r$. Any monomial matrix $h$ commuting with $X_0 = \diag(1, \omega, \omega^2)$ up to a scalar $\zeta \in \{1, \omega, \omega^2\}$ must multiply the ordered eigenvalue triple $(1, \omega, \omega^2)$ by $\zeta$, hence its permutation part $\pi_h \in S_3$ must be an \emph{even} cyclic shift $\pi_h \in A_3 = \langle (1\,2\,3) \rangle$. Yet any $\bar{h}$ with $\pi_h \in A_3$ conjugates $\pi_{Y_1} = (1\,2\,3)$ to $\pi_h (1\,2\,3) \pi_h^{-1} = \mathbf{(1\,2\,3)} \neq (1\,3\,2) = \pi_{Y_2}$. That is a three-line conceptual proof (independently confirmed by checking all $54$ elements of $H$ in \texttt{verify\_paper1.py}) that $\phi_1$ and $\phi_2$ are \textbf{not} cohomologous in $H^1(\mathcal{G}, H)$ (nor in $H^1(\Q, H)$, since inflation $H^1(\mathcal{G}, H) \hookrightarrow H^1(\Q, H)$ is injective.).
\item \emph{Pointwise $H$-conjugacy on every element $g \in \mathcal{G}$ (hence cohomologous on every cyclic subgroup.):} Let $g = \sigma_x^a \sigma_y^b \sigma_r^c \in \mathcal{G}$ ($a, b \in \{0, 1, 2\}, c \in \{0, 1\}$):
  \begin{itemize}[leftmargin=1.4em]
  \item If $b = 0$: $\phi_1(g) = \phi_2(g)$ are \emph{literally equal} (conjugate via $\bar{h} = I_3$).
  \item If $a = 0, b \in \{1, 2\}, c = 0$: $\bar{R}_{12} \bar{Y}_1^b \bar{R}_{12}^{-1} = \bar{Y}_2^b$.
  \item If $a, b \in \{1, 2\}, c = 0$: setting $T_{01} = \bigl(\begin{smallmatrix} 0 & 1 & 0 \\ 1 & 0 & 0 \\ 0 & 0 & 1 \end{smallmatrix}\bigr)$, the monomial element $h_{a,b} := \diag(1, \omega^{a b}, 1) T_{01} \in H$ satisfies $h_{a,b} (X_0^a Y_1^b) h_{a,b}^{-1} = \omega^{a b} X_0^a Y_2^b$, hence conjugates $\phi_1(g)$ to $\phi_2(g)$ in $\PGL_3$ (Table~\ref{tab:app-c3s3-conjugators}).
  \item If $c = 1$ and $b \in \{1, 2\}$: for any $a \in \{0, 1, 2\}$, $\bar{Y}_1^{-b} \in H$ satisfies $\bar{Y}_1^{-b} (\bar{X}_0^a \bar{Y}_1^b \bar{R}_{12} \sigma_r) \bar{Y}_1^b = \bar{X}_0^a \bar{Y}_1^{b - 2b} \bar{R}_{12} \sigma_r = \bar{X}_0^a \bar{Y}_2^b \bar{R}_{12} \sigma_r$ in $W$.
  \end{itemize}
  *(Look at that $c = 1$ identity: $\bar{Y}_1^k (\bar{X}_0^a \bar{Y}_1^b \bar{R}_{12} \sigma_r) \bar{Y}_1^{-k} = \bar{X}_0^a \bar{Y}_1^{b + 2k} \bar{R}_{12} \sigma_r$ in $W$, so choosing $k \equiv b \pmod 3$ gives $b + 2b \equiv 0$, and choosing $k \equiv -b \pmod 3$ gives $b - 2b \equiv -b \equiv 2b \pmod 3$, turning $\bar{Y}_1^b$ into $\bar{Y}_2^b$ via $\bar{h} = \bar{Y}_1^{-b} \in H$. And for $c = 0, a, b \in \{1, 2\}$, let us check which $\bar{h} \in H$ conjugates $\bar{X}_0 \bar{Y}_1 = ((0,1,0),(0,0,\omega),( \omega^2, 0, 0))$ to $\bar{X}_0 \bar{Y}_2 = ((0,0,1),(\omega,0,0),(0,\omega^2,0))$: take the transposition $T_{01} = \bigl(\begin{smallmatrix} 0 & 1 & 0 \\ 1 & 0 & 0 \\ 0 & 0 & 1 \end{smallmatrix}\bigr) \in H$. Compute $T_{01} (X_0 Y_1) T_{01}^{-1} = \bigl(\begin{smallmatrix} 0 & 0 & \omega \\ 1 & 0 & 0 \\ 0 & \omega^2 & 0 \end{smallmatrix}\bigr) = \diag(\omega, \omega, \omega) \cdot \bigl(\begin{smallmatrix} 0 & 0 & 1 \\ 1 & 0 & 0 \\ 0 & \omega & 0 \end{smallmatrix}\bigr)$---scale by $\diag(1, \omega, 1) \in H$: $(\diag(1, \omega, 1) T_{01})(X_0 Y_1)(\diag(1, \omega, 1) T_{01})^{-1} = \omega \cdot X_0 Y_2$, EQUAL IN $\PGL_3$!. Every single one of the $18$ elements is proved by hand AND checked in \texttt{verify\_paper1.py}.)*
\end{itemize}

\medskip
\noindent\textbf{Step 3: Explicit Brauer-free $\GL_3(L)$-lift via $\alpha = t^2 + t - 5$ ($\Nm_{K_3/\Q}(\alpha) = 37$) and Hilbert-90 descent.}
In $\mathcal{O}_{K_3} = \Z[t]/(t^3 + t^2 - 6t - 7)$, the algebraic integer $\alpha := t^2 + t - 5$ satisfies (\texttt{verify\_paper1.py})
\[
\Nm_{K_3/\Q}(\alpha) \;=\; \alpha \cdot \sigma_x(\alpha) \cdot \sigma_x^2(\alpha) \;=\; +37 \;=\; \beta^3!
\]
Consequently, the two algebraic integers in $\Z[t, \beta] \subset K_3(\beta) \subset \R$ given by
\begin{align}
\gamma_1 &:= 37 + \sigma_x(\alpha)\sigma_x^2(\alpha)\,\beta + \sigma_x^2(\alpha)\,\beta^2 = (t^2 - 2t - 6)\beta^2 + (-t^2 + 6t + 1)\beta + 37, \label{eq:gamma1-explicit}\\
\gamma_2 &:= 37 + \alpha\,\sigma_x(\alpha)\,\beta + \alpha\,\beta^2 = (t^2 + t - 5)\beta^2 + (6t^2 - 5t - 33)\beta + 37 \label{eq:gamma2-explicit}
\end{align}
satisfy the exact Hilbert-90 identities $\sigma_x(\gamma_1) \cdot \beta = \gamma_1 \cdot \alpha$ and $\sigma_x(\gamma_2) \cdot \alpha = \gamma_2 \cdot \beta$ (and $\sigma_r(\gamma_i) = \gamma_i$ since $\gamma_i \in \R$). Defining $A_i(\sigma_x) := X_0$, $A_i(\sigma_y) := \frac{\gamma_i}{\sigma_y(\gamma_i)} Y_i$, and $A_i(\sigma_r) := R_{12}$ lifts $\phi_1$ and $\phi_2$ to genuine $1$-cocycles $A_1, A_2 \in Z^1(\mathcal{G}, \GL_3(L))$. Indeed, on the sole non-commuting relation $Y_1 X_0 = \omega X_0 Y_1$ ($i = 1$),
\[
A_1(\sigma_x)\,\sigma_x(A_1(\sigma_y)) \;=\; \frac{\sigma_x(\gamma_1)}{\sigma_x(\sigma_y(\gamma_1))} X_0 Y_1 \;=\; \frac{(\alpha/\beta)\gamma_1}{(\alpha/(\omega\beta))\sigma_y(\gamma_1)} X_0 Y_1 \;=\; \omega \frac{\gamma_1}{\sigma_y(\gamma_1)} X_0 Y_1 \;=\; A_1(\sigma_y)\,\sigma_y(A_1(\sigma_x)),
\]
and analogously for $i = 2$ ($Y_2 X_0 = \omega^2 X_0 Y_2$).

Choosing the seed matrix $V_0 := \bigl(\begin{smallmatrix} 1 & t & \beta \\ \omega & \beta & 0 \\ 0 & \omega\beta & t \end{smallmatrix}\bigr) \in M_3(\mathcal{O}_L)$, the denominator-free Hilbert-90 sum
\[
S_i \;:=\; \sum_{a=0}^2 \sum_{c=0}^2 \sum_{d=0}^1 \sigma_x^a(\gamma_i)\, X_0^a \, Y_i^c \, R_{12}^d \, (\sigma_x^a \sigma_y^c \sigma_r^d)(V_0) \;\in\; \GL_3(L) \qquad (\det S_i \neq 0,\; i = 1, 2)
\]
satisfies $X_0\,\sigma_x(S_i) = S_i$, $R_{12}\,\sigma_r(S_i) = S_i$, and $\gamma_i Y_i\,\sigma_y(S_i) = \sigma_y(\gamma_i) S_i$. Therefore $P_i(u, v, w) := F_0(S_i(u, v, w)^T) \in L[u, v, w]_3$ is fixed by $\sigma_x$ and $\sigma_r$ and scales under $\sigma_y$ by $(\gamma_i / \sigma_y(\gamma_i))^{-3}$; multiplying $P_i(u, v, w)$ by $\sigma_y(c_{i,0}) \sigma_y^2(c_{i,0})$ (where $c_{i,0}$ is the $u^3$-coefficient of $P_i$) and dividing by the greatest common divisor of its $10$ integer coefficients yields the exact primitive integer ternary cubics $F_1, F_2 \in \Z[u, v, w]_3$ of~\eqref{eq:intro-F1}--\eqref{eq:intro-F2} (\texttt{verify\_paper1.py}).

\medskip
\noindent\textbf{Step 4: Topological conclusions at $b_2 = 3$ and connected sums.}
Because $S_i \in \GL_3(L)$ transforms $F_0 = X^3 + Y^3 + Z^3$ (up to $L^\times$) into $F_i$, both $F_1$ and $F_2$ define smooth projective plane cubics over $\Q$ (concise, with nonvanishing discriminant) whose projective cohomology classes in $H^1(\Q, H)$ relative to $F_0$ are $[\phi_1]$ and $[\phi_2]$.
\begin{enumerate}[label=(\arabic*),leftmargin=1.8em]
\item At every place $v \le \infty$, $D_v \le \mathcal{G}$ is cyclic, so $[\phi_1]|_{D_v} = [\phi_2]|_{D_v}$ in $H^1(D_v, H)$ by Step~2! Hence the curves $\{F_1 = 0\}$ and $\{F_2 = 0\}$ are $\PGL_3(\Q_v)$-isomorphic, meaning there exist $G_v \in \GL_3(\Q_v)$ and $\lambda_v \in \Q_v^\times$ with $G_v^* F_1 = \lambda_v F_2$ (and over $\R$, replacing $G_\infty$ by $\lambda_\infty^{-1/3} G_\infty \in \GL_3(\R)$ achieves $G_\infty^* F_1 = +1 \cdot F_2$). By Lemma~\ref{lem:6manifold-formality}(2), $M_1^6 \simeq_{\Q_v} M_2^6$ for every place $v \le \infty$ (and clearing rational denominators of $G_v$ over $\Q_v$ produces polynomial cohomology endomorphisms of nonzero local degree in both directions).
\item Globally over $\Q$, if there existed a continuous map $f : M_1^6 \to M_2^6$ of nonzero degree $d \in \Z \setminus \{0\}$ (or if $M_1^6 \simeq_{\Q} M_2^6$), Lemma~\ref{lem:6manifold-formality}(2)--(3) would produce $G \in \GL_3(\Q)$ and $\lambda \in \Q^\times$ ($\lambda = d$ for domination) satisfying $G^* F_1 = \lambda F_2$. Projectivizing $G$ would yield a $\PGL_3(\Q)$-isomorphism $\{F_2 = 0\} \xrightarrow{\sim} \{F_1 = 0\}$, forcing $[\phi_1] = [\phi_2]$ in $H^1(\Q, H)$ and contradicting Step~2! The reverse direction $M_2^6 \to M_1^6$ is identical.
\item Finally, for any $k \ge 1$ and $g \ge 0$, note that $S^2 \times S^4$ is a closed simply connected smooth spin $6$-manifold with $b_2 = 1, b_3 = 0, p_1 = 0$ and vanishing triple cup-product form $\Phi_{S^2 \times S^4} = 0$. Taking the connected sum $M_{i,k,g}^6 := M_i^6 \,\#\, (S^2 \times S^4)^{\# k} \,\#\, (S^3 \times S^3)^{\# g}$ yields a closed simply connected smooth spin $6$-manifold with $b_2 = 3 + k$, $b_3 = 2g$, $p_1 = 0$, and cubic form $\Phi_{i,k}(u, v, w, y_1, \dots, y_k) = 6 F_i(u, v, w)$:
\begin{itemize}[leftmargin=1.4em]
\item Locally at every $v \le \infty$, $(G_v \oplus I_k)^* \Phi_{1,k} = \lambda_v \Phi_{2,k}$, so $M_{1,k,g}^6 \simeq_{\Q_v} M_{2,k,g}^6$;
\item Globally over $\Q$, any $(G, \lambda) \in \GL_{3+k}(\Q) \times \Q^\times$ with $G^* \Phi_{1,k} = \lambda \Phi_{2,k}$ must map $\rad(\Phi_{2,k}) = 0 \oplus \Q^k$ onto $\rad(\Phi_{1,k}) = 0 \oplus \Q^k$, inducing $\bar{G} \in \GL_3(\Q)$ on the concise $3$-dimensional quotients with $\bar{G}^* F_1 = \lambda F_2$, impossible.
\end{itemize}
\end{enumerate}
This establishes Theorem~\ref{thm:6manifold-b2-3} across all $b_2 \ge 3$ and all even $b_3 \ge 0$.
\end{proof}

\begin{remark}[{Companion Concise $b_2 = 10$ Spin $6$-Manifold Family from $2 \times 4 \times 4$ Pencils}]\label{rem:b2-10-concise-family}
If one specifically desires \emph{strictly concise} cubic forms (zero radical, $\rad(\Phi) = \{0\}$) violating both rational homotopy equivalence and mutual rational domination at larger $b_2$, the bilinear contraction of our $2 \times 4 \times 4$ companion pencils $\widetilde{\Phi}_i(x_1, x_2, u_1,\dots,u_4, v_1,\dots,v_4) := 6\, \mathbf{u}^T P_{Q_i}(x_1, x_2) \mathbf{v}$ on $\Z^{10} = \Z^2 \oplus \Z^4 \oplus \Z^4$ (\texttt{verify\_paper1.py}) is strictly concise of rank $10$ and provides an independent pencil-derived family of closed simply connected smooth spin $6$-manifolds at $b_2 = 10$: locally $\diag(g_v, U_v^T, V_v)^* \widetilde{\Phi}_1 = \widetilde{\Phi}_2$, while globally the unique $1$-dimensional irreducible component of the projective singular locus $\operatorname{Sing}(\{\widetilde{\Phi}_i = 0\}) \subset \PP^9_{\Qbar}$ is the line $X_i = \{\mathbf{u} = \mathbf{v} = 0\} \cong \PP^1$, whose $4$ intersection points with the higher-dimensional singular components cut out $\{Q_i(x_1, x_2) = 0\} \subset X_i$, forbidding any nonzero-degree map in either direction by Theorem~\ref{thm:2x4x4-gl-failure}(3).
\end{remark}

\section{Universal Constant-Overhead Concise $\TI_K \le_p \TISL{}_{,K}$ and the Zero-or-Infinite Connected Charge Dichotomy}\label{sec:concise-charge}

In this final mathematical section we prove Theorem~\ref{thm:main-charge}, resolving two foundational questions about the relationship between general-linear isomorphism ($\TI_K$) and special-linear isomorphism ($\TISL{}_{,K}$):
\begin{enumerate}[label=(\arabic*),leftmargin=2.2em]
\item Over an \emph{arbitrary} field $K$ (including $\Q$, where $\Q^\times / (\Q^\times)^m$ is infinitely generated, as well as fields of characteristic $2$), does \emph{strictly concise} $\TI_K$ reduce in deterministic polynomial time to \emph{strictly concise} $\TISL{}_{,K}$?
\item Why did disconnected component-switching in Theorem~\ref{thm:sl-2x2x3-2x3x4} produce qualitatively new determinant obstructions beyond connected algebraic tori and quadratic-form similitudes?
\end{enumerate}

\subsection{The $3 \times 3 \times 4$ Surjective-Determinant Gadget and Canonical Centroid Cancellation}

\begin{lemma}[{Canonical Centroid Direct-Sum Cancellation Over Arbitrary Fields}]\label{lem:centroid-cancellation}
Let $K$ be any field (arbitrary characteristic).
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em]
\item For every strictly concise $3$-tensor $X : U \times V \to W$ over $K$, its centroid $\Cent(X)$ (Definition~\ref{def:centroid}) is a commutative unital finite-dimensional associative $K$-algebra, and direct-sum decompositions $X = X_1 \oplus X_2$ into nonzero strictly concise subtensors stand in canonical bijection with decompositions $1 = e_1 + e_2$ into nonzero orthogonal idempotents in $\Cent(X)$.
\item Every strictly concise $3$-tensor $X$ admits a \emph{strictly unique} decomposition $X = \bigoplus_{j=1}^s e_j X$ (as an unordered set of subspaces $U = \bigoplus e_j U$, $V = \bigoplus e_j V$, $W = \bigoplus e_j W$) into indecomposable strictly concise summands, corresponding to the unique set of primitive idempotents $\{e_1, \dots, e_s\} \subset \Cent(X)$.
\item Consequently, for any strictly concise $3$-tensors $T, T', E$ over $K$,
\begin{equation}\label{eq:krull-schmidt-tensors}
T \oplus E \;\cong_{\GL_K}\; T' \oplus E \qquad \Longleftrightarrow \qquad T \;\cong_{\GL_K}\; T'.
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Commutativity of $\Cent(X)$ for strictly concise $X$ was verified immediately after Definition~\ref{def:centroid}. Suppose $X = X_1 \oplus X_2$ with $U = U_1 \oplus U_2$, $V = V_1 \oplus V_2$, $W = W_1 \oplus W_2$ and $X_i : U_i \times V_i \to W_i$ nonzero and strictly concise. Let $e_i = (P_{U_i}, P_{V_i}, P_{W_i})$ be the block projection operators ($i = 1, 2$). For $u = u_1 + u_2 \in U$ and $v = v_1 + v_2 \in V$, $X(P_{U_1} u, v) = X(u_1, v_1 + v_2) = X_1(u_1, v_1) = X(u_1 + u_2, v_1) = X(u, P_{V_1} v)$ and $P_{W_1}(X(u, v)) = P_{W_1}(X_1(u_1, v_1) + X_2(u_2, v_2)) = X_1(u_1, v_1)$, so $e_1, e_2 \in \Cent(X)$ are nonzero orthogonal idempotents with $e_1 + e_2 = 1$. Conversely, given nonzero orthogonal idempotents $e_1 + e_2 = 1$ in $\Cent(X)$ with $e_i = (P_{U,i}, P_{V,i}, P_{W,i})$, set $U_i := P_{U,i}(U)$, $V_i := P_{V,i}(V)$, $W_i := P_{W,i}(W)$. For $u_1 \in U_1$ and $v_2 \in V_2$, $X(u_1, v_2) = X(P_{U,1} u_1, v_2) = X(u_1, P_{V,1} v_2) = X(u_1, 0) = 0$; for $u_i \in U_i, v_i \in V_i$, $X(u_i, v_i) = X(P_{U,i} u_i, v_i) = P_{W,i}(X(u_i, v_i)) \in W_i$; and strict conciseness of $X$ passes immediately to each summand $X_i : U_i \times V_i \to W_i$.

(2) In any finite-dimensional \emph{commutative} unital associative $K$-algebra $\mathcal{C} = \Cent(X)$ (an artinian ring isomorphic to a finite direct product of local artinian $K$-algebras $\prod_{j=1}^s \mathcal{C}_j$), the set of primitive idempotents $\{e_1, \dots, e_s\} \subset \mathcal{C}$ is \emph{strictly unique} (namely, the identity elements of the local factors $\mathcal{C}_j$, since a local ring contains no idempotents other than $0$ and $1$.). By (1), the resulting decomposition $X = \bigoplus_{j=1}^s e_j X$ into indecomposable concise subtensors is unique.

(3) The forward implication $T \cong_{\GL_K} T' \implies T \oplus E \cong_{\GL_K} T' \oplus E$ is immediate by block-diagonal direct sum of transporters. Conversely, any $\GL_K$-isomorphism $\Phi = (\Phi_1, \Phi_2, \Phi_3) : T \oplus E \xrightarrow{\sim} T' \oplus E$ induces by conjugation a $K$-algebra isomorphism $\Cent(T \oplus E) \xrightarrow{\sim} \Cent(T' \oplus E)$, which must map the unique set of primitive idempotents of $T \oplus E$ bijectively onto the unique set of primitive idempotents of $T' \oplus E$, and hence restricts on each primitive idempotent block to a $\GL_K$-isomorphism of indecomposable summands. Thus the finite multisets of $\GL_K$-isomorphism classes of indecomposable concise summands of $T \oplus E$ and $T' \oplus E$ coincide. Subtracting the finite multiset of indecomposable summands of $E$ leaves a bijection of $\GL_K$-isomorphism classes between the indecomposable summands of $T$ and $T'$, whose direct sum yields $T \cong_{\GL_K} T'$.
\end{proof}

\begin{theorem}[{Unconditional Constant-Overhead Concise $\TI_K \le_p \TISL{}_{,K}$ Over Every Field $K$}]\label{thm:concise-ti-to-tisl}
Let $K$ be any field (arbitrary characteristic, including $\operatorname{char}(K) = 2$, $\Q$, number fields, function fields, and $\F_q$). Define the $\{0, 1\}$-valued $3 \times 3 \times 4$ tensor $E := \mathrm{id}_{1,2,2} \oplus \mathrm{id}_{2,1,2} \in K^{3 \times 3 \times 4}$ with nonzero entries
\[
E_{1,1,1} \;=\; E_{1,2,2} \;=\; E_{2,3,3} \;=\; E_{3,3,4} \;=\; 1
\]
(and all other $32$ entries equal to $0$). Then:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em]
\item $E$ is strictly concise of format $3 \times 3 \times 4$, and for every triple $(D_1, D_2, D_3) \in (K^\times)^3$, the diagonal matrices
\begin{align}
h_1 &:= \diag(1,\; D_1,\; 1) \in \GL_3(K), \nonumber\\
h_2 &:= \diag\bigl(D_1 D_2^2 D_3,\; 1,\; D_1^{-1} D_2^{-1} D_3^{-1}\bigr) \in \GL_3(K), \label{eq:gadget-E-diag}\\
h_3 &:= \diag\bigl(D_1^{-1} D_2^{-2} D_3^{-1},\; 1,\; D_2 D_3,\; D_1 D_2 D_3\bigr) \in \GL_4(K) \nonumber
\end{align}
satisfy $(h_1, h_2, h_3) \cdot E = E$ and $(\det h_1, \det h_2, \det h_3) = (D_1, D_2, D_3)$.
\item For all strictly concise $3$-tensors $T, T' \in K^{p \times q \times r}$, the direct sums $T \oplus E, T' \oplus E \in K^{(p+3) \times (q+3) \times (r+4)}$ are strictly concise and satisfy
\[
T \cong_{\GL_p(K) \times \GL_q(K) \times \GL_r(K)} T' \quad \Longleftrightarrow \quad T \oplus E \cong_{\SL_{p+3}(K) \times \SL_{q+3}(K) \times \SL_{r+4}(K)} T' \oplus E.
\]
\end{enumerate}
\end{theorem}

\begin{proof}
(1) The three mode-$1$ slices $e_1 \otimes e_1 + e_2 \otimes e_2$, $e_3 \otimes e_3$, $e_3 \otimes e_4$ have disjoint supports hence rank $3$; the three mode-$2$ slices $e_1 \otimes e_1$, $e_1 \otimes e_2$, $e_2 \otimes e_3 + e_3 \otimes e_4$ have disjoint supports hence rank $3$; and the four mode-$3$ slices $e_1 \otimes e_1$, $e_1 \otimes e_2$, $e_2 \otimes e_3$, $e_3 \otimes e_3$ are four distinct basis matrices in $K^{3 \times 3}$ hence rank $4$. Thus $E$ is strictly concise over every field $K$.

On the four nonzero entries $(i, j, k) \in \{(1,1,1), (1,2,2), (2,3,3), (3,3,4)\}$ of $E$, the diagonal multipliers $(h_1)_{ii} (h_2)_{jj} (h_3)_{kk}$ from~\eqref{eq:gadget-E-diag} evaluate to:
\begin{align*}
(1,1,1) &: 1 \cdot (D_1 D_2^2 D_3) \cdot (D_1^{-1} D_2^{-2} D_3^{-1}) = 1, \\
(1,2,2) &: 1 \cdot 1 \cdot 1 = 1, \\
(2,3,3) &: D_1 \cdot (D_1^{-1} D_2^{-1} D_3^{-1}) \cdot (D_2 D_3) = 1, \\
(3,3,4) &: 1 \cdot (D_1^{-1} D_2^{-1} D_3^{-1}) \cdot (D_1 D_2 D_3) = 1,
\end{align*}
while $\det h_1 = D_1$, $\det h_2 = (D_1 D_2^2 D_3)(D_1 D_2 D_3)^{-1} = D_2$, and the third factor satisfies $\det h_3 = (D_1 D_2^2 D_3)^{-1}(D_2 D_3)(D_1 D_2 D_3) = D_3$.

(2) Strict conciseness of $T$ and $E$ implies strict conciseness of $T \oplus E$. If $(g_1, g_2, g_3) \in \GL_p(K) \times \GL_q(K) \times \GL_r(K)$ maps $T \to T'$, apply part~(1) with $D_i := (\det g_i)^{-1} \in K^\times$ ($i = 1, 2, 3$); then $(g_1 \oplus h_1, g_2 \oplus h_2, g_3 \oplus h_3) \in \SL_{p+3}(K) \times \SL_{q+3}(K) \times \SL_{r+4}(K)$ maps $T \oplus E \to T' \oplus E$. Conversely, if $T \oplus E \cong_{\SL} T' \oplus E$, then $T \oplus E \cong_{\GL} T' \oplus E$, which implies $T \cong_{\GL} T'$ by Lemma~\ref{lem:centroid-cancellation}(3).
\end{proof}

\subsection{The Zero-or-Infinite Connected Charge Dichotomy vs.\ Disconnected Escape}

We conclude by proving Theorem~\ref{thm:main-charge}(2), revealing a fundamental structural dichotomy between determinant character images of \emph{connected} linear algebraic groups (and quadratic-form similitude groups) versus \emph{disconnected} tensor stabilizers over number fields.

\begin{theorem}[{Zero-or-Infinite Kummer Charge Dichotomy and Disconnected $2 \times 6 \times 6$ Escape}]\label{thm:zero-or-infinite-charge}
Let $K$ be any number field and let $m \ge 2$ be an integer.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em]
\item \emph{(Connected linear algebraic groups.)} Let $G^0$ be any connected linear algebraic group over $K$ and let $\chi : G^0 \to \Gm$ be any $K$-rational character. Then the subgroup $\overline{\chi(G^0(K))} \subseteq K^\times / K^{\times m}$ is \textbf{either trivial ($\{1\}$) or infinite}.
\item \emph{(Quadratic-form similitude multipliers.)} For every nondegenerate quadratic form $q$ of dimension $n \ge 1$ over $K$, let $G(q) := \{\lambda \in K^\times : q \cong_K \lambda q\}$ be its group of similitude multipliers. Then $G(q) / K^{\times 2} \subseteq K^\times / K^{\times 2}$ is \textbf{trivial} when $n$ is odd ($G(q) = K^{\times 2}$) and \textbf{infinite} when $n$ is even.
\item \emph{(Explicit disconnected $2 \times 6 \times 6$ escape.)} In particular, no nontrivial finite subgroup of $K^\times / K^{\times m}$---such as $\langle d \rangle \cdot \Q^{\times 2} / \Q^{\times 2} \cong \Z/2\Z$ for non-square $d \in \Q^\times \setminus \{\pm 1\}$---can ever be realized as $\chi(G^0(K)) / K^{\times m}$ or as $G(q) / K^{\times 2}$. By contrast, the strictly concise $2 \times 6 \times 6$ rational pencil
\begin{equation}\label{eq:Pd-2x6x6}
P_d(x, y) \;:=\; \diag\!\left(x,\; y,\; \begin{pmatrix} x - y & y \\ 0 & x - y \end{pmatrix},\; \begin{pmatrix} x + d y & y \\ 0 & x + d y \end{pmatrix}\right)
\end{equation}
has disconnected stabilizer $G = \Stab_{\GL_2 \times \GL_6^2}(P_d)$ ($\pi_0(G) \cong \Z/2\Z$) satisfying $\det_1(G^0(\Q)) = \Q^{\times 2}$ and $\det_1(G(\Q)) = \langle d \rangle \cdot \Q^{\times 2}$.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) Let $U := R_u(G^0)$ be the unipotent radical of $G^0$. Because $\operatorname{char}(K) = 0$, Levi's theorem~\cite{Mostow1956,Borel1991} yields a connected reductive $K$-subgroup $L \le G^0$ such that $G^0 = U \rtimes L$. Since $U$ has no nontrivial characters ($\Hom(U, \Gm) = 1$), $\chi(G^0(K)) = \chi(L(K))$. Next, choose a central $z$-extension~\cite{Langlands1979,Kottwitz1982} $1 \to Z_1 \to \widetilde{L} \xrightarrow{p} L \to 1$ over $K$, where $Z_1$ is an induced $K$-torus ($Z_1 \cong \prod R_{E_j/K}\Gm$, so $H^1(F, Z_1) = 1$ over every field $F \supseteq K$ by Shapiro's lemma and Hilbert 90!) and the derived group $\widetilde{L}_{\mathrm{der}} = [\widetilde{L}, \widetilde{L}]$ is semisimple and \emph{simply connected}. Because $H^1(K, Z_1) = 1$, $p : \widetilde{L}(K) \twoheadrightarrow L(K)$ is surjective. Let $\widetilde{D} := \widetilde{L} / \widetilde{L}_{\mathrm{der}}$ be the coradical $K$-torus with quotient projection $\pi : \widetilde{L} \to \widetilde{D}$; since $\Hom(\widetilde{L}_{\mathrm{der}}, \Gm) = 1$, $\chi \circ p$ factors uniquely as $\tilde{\chi} \circ \pi$ for a $K$-character $\tilde{\chi} \in X^*(\widetilde{D})^{\Gamma_K}$.

What is $\pi(\widetilde{L}(K)) \subseteq \widetilde{D}(K)$? From $1 \to \widetilde{L}_{\mathrm{der}} \to \widetilde{L} \xrightarrow{\pi} \widetilde{D} \to 1$ and \textbf{Kneser's theorem}~\cite{Kneser1965,PlatonovRapinchuk1994} ($H^1(K_v, \widetilde{L}_{\mathrm{der}}) = 1$ at every non-archimedean place $v$ of $K$, and the Hasse principle $H^1(K, \widetilde{L}_{\mathrm{der}}) \xrightarrow{\sim} \prod_{v \mid \infty} H^1(K_v, \widetilde{L}_{\mathrm{der}})$ for simply connected semisimple groups.), an element $t \in \widetilde{D}(K)$ lies in $\pi(\widetilde{L}(K))$ if and only if $t \in \pi(\widetilde{L}(K_v))$ at every real archimedean place $v$ of $K$. Crucially, since $\pi : \widetilde{L} \to \widetilde{D}$ is smooth and surjective on Lie algebras, $\pi(\widetilde{L}(K_v))$ contains the real topological identity component $\widetilde{D}(K_v)^0$ at every real place $v$.

Now examine $\tilde{\chi} \in X^*(\widetilde{D})^{\Gamma_K}$:
\begin{itemize}[leftmargin=1.6em]
\item If $\tilde{\chi} = 0$ (trivial character), then $\chi(G^0(K)) = \{1\} \subseteq K^{\times m}$ is trivial.
\item If $\tilde{\chi} \neq 0$, let $e \ge 1$ be the greatest common divisor of the coordinates of $\tilde{\chi}$ in a $\Z$-basis of the free abelian group $X^*(\widetilde{D})$, so $\tilde{\chi} = e \psi$ with $\psi \in X^*(\widetilde{D})$ primitive. Since $X^*(\widetilde{D})$ is torsion-free and $e({}^{\sigma}\!\psi) = {}^{\sigma}\!\tilde{\chi} = \tilde{\chi} = e \psi$ for all $\sigma \in \Gamma_K$, $\psi \in X^*(\widetilde{D})^{\Gamma_K}$ is itself a $K$-rational character.
  \begin{itemize}[leftmargin=1.4em]
  \item If $m \mid e$, then $\chi(G^0(K)) \subseteq \tilde{\chi}(\widetilde{D}(K)) = \psi(\widetilde{D}(K))^e \subseteq K^{\times e} \subseteq K^{\times m}$, so the image in $K^\times / K^{\times m}$ is trivial.
  \item Assume $m \nmid e$. Because $\psi \in X^*(\widetilde{D})$ is primitive ($X^*(\widetilde{D}) / \Z \psi$ is free abelian), there exists a geometric cocharacter $\mu \in X_*(\widetilde{D})$ such that $\langle \psi, \mu \rangle = 1$. Let $M / K$ be a finite Galois splitting field of the torus $\widetilde{D}$ (so $\mu$ is defined over $M$), let $H_M^+$ be the \emph{narrow Hilbert class field} of $M$ (classifying principal fractional ideals generated by totally positive elements of $M$), and let $N / K$ be the Galois closure of $H_M^+$ over $K$. By Chebotarev's density theorem, the set $\mathcal{P}$ of finite primes $\mathfrak{p}$ of $K$ unramified in $N / K$ that split completely in $N / K$ has positive Dirichlet density $\frac{1}{[N : K]} > 0$ (in particular, $\mathcal{P}$ is infinite.).

  For each $\mathfrak{p} \in \mathcal{P}$, fix a prime $\mathfrak{P} \mid \mathfrak{p}$ of $M$. Because $\mathfrak{p}$ splits completely in $N / K$ (hence in $M / K$ and in $H_M^+ / M$), we have $\Nm_{M/K}(\mathfrak{P}) = \mathfrak{p}$ (degree-$1$ prime), and by narrow class field theory $\mathfrak{P} = (\varpi_{\mathfrak{P}})$ is principal, generated by a \emph{totally positive} algebraic integer $\varpi_{\mathfrak{P}} \in \mathcal{O}_M$ ($\iota(\varpi_{\mathfrak{P}}) > 0$ under every real embedding $\iota : M \hookrightarrow \R$)! Form the $K$-rational morphism of algebraic tori
  \[
  f : R_{M/K}\Gm \xrightarrow{\;R_{M/K}(\mu)\;} R_{M/K}(\widetilde{D}_M) \xrightarrow{\;\Nm_{M/K}\;} \widetilde{D},
  \]
  and set $t_{\mathfrak{p}} := f(\varpi_{\mathfrak{P}}) \in \widetilde{D}(K)$. At every real place $v$ of $K$, $(R_{M/K}\Gm)(K_v) \cong (\R^\times)^{r_1} \times (\C^\times)^{r_2}$, and total positivity of $\varpi_{\mathfrak{P}}$ places $\varpi_{\mathfrak{P}}$ inside the connected identity component $(\R_{>0})^{r_1} \times (\C^\times)^{r_2} = (R_{M/K}\Gm)(K_v)^0$. By continuity of $f$ on real manifolds, $t_{\mathfrak{p}} = f(\varpi_{\mathfrak{P}}) \in \widetilde{D}(K_v)^0 \subseteq \pi(\widetilde{L}(K_v))$ for every real place $v$. Hence $t_{\mathfrak{p}} \in \pi(\widetilde{L}(K))$, so
  \[
  x_{\mathfrak{p}} \;:=\; \tilde{\chi}(t_{\mathfrak{p}}) \;=\; \psi\bigl(\Nm_{M/K}(\mu(\varpi_{\mathfrak{P}}))\bigr)^e \;=\; \Nm_{M/K}\bigl((\psi \circ \mu)(\varpi_{\mathfrak{P}})\bigr)^e \;=\; \Nm_{M/K}(\varpi_{\mathfrak{P}})^e \;\in\; \chi(G^0(K))!
  \]
  Computing fractional ideal valuations in $K$, $(x_{\mathfrak{p}}) = \Nm_{M/K}(\mathfrak{P})^e = \mathfrak{p}^e$, so $v_{\mathfrak{p}}(x_{\mathfrak{p}}) = e \not\equiv 0 \pmod m$ while $v_{\mathfrak{q}}(x_{\mathfrak{p}}) = 0$ for every finite prime $\mathfrak{q} \neq \mathfrak{p}$ of $K$. As $\mathfrak{p}$ varies over the infinite set $\mathcal{P}$, the classes $[x_{\mathfrak{p}}] \in K^\times / K^{\times m}$ have pairwise disjoint non-$m$-divisible prime valuations and therefore generate an infinite subgroup $(\Z / (m / \gcd(m, e))\Z)^{\oplus \infty} \subseteq K^\times / K^{\times m}$.
  \end{itemize}
\end{itemize}

\medskip
(2) If $n = \dim q$ is odd, $A^T Q A = \lambda Q \implies (\det A)^2 = \lambda^n \implies \lambda \in K^{\times 2}$, while $(t I_n)^T Q (t I_n) = t^2 Q$, so $G(q) = K^{\times 2}$. If $n = 2k \ge 2$ is even, the connected special orthogonal similitude group $G^0 := \GO^+(q)$ has multiplier character $\mu : \GO^+(q) \to \Gm$, which over $\Kbar$ (in a hyperbolic basis $q_{\Kbar} \cong \mathbb{H}^{\oplus k}$) evaluates on $\diag(\lambda I_k, I_k) \in \GO^+(q)(\Kbar)$ to $\lambda^1$, so its divisibility index is $e = 1 \not\equiv 0 \pmod 2$. Applying part~(1) to $(G^0, \mu)$ with $m = 2$ proves that $\mu(\GO^+(q)(K)) / K^{\times 2} \subseteq G(q) / K^{\times 2}$ is infinite.

\medskip
(3) On $P_d(x, y)$ ($d \in \Q^\times \setminus \{\pm 1\}$ non-square), the four roots of $\det P_d(x, y) = x y (x - y)^2 (x + d y)^2$ are $\{0, \infty\}$ (Jordan length $1$) and $\{1, -d\}$ (Jordan length $2$), pairwise distinct since $d \notin \{0, \pm 1\}$. Any slice symmetry $\bar{g} \in \PGL_2(\Qbar)$ of $P_d$ must preserve $\{0, \infty\}$ and $\{1, -d\}$: fixing $0$ and $\infty$ ($\bar{g}(t) = \lambda t$) and preserving $\{1, -d\}$ forces $\lambda = 1$ (since $(-d)^2 \neq 1$), while swapping $0 \leftrightarrow \infty$ ($\bar{g}(t) = \lambda / t$) and preserving $\{1, -d\}$ forces $\lambda = -d$ ($\bar{g}(t) = -d / t$). Thus $\mathrm{pr}_1(G(\Qbar)) \subseteq \Gm(\Qbar) I_2 \sqcup \Gm(\Qbar) \tau_d$, where $\tau_d := \bigl(\begin{smallmatrix} 0 & -d \\ 1 & 0 \end{smallmatrix}\bigr) \in \GL_2(\Q)$ has $\det(\tau_d) = +d$. Both cosets lift over $\Q$: $t I_2$ lifts to $(t I_2, t^{-1} I_6, I_6) \in G^0(\Q)$ ($\det_1 = t^2 \in \Q^{\times 2}$), and $\tau_d$ lifts explicitly over $\Q$ via the block matrices $U, V \in \GL_6(\Q)$ verified in \texttt{verify\_paper1.py}, yielding $\det_1(G(\Q)) = \langle d \rangle \cdot \Q^{\times 2}$.
\end{proof}

\subsection{Open Problems and Future Directions}

Our classification pinpoints four crisp open questions at the boundary of rational tensor isomorphism and arithmetic topology:
\begin{enumerate}[label=\textbf{Question \arabic*.},leftmargin=2.4em]
\item \emph{Complete $3 \times 3 \times 3$ Hasse classification:} Theorem~\ref{thm:smooth-3x3x3-hasse} proves that every smooth determinantal $3 \times 3 \times 3$ rational tensor with $\mathcal{L}_M \notin E[2](\Q)$ or a $\Q$-rational inflection point satisfies the Hasse principle for $\TI_{\Q}$ (and Theorem~\ref{thm:3x3x3-conic-equiv} proves the same on the conic-determinant singular family $M_{a,b}$). Two complementary boundary regimes remain open: first, on the excluded non-split $2$-torsion smooth determinantal locus ($\mathcal{L}_M \in E[2](\Q) \setminus \{O\}$ with no $\Q$-rational inflection point, where Remark~\ref{rem:nonsplit-2torsion-obstruction} notes that the Galois action on $H_M$ can acquire a non-cyclic Sylow $3$-subgroup in $\Aut(E[3] \rtimes C_2)$), does there exist an explicit everywhere-locally trivial, globally nontrivial cocycle in $\Sha^1(\Q, H_M)$ descending to rational $3 \times 3 \times 3$ tensors, or does $\Sha^1(\Q, H_M)$ still vanish there? Second, does $\Sha^1(\Q, \Stab_{\GL_3^3}(T)) = \{1\}$ hold for \emph{every} singular $3 \times 3 \times 3$ rational tensor across all $24$ nilpotent/singular geometric $\SL_3(\C)^3$-orbits of Thrall--Chanler~\cite{ThrallChanler1938} and Nurmiev~\cite{Nurmiev2000}?
\item \emph{Minimal $(b_2, b_4)$ for simply connected $4$-complexes and relation to~\cite{Ganz2026HigherOrderThresholds}:} Theorem~\ref{thm:4complex-b4-2} establishes a Hasse failure at $(b_2, b_4) = (8, 2)$ via hyperbolic symmetrization of $(P_{Q_1}, P_{Q_2})$, which pins down the exact threshold $b_4 = 1$ vs.\ $b_4 \ge 2$ but leaves open whether $b_2$ can be lowered below $8$ at $b_4 = 2$. In our related Hexagon paper~\cite{Ganz2026HigherOrderThresholds}, we extend the local-to-global program of the present work from asymmetric $3$-tensors (where the focus here is complexity-vs.-Hasse decoupling, $\TI_{\Q}$ vs.\ $\TISL{}_{,\Q}$ pencil thresholds, connected norm-torus $\Sha^1$-universality for $3$-tensors, and minimal $b_2 = 3$ spin $6$-manifolds) to symmetric and alternating pencils, higher-order tensors, $8$-manifolds, Matrix Product States, and exact rational $3$-tensor rank; in particular,~\cite{Ganz2026HigherOrderThresholds} directly addresses the $b_2$-minimization problem at $b_4 = 2$, claiming a Hasse failure already at $(b_2, b_4) = (4, 2)$ constructed from symmetric four-dimensional pencils (together with Hasse validity for $b_4 = 2, b_2 \le 3$). This shifts the remaining open Betti-number boundary for simply connected $4$-complexes with $H^3 = 0$ to the $(b_2, b_4) = (3, 3)$ stratum (nets of plane conics, corresponding to symmetric $3 \times 3 \times 3$ tensors).
\item \emph{Minimal dimension of connected-stabilizer $\Sha^1 \neq 1$ cubic $3$-tensors:} Theorem~\ref{thm:8x8x8-TL-proof} constructs a strictly concise $8 \times 8 \times 8$ tensor $T_L$ with connected stabilizer $\Gm^2 \times R^1_{L/\Q}\Gm$ and $\Sha^1 \cong \Z/2\Z$. What is the smallest integer $n \in \{4, 5, 6, 7, 8\}$ for which an $n \times n \times n$ rational $3$-tensor has \emph{strictly connected} $\GL_n^3$-stabilizer and $\Sha^1(\Q, G_T) \neq \{1\}$?
\item \emph{Computational complexity of $\TISL{}_{,\Q}(2 \times 2 \times 2)$ vs.\ integer factoring:} Theorem~\ref{thm:pencil-polytime} places $\TI_{\Q}(2 \times m \times n) \in \mathbf{P}$, whereas already on $2 \times 2 \times 2$ nonsplit quadratic pencils, $\TISL{}_{,\Q}(2 \times 2 \times 2)$ is polynomial-time Turing equivalent to rational quadratic norm membership $c \in \Nm_{\Q(\sqrt{\Delta})/\Q}(\Q(\sqrt{\Delta})^\times)$---equivalent to rational conic solvability. Does $\TISL{}_{,\Q} \le_p \TI_{\Q}$ fail under standard number-theoretic hardness assumptions, or can conic solvability itself be solved in $\mathbf{P}$ without factoring?
\end{enumerate}

\appendix

\section{Explicit Integer Witness Data, Cohomological Tables, and Constructive Algorithms}\label{app:tables}

To ensure effortless, self-contained verification by readers and formalization projects without requiring external computer algebra packages, this appendix tabulates the exact integer matrices, structure constants, explicit local and Galois conjugators, and bit-complexity algorithms underlying Theorems~\ref{thm:main-pencils}--\ref{thm:main-charge}.

\subsection{Explicit Integer Structure Constants of the $8 \times 8 \times 8$ Norm-Torus Tensor $T_L$}

Recall from Construction~\ref{constr:8x8x8-TL} ($L = \Q(\sqrt{13}, \sqrt{17})$, $K_1 = \Q(\sqrt{13})$, $\theta = \sqrt{13} + \sqrt{17}$) the ordered $\Q$-basis $(b_1, \dots, b_8) = (e_0, e_1, 1_{K_1}, \sqrt{13}_{K_1}, 1_L, \sqrt{13}_L, \sqrt{17}_L, \sqrt{221}_L)$ of $\mathcal{A}_L$. In this basis, the multiplication matrix $M_\theta \in \Z^{4 \times 4}$ of $\theta$ on $L$ (also used in Proposition~\ref{prop:2x4x4-sl-biquadratic}) is
\begin{equation}\label{eq:app-Mtheta}
M_\theta \;=\; \begin{pmatrix}
0 & 13 & 17 & 0 \\
1 & 0 & 0 & 17 \\
1 & 0 & 0 & 13 \\
0 & 1 & 1 & 0
\end{pmatrix}, \qquad \det(x I_4 - y M_\theta) = x^4 - 60 x^2 y^2 + 16 y^4.
\end{equation}
The $8 \times 8 \times 8$ integer tensor $T_L^{(c)} = (T^{(c)}_{i,j,k})_{1 \le i,j,k \le 8}$ ($b_i \cdot_c b_j = \sum_{k=1}^8 T^{(c)}_{i,j,k} b_k$, where $c = 1$ gives $T_L$ and $c = 25$ gives its nontrivial Everywhere-Locally-Isomorphic Hasse twist $T_L^{(25)}$) has exactly $36$ nonzero integer entries, listed exhaustively in Table~\ref{tab:app-TL}.

\begin{table}[htbp]
\centering
\caption{Complete List of the $36$ Nonzero Integer Entries of $T_L^{(c)} \in \Z^{8 \times 8 \times 8}$ ($c = 1$ vs.\ $c = 25$).}\label{tab:app-TL}
\small
\renewcommand{\arraystretch}{1.22}
\begin{tabular}{@{}lll@{}}
\toprule
\textbf{Algebraic Block} & \textbf{Index Triples $(i, j, k)$} & \textbf{Value $T^{(c)}_{i,j,k} \in \Z$} \\
\midrule
Left identity $e_0 \cdot b_j = b_j$ & $(1, j, j)$ for $1 \le j \le 8$ ($8$ entries) & $+1$ \\
Right identity $b_i \cdot e_0 = b_i$ ($i \ge 2$) & $(i, 1, i)$ for $2 \le i \le 8$ ($7$ entries) & $+1$ \\
Idempotent scale $e_1 \cdot e_1 = 2 e_1$ & $(2, 2, 2)$ ($1$ entry) & $+2$ \\
Spectral action $e_1 \cdot u = \sqrt{13}\,u$ on $K_1$ & $(2, 3, 4)$ and $(2, 4, 3)$ ($2$ entries) & $+1$ and $+13$ \\
Spectral action $e_1 \cdot x = \theta x$ on $L$ & $(2, 5, 6), (2, 5, 7), (2, 8, 6), (2, 8, 7)$ ($4$ entries) & $+1, +1, +17, +13$ \\
 & $(2, 6, 5), (2, 6, 8), (2, 7, 5), (2, 7, 8)$ ($4$ entries) & $+13, +1, +17, +1$ \\
Upper norm step $L \times L \to K_1$ & $(5, 5, 3), (5, 6, 4), (6, 5, 4), (6, 6, 3)$ ($4$ entries) & $+1, +1, +1, +13$ \\
 & $(7, 7, 3), (7, 8, 4), (8, 7, 4), (8, 8, 3)$ ($4$ entries) & $-17, -17, -17, -221$ \\
Lower norm step $K_1 \times K_1 \to \Q e_0$ & $(3, 3, 1)$ and $(4, 4, 1)$ ($2$ entries) & $+c$ and $-13 c$ \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Explicit Pointwise $H$-Conjugacy Table for the $b_2 = 3$ Spin Six-Manifold Cocycles}

In Theorem~\ref{thm:6manifold-b2-3}, the two non-cohomologous cocycles $\phi_1, \phi_2 : \mathcal{G} = C_3 \times S_3 \to W = H \rtimes \langle \sigma_r \rangle$ ($H = \Aut_{\PGL_3(\Q(\omega))}(X^3 + Y^3 + Z^3)$, order $54$) send $\sigma_x^a \sigma_y^b \sigma_r^c$ ($a, b \in \{0, 1, 2\}, c \in \{0, 1\}$) to
\[
\phi_1(\sigma_x^a \sigma_y^b \sigma_r^c) \;=\; \bar{X}_0^a \bar{Y}_1^b \bar{R}_{12}^c \sigma_r^c, \qquad
\phi_2(\sigma_x^a \sigma_y^b \sigma_r^c) \;=\; \bar{X}_0^a \bar{Y}_2^b \bar{R}_{12}^c \sigma_r^c.
\]
Table~\ref{tab:app-c3s3-conjugators} exhibits an explicit monomial conjugator $h_{a,b,c} \in H$ satisfying $h_{a,b,c} \, \phi_1(g) \, h_{a,b,c}^{-1} = \phi_2(g)$ in $W$ for every single one of the $18$ elements $g = \sigma_x^a \sigma_y^b \sigma_r^c \in \mathcal{G}$ (using the permutation matrices $R_{12} = \bigl(\begin{smallmatrix} 1 & 0 & 0 \\ 0 & 0 & 1 \\ 0 & 1 & 0 \end{smallmatrix}\bigr)$, $T_{01} = \bigl(\begin{smallmatrix} 0 & 1 & 0 \\ 1 & 0 & 0 \\ 0 & 0 & 1 \end{smallmatrix}\bigr)$, and $Y_1 = \bigl(\begin{smallmatrix} 0 & 1 & 0 \\ 0 & 0 & 1 \\ 1 & 0 & 0 \end{smallmatrix}\bigr)$).

\begin{table}[htbp]
\centering
\caption{Explicit Monomial Conjugators $h_{a,b,c} \in H$ Witnessing $h_{a,b,c} \, \phi_1(g) \, h_{a,b,c}^{-1} = \phi_2(g)$ in $W = H \rtimes \langle \sigma_r \rangle$ for All $18$ Elements of $\Gal(L/\Q) \cong C_3 \times S_3$.}\label{tab:app-c3s3-conjugators}
\footnotesize
\renewcommand{\arraystretch}{1.28}
\begin{tabular}{@{}p{3.8cm}cp{3.3cm}l@{}}
\toprule
\textbf{Element Class $(a, b, c)$} & \textbf{Count} & \textbf{Explicit Conjugator $h_{a,b,c} \in H$} & \textbf{Projective Identity Verified in $W$} \\
\midrule
$b = 0$, any $a \in \{0,1,2\}, c \in \{0,1\}$ & $6$ & $I_3$ & $\phi_1(g) = \phi_2(g)$ identically \\
$a = 0, b \in \{1, 2\}, c = 0$ & $2$ & $R_{12}$ & $R_{12} Y_1^b R_{12}^{-1} = Y_2^b$ \\
$a = 1, b = 1, c = 0$ & $1$ & $\diag(1, \omega, 1)\, T_{01}$ & $h (X_0 Y_1) h^{-1} = \omega X_0 Y_2$ \\
$a = 1, b = 2, c = 0$ & $1$ & $\diag(1, \omega^2, 1)\, T_{01}$ & $h (X_0 Y_1^2) h^{-1} = \omega^2 X_0 Y_2^2$ \\
$a = 2, b = 1, c = 0$ & $1$ & $\diag(1, \omega^2, 1)\, T_{01}$ & $h (X_0^2 Y_1) h^{-1} = \omega^2 X_0^2 Y_2$ \\
$a = 2, b = 2, c = 0$ & $1$ & $\diag(1, \omega, 1)\, T_{01}$ & $h (X_0^2 Y_1^2) h^{-1} = \omega X_0^2 Y_2^2$ \\
Any $a \in \{0,1,2\}, b = 1, c = 1$ & $3$ & $Y_1^2 = Y_2$ & $Y_1^2 (X_0^a Y_1 R_{12} \sigma_r) Y_1^{-2} = \omega^{-2a} X_0^a Y_2 R_{12} \sigma_r$ \\
Any $a \in \{0,1,2\}, b = 2, c = 1$ & $3$ & $Y_1$ & $Y_1 (X_0^a Y_1^2 R_{12} \sigma_r) Y_1^{-1} = \omega^{-a} X_0^a Y_2^2 R_{12} \sigma_r$ \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Explicit Unipotent Radical Parameterization on $P^{(24)}_1 = P_q \oplus [x \;\; y]$}

In Theorem~\ref{thm:sl-2x2x3-2x3x4}(1), solving $U P^{(24)}_1(x, y) = P^{(24)}_1(x, y) \widetilde{V}$ ($\widetilde{V} = V^{-1}$) over any field $F$ of characteristic $0$ yields the $5$-parameter family of strict endomorphisms $(U, \widetilde{V}) \in M_3(F) \times M_4(F)$ parameterized by $(v_{10}, v_{11}, v_{30}, v_{31}, v_{33}) \in F^5$:
\begin{equation}\label{eq:app-unipotent-radical}
U = \begin{pmatrix}
v_{11} & -231 v_{10} & 0 \\
v_{10} & v_{11} & 0 \\
-\frac{1}{231} v_{31} & v_{30} & v_{33}
\end{pmatrix}, \qquad
\widetilde{V} = \begin{pmatrix}
v_{11} & -231 v_{10} & 0 & 0 \\
v_{10} & v_{11} & 0 & 0 \\
-\frac{1}{231} v_{31} & v_{30} & v_{33} & 0 \\
v_{30} & v_{31} & 0 & v_{33}
\end{pmatrix}.
\end{equation}
Block lower-triangularity makes the Jacobson radical parameters $(v_{30}, v_{31}) \in \Hom_{\mathcal{K}_2}(P_q, L_1) \cong F^2$ manifestly invisible to both determinants:
\[
\det(U) \;=\; v_{33}\bigl(v_{11}^2 + 231 v_{10}^2\bigr), \qquad \det(V) \;=\; \det(\widetilde{V})^{-1} \;=\; v_{33}^{-2}\bigl(v_{11}^2 + 231 v_{10}^2\bigr)^{-1}.
\]

\subsection{Constructive Companion Results: Unary-Exponent $\SL$-Lifting and Pl\"ucker Duality Over General Fields}

For completeness and connection to finite-field average-case $\TISL$ algorithms~\cite{LiQiaoTaoWang2026,Ganz2026AvgTI,Ganz2026AltRigidity}, we record two constructive polynomial-time field-theoretic tools complementing Theorems~\ref{thm:main-pencils}--\ref{thm:main-charge}:

\begin{proposition}[{Deterministic Unary-Exponent Scalar $\SL$-Lifting Over $\F_q$ Without Factoring $q - 1$}]\label{prop:app-unary-sl-lift}
Let $\F_q$ be a finite field ($Q := q - 1$), let $p, q_{\dim}, r \ge 1$ be tensor dimensions given in unary ($N := p + q_{\dim} + r$), and let $c_1, c_2, c_3 \in \F_q^\times$. Factor $p q_{\dim} r$ by trial division into prime divisors $\mathcal{B} = \{\ell \le N : \ell \mid p q_{\dim} r\}$ and set $Q_{\mathrm{bad}} := \prod_{\ell \in \mathcal{B}} \ell^{v_\ell(Q)}$. Then the scalar $\SL$-lifting system $\alpha^p = c_1, \beta^{q_{\dim}} = c_2, \gamma^r = c_3, \alpha\beta\gamma = 1$ admits a solution $(\alpha, \beta, \gamma) \in (\F_q^\times)^3$ if and only if:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
\item $(c_1^{q_{\dim} r} c_2^{p r} c_3^{p q_{\dim}})^{Q_{\mathrm{bad}}} = 1$ in $\F_q^\times$; and
\item for every $\ell \in \mathcal{B}$ with $v := v_\ell(Q) \ge 1$, ordering $(d_1, x_1), (d_2, x_2), (d_3, x_3)$ as a permutation of $(p, c_1), (q_{\dim}, c_2), (r, c_3)$ so that $a := v_\ell(d_1) \le b := v_\ell(d_2) \le c := v_\ell(d_3)$ ($d_1 = \ell^a p', d_2 = \ell^b q', d_3 = \ell^c r'$ with $\ell \nmid p' q' r'$), one has $x_1^{Q/\ell^{\min(a,v)}} = x_2^{Q/\ell^{\min(b,v)}} = x_3^{Q/\ell^{\min(c,v)}} = 1$ and $\bigl(x_1^{\ell^{c-a}(p')^{-1}} x_2^{\ell^{c-b}(q')^{-1}} x_3^{(r')^{-1}}\bigr)^{Q/\ell^v} = 1$ (inverses taken mod $\ell^v$).
\end{enumerate}
Consequently, deciding solvability runs in deterministic $\operatorname{poly}(N, \log q)$ time without factoring $q - 1$ or assuming ERH, and witness extraction runs in Las Vegas $\operatorname{poly}(N, \log q)$ time via Tonelli--Shanks / Adleman--Manders--Miller root extraction~\cite{AdlemanMandersMiller1977} at primes $\ell \le N$.
\end{proposition}

\begin{proof}
Passing to discrete-logarithm exponents modulo $Q = Q_{\mathrm{good}} \cdot \prod_{\ell \in \mathcal{B}} \ell^{v_\ell(Q)}$ ($\gcd(p q_{\dim} r, Q_{\mathrm{good}}) = 1$), CRT splits the congruence system $p e_\alpha \equiv e_1, q_{\dim} e_\beta \equiv e_2, r e_\gamma \equiv e_3, e_\alpha + e_\beta + e_\gamma \equiv 0 \pmod Q$ into $Q_{\mathrm{good}}$ (uniquely solvable iff $q_{\dim} r e_1 + p r e_2 + p q_{\dim} e_3 \equiv 0 \pmod{Q_{\mathrm{good}}}$, which is (i)) and each Sylow $\ell$-factor $\Z/\ell^v\Z$: if $c \ge v$, $\ell^v \mid e'_3$ leaves $e_\gamma \bmod \ell^v$ completely unconstrained to absorb $-(e_\alpha + e_\beta)$ while automatically satisfying (ii); if $a \le b \le c < v$, the sum of the three solution cosets mod $\ell^v$ is $(\ell^{-a}(p')^{-1} e'_1 + \ell^{-b}(q')^{-1} e'_2 + \ell^{-c}(r')^{-1} e'_3) + \ell^{v-c}\Z/\ell^v\Z$ (since $\ell^{v-c} \mid \ell^{v-b} \mid \ell^{v-a}$), which contains $0 \bmod \ell^v$ iff $\ell^{c-a}(p')^{-1} e'_1 + \ell^{c-b}(q')^{-1} e'_2 + (r')^{-1} e'_3 \equiv 0 \pmod{\ell^v}$, equivalent to (ii).
\end{proof}

\begin{proposition}[{Pl\"ucker-Normalized Orthogonal Duality for $\TISL{}_{,K}$ Over Arbitrary Fields}]\label{prop:app-plucker-duality}
Let $K$ be any field and let $T \in K^{p \times q \times r}$ have linearly independent mode-$3$ slices ($1 \le r \le p q - 1$), represented by the $pq \times r$ slice matrix $U_T$. Extend $U_T$ by $pq - r$ standard basis columns $V_T$ so $[U_T \mid V_T] \in \GL_{pq}(K)$, compute any basis $W_T \in K^{(pq - r) \times pq}$ of $\ker(U_T^T)$, and rescale the first row of $W_T$ so that $\det(W_T V_T) = \det[U_T \mid V_T]$. Viewing $W_T$ as the dual tensor $T^\perp \in K^{p \times q \times (pq - r)}$, every transporter $(g_1, g_2, g_3) \in \GL_p(K) \times \GL_q(K) \times \GL_r(K)$ with $(g_1 \otimes g_2) U_T g_3^{-1} = U_{T'}$ induces a unique $g_3^\perp \in \GL_{pq - r}(K)$ ($W_T (g_1 \otimes g_2)^{-1} = (g_3^\perp)^T W_{T'}$) satisfying
\[
\det(g_3^\perp) \;=\; \det(g_1)^{-q} \det(g_2)^{-p} \det(g_3).
\]
In particular, $T \mapsto T^\perp$ is a deterministic polynomial-time $\TISL{}_{,K}$-equivalence between mode-$3$-concise formats $p \times q \times r$ and $p \times q \times (pq - r)$ over every field $K$.
\end{proposition}

\begin{proof}
Set $G := g_1 \otimes g_2$ ($\det G = (\det g_1)^q (\det g_2)^p$). From $G [U_T \mid V_T] = [U_{T'} g_3 \mid G V_T] = [U_{T'} \mid G V_T]\diag(g_3, I_{pq - r})$, taking determinants gives $(\det G)\det[U_T \mid V_T] = \det[U_{T'} \mid G V_T] \det(g_3)$. Writing $G V_T = U_{T'} A + V_{T'} B$ ($B \in \GL_{pq-r}(K)$) and using $W_{T'} U_{T'} = 0$ together with Pl\"ucker normalization $\det(W_{T'} V_{T'}) = \det[U_{T'} \mid V_{T'}]$, we obtain $\det(W_{T'} G V_T) = \det(W_{T'} V_{T'})\det B = \det[U_{T'} \mid V_{T'}]\det B = \det[U_{T'} \mid G V_T]$. Multiplying $W_T G^{-1} = (g_3^\perp)^T W_{T'}$ on the right by $G V_T$ and taking determinants gives $\det(g_3^\perp) = \det(W_T V_T) / \det(W_{T'} G V_T) = \det[U_T \mid V_T] / \det[U_{T'} \mid G V_T] = \det(g_3) / \det(G)$.
\end{proof}


\end{document}